\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,bm,microtype,tikz}
\usepackage[a4paper,textwidth=494pt,textheight=750pt,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue!43!black,citecolor=blue!43!black,urlcolor=blue!50!black]{hyperref}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=0,numbered}
\definecolor{ink}{HTML}{162D43}
\definecolor{ocean}{HTML}{006E70}
\definecolor{moss}{HTML}{2A538A}
\definecolor{umber}{HTML}{965127}
\newcommand{\running}[1]{\markboth{\textsc{#1}}{\textsc{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diff}{\mathrm d}
\newcommand{\cH}{\mathcal H}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\op}{\mathrm{op}}
\allowdisplaybreaks[3]
\AddToHook{cmd/normalsize/after}{\baselineskip=11.2pt\relax\abovedisplayskip=3pt plus 1pt minus .5pt\relax\belowdisplayskip=\abovedisplayskip\relax\jot=1.8pt\relax}

\newcommand{\archivefile}[2]{\href{https://github.com/michaeliu4/symmetric-gaussian-isoperimetry/blob/c4a73b128488784d2da5e0927e191e3098b36150/#1}{#2}}
\newcommand{\archivefolder}[2]{\href{https://github.com/michaeliu4/symmetric-gaussian-isoperimetry/tree/c4a73b128488784d2da5e0927e191e3098b36150/#1}{#2}}
\usepackage{array}\providecommand{\mathscr}{\mathfrak}
\title[Symmetric Gaussian isoperimetry]{Symmetric Gaussian isoperimetry\\ in prescribed dimension}
\author{Mingchang Liu}
\hypersetup{pdftitle={Symmetric Gaussian isoperimetry in prescribed dimension},pdfauthor={Mingchang Liu}}
\date{}
\begin{document}
\frenchspacing
\medmuskip=3.5mu plus 2mu minus 3mu
\thickmuskip=4mu plus 3mu
\begin{abstract}
We classify the sets symmetric about the origin that minimize Gaussian
perimeter at each mass in every finite dimension. Above half mass
the minimizers are round cylinders. As the mass decreases, every
rank occurs in order from one to the ambient dimension, with exactly two
adjacent ranks minimizing at each transition. At half mass only the
centered ball and its complement minimize. Complementation settles
smaller masses. A sweep by symmetric sets controls the profile near
half mass. Computer-assisted comparisons at changes of rank rule
out a smaller perimeter and exclude further ties.
\end{abstract}
\maketitle

\bookmark[level=0,dest=section.1]{I. The theorem and geometric reductions}
\section{Introduction}\label{sec:intro}
\running{1.\enspace The symmetric Gaussian profile}
Of the centered ball, circular cylinder and slab of Gaussian mass
$0.67$ in $\R^3$, the cylinder has least perimeter. Can any other
set symmetric about the origin do better? Theorem~\ref{thm:1.3} gives uniqueness
up to rotation at this mass and classifies all minimizers in general.

Let $\gamma_n$ be standard Gaussian measure on $\R^n$, abbreviated to
$\gamma$ when the dimension is clear. For a set of locally finite perimeter let
\[
 P_\gamma(E)=(2\pi)^{-n/2}\int_{\partial^*E}e^{-|x|^2/2}\,\diff\cH^{n-1}(x).
\]
Set $P_\gamma(E)=+\infty$ otherwise.
Throughout, sets are taken up to null sets, and \emph{even} means $E=-E$.
For $0<p<1$ put
\[
 I_n(p)=\inf\{P_\gamma(E): E\subset\R^n\text{ even},\ \gamma_n(E)=p\},
 \qquad I_\infty(p)=\inf_{n\ge1} I_n(p).
\]
Taking a product with a line gives $I_{n+1}\le I_n$. Complementation
preserves perimeter, so it suffices to study $m=\max(p,1-p)$.

A round cylinder of rank $k$ is a centered ball in $k$ coordinates
times the full space in the remaining coordinates, up to rotation.
Write $F_k$ and $\rho_k$ for the distribution function and density of
the length of a standard Gaussian vector in $\R^k$. The cylinder of
mass $m$ has radius $R_k(m)=F_k^{-1}(m)$ and perimeter $j_k(m)=\rho_k(R_k(m))$.
Write
\[
 J_n(m)=\min_{1\le k\le n}j_k(m),\qquad J(m)=\inf_{k\ge1}j_k(m)
\]
over integer ranks. We call a rank attaining $J_n(m)$ a winning rank in
dimension $n$.

Barthe \cite{ref5} raised the symmetric problem. For the round-cylinder
conjecture see \cite[Conjecture~1.3]{morgan} and \cite[Conjecture~1.1]{ref20}.

\begin{theorem}[Symmetric Gaussian profile]\label{thm:1.3}
For $n\ge1$ and $0<p<1$ set $m=\max(p,1-p)$. Then
\begin{equation}\label{eq:1.4}
 I_n(p)=J_n(m).
\end{equation}
For $p>1/2$ the minimizers are precisely the round cylinders of
winning rank in $\R^n$. At $p=1/2$ only the centered ball and its
complement minimize. For $p<1/2$ take complements.
Over all dimensions,
\begin{equation}\label{eq:1.3}
 I_\infty(m)=J(m).
\end{equation}
\end{theorem}

Let $\tau_k$ be the mass at which ranks $k$ and $k+1$ tie.
The sequence $\tau_k$ decreases strictly to $1/2$
(Proposition~\ref{prop:8.1}). As the mass decreases from one,
the unrestricted problem visits every rank in order, as Morgan
predicted (see \cite[Conjecture~1.14]{morgan}). In dimension $n$ the
sequence stops at $n$. Exactly the two adjacent ranks minimize at
each transition. For $n\ge2$ the last tie visible in that
dimension is at $\tau_{n-1}$. At $\tau_n$ the unrestricted problem
has two winners, but only the cylinder of rank $n$ fits in $\R^n$.
This gives the contact used in Section~\ref{sub:ties}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.94pt,y=.87pt,line cap=round,line join=round]
\begin{scope}[shift={(73,14)},color=ocean]
\fill[ocean!9] (0,0) circle(29);
\draw[thick] (0,0) circle(29);
\draw[thin] (-29,0) arc[start angle=180,end angle=360,x radius=29,y radius=9];
\draw[thin,densely dashed] (-29,0) arc[start angle=180,end angle=0,x radius=29,y radius=9];
\draw[thin,densely dashed] (0,29) arc[start angle=90,end angle=-90,x radius=10,y radius=29];
\draw[thin] (0,29) arc[start angle=90,end angle=270,x radius=10,y radius=29];
\end{scope}
\begin{scope}[shift={(216,14)},color=moss]
\fill[moss!9] (-19,-25)--(-19,25) arc[start angle=180,end angle=0,x radius=19,y radius=6]--(19,-25) arc[start angle=0,end angle=-180,x radius=19,y radius=6];
\draw[thick] (-19,-25)--(-19,25) (19,-25)--(19,25);
\draw[thin] (0,0)ellipse(19 and 6);
\draw[thin,densely dashed] (0,25)ellipse(19 and 6) (0,-25)ellipse(19 and 6);
\draw[thin,->] (0,18)--(0,38);
\draw[thin,->] (0,-18)--(0,-38);
\end{scope}
\begin{scope}[shift={(359,14)},color=umber]
\fill[umber!9] (-26,-24)--(9,-24)--(26,-11)--(26,24)--(-9,24)--(-26,11)--cycle;
\filldraw[draw=umber,fill=umber!12,densely dashed] (-26,-24)--(-9,-11)--(-9,24)--(-26,11)--cycle;
\filldraw[draw=umber,fill=umber!13,densely dashed] (9,-24)--(26,-11)--(26,24)--(9,11)--cycle;
\draw[thick] (-26,-24)--(-26,11) (-9,-11)--(-9,24) (9,-24)--(9,11) (26,-11)--(26,24);
\draw[thin,<->] (0,-34)--(0,34);
\draw[thin,<->] (-34,-26)--(34,26);
\end{scope}
\foreach \x/\name/\eqn/\clr in {73/{Ball, rank 3}/{x^2+y^2+z^2\le r^2}/ocean,216/{Cylinder, rank 2}/{x^2+y^2\le r^2}/moss,359/{Slab, rank 1}/{|x|\le r}/umber}{
\node[font=\sffamily\bfseries\small,text=\clr] at (\x,-37){\name};
\node at (\x,-54){$\eqn$};
}
\draw[line width=3pt,ocean] (10,-82)--(130.48,-82);
\draw[line width=3pt,moss] (130.48,-82)--(179.96,-82);
\draw[line width=3pt,umber] (179.96,-82)--(422,-82);
\foreach \x/\m in {10/0.50,130.48/0.6462,179.96/0.7063,422/1.00}{
\draw[ink,thin] (\x,-78)--(\x,-86);
\node[font=\small] at (\x,-96){$\m$};}
\node[font=\small] at (438,-82){$m$};
\draw[fill=white,draw=umber,thick] (422,-82) circle(2.6);
\fill[draw=white,fill=ink] (150.08,-82) circle(2.8);
\node[font=\small\sffamily,text=ocean] at (69,-72){Ball};
\node[font=\small\sffamily,text=moss] at (155,-72){Cylinder};
\node[font=\small\sffamily,text=umber] at (302,-72){Slab};
\end{tikzpicture}
\caption{Minimizers in $\R^3$ for $1/2\le m<1$. Arrows indicate unbounded directions.
The ball and cylinder tie at $\tau_2$, the cylinder and slab at $\tau_1$.
The transition masses are rounded. The ball's complement also minimizes at $1/2$.
The dot marks $m=0.67$.}\label{fig:three}
\end{figure}

The cylinder in Figure~\ref{fig:three} has mass $1-e^{-r^2/2}$.
Differentiating in $r$ gives its perimeter. At mass $0.67$ this is
$.33\sqrt{-2\log .33}\simeq .49139$, compared with $.49255$
for the ball and $.49647$ for the slab (Appendix~\ref{sub:8.4}).

\subsection{Why the dimension matters}
At half mass the minimum in $\R^3$ is about $.57834$. As the
dimension grows it decreases to $1/\sqrt\pi$, never attained.
Chen \cite[Theorem~1.1 and Remark~1.4]{ref10} states \eqref{eq:1.3}
and gives a sufficient dimension threshold away from half mass.
For $m>1/2$, \eqref{eq:1.3} fixes the value in $\R^n$ whenever
a winning cylinder for $J$ fits. In smaller dimensions we must prove
that the ball minimizes. For $n\ge3$, equality with the ball at one
mass above $1/2$ propagates down to half mass.

\begin{proposition}[One contact]\label{prop:10.1}
Let $n\ge3$. If $I_n(a)=j_n(a)$ for some $1/2<a<1$, then
$I_n(m)=j_n(m)$ for all $1/2\le m\le a$.
\end{proposition}

The perimeter of a growing ball peaks at radius $\sqrt{n-1}$,
before it reaches half mass. A bound at half mass alone would
therefore miss the peak. Section~\ref{sec:9} shows that every
continuous sweep by even sets from the empty set to $\R^n$ must
reach at least this perimeter. If the right derivative satisfies
$I'_{n,+}(1/2)>j_n'(1/2)$ (Corollary~\ref{cor:10.concavity} gives its existence),
Section~\ref{sec:10} constructs a sweep below it. An exterior tube
estimate then propagates the resulting slope bound to the given contact.

\subsection{When the dimension can vary}
Away from half mass, Heilman \cite[p.~4]{ref15} conjectured finite
attainment. Chen's formula implies it. Section~\ref{sec:B} proves it
directly in Gaussian space. Write $\lambda=H-x\cdot\nu$
for the first variation slope, or pressure. Here $\nu$ is the outer
normal and $H$ is the sum of principal curvatures, positive on spheres.
Complementation reverses the sign of $\lambda$.
\begin{proposition}[Finite attainment]\label{prop:B.1}
For $1/2<m<1$ some finite dimension attains $I_\infty(m)$.
Every set attaining it is, after rotation, a centrally symmetric compact convex body with
smooth boundary times a linear space. If the convex factor has dimension
$\ell\ge2$, its pressure $-b$ satisfies
\begin{equation}\label{eq:B.1}
 b\ge\sqrt\pi\,(m-\tfrac12)>0,\qquad (\ell+1)b^2\le4 .
\end{equation}
The lower bound for $b$ also holds for $\ell=1$.
For $0<p<1/2$ the complementary assertion holds.
\end{proposition}
Thus one dimension suffices on each compact subinterval of $(1/2,1)$.
Section~\ref{sec:B} varies mass slightly as dimension grows, using
the local variations of Sections~\ref{sub:10.1}--\ref{sub:10.2}
independently of the sweep and one-contact results.

\subsection{Why a change of rank matters}
Plot perimeter against exterior mass $1-m$, so that pressure $-b$
corresponds to slope $b$. Suppose $I_\infty=J$
on $[\tau_8,1)$ but $I_\infty<J$ somewhere else. A contraction of
$J$ about the origin then touches $I_\infty$ locally from below
(Figure~\ref{fig:contact}, p.~\pageref{fig:contact}). The point for a minimizer of mass $v$
lies on the same ray as the point for a cylinder of mass $w<v$,
\[
 \frac{I_\infty(v)}{1-v}=\frac{J(w)}{1-w},\qquad
 \text{contraction factor}=\frac{1-v}{1-w}.
\]
Contraction preserves both the slope and the product of height and
second derivative. If $b$ equals a branch slope, the second variation
gives $\E[x\cdot\nu]\le R$, where $R$ is the branch radius and $\E$
denotes the Gaussian surface average on the minimizer. Since the two
sets have the same ratio of exterior mass to perimeter, the tube
estimate~\eqref{eq:10.3} gives $\E[x\cdot\nu]\ge R$. Equality forces
a round cylinder (Lemma~\ref{lem:one-sided}), contrary to the deficit.
Hence $w=\tau_k$. Even when the profiles agree we must ask whether
a third minimizer can tie the two cylinders.

\subsection{Deduction of the main theorem}\label{sub:ties}
Proposition~\ref{assembly} excludes both possibilities using
Sections~\ref{out-section}--\ref{lg-section} and the checks in Section~\ref{sec:complete}.

\begin{proof}[Proof of Theorem~\ref{thm:1.3} from these results]
Proposition~\ref{assembly} gives $I_\infty=J$ on $[\tau_8,1)$.
If the value were smaller anywhere else,
Theorem~\ref{main}, using Proposition~\ref{prop:B.1}, would produce
a contact with $v>w$ in the sense of Definition~\ref{def:contact}.
Proposition~\ref{assembly} excludes it. This proves \eqref{eq:1.3}.

It remains to pass from the unrestricted value to a fixed dimension.
For example, in dimension three the tie between ranks three and four
determines the value at one mass even though rank four is unavailable.
For $n\ge3$ and $m\ge\tau_n$, Proposition~\ref{prop:8.1} gives
\[
 J(m)=I_\infty(m)\le I_n(m)\le J_n(m)=J(m).
\]
In particular $I_n(\tau_n)=j_n(\tau_n)$. Proposition~\ref{prop:10.1}
now gives $I_n=j_n=J_n$ down to half mass. The ball continues to
minimize up to $\tau_{n-1}$, where rank $n-1$ first matches its perimeter.
Section~\ref{sub:11.1} treats dimensions one and two.
Thus \eqref{eq:1.4} holds, and $I_n(1/2)=j_n(1/2)>1/\sqrt\pi$
in each finite dimension.

Section~\ref{sub:11.2} gives rigidity at half mass, on each smooth
branch and at a crossing when the pressure equals $j_k'$ for a winning rank $k$.
At any crossing $\tau_k$ with $n\ge k+1$, both ranks fit. Hence
every minimizer in $\R^n$ there attains $I_\infty(\tau_k)$.
Proposition~\ref{assembly} settles the first eight crossings.
For $k\ge9$, first variation places the pressure between the two
branch slopes. Strictly intermediate pressure would give a contact
with $v=w$, excluded by Proposition~\ref{assembly}. If $n\le k$,
the finite-dimensional profile is smooth at $\tau_k$.
Complementation gives the remaining cases.
\end{proof}

\subsection{Background and proof materials}
Barthe \cite{ref5} studied an anisotropic version for unconditional sets.
Barchiesi and Julin \cite[Corollary~1]{ref4} proved that strips minimize
at masses close to one. Barchiesi, Cagnetti and Julin
\cite[Theorem~1]{ref3} introduced a double-arc rearrangement that
does not increase perimeter for unconditional sets.
For the planar classification see Z.~Liu \cite[Theorem~1.1]{plane}
and Milman \cite[Theorem~1.2]{ref20}. We use Milman's theorem
in the plane and in the comparison in higher dimensions.
Heilman proves convexity up to complementation when a minimizer
remains minimizing after taking a product with a line
\cite[Theorem~2.4]{ref15}. His classification
\cite[Theorem~1.18]{bubbles} assumes stabilization and a curvature
condition.

Chen's proof of \eqref{eq:1.3} uses a classification in real
projective space. Appendix~\ref{sub:11.3} examines the balance
condition in the preprint of Viana \cite[Lemma~4.2]{ref30}.
The example in \cite[Section~11.3]{vone} violates this condition
at a critical point. Proposition~\ref{prop:torus} exhibits the
failure at the max--min level itself. The example does
not contradict the classification.

The earlier paper on perimeter and noise stability \cite[Sections~8--11]{vone}
gave the ordering, sweep bound and one-contact principle of
Propositions~\ref{prop:8.1}, \ref{prop:9.1} and~\ref{prop:10.1}.
Its Theorem~1.3 assumed Chen's formula above half mass and gave rigidity
at half mass and on branches with a unique winning rank. Appendix~B there
proved finite attainment (Proposition~\ref{prop:B.1} here) and reduced a possible deficit to a crossing.
The present paper gives a direct proof in Gaussian space and
classifies the minimizers at ties. It revises \cite{standalone},
expanding the comparisons and the accompanying computations.

Section~\ref{short-assembly} (p.~\pageref{short-assembly}) assembles
the comparison estimates. Table~\ref{tab:routes} gives the argument
for each remaining rank and dimension. Sections~\ref{out-section}--\ref{lg-section}
use the appendices, the linked proof notes and two collections
of programs. The ancillary files give a second computation for
the five crossings in Section~\ref{lk-section}. See
Section~\ref{sec:methodology} (p.~\pageref{sec:methodology}) for
the scope of the ancillary checks and instructions for both collections.

\section*{Methodology}
\subsection*{AI statement}
From September to December 2026 I developed this work with AI assistance.
I explored a spherical approach and reviewed the literature with
OpenAI's GPT-6 Astra. With GPT-6 I proved the one-contact principle
and finite attainment in \cite{vone}. To dispense with Chen's formula,
I returned to the Gaussian argument of
\cite[Proposition~B.2 and Appendix~C.1]{vone} and rescaled the cylinder
profile. GPT-6.2 Astra proposed geometric comparisons and wrote code to
check them. I also used these comparisons to exclude intermediate
pressure at a tie. I developed the proofs and drafted the paper with
GPT-6.2 Astra and Anthropic's Claude Fable 5.2. The AI models identified
a missing starting bound in Section~\ref{cp-entry}, now supplied by
Lemma~\ref{lem:debit}. I used GPT-6.3 Astra, Claude Fable 5.2 and
Google's Gemini Neon to review the exposition, selected proof steps
and references. I take full responsibility for the mathematics and
the text.

\subsection*{Computations and data access}
The programs assume the geometric and spectral reductions and use
rational and interval arithmetic to bound expressions over whole
parameter regions. In Sections~\ref{lk-section}--\ref{lg-section}
these checks cover 252 pairs of rank and effective dimension.
The \href{https://github.com/michaeliu4/symmetric-gaussian-isoperimetry/tree/c4a73b128488784d2da5e0927e191e3098b36150}{computation archive}
(revision \texttt{c4a73b128488}) contains the original programs, inputs
and outputs. Its proof notes supply part of the argument. Neither
invocation of \nolinkurl{verify.py} regenerates every certificate. The
\href{https://hexagonmath.org/2612.03860v2}{source of Hexagon 2612.03860v2}
contains the supplementary checks, including a separate calculation
for the five crossings in Section~\ref{lk-section}. The calculations
use Python 3.12, SymPy, python-flint and Node.js. Section~\ref{sec:methodology}
gives the instructions for both collections, identifies corrections to
the notes and distinguishes fresh calculations from checks of recorded
outputs.

\section{Which cylinder ranks occur?}\label{sec:8}
\running{2.\enspace Which cylinder ranks occur?}

Extend $j_k=\rho_k\circ R_k$ to real ranks $k\ge1$ using the density
\[
 \rho_k(r)=\frac{2^{1-k/2}}{\Gamma(k/2)}r^{k-1}e^{-r^2/2},
 \qquad r>0.
\]
Here $R_k$ is the quantile function of $\rho_k$.

\begin{proposition}\label{prop:8.1}
For each real $k\geq1$, the equation $j_k(\tau_k)=j_{k+1}(\tau_k)$ has a
unique solution in $(0,1)$. For integer $k\geq1$, the numbers $\tau_k$ decrease
strictly to $1/2$, and $\tau_3<0.630$. For every integer $N\geq1$,
\[
 \min_{1\leq k\leq N}j_k(m)=
 \begin{cases}
 j_N(m),&1/2\leq m\leq\tau_N,\\
 \inf_{k\geq1}j_k(m),&\tau_N\leq m<1,
 \end{cases}
\]
over integer ranks. Among all integer ranks, $k$ alone wins on $(\tau_k,\tau_{k-1})$,
where $\tau_0=1$, and $j_k(m)<j_k(1-m)$ for $1/2<m<1$.
\end{proposition}

After proving single crossing, we show that no rank is skipped.
Starting at radius $\sqrt{k}$ and differentiating in the rank, we
find for each real $k\ge4$ a mass at which it beats every other real
rank at least four. Appendix~\ref{sec:ranks-app} treats the first three
integer ranks by explicit comparison.

\subsection{Single crossings}\label{sub:8.1}
For $1\leq k<l$, independent Gamma increments show that
$R_l(m)-R_k(m)>0$. This difference tends to zero at both endpoints. At the
upper endpoint, use
\[
 \frac{\rho_l(y+h)}{\rho_k(y)}\longrightarrow0
 \qquad(y\longrightarrow\infty)
\]
for every fixed $h>0$, and integrate over the tail.

At a stationary point of the quantile difference, write
$x=R_k(m)$ and $h=R_l(m)-x$. The function
$H(y)=F_l(y+h)-F_k(y)$ satisfies $H(x)=H'(x)=0$. For
$q(y)=\rho_l(y+h)/\rho_k(y)$,
\[
 (\log q)'=\frac{l-1}{y+h}-\frac{k-1}{y}-h.
\]
After multiplication by $y(y+h)$, the right side is a concave quadratic
nonpositive at zero. Thus $q$ can only decrease, increase, and decrease, with
phases possibly absent. At a root of $q=1$ in the first decreasing phase,
including its right endpoint, integration from zero gives $H>0$, since
$H(0)>0$. At such a root in the last decreasing phase, including its left
endpoint, integration back from infinity again gives $H>0$. Consequently
$q'(x)>0$ and $H''(x)>0$. Implicit differentiation now shows that the quantile
difference has strictly negative second derivative at every stationary point.
It therefore has exactly one critical point, a maximum. Its derivative
$1/j_l-1/j_k$ changes sign once, from positive to negative.
Thus $j_k>j_l$ before their crossing, and $j_k<j_l$ afterwards.

For the last assertion of Proposition~\ref{prop:8.1}, $j_1$ decreases. For
$k>1$, differentiation gives
\[
 j_k''=-\frac{1+(k-1)/R_k^2}{j_k}.
\]
The function $j_k(1-m)-j_k(m)$ is zero at both ends of $[1/2,1]$. At any
nonpositive interior minimum, the displayed identity would make its second
derivative strictly negative. Hence it is positive in the interior.

To identify the lower envelope, it remains to order the adjacent crossings.
Once they are in decreasing order, chaining these signs shows that rank $k$
wins on $(\tau_k,\tau_{k-1})$. The proof of this ordering occupies
Appendix~\ref{sec:ranks-app}.
We also record the median estimate used later in the half-mass comparison.

\begin{lemma}\label{lem:8.3}
For $n\geq2$, the median $t_n=R_n(1/2)^2$ satisfies
\[
 n-\frac23<t_n<n\exp\left(-\frac{2}{3n}\right).
\]
\end{lemma}

We prove the lemma in Appendix~\ref{sub:8.2}.

\section{The least maximal perimeter of an even sweep}\label{sec:9}
\running{3.\enspace The least height of an even sweep}

\begin{proposition}\label{prop:9.1}
Let $n\geq3$ and $C=\rho_n(\sqrt{n-1})$. Let $E_t=-E_t$,
$0\leq t\leq1$, be continuous in Gaussian symmetric
difference, with $E_0=\varnothing$ and $E_1=\R^n$. Then
\[
  \sup_{0\leq t\leq1}P_\gamma(E_t)\geq C.
\]
The least possible maximal perimeter is $C$, attained by a sweep
of increasing centered balls.
\end{proposition}

Put $d=n-1$. We approximate sets by functions near $\pm1$.
The limiting mountain-pass interface has area at most the height of
every sweep. The ball sweep bounds this area by $C$, forcing
multiplicity one. The even index bound gives regularity and mean convexity.

Ketover and Zhou \cite{kz} developed Gaussian area min--max theory in
$\R^3$. For the Allen--Cahn approach to min--max see Guaraco
\cite{guaraco} and, for stable interfaces, Tonegawa and Wickramasekera
\cite{tw}. On closed manifolds Dey \cite{dey} compared the Almgren--Pitts
and Allen--Cahn widths. Gaspar \cite{gaspar} and Hiesmayr \cite{hies}
proved limiting index bounds, the latter in the two-sided case.
Here the conformal metric is incomplete and the even path is continuous
only in measure. We therefore supply the interpolation, tail control
and index transfer needed in this setting.

\subsection{The diffuse minimax problem}\label{sub:9.1}
Put
\[
 h(x)=\exp\!\left(-\frac{|x|^2}{2d}\right),\qquad
 g=h^2\diff x^2,\qquad a_n=(2\pi)^{-n/2}.
\]
Since the $d$-area element of $g$ is $h^d\diff\cH^d$, Gaussian
perimeter is $a_n$ times area in $g$. Choose a smooth even double
well $W$, equal to $(1-t^2)^2/4$ near $[-1,1]$, with bounded second
derivative, uniformly convex for $|t|\geq .9$, and quadratic near infinity.
Set
\[
 \sigma=\int_{-1}^1\sqrt{2W(t)}\,\diff t,
 \qquad
 \mathcal E_\eps(v)=\frac{a_n}{\sigma}
 \int\left(\frac\eps2|\nabla_gv|^2+\frac{W(v)}\eps\right)
       \diff\operatorname{vol}_g.
\]
Let $c_\eps$ be the infimum of the maximal energy over continuous
paths from $-1$ to $1$ in the even subspace of $H^1(g)$.
The even index is the maximal dimension of an even subspace on which
the second variation is negative definite, without a volume constraint.

\begin{lemma}\label{lem:9.minimax}
For each $\eps>0$, the level $c_\eps$ is attained by a smooth even
critical point $v_\eps$ with $|v_\eps|\leq1$. Its index in the even
subspace is at most one. Moreover,
$\liminf_{\eps\downarrow0}c_\eps>0$.
\end{lemma}

\begin{proof}
The Gaussian Poincar\'e inequality for the integrable weight $h^{n-2}$,
with the mean anchored on $B_1$, gives
\[
 \int v^2h^{n-2}\,\diff x
 \leq C_n\left(\int|\nabla v|^2h^{n-2}\,\diff x
                  +\int_{B_1}v^2\,\diff x\right).
\]
To avoid assuming the left side finite, apply the inequality to
$\max\{-T,\min\{v,T\}\}$, compare global and local means by
Cauchy--Schwarz, and let $T\to\infty$ by Fatou.
The tail factor $h^n/h^{n-2}\leq e^{-R^2/d}$ outside $B_R$, together
with Rellich compactness on balls, proves $H^1(g)\Subset L^2(g)$.
It also makes $\mathcal E_\eps$ a $C^2$ functional: if $v_i\to v$
in $H^1(g)$, the bounded multipliers $W''(v_i)$ converge in measure
and act uniformly convergently on the precompact image of the Sobolev
unit ball, by a finite-net argument.

Exhaust the even space by finite-dimensional spaces spanned by $1$
and even $C^\infty_c$ functions. The preceding estimate permits outer
cutoff, then even mollification, so their union is dense. Orthogonal
projections converge uniformly on compact paths, so their minimax
levels decrease to $c_\eps$. In each space the wells are strict
nondegenerate minima. Small linear perturbations are proper Morse
functions for almost every parameter, by Sard's theorem for the gradient.
At the first level joining the two well components there is an index-one
critical point: only a one-cell can join components, even if several
cells attach at that level \cite[Theorems~3.1--3.2 and Remark~3.3]{ref21}.

For fixed $\eps$, quadratic growth gives
\[
 \mathcal E_\eps(v)\geq a_\eps\|v\|_{H^1(g)}^2-b_\eps,
 \qquad a_\eps>0,
\]
uniformly over the finite-dimensional approximating spaces. Small linear perturbations preserve this
bound with $a_\eps/2$ and a larger constant. Their joining sublevels
are therefore uniformly bounded. In each fixed space, small disjoint
spheres about the wells give a barrier. The perturbed minima approach
the wells, and their connecting short segments stay below it.
Uniform convergence on bounded sets now compares the joining levels
in both directions. Removing the perturbation gives a critical point
of index at most one by continuity of the Hessian.

As the spaces increase, take a weak $H^1(g)$ and strong $L^2(g)$ limit.
Testing the projected equation against the critical point minus the
projection of its limit gives strong gradient convergence. Density gives
criticality, and any negative two-plane would persist under projection.
Reflection makes the first variation vanish on odd tests as well.
Testing above $1$ and below $-1$ gives $|v_\eps|\leq1$. Local elliptic
regularity gives smoothness.

If $c_\eps\to0$ along a sequence $\eps\downarrow0$, clip almost
minimizing paths to $[-1,1]$ and choose a zero-$g$-mean state on each.
Its potential integral tends to zero, as does the local total variation
of $\int_0^v\sqrt{2W(t)}\,\diff t$. Local BV compactness and
connectedness give a single pure phase in the limit. Boundedness by one
and finite $g$-volume then contradict the zero mean.
\end{proof}

\subsection{Interpolating an arbitrary path}\label{sub:9.2}
The interpolation below permits concentration of perimeter in an active
cell: erasing that cell before replacing it avoids charging its old
and new interfaces simultaneously.

\begin{lemma}\label{lem:9.interpolation}
If the path in Proposition~\ref{prop:9.1} has
$M=\sup_tP_\gamma(E_t)<\infty$, then
\begin{equation}\label{eq:9.1}
 \limsup_{\eps\downarrow0}c_\eps\leq M.
\end{equation}
\end{lemma}

\begin{proof}
Fix $\zeta>0$. Intersect the path with a large $B_R$, adding at most
$\rho_n(R)<\zeta$ to the perimeters by submodularity. Choose a mesh
$\ell$ with $C_n\ell^d<\zeta$, and finitely many samples with
consecutive Gaussian symmetric differences at most $\zeta\ell$.
Even convolution and a regular coarea level approximate these by
smooth even sets in $B_{R+1/2}$, within $\zeta\ell$ in measure and
$\zeta$ in excess perimeter. Keep the endpoints $\varnothing,B_R$.

Choose a smooth increasing odd transition $q$, constant at the wells
outside $[-K,K]$, with
\[
 \int_\R\left(\frac{(q')^2}{2}+W(q)\right)\diff t
       \leq(1+\zeta)\sigma.
\]
It is obtained by truncating $q'=\sqrt{2W(q)}$ and smoothing the
joins to the wells. Put $h_0=\max\{h,h(R+1)\}$. With $\delta_A$
the signed distance positive inside $A$, define
\[
 v_A=q(h_0\delta_A/\eps),\qquad v_\varnothing=-1.
\]
For each smooth sample, normal coordinates give energy-measure
convergence to its Gaussian perimeter measure times
$\sigma^{-1}\int_\R((q')^2/2+W(q))$.

For consecutive samples $A_1,A_2$, shift a rectangular grid of mesh
$\ell$ in a centered box containing $B_{R+2}$ and add its reflected
planes. Averaging the offsets bounds the Gaussian face area in the
disagreement by
\[
 O_n\!\left(\frac{\gamma(A_1\mathbin\triangle A_2)}\ell\right)
       =O_n(\zeta).
\]
Choose offsets also avoiding perimeter mass on faces. Reflected planes
only subdivide cells, whose sides remain at most $\ell$.
Pair cells by negation, allowing one central cell. Replace pairs with
nonpositive net interior-perimeter change first, then the others.
Every completed interior total stays below the larger endpoint total.

For the union $B$ of completed closed cells, put $v_i=v_{A_i}$ and
\[
 S_B=\begin{cases}
  \operatorname{med}(v_1,v_2,v_B),&v_1\leq v_2,\\
  \operatorname{med}(v_1,v_2,-v_B),&v_1>v_2.
 \end{cases}
\]
This selects $v_2$ where $v_B=1$ and $v_1$ where $v_B=-1$.
The formulas agree at equality and follow one input gradient almost
everywhere. The mask adds energy only on the disagreement, costing
$O_n(\zeta)+o(1)$ at fixed grid as $\eps\downarrow0$.
Indeed edge tubes have volume $O_R(\eps^2)$. Overlap of a face tube
with the sample layers has volume $o(\eps)$ because the sample
perimeters charge no face. The sample energy in these tubes vanishes.
Elsewhere integration normal to the face gives the face-area bound.
Distance to the union $B$ avoids seams between completed cells. Thus
\begin{equation}\label{eq:9.completed-states}
 \mathcal E_\eps(S_B)
 \leq(1+\zeta)\max\{P_\gamma(A_1),P_\gamma(A_2)\}
                 +C_n\zeta+o(1),
\end{equation}
uniformly over the finitely many completed states.

To join successive states, erase the active pair and reverse the
erasure for the new state. For a box of center $y$ and half-sides $b_i$,
put
\[
 w_L(x)=q\!\left(\frac{h_0(x)}\eps
                 \min_i\{b_i+L-|x_i-y_i|\}\right).
\]
Use $\widehat w_L(x)=\max\{w_L(x),w_L(-x)\}$ and the erased state
$\min\{S_B,-\widehat w_L\}$, increasing $L$ from $-2\ell$ to
$2r_\eps$, where $r_\eps=K\eps/\inf h_0$.
Initially the mask is $-1$ for small $\eps$, since $b_i\leq\ell/2$.
Outside the $r_\eps$-collar of the active boxes, the old and new unions
coincide on $B_{r_\eps}(x)$, so their signed distances truncated at
$\pm r_\eps$, and hence their selections, agree. Within this collar
the final mask is $1$. The two final erased states therefore agree
exactly. At fixed $\eps$ the masks are continuous in $H^1(g)$ by
dominated convergence on their bounded transition region. The Sobolev
chain rule and almost-everywhere gradient formulas give the same
continuity for minimum, maximum and median, hence for this path.

Only moving faces where the selection differs from $-1$ add energy.
They lie in $B_{R+1}$ for small $\eps$, where $h_0=h$, since the
samples lie in $B_{R+1/2}$ and the selection lies between them.
Slice where a coordinate realizes the minimum in $w_L$. Its argument
has derivative $\pm h/\eps+O_R(1)$ in that coordinate and $O_R(1)$
in the others. The one-dimensional bound for $q$ gives cost per unit
projected area at most $(1+\zeta)\sup a_nh^d+o(1)$.
All other sides have length $O(\ell)$, so the cost is
$O_n(\ell^d)+o(1)$ uniformly in $L$, even when a face collapses.
The lattice energy inequality gives
\begin{equation}\label{eq:9.active-mask}
 \mathcal E_\eps(\min\{S_B,-\widehat w_L\})
       \leq\mathcal E_\eps(S_B)+C_n\ell^d+o(1)
\end{equation}
for both states. Concatenating erasure and reverse erasure joins them
at the bounds in~\eqref{eq:9.completed-states}--\eqref{eq:9.active-mask},
regardless of the active cell's interior perimeter.

Finally join $B_R$ to the whole space by $q(h_0(s-|x|)/\eps)$,
$s\geq R$. In $B_{R+1}$ the cost is at most $1+\zeta$ times the
radial perimeter tail, up to $o(1)$. Outside, the two radial factors
after change of variables are
\[
 r^dh^{n-2}h_0\quad\hbox{and}\quad r^dh^n/h_0.
\]
For large $R$ both decrease from $(R+1)^de^{-(R+1)^2/2}$.
At fixed $\eps$ this path converges in $H^1(g)$ to $1$ as $s\to\infty$.

With samples, grids, $q$ and $R$ fixed, let $\eps\downarrow0$.
The maximal energy is at most
$(1+\zeta)(M+O_n(\zeta))+O_n(\ell^d)$ plus the radial tail.
Let $R\to\infty$, rebuilding the finite approximation as needed,
then $\zeta\downarrow0$ with $C_n\ell^d<\zeta$.
\end{proof}

\subsection{A nonzero limit with no lost area}\label{sub:9.3}
Applying Lemma~\ref{lem:9.interpolation} to centered balls and using
Lemma~\ref{lem:9.minimax}, choose a subsequence with $c_\eps\to c$,
$0<c\leq C$. In Euclidean coordinates Gaussian stationarity is
$H=x\cdot\nu$. Dilation by $\sqrt2$ gives the convention
$H=x\cdot\nu/2$ used in the classification below.

\begin{lemma}\label{lem:9.limit}
The critical points have a subsequence converging locally to an even
phase and a nonzero integral interface $V$. In Euclidean coordinates,
$V$ has multiplicity one and satisfies
\begin{equation}\label{eq:9.stationarity}
 a_n\int h^d\,\diff\|V\|=c,\qquad
 \int(\operatorname{div}_T X-x^\perp\cdot X)\,\diff\|V\|=0
\end{equation}
for smooth compactly supported fields $X$ and approximate tangent plane $T$.
The regular part of $V$ has full area and admits a normal $\nu$ with
$\nu(-x)=-\nu(x)$. For all $y\in\R^n$ and $s>0$,
\[
 G(y,s):=\int (2\pi s)^{-d/2}e^{-|x-y|^2/(2s)}\,\diff\|V\|
 \leq\sqrt{2\pi}\,c\leq4/e<3/2 .
\]
In particular $\|V\|(B_r(y))=O(r^d)$ uniformly in $y,r$.
Here $G$ uses interface dimension $d$ and $c$ ambient dimension $n=d+1$.
\end{lemma}

\begin{proof}
Put
\[
 e_1=\frac\eps2|\nabla v_\eps|^2h^{n-2},\qquad
 e_0=\frac{W(v_\eps)}\eps h^n.
\]
For a smooth cutoff $\chi_R$, equal to one on $B_R$, supported in
$B_{2R}$ and satisfying $|x||\nabla\chi_R|=O(1)$, domain variation
by $x\chi_R$ gives
\[
 \int\chi_R\left(1-\frac{|x|^2}{d}\right)
             ((n-2)e_1+ne_0)\,\diff x
   =O\!\left(\int_{B_{2R}\setminus B_R}(e_1+e_0)\,\diff x\right).
\]
Letting $R\to\infty$ and using Fatou yields
\[
 \int|x|^2(e_1+e_0)\,\diff x
    \leq\frac{nd}{n-2}\int(e_1+e_0)\,\diff x.
\]
Thus energy cannot escape to infinity.

Use the interior case of Li--Parise--Sarnataro
\cite[Theorem~3.3 and Remark~3.4]{ref18}, the Riemannian interface
convergence theory extending Hutchinson--Tonegawa~\cite{ht}.
For each compact ball, extend $g$ outside a larger ball to a smooth
closed manifold, and choose smooth domains $U\Subset\Omega$ in the
original chart with the ball contained in $U$. This gives bounded
geometry and bounded ball curvatures for $\partial\Omega$.
The solutions and energies are bounded on $U$, their multiplier is
zero, and the Neumann condition is vacuous because
$U\cap\partial\Omega=\varnothing$. These are the hypotheses of
\cite[Sections~2.5 and~3.1]{ref18}, with its transition constant
$h_0=\sigma$. The geometric bounds may depend on the ball.
Diagonal extraction gives a stationary integral $d$-varifold in $g$
and an even locally finite-perimeter phase. Multiplicity is odd on
the reduced phase boundary and even elsewhere, almost everywhere.
Removing the area factor $h^d$ gives the Euclidean varifold $V$.
Local energy convergence and the tail bound give the first identity
in~\eqref{eq:9.stationarity}. Testing weighted stationarity with
$h^{-d}X$ gives the second.

Write $g_{y,s}=(2\pi s)^{-d/2}e^{-|x-y|^2/(2s)}$.
With a nonincreasing radial cutoff, variation by $\chi_Rg_{0,s}x$
expresses $2s^2$ times the derivative of the truncated $G(0,s)$ as
\[
 \int\bigl((1-s)|x^\perp|^2\chi_R
                  +s x^\top\cdot\nabla\chi_R\bigr)
                  g_{0,s}\,\diff\|V\|\leq0\qquad(s\geq1).
\]
Hence $G(0,s)\leq G(0,1)$ for $s\geq1$, giving
$\|V\|(B_R)=O(R^d)$ for $R\geq1$. This growth justifies removing
cutoffs in the following calculation. For $s_1>0$ put
$s=1+t^2(s_1-1)$, $z=ty$, $Y=x-z$, $0\leq t\leq1$.
Differentiation and the tests $g_{z,s}x,g_{z,s}Y$ give
\begin{align*}
 t\frac{\diff}{\diff t}G(z,s)
 &=\int\left(\frac{Y\cdot x}{s}-\frac{|Y|^2}{s^2}
                         -\frac{d(s-1)}s\right)g_{z,s}\,\diff\|V\|\\
 &=-\int|x^\perp-Y^\perp/s|^2g_{z,s}\,\diff\|V\|\leq0.
\end{align*}
Thus $G(y,s_1)\leq G(0,1)=\sqrt{2\pi}\,c$. Compare
\cite[Lemma~7.10]{cm}. This non-strict argument permits singularities
and Euclidean factors.

The peaks $\rho_n(\sqrt{n-1})$ decrease with $n$. Regarding $d=n-1>0$
as real, their logarithmic derivative is
\[
 \frac12\left(\log(d/2)-\psi((d+1)/2)\right)<0,
 \qquad \psi=\Gamma'/\Gamma.
\]
Indeed $\psi(x+1/2)-\log x$ decreases to zero, since
\[
 \sum_{j\geq0}(x+j+1/2)^{-2}
       <\int_0^\infty(x+t)^{-2}\,\diff t.
\]
The $n=3$ peak is $4/(e\sqrt{2\pi})$, giving $G(y,s_1)\leq4/e<3/2$.
For $n=2$ the bound is $\sqrt{2\pi/e}>3/2$, insufficient to exclude
triple junctions.

Taking $s_1=r^2$ gives the uniform area bound. Locally bounded mean
curvature gives densities by monotonicity. Integration by layers and
the area bound give $G(y,s_1)\to\Theta(V,y)$ as $s_1\downarrow0$.
All densities are therefore below $3/2$. Integrality forces
multiplicity one almost everywhere and excludes classical junctions
of three or more sheets. At density-one points, Allard
regularity~\cite[Section~8]{ref1} applies because the rescaled mass
ratio tends to one and mean curvature to zero. The shrinker equation
bootstraps the resulting full-area regular part to smoothness.
Phase parity identifies its area measure with the phase perimeter.
The phase takes different constants on the two sides of each regular
graph. Its outward normal is therefore smooth and odd. In particular
the interface cannot be a plane through the origin.
\end{proof}

\subsection{Index transfer and regularity}\label{sub:9.4}
Let $\Sigma$ be the regular part of $V$ and $A=\nabla_\Sigma\nu$
its Euclidean second fundamental form. We transfer the even index,
then use it twice: to obtain ordinary stability near singularities
and to make mean curvature have one sign.

\begin{lemma}\label{lem:9.index}
For compactly supported smooth even functions on $\Sigma$, the form
\begin{equation}\label{eq:9.index}
 Q(f)=\int_\Sigma\bigl(|\nabla_\Sigma f|^2-(1+|A|^2)f^2\bigr)
                          h^d\,\diff\cH^d
\end{equation}
has index at most one. Every singular point has a neighborhood of
ordinary stability. The singular set has dimension at most $d-7$
and is empty for $d<7$. It has cutoffs with arbitrarily small
Dirichlet energy on compact sets, and $\Sigma$ is connected.
\end{lemma}

\begin{proof}
Extend an even test $f$ as the odd field $X=f\nu$ by $g$-parallel
transport along short $g$-normal geodesics, with a symmetric compact
cutoff constant near its support. A finite family uses a common tube
over a relatively compact regular neighborhood avoiding singularities.
Let $\Psi_t$ be the flow, $J_t$ its $g$-volume Jacobian and
$l_t=|(D\Psi_t)^{-*}N|_g$ for a unit conormal $N$.

In $\mathcal E_\eps(v_\eps\circ\Psi_t^{-1})$ the pulled-back kinetic
and potential factors are $J_tl_t^2$ and $J_t$, with
$N=\diff v_\eps/|\diff v_\eps|_g$ where defined. Their densities
differ by a quantity tending to zero in $L^1_{\rm loc}$
\cite[Theorem~5.4]{ref18}. In particular potential mass where
$\diff v_\eps=0$ vanishes. Varifold convergence
\cite[(3.4)--(3.5), Theorem~3.3]{ref18} therefore gives the limiting
second variation by integrating
$\partial_t^2[J_t(1+l_t^2)/2]_{t=0}$ against $a_n$ times $g$-area.
The differentiated factors are continuous compactly supported functions
of position and unoriented plane.

The corresponding area factor is $J_tl_t$. The two second derivatives
differ by $(l'_0)^2$, which vanishes on the interface since
$l'_0=-\langle\nabla^g_{N^\sharp}X,N^\sharp\rangle_g=0$.
By stationarity, compute the area variation instead along
$x\mapsto x+tf\nu$. The log Euclidean area has derivatives $fH$
and $|\nabla_\Sigma f|^2-|A|^2f^2$. The log Gaussian weight contributes
$-fx\cdot\nu$ and $-f^2$. The first derivatives cancel and the
second variation is $a_nQ(f)$. Criticality identifies the diffuse
variation with its Hessian on the even function $-\diff v_\eps(X)$.
Polarization would carry any negative two-plane for $Q$ to one for
$\mathcal E_\eps$, contradicting Lemma~\ref{lem:9.minimax}.

For any compact regular test, norm symmetrization
\[
 f_{\rm ev}(x)=\left(\frac{f(x)^2+f(-x)^2}{2}\right)^{1/2}
\]
preserves the potential term and decreases the Dirichlet term.
Compact Lipschitz tests are admitted by approximation. If every ball
about a singular point $y$ were ordinarily unstable, choose one
negative test, then a second nearer $y$ whose paired support misses
the first paired support. This is possible even at $y=0$, since a
compact regular support avoids $\{y,-y\}$. Symmetrization gives two
disjoint negative even tests, a contradiction. Every singularity
therefore has a neighborhood of ordinary stability.

Apply Wickramasekera \cite[Section~18, Theorem~18.1]{ref31} in $g$.
The stationary integral varifold has no classical singularity of
three or more $C^{1,\alpha}$ half-sheets meeting along a common
boundary, since such a junction has density at least $3/2$.
Moreover $f\nu=(hf)n_g$ tests every compact regular $g$-normal speed,
giving the stability condition \cite[Section~18, $(S^\star 2)$]{ref31}.
Use $\alpha=1/4$ and the constant sequence on relatively compact stable
neighborhoods, where mass is finite. Completeness of $g$ is not needed.
A countable subcover gives singular dimension at most $d-7$, and no
singularities for $d<7$.

On compacts, symmetric covers of the singular set with arbitrarily
small $\sum r_i^{d-2}$ and minima of ball cutoffs give arbitrarily
small Dirichlet energy by the area bound. Cauchy--Schwarz in first
variation then extends each regular component across the omitted set
as a stationary Gaussian varifold. Its density is one at any regular
point, so the Gaussian calculation in Lemma~\ref{lem:9.limit} gives
$G(0,1)\geq1$ for that component. The total is below $3/2$, so
$\Sigma$ is connected.
\end{proof}

\subsection{Classification at the critical level}\label{sub:9.5}
\begin{proof}[Proof of Proposition~\ref{prop:9.1}]
Assume $M=\sup_tP_\gamma(E_t)<\infty$. The preceding interface has
area $c\leq C$ and, by Lemma~\ref{lem:9.interpolation}, $c\leq M$.
It remains to prove $c\geq C$.

The even function $H=\tr A=x\cdot\nu$ satisfies
$(\Delta_\Sigma-x^\top\cdot\nabla_\Sigma+1+|A|^2)H=2H.$
For a compact regular even cutoff $\eta$, integration by parts gives
\[
 Q(\eta H_\pm)=\int_\Sigma
       H_\pm^2\bigl(|\nabla_\Sigma\eta|^2-2\eta^2\bigr)
                                      h^d\,\diff\cH^d.
\]
Remove singular neighborhoods on compacts by Lemma~\ref{lem:9.index},
then let the outer radius grow, since $|H|\leq|x|$ and polynomial area growth
control the tails. Both signs would give orthogonal negative even
tests. Reverse orientation if needed to obtain $H\geq0$.

The support is the connected closure of $\Sigma$. After dilation by
$\sqrt2$, it is an integral $F$-stationary varifold of finite entropy,
with orientable regular part, $H\geq0$ and $\cH^{d-1}$-null singular
set. Zhu \cite[Theorem~0.4]{ref33} gives a generalized cylinder or
a stationary cone. Phase parity already excludes a flat cone.

Heilman \cite[Section~11]{ref15} combines a radial test with a link
eigenfunction to rule out stability of a nonflat cone. Here we need
two independent negative even directions for the unconstrained index.
For a nonflat cone the vertex is singular, so $d\geq7$.
Radial slicing gives an integral link. Testing with spherical tangential
fields times radial cutoffs gives its stationarity. Its regular part
inherits the normal and is connected, since its product with
$(0,\infty)$ is the regular cone. It is dense in the link, whose
singular set has dimension at most $d-8$. Thus the structural
hypothesis of \cite[Theorem~0.1 and (1.8)]{ref32} holds. Subtracting
the spherical Ricci term, that theorem bounds the supremum of
\[
 \frac{\int(|A_{\rm link}|^2f^2-|\nabla f|^2)}{\int f^2}
\]
from below by $d-1$ over compact regular tests. Choose a test with
quotient $\alpha>d-3$ and norm-symmetrize as in
Lemma~\ref{lem:9.index}. The quotient cannot decrease.
With $\alpha$ denoting the resulting quotient, choose
\[
 d-3<\beta<\min\{\alpha,(d-2)^2/4\},\qquad
 -\frac{d-2}{2}<s<-1,\qquad s(s+d-2)=-\beta.
\]
On radial factors $u$ of this angular test, $Q/\int f^2$ is
\[
 \int_0^\infty\left((u')^2-(1+\alpha/r^2)u^2\right)
                         r^{d-1}e^{-r^2/2}\,\diff r.
\]
Replacing $\alpha$ by $\beta$ increases the form. Its operator
\[
 \mathcal A_\beta u=-u''-\left(\frac{d-1}{r}-r\right)u'
                              -\left(1+\frac\beta{r^2}\right)u
\]
has orthogonal eigenfunctions $r^s$ and $r^s(r^2-d-2s)$ with negative
eigenvalues $s-1,s+1$, by direct differentiation. Cutoff near zero
costs $O(r^{d-2+2s})\to0$, and tail errors decay exponentially.
They give a compact negative even two-plane for $Q$, contradicting
Lemma~\ref{lem:9.index}.

The interface is therefore $S^{k-1}(\sqrt{k-1})\times\R^{n-k}$
in the original scale, for some $2\leq k\leq n$.
Its perimeter is $\rho_k(\sqrt{k-1})\geq C$ by peak monotonicity,
so $M\geq c\geq C$.
\end{proof}

\section{A single contact determines the central interval}\label{sec:10}
\running{4.\enspace The ball phase}

Fix $n\geq3$, $d=n-1$, $C=\rho_n(\sqrt d)$ and $I=I_n$.
We need local variations both for $I$ and for a profile restricted
to sets reachable below height $C$.

\subsection{Local profiles and variations}\label{sub:10.1}
Let $\mathcal O$ consist of the even sets reachable from the empty set
by an $L^1(\gamma)$-continuous path of even sets whose supremum Gaussian
perimeter is strictly less than $C$. At every mass $v$ represented in
$\mathcal O$, define
$p(v)=\inf\{P_\gamma(E):E\in\mathcal O,\ \gamma(E)=v\}.$
The next lemma keeps limits of minimizing sequences in this class
when their perimeters stay a fixed distance below $C$.

\begin{lemma}[Local paths below a perimeter bound]\label{lem:10.local-path}
Suppose that even sets $E_i$ converge to an even set $E$ in
$L^1(\gamma)$ and that, for some $\delta>0$,
\[
 \max\{P_\gamma(E_i),P_\gamma(E)\}\leq C-\delta.
\]
For all sufficiently large $i$, there is an $L^1(\gamma)$-continuous
path of even sets from $E_i$ to $E$ whose supremum perimeter is less
than $C$.
\end{lemma}

\begin{proof}
Truncate both sets by a large centered cube, moving its faces from
infinity. These paths are continuous in measure, and the added face
areas are uniformly small. In the cube choose a rectangular grid of
mesh $\ell$, reflected across each coordinate hyperplane, with no cut
at zero. Almost every offset gives walls of zero perimeter measure.
Averaging offsets over one mesh length bounds the Gaussian wall
measure of trace disagreement by
$K\frac{\gamma(E_i\mathbin\triangle E)}{\ell},$
where $K$ depends on the cube. Fix $\ell$ before sending $i$ to infinity.
The offsets may depend on $i$. Pair opposite cells, with the central
cell paired with itself. Nonatomicity of the fixed target's perimeter
measure and compactness make its perimeter in each pair uniformly
small for small $\ell$. Coordinate sections of cells also have small area.

Replace cell pairs one at a time, first those with nonpositive change
in interior perimeter. Completed states then have interior perimeter
at most the larger endpoint sum. Sweep each active pair $Q$ by reflected
coordinate cuts (two opposite cuts in the central cell). At an
intermediate state $G_t$,
\[
 P_\gamma(G_t;Q)\leq P_\gamma(E_i;Q)+P_\gamma(E;Q)
                  +\text{area of the moving faces}.
\]
Charge the old term to the preceding completed state: only the fixed
target's perimeter in $Q$ is extra, so no nonconcentration assumption
on $E_i$ is needed. The other errors are the moving faces, grid-wall
disagreement and outer cube faces. BV gluing proves these estimates
for almost every cut, and lower semicontinuity covers the rest.
The paths are continuous in measure. Choose the cube and mesh to make
the fixed errors less than $\delta/2$, then $i$ to absorb the wall
error. Concatenating with truncation of $E_i$ and reverse truncation
of $E$ gives the required path.
\end{proof}

\begin{proposition}[Local profile and variation facts]\label{prop:10.local-variation}
Let $h=I$ at any mass in $(0,1)$, or let $h=p$ at an attainable
mass in $(0,1)$. Its infimum is attained, and
every minimizer is an ordinary local Euclidean perimeter quasiminimizer.
Its regular boundary is smooth, its singular set has dimension at most
$d-7$ (and is empty for $d<7$), and all polynomial Gaussian
boundary-area moments are finite.
The pressure $\lambda=H-x\cdot\nu$ is constant.

Write $P$ for its perimeter and $\E$ for its normalized Gaussian
boundary average. With the form $Q$ defined below, every even compactly
supported regular speed $f$ satisfies $Q(f)\geq0$ if $\E f=0$.
If $\E f\ne0$, it gives a smooth function above $h$ and touching it at
the prescribed mass, with slope $\lambda$ and second derivative
$Q(f)/(P(\E f)^2)$.
\end{proposition}

\begin{proof}
Local BV compactness, Gaussian tightness and lower semicontinuity give
attainment for $I$. For $p$, a minimizing sequence stays uniformly below
$C$, so Lemma~\ref{lem:10.local-path} places its limit in $\mathcal O$.
The same lemma admits nearby even competitors of no greater perimeter.
Small smooth variations also remain in $\mathcal O$. Thus restricted
minimizers are local constrained minimizers among all even sets.

The attainable masses form an interval by continuity of volume along
paths. Volume variation makes it open at attained masses in $(0,1)$.
Together with compactness it gives continuity of both profiles. We
will use the following endpoint consequence: if $p$ stays uniformly
below $C$, compactness attains its right endpoint. Local variation
extends any endpoint below $1$. At $1$, Lemma~\ref{lem:10.local-path}
joins the full space below $C$, without volume variation there.

For the finite-group form of the volume repair and comparison below,
see Z.~Liu \cite[Lemmas~2.1--2.2]{plane}. We give the argument also
for the restricted profile. Fix two disjoint pairs of small opposite balls about
reduced boundary points. The divergence formula supplies odd smooth
fields supported there with nonzero volume derivative. Their flows
repair a small error at perimeter cost at most a fixed constant times
its size. One pair avoids any sufficiently small modification ball
and its reflection. For $F$ differing from $E$ only in that ball, put
$G_+=F\cup(-F)$ and $G_-=F\cap(-F)$. Repair their volumes in the
available pair. Each repair is an even local competitor. If its
perimeter does not exceed $P_\gamma(E)$, the preceding observation
also admits it for $p$. Otherwise the perimeter comparison is
immediate. Adding the two comparisons gives
\[
\begin{aligned}
 2P_\gamma(E)
 &\leq P_\gamma(G_+)+P_\gamma(G_-)
          +K\gamma(E\mathbin\triangle F)\\
 &\leq2P_\gamma(F)+K\gamma(E\mathbin\triangle F).
\end{aligned}
\]
Submodularity and reflection invariance give the last step, hence
$P_\gamma(E)\leq P_\gamma(F)+K\gamma(E\mathbin\triangle F)$ after
adjusting $K$. This also works for modifications at the origin.

To obtain the Euclidean quasiminimizer inequality, extend the last
estimate by coarea to functions in $[0,1]$ agreeing with $\1_E$ outside
a compact subset of the ball. Write $w$ for the Gaussian density and
substitute
\[
 \1_E+\frac{\eps}{w}(\1_F-\1_E),
 \qquad 0<\eps<\min w.
\]
Write $P_{\rm euc}(\,\cdot\,;B)$ for Euclidean perimeter in the
modification ball $B$. The BV product rule bounds the weighted
variation of this function above by
\[
 P_\gamma(E)+\eps\bigl(P_{\rm euc}(F;B)-P_{\rm euc}(E;B)\bigr)
       +\eps\sup_B|\nabla\log w|\,|E\mathbin\triangle F|.
\]
Its weighted $L^1$ distance from $\1_E$ is
$\eps|E\mathbin\triangle F|$. Apply the coarea comparison, cancel
$P_\gamma(E)$ and divide by $\eps$. This gives the ordinary
Euclidean quasiminimizer inequality with error
$(K+\sup_B|\nabla\log w|)|F\mathbin\triangle E|$.

On bounded patches fix the error constant $\Lambda$ and a modification
radius $r_0$ with $\Lambda r_0\le1$. By
\cite[Theorems 21.11, 26.5 and 28.1]{ref19}, the density-one
representative is open, its boundary is the perimeter support, its
regular part $\Sigma$ has local area bound $O(r^d)$, and its singular
set has dimension at most $d-7$ (empty for $d<7$). With outward normal
$\nu$, write
\[
 A=\nabla_\Sigma\nu,\qquad H=\tr A,\qquad u=x\cdot\nu.
\]
First variation gives the constant \emph{pressure}
$\lambda=H-u.$
Odd fields and volume repair compare any two regular patches, even on
different components. Graph regularity then bootstraps to smoothness.
Truncation in a large ball, with lost volume repaired in a fixed
interior region, bounds the perimeter outside radius $r$ by
$\rho_n(r)+K(1-F_n(r))$ for almost every large $r$. Hence all polynomial
Gaussian area moments are finite.

For the normalized boundary average in the statement, set
\[
 q=|A|^2,\qquad
 L=\Delta_\Sigma-x^\top\cdot\nabla_\Sigma+1+q.
\]
For an even compactly supported regular normal speed $f$, the
derivative of $H-u$ is $-Lf$. Unlike the unnormalized index form in
Section~\ref{sec:9}, here we divide by $P$ and write
$Q(f)=\E\bigl[|\nabla_\Sigma f|^2-(1+q)f^2\bigr].$
Second-order volume repair gives $Q(f)\geq0$ when $\E f=0$.
If $\E f\ne0$, the variation provides a smooth upper support of the
profile $h=I$ or $p$, with first derivative $\lambda$ and second
derivative
$\frac{Q(f)}{P(\E f)^2}.$
See also \cite[Sections 4--5]{ref15}.
\end{proof}

The following cutoff lemma permits the constant speed, the support
function and the negative curvature part in these formulas.

\begin{lemma}[Curvature-weighted cutoffs]\label{lem:10.cutoffs}
For a minimizer in Proposition~\ref{prop:10.local-variation}, with
$q=|A|^2$ and normalized boundary area $\mu$, one has
$\int(1+|x|)^m q\,\diff\mu<\infty$ for every $m\geq0$.
There are even compactly supported Lipschitz cutoffs
$\eta_j$ on the regular part, with $0\leq\eta_j\leq1$ and
$\eta_j\to1$ almost everywhere, such that
\[
 \int(1+q)|\nabla_\Sigma\eta_j|^2\,\diff\mu\longrightarrow0.
\]
The same limit holds with any fixed polynomial weight in $|x|$.
Compact Lipschitz tests follow by smooth approximation.
\end{lemma}

\begin{proof}
On each compact set, the local area bound gives singular cutoffs of
Dirichlet cost at most $K\sum_i r_i^{d-2}$. This tends to zero because
the singular dimension is at most $d-7$. No cutoffs are needed if the
singular set is empty.

Choose a fixed smooth even regular bump $\psi$ with $\E\psi=1$.
For an even regular test $f$, put $t=\E f$. Stability gives
$0\leq Q(f-t\psi)=Q(f)-2tQ(f,\psi)+t^2Q(\psi).$
Since $Q(f,\psi)=-\E[fL\psi]$ and $L\psi$ is bounded and compactly
supported, this gives
\begin{equation}\label{eq:10.curvature}
 \E[qf^2]\leq\E|\nabla_\Sigma f|^2+K(\E|f|)^2.
\end{equation}
Test this estimate, which uses no global curvature bound, with
polynomial weights times singular and outer radial cutoffs. Remove
singular neighborhoods at fixed outer radius: their Dirichlet errors
vanish, and Fatou bounds the weighted $q$ integral. Then let the radius
increase, using the polynomial area moments already proved. This gives
all polynomial moments with weight $q$.

Next use an even cutoff $\phi_r$ equal to $1$ on
$B_r(x)\cup B_r(-x)$, supported in the $2r$ balls and with gradient
at most $K/r$. Apply \eqref{eq:10.curvature} to $\phi_r\chi_\delta$
and remove the singular cutoff $\chi_\delta$ at fixed $r$. The local
area bound gives
\[
 \int_{B_r(x)}q\,\diff\mu\leq K r^{d-2}
\]
uniformly on compact sets. Singular cutoffs therefore have
curvature-weighted cost at most $K\sum_i r_i^{d-4}\to0$, since
$d-7<d-4$. Remove these neighborhoods at fixed outer radius, then
let the radius increase using the weighted moments to control the
outer error. Diagonalizing over radii and polynomial degrees proves
the assertion.
\end{proof}

\begin{corollary}\label{cor:10.concavity}
The profiles $I$ and $p$ are continuous and concave on the interiors
of their domains, satisfy $h''\leq-1/h$ almost everywhere, and have
nonpositive singular second derivative.
\end{corollary}

\begin{proof}
Approximating $1$ by Lemma~\ref{lem:10.cutoffs} provides strictly
concave upper supports at every
point of either profile. A profile below a chord would have an
interior minimum relative to the chord. Any touching function from
above would also have a local minimum there, contrary to its negative
second derivative. Hence $h$ is concave, and the upper-support formula at
twice differentiability points gives
\[
 h''\leq-\frac1h\qquad\text{almost everywhere}.
\]
Its distributional second derivative has nonpositive singular part.
\end{proof}

In particular,
$I(v)\geq g(v):=\varphi(\Phi^{-1}(v)),$
where $\varphi$ and $\Phi$ are the standard normal density and
distribution function. Indeed, $g''=-1/g$, so $I-g$ is concave on
every component where it is negative. No such component is possible,
since $I\geq0$ and $g$ vanishes at both endpoints.

\subsection{The sign of the mean support and convexity}\label{sub:10.2}
Put $U=\E u$. Complementation reverses both $\lambda$ and $U$.
For negative pressure, $U>0$ will force convexity and permit an
exterior tube estimate. $U<0$ gives a direct profile inequality.

The identities
\[
 Lu=2u+\lambda,\qquad LA=2A+\lambda A^2
\]
follow from $\nabla_\Sigma u=Ax^\top$ and the Euclidean Simons equation
\[
 \Delta_\Sigma A=\nabla_\Sigma^2H+HA^2-qA,
 \qquad
 \nabla_\Sigma^2H=\nabla_{x^\top}A+A-uA^2.
\]
Lemma~\ref{lem:10.cutoffs} justifies using $u$ in
the form norm. Stability of $u-U$ and the upper-support test with $u$
give, respectively,
\begin{align}
 0&\leq(1-\E q)U^2-2\Var u+\lambda U,
 \label{eq:10.1}\\
 Ph''&\leq-2-\frac{\lambda}{U}-\frac{2\Var u}{U^2}.
 \label{eq:10.2}
\end{align}
The second inequality holds at twice differentiability points with
$U\ne0$. If $\lambda\ne0$, then $U=0$ would imply $u=0$ by
\eqref{eq:10.1}, contrary to $Lu=2u+\lambda$.

Suppose now that $\lambda=-b<0$ and $U>0$. For $t=\E f$, stability
gives
\[
 0\leq Q(f-tu/U)
 =Q(f)+2\E f^2-2\E[(f-tu/U)^2]-\frac{bt^2}{U}.
\]
Let $B$ be the metric projection of $A$ onto the cone of nonpositive
symmetric matrices, and set $g=|B|$. In parallel frames the projection
satisfies, almost everywhere,
\[
 \langle\nabla A,\nabla B\rangle\geq|\nabla B|^2
 \geq|\nabla g|^2,
 \qquad \langle\nabla A,B\rangle=g\nabla g.
\]
The metric projection is Lipschitz, so compact regular smooth
approximation makes $\eta^2B$ a valid weak tensor test. Testing the
tensor identity against it and using
$-b\tr(B^3)\geq0$ gives
$Q(\eta g)+2\E[(\eta g)^2] \leq\E[g^2|\nabla\eta|^2].$
The right side tends to zero by the curvature-weighted cutoff estimate.
The preceding stability inequality therefore implies $\E g=0$.
Consequently $A\geq0$ and $u=H+b\geq b$.

These pointwise conclusions imply that the set itself is convex, even
before we know that the entire boundary is smooth. Work with its open
density-one representative. For every $|z|<b$ we have
$(x-z)\cdot D\1_E\leq0$. Slicing along rays from $z$ gives inclusion
under every contraction of ratio $0<t<1$ about $z$, first almost
everywhere and then at every density-one point. Thus
\[
 tx+(1-t)B_b\subset E\quad(x\in E),
 \qquad B_b\subset E,
\]
where the second inclusion follows by letting $t$ decrease to zero.
The gauge
$g_E(x)=\inf\{s>0:x\in sE\}$
is homogeneous and $1/b$-Lipschitz by these inclusions, and
$E=\{g_E<1\}$. On smooth rays its Hessian is nonnegative. Indeed,
the tangential Hessian on the unit level is $|\nabla g_E|A$, and the
radial direction is null.

The rays through singular points have dimension at most $d-6$.
Their projection onto any fixed transverse $d$-plane has measure zero,
so almost every parallel line avoids them. On such a line the gauge
is continuous, nonnegative and locally convex where positive. A positive
component bounded by two zeros is impossible by convexity. The
remaining positive components glue convexly to the zero interval,
since their one-sided slopes point away from zero. Approximation by
parallel lines proves convexity on every line.

We record why a supporting plane, or even a ball touching from
either side, implies regularity. By
\cite[Theorems 21.14 and 28.6]{ref19} a subsequential blow-up is a
perimeter-minimizing cone of sets, with convergence of perimeter
measures. Its boundary lies in a closed half-space $x\cdot e\ge0$.
On the cone the radial vector is tangent almost everywhere, so
testing stationarity with $\chi(|x|)e$ gives
\[
 \int \chi'(|x|)\frac{x\cdot e}{|x|}\,\diff\cH^d(x)=0
\]
on the boundary. Taking $\chi$ nonincreasing and strictly decreasing
on any chosen annulus places the boundary in the plane. Each open
half-space has constant phase and the two density bounds force
different phases. The limiting boundary therefore has multiplicity one.
Small-excess regularity gives smoothness at the original point.
For a convex set every boundary point has a supporting plane.

\begin{lemma}\label{lem:split}
A nonempty closed centrally symmetric convex set in $\R^n$ is, after
rotation, the product of a compact convex set and a linear space.
\end{lemma}
\begin{proof}
If the set is unbounded, normalize an unbounded sequence and pass to
a limiting direction. By symmetry, convexity and closure the whole
line in that direction lies in the set. If $v$ lies on the line and
$x$ belongs to the set, then $(1-t)x+t(v/t)$ belongs to it for
$0<t<1$. Letting $t\downarrow0$ gives $x+v$. Split off the line and
repeat in its orthogonal complement.
\end{proof}

\subsection{An exterior tube bound}\label{sub:10.3}
In the convex case write $V=U>0$, $\lambda=-b<0$, and let $R=R(b)$
be the positive solution of
$R-\frac dR=b.$
Equation~\eqref{eq:10.1} and Cauchy--Schwarz give
\[
 \E q\leq1-\frac bV,
 \qquad (V-b)^2=(\E H)^2\leq d\E q.
\]
Together with $u\geq b$, these imply $b\leq V\leq R$. For $s\geq0$,
concavity of $x/(1+sx)$, applied with weights proportional to the
principal curvatures, gives
\[
 \E\sum_i\frac{\kappa_i^2}{1+s\kappa_i}
 \leq\frac{(\E H)(\E q)}{\E H+s\E q}
 \leq\frac{V-b}{V+s}.
\]
If $\E H=0$, every principal curvature vanishes and the last bound
holds directly.

At outward distance $s$, the logarithm of the Gaussian normal Jacobian
has derivative
\[
 -b-s-s\sum_i\frac{\kappa_i^2}{1+s\kappa_i}.
\]
Exterior normal coordinates are global by convexity. Integrating the
last two displays and applying Jensen's inequality to the exponential
therefore gives
\begin{equation}\label{eq:10.3}
\begin{aligned}
 \frac{1-\gamma(E)}P
 &\geq T(b,V)
 :=\int_0^\infty
 \exp\left(-bs-\frac{s^2}{2}
       -\int_0^s\frac{t(V-b)}{V+t}\,\diff t\right)\diff s\\
 &\geq T(b,R)=:L_n(b)=\frac{1-F_n(R)}{\rho_n(R)}.
\end{aligned}
\end{equation}
Thus $L_n(b)$ is the exterior-mass/perimeter ratio of the
$n$-dimensional ball with pressure $-b$. For $b\geq0$,
\begin{equation}\label{eq:10.4}
 L_n'(b)=\frac{bL_n(b)-1}{1+d/R^2}<0,
\end{equation}
since $L_n(b)\leq\int_0^\infty e^{-bs-s^2/2}\,\diff s$.

The half-mass argument needs a quantitative gap in this comparison
only for $0<b\leq0.26$. In this range
$|L_n'(b)|\leq(2-0.26/\sqrt2)^{-1}<0.56$
and
\begin{equation}\label{eq:10.5}
 T(b,V)-L_n(b)\geq0.09\left(\frac bV-\frac bR\right).
\end{equation}
To prove the second estimate, compare the inner fractions in
\eqref{eq:10.3} before multiplying by $t$,
\[
 \frac{R-b}{R+t}-\frac{V-b}{V+t}
 =\left(\frac bV-\frac bR\right)
   \frac{1+t/b}{(1+t/V)(1+t/R)}
 \geq\frac{b/V-b/R}{1+t/\sqrt d}.
\]
The integrand defining $T(b,R)$ is at least $e^{-bs-s^2}$. Using
$e^x-1\geq x$ shows that the coefficient of $b/V-b/R$ in the
difference is at least
\[
 \int_0^\infty\frac{s^2e^{-bs-s^2}}{2(1+s/\sqrt d)}\,\diff s
 \geq\frac{\sqrt\pi}{8}
       \frac{e^{-0.52/\sqrt\pi}}{1+\sqrt{2/\pi}}
 >0.09.
\]
The middle inequality is Jensen's inequality with weight $s^2e^{-s^2}$.

\subsection{The slope at half mass}\label{sub:10.4}
Set
\[
 r_*=F_n^{-1}(1/2),\qquad
 B_*=r_*-\frac d{r_*},\qquad
 v_0=1-F_n(\sqrt d).
\]
We compare $p$ with the increasing exterior-ball profile on
$[1/2,v_0]$, where the latter reaches height $C$. The following rough
bounds keep the comparison positive on this short interval and
control the subsequent concave gain:
\begin{equation}\label{eq:10.6}
 0<B_*<0.26,\qquad
 0<v_0-1/2<0.08,\qquad
 \frac1{\sqrt\pi}<C<0.588.
\end{equation}
Differentiating the logarithm of the density ratio gives
\[
 \rho_n(\sqrt d+s)>\rho_n(\sqrt d-s)
 \qquad(0<s<\sqrt d),
\]
so $r_*>\sqrt d$. Lemma~\ref{lem:8.3} gives
$r_*^2<n\exp(-2/(3n))$. For $n=3$, use $e^{-2/9}<0.80075$.
For $n\geq4$, use $r_*^2-d<1/3+2/(9n)$. These bounds imply
$B_*<0.26$ and $r_*-\sqrt d<0.136$.

The peak monotonicity in Lemma~\ref{lem:9.limit} and the Stirling
limit $\rho_n(\sqrt{n-1})\to1/\sqrt\pi$ give the bounds on $C$. Finally,
$v_0-1/2\leq C(r_*-\sqrt d)<0.08$.

We prove
\begin{equation}\label{eq:10.7}
 -I'_+(1/2)\geq B_*.
\end{equation}
The same argument will serve the equality case: we rule out a
half-mass minimizer with
\[
 P\leq j_n(1/2),\qquad b:=|\lambda|\leq B_*,
 \qquad\text{at least one inequality strict}.
\]
Orient it by complementation so that $\lambda=b\geq0$.

Here $P=I(1/2)$. Its inner parallel sets put it in $\mathcal O$. Indeed, a nearest
boundary point admits a touching ball and is regular by
Section~\ref{sub:10.2}. For almost every $t>0$ the inner parallel
set has locally finite perimeter and finite Gaussian perimeter. Its
reduced boundary lies on the level at distance $t$. The inward normal
map up to and including cut time covers this level, with
$1-t\kappa_i\geq0$. Its Gaussian Jacobian satisfies
\[
 e^{tu-t^2/2}\prod_i(1-t\kappa_i)\le e^{t(u-H)-t^2/2}=e^{-bt-t^2/2}.
\]
The area formula and coarea give perimeter at most $Pe^{-bt-t^2/2}$
at almost every level, and lower semicontinuity gives it at every
level. Positive distance levels have zero volume, since the distance
function has unit gradient almost everywhere there. The parallel sets
therefore form a path continuous in measure, including the limits at
zero and infinity, with supremum perimeter $P\leq j_n(1/2)<C$.

Consequently $p(1/2)=I(1/2)$ and $p'_+(1/2)\leq b$. For
$1/2\leq v\leq v_0$ define
\[
 j(v)=j_n(1-v),\qquad D(v)=j(v)-p(v).
\]
For $b_0=j'(v)$,
\[
 R(b_0)=F_n^{-1}(1-v),\qquad 0\leq b_0\leq B_*,
 \qquad j''=-\frac{2-b_0/R(b_0)}j.
\]
The logarithmic curvature of $\rho_n$ to the right of its mode gives
$j\geq Ce^{-0.136^2}>0.55$. Also $p(v)\geq I(v)>0.38$, since
$\Phi(0.25)>0.58$ and $\varphi(0.25)>0.38$.

As long as $p$ exists, is increasing and satisfies $D\geq0$, we claim
that
\begin{equation}\label{eq:10.8}
 D''\geq-60D-13|D'|
\end{equation}
in distributions. The singular part of $D''$ is nonnegative by
concavity of $p$. At almost every point under consideration,
$\lambda=p'\in(0,B_*]$. If $U>0$, equation~\eqref{eq:10.2} gives
$D''\geq0$. If $U<0$, the complement has pressure $-\lambda$ and
$V=-U>0$, so the convex comparison applies to it. Put
$R=R(\lambda)$ and $R_0=R(b_0)$. Equations~\eqref{eq:10.2},
\eqref{eq:10.3} and \eqref{eq:10.5}, together with
$L_n(b_0)=v/j$, give
\[
 D''\geq-\frac{\lambda/V-b_0/R_0}{j},
\]
and
\[
 \frac\lambda V-\frac{b_0}{R_0}
 \leq\frac{vD/(pj)+0.56|D'|}{0.09}
       +\frac{|D'|}{\sqrt d}.
\]
In the last estimate we used
$0\leq(b/R(b))'\leq1/\sqrt d$. The bounds on $v$, $p$ and $j$
above yield \eqref{eq:10.8}.

For $s=v-1/2\in[0,.08]$ put
\[
 a(s)=\frac{60s}{1-7.5s},\qquad \mathcal W=D'_++aD.
\]
Then $0\le a\le12$ and
$a'-60-13a-a^2=60s(2-18.75s)/(1-7.5s)^2\ge0$.
As long as $D\ge0$, \eqref{eq:10.8} gives
$\mathcal W'\ge a\mathcal W-13|\mathcal W|$ as measures.
Indeed $\mathcal W$ has locally bounded variation with nonnegative
singular derivative. Since $\mathcal W(0+)\ge B_*-b\ge0$, the
integrating factor $\exp\!\int_0^s(13\sgn\mathcal W(t)-a(t))\,\diff t$ gives
$\mathcal W\ge0$. Thus $D\exp(\int_0^s a(t)\,\diff t)$ is nondecreasing.
If $D(1/2)>0$, it stays positive.
If $D(1/2)=0$, then $D'_+(1/2)\geq B_*-b>0$ starts the same
comparison immediately to the right. In either case, a first zero
is impossible. Continuity near $1/2$, where $p<C$, and a positive
lower bound for $D$ from any early interior point keep $p$ uniformly
below $C$ on its increasing interval up to $v_0$.

We continue the restricted profile $p$ here. Equality with $I$
at half mass suffices for the initial condition, and no equality
between the profiles at $v_0$ is needed.
If $p$ is initially nonincreasing, or turns down before $v_0$,
concavity keeps it uniformly below $C$ afterwards. Otherwise compactness and local variation extend
it through $v_0$. Since $j'(v_0)=0$, the inequality $\mathcal W(v_0-)\geq0$
gives
$p'_+(v_0)\le p'_-(v_0)\le a(v_0-1/2)D(v_0)\le12D(v_0).$
Write $q_0=\max\{0,p'_+(v_0)\}$. The further gain in $p$ is at most
$Cq_0^2/2$, by $p''\leq-1/C$. Since $q_0\leq0.26$, it is bounded
by
$\frac{Cq_0^2}{2} \leq0.588\cdot0.26\cdot6D(v_0)<D(v_0).$
Thus $p$ remains uniformly below $C$ up to its right endpoint in all
cases. The endpoint observation in Section~\ref{sub:10.1} puts the
full space in $\mathcal O$, contrary to Proposition~\ref{prop:9.1}.
This excludes both strict cases above. If $I(1/2)<j_n(1/2)$, every
half-mass minimizer therefore has $b>B_*$, and its upper support of
slope $-b$ gives \eqref{eq:10.7}. If $I(1/2)=j_n(1/2)$, the ball
itself gives that upper support with slope $-B_*$.

\subsection{Return to the full profile}\label{sub:10.5}
The slope estimate \eqref{eq:10.7} implies a comparison at every
mass above one half, even in the absence of a contact.

\begin{corollary}\label{cor:tube}
For $n\ge3$ and $1/2\le m<1$,
$\frac{1-m}{I_n(m)}\ge L_n(-I'_{n,+}(m)).$
\end{corollary}
\begin{proof}
Write $P=I(m)$, $b=-I'_+(m)$ and $W(m)=L_n(b)-(1-m)/P$.
Concavity makes $b$ nondecreasing and right continuous. At half mass,
$W\leq0$ by \eqref{eq:10.7}, \eqref{eq:10.4} and $P\leq j_n$.
We show that $W$ cannot become positive.

The singular part of the derivative of $W$ is nonpositive. At almost
every point where $W>0$, a minimizer has pressure $-b$. The case
$U>0$ would contradict \eqref{eq:10.3}, so $U<0$ there. Equation~
\eqref{eq:10.2} then gives $b'\geq2/P$. Since $L_n'<0$ and
$1+d/R^2\leq2$, equation~\eqref{eq:10.4} yields
\[
 W'\leq\frac{bL_n(b)-1}{P}
           +\frac1P-\frac{(1-m)b}{P^2}
       =\frac bP W.
\]
Apply the integrating factor to the positive part of $W$, whose
singular derivative is also nonpositive. It follows that $W\leq0$
on each compact subinterval starting at half mass.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:10.1}]
Now assume contact at $a$. For $1/2\le m\le a$, keep $P=I(m)$,
$b=-I'_+(m)$ and set $b_n=-j_n'(m)$ and $D=j_n-P\geq0$.
By \eqref{eq:10.7} and concavity, $b\ge B_*>0$. For the ball,
$b_n=F_n^{-1}(m)-d/F_n^{-1}(m)$ and $j_n(m)/(1-m)=A_n(b_n)$,
where $A_n=1/L_n$. Its derivative is bounded below by a constant $c>0$ on
$[0,b_n(a)]$, by \eqref{eq:10.4}. Wherever $b<b_n$, Corollary~\ref{cor:tube} gives
$\frac{D}{1-m}\geq A_n(b_n)-A_n(b)\geq c(b_n-b).$
Therefore
$D'\geq-\frac{D}{c(1-m)}$
almost everywhere, also where $b\geq b_n$. The absolutely continuous
function $D/(1-m)^{1/c}$ is nondecreasing and vanishes at $a$.
Since it is nonnegative, it vanishes throughout $[1/2,a]$.
\end{proof}

\subsection{Equality on the central interval}\label{sub:10.6}
For $1/2<m<a$, differentiability of the value formula gives
$\lambda=-b_n$ for every minimizer. At half mass, let $b=|\lambda|$.
The upper support of slope $-b$ and the known right derivative $-B_*$
give $b\leq B_*$. Since $P=j_n(1/2)$, the strict case excluded in
Section~\ref{sub:10.4} gives the reverse inequality. Hence $b=B_*$.

\section{Rigidity on a winning branch}\label{sec:11}
\running{5.\enspace Rigidity on a winning branch}

\subsection{Dimensions one and two}\label{sub:11.1}
In the plane, Milman \cite[Conjecture~1.1 and Theorem~1.2]{ref20}
shows that at each mass in $(0,1)$ every minimizer among even sets
is a centered disk, a centered strip or the complement of one of these,
up to null sets. Proposition~\ref{prop:8.1} selects the disk and its
complement at half mass. Above half mass the disk wins up to
$\tau_1$, the strip wins thereafter, and both win at $\tau_1$.
For the one-dimensional classification see also
\cite[Appendix~A, Proposition~7]{ref3}. Here is a direct proof.
In one dimension $F_1(|X|)$ is uniform on $(0,1)$ for $X$ standard
Gaussian. Each interior transition at $u$ of the corresponding subset
of $(0,1)$ costs $j_1(u)$. Since $j_1$ is decreasing, finite perimeter
precludes accumulation away from $1$. The first transition is at
$u\le m$ since the initial interval lies on one side of the partition.
Its cost alone is at least $j_1(m)$. Equality requires a single
transition at $m$, giving also the asserted rigidity.

\subsection{A one-sided test for rigidity}\label{sub:11.2}
\begin{lemma}[One-sided rigidity]\label{lem:one-sided}
Let $E$ attain $P=I_n(v)$ in dimension $n\ge3$ with pressure $-b<0$.
Suppose $g\le I_n$ on one side of $v$, with $g$ of class $C^2$ up to
$v$, $g(v)=P$ and $g'(v)=-b$. If $r\ge b$ and
\[
 Pg''(v)=-2+b/r,\qquad T(b,r)=(1-v)/P,
\]
then $E$ is a round cylinder of radius $r$.
\end{lemma}
\begin{proof}
Each regular compactly supported even speed $f$ with $\E f\ne0$
gives a smooth upper support tangent to $g$. Comparison on the given
side yields $Pg''(v)\le Q(f)/(\E f)^2$. Since $U=\E u\ne0$ by
\eqref{eq:10.1} and the argument following \eqref{eq:10.2}, cutoffs of
$u=x\cdot\nu$ give
\[
 -2+b/r\le-2+b/U-2\Var(u)/U^2 .
\]
Thus $0<U\le r$. Section~\ref{sub:10.2} gives convexity and smoothness,
so $U\ge b$. By \eqref{eq:10.3},
$T(b,r)=(1-v)/P\ge T(b,U)\ge T(b,r)$.
Strict decrease of $T(b,\cdot)$ on $[b,\infty)$ forces $U=r$,
hence $\Var u=0$. Smoothness gives $u=r$ everywhere on the boundary.
Apply Lemma~\ref{lem:split} to the closure. The compact factor has
support $r$ in every direction and is a ball.
\end{proof}

For agreement of $I_n$ with $j_k$ on a one-sided interval at $v\ge1/2$,
take $g=j_k$ and $r=R_k(v)$. Here $0<b=r-(k-1)/r\le r$ by
Lemma~\ref{lem:8.3} for $k\ge2$ and directly for $k=1$.
Differentiation and the cylinder tube formula give the two identities.
The pressure $-b=j_k'(v)$ determines the rank. Every minimizer has this
pressure at an interior differentiability point, and at half mass
Section~\ref{sub:10.6} gives it with $k=n$ after complementation if needed.
At a corner the test covers either endpoint pressure.

\section{Finite attainment away from half mass}\label{sec:B}
\running{6.\enspace Finite attainment}

We cannot take a compactness limit of sets in increasing dimensions.
Instead we move the mass to a contact with a smooth lower support.
Either the minimizing factor then has bounded dimension or a variation
in two extra coordinates saves a nonsummable amount of perimeter.
The constants below can depend on the support and its fixed interval,
but are independent of dimension. We use the notation of Section~\ref{sub:10.2}, with boundary expectations normalized to have total mass one.

\subsection{A bound on the dimension of the convex factor}\label{sub:B.1}

Suppose first that a minimizer in ambient dimension $n\ge3$ has pressure
\(\lambda=-b<0\) and \(U>0\). The convexity argument in
Section~\ref{sub:10.2} gives a smooth convex representative.
Lemma~\ref{lem:split} splits its closure, after a rotation, as a compact
convex body times a linear subspace. The compact factor has nonempty
interior and smooth boundary because the original set does.

Let \(\ell\) be the dimension of this compact factor. It is itself a
minimizer in \(\R^\ell\), since any better competitor could be multiplied by
the free factor. There is nothing to prove for the dimension estimate when
\(\ell=1\). For \(\ell\ge2\), work in the factor and put \(d=\ell-1\).
Even mean-zero stability descends to this factor, including when
$\ell=2$. Indeed, multiply each such speed by even compact cutoffs
on the free variables tending to one with Gaussian Dirichlet energy
tending to zero. The mean remains zero and the product form tends
to the factor form.
Extend \(A\) by zero on the normal direction. Weighted integration by parts
and the product rule give
\begin{equation}\label{eq:B.rank-identities}
 F:=\E(x\otimes\nu)=\E A+b\E(\nu\otimes\nu),
 \qquad
 L\bigl((x\cdot v)\nu\bigr)=2Av+b(v\cdot\nu)\nu.
\end{equation}
Indeed, the drift Laplacian \(L-1-q\) sends \(x\) to \(-x+b\nu\) and
\(\nu\) to \(-q\nu\). The matrix \(F\) is symmetric positive definite.
Here \(A\ge0\), and every normal direction occurs on the boundary of the
compact convex factor.

We need the full matrix inequality, since the two matrices need
not commute. Put $N=\E(\nu\otimes\nu)$, $g=3-\E q$. For arbitrary
$v$, the even field $f=(x\cdot v)\nu$ has $\E f=Fv$,
$\E Lf=(2F-bN)v$ and $\E(f\cdot Lf)=b\,v^\top Fv$.
Componentwise stability of $f-Fv$ gives
$B=gF^2-bF-b(FN+NF)\succeq0$. Consequently
\begin{equation}\label{r27}
 gF\succeq b(I+2N).
\end{equation}
Indeed the difference $X$ satisfies $FX+XF=2B$, whence
$X=2\int_0^\infty e^{-tF}B e^{-tF}\,\diff t\succeq0$.
Taking traces and using $\tr F=U$, $\tr N=1$ gives the first bound in
\begin{equation}\label{eq:B.rank-estimates}
 (\ell+2)b\le(3-\E q)U,
 \qquad
 \frac{(U-b)^2}{d}\le\E q\le1-\frac bU.
\end{equation}
The second pair follows from \(H=u-b\), Cauchy--Schwarz and
\eqref{eq:10.1}. Consequently \(b\le U\le r\), where \(r-d/r=b\).
The function
$y\longmapsto y\left(3-\frac{(y-b)^2}{d}\right)$
has decreasing derivative on \([b,r]\), with derivative \(b/r>0\) at
\(r\). Thus \eqref{eq:B.rank-estimates} implies
\[
 (\ell+2)b\le2r+b,
 \qquad \frac br\le\frac2{\ell+1}.
\]
Using \(d=r^2(1-b/r)\) now gives
\[
 b^2=d\frac{(b/r)^2}{1-b/r}\le\frac4{\ell+1},
\]
which is \eqref{eq:B.1}. This argument uses no variation in a free coordinate.

\begin{lemma}[Curvature of the compact factor]\label{lem:positive}
If the compact factor has dimension at least two, its principal
curvatures are everywhere positive.
\end{lemma}
\begin{proof}
On this factor put $\mathcal D=\Delta_\Sigma-\nabla_{x^\top}$.
The least eigenvalue $\rho$ of the tangent shape operator is
nonnegative. If $\phi$ is a smooth lower test for $\rho$ at $p$,
extend a unit eigenvector at $p$ to a local unit field $V$ with
$\nabla V(p)=0$. Then $\phi\le\rho\le\langle AV,V\rangle$, with
equality at $p$. The tensor equation in Section~\ref{sub:10.2} yields
\[
  \mathcal D\phi(p)\le
  \mathcal D\langle AV,V\rangle(p)
  =(1-q(p))\rho(p)-b\rho(p)^2\le\phi(p).
\]
Here $\langle\mathcal DV,V\rangle(p)=0$ by the choice of $V$.
At a farthest point from the origin the tangential Hessian of
$|x|^2/2$ is $I-uA\le0$, so $\rho$ is positive there.

If $\rho$ vanishes somewhere, connectedness gives a small coordinate
ball in $\{\rho>0\}$ tangent to the zero set. In its outer half-annulus
the function $w(y)=e^{-c|y-y_0|^2}-e^{-cr^2}$, with $y_0,r$ the
center and radius, satisfies $(\mathcal D-1)w>0$ for $c$ large by
ellipticity. A small positive multiple of $w$ lies below $\rho$ on both
boundary spheres. A negative interior minimum of the difference would
contradict the lower-test inequality. Extending $w$ across the outer
sphere now gives a lower test at the tangent zero, with the same
contradiction.
\end{proof}

\subsection{Moving the mass to a smooth contact}\label{sub:B.2}

By Corollary~\ref{cor:10.concavity}, $I_n''\le-1/I_n\le-1/C_n$ in
distributions for $n\ge3$, where $C_n=\rho_n(\sqrt{n-1})$.
As $I_n\downarrow I_\infty$ and $C_n\to1/\sqrt\pi$ by Stirling,
$I_\infty(v)+\sqrt\pi(v-1/2)^2/2$ is concave. Thus convergence is
locally uniform by continuity and monotonicity. By symmetry the slopes
of $I_\infty$ below half are locally bounded away from zero and positive.

Fix \(v_0\in(0,1/2)\) where \(I_\infty\) has a smooth local lower support
\(\psi\). Such points have full measure. Indeed, a concave function has a
second-order expansion almost everywhere, and decreasing the quadratic
coefficient of that expansion gives a smooth lower support on a small
interval. Subtract \((v-v_0)^2\) from \(\psi\), if necessary, so that the
contact is unique on a small closed interval \(J_0\subset(0,1/2)\) with
\(v_0\) in its interior. Define
\[
 e_n=\min_{v\in J_0}\bigl(I_n(v)-\psi(v)\bigr),
 \qquad
 v_n\in\operatorname*{arg\,min}_{v\in J_0}
             \bigl(I_n(v)-\psi(v)\bigr).
\]
Uniform convergence and the isolated contact imply
\(e_n\downarrow0\) and \(v_n\to v_0\).

For large $n$ take a minimizer $E$ at $v_n$, and put $d=n-1$,
$P=I_n(v_n)$. Each smooth upper support from
Proposition~\ref{prop:10.local-variation} touches $\psi+e_n$ from
above. Comparing their first two derivatives, with
$a>\max(2,\|\psi''\|_{L^\infty(J_0)})$ fixed, gives
\begin{equation}\label{eq:B.contact-variation}
 \begin{gathered}
 \lambda=b=\psi'(v_n),\qquad 0<b_0\le b\le b_1,\qquad
 Q(f)\ge-a(\E f)^2,\\
 2\E u^2+bU\le aU^2.
 \end{gathered}
\end{equation}
The bound on \(Q\) uses \(P\le1\). The last inequality uses
\(Lu=2u+b\), with the cutoffs of Lemma~\ref{lem:10.cutoffs}. It also implies
\(U\ne0\), since otherwise
\(u=0\), contradicting this identity.

If $U<0$ infinitely often, the complements have negative pressure
and positive mean support. By Section~\ref{sub:B.1} their compact
factors fit in a common finite dimension $N$. Thus $I_N(v_n)=I_n(v_n)$
on a subsequence and $I_N(v_0)=I_\infty(v_0)$. Otherwise $U>0$
eventually. We show that for a fixed $c>0$,
\begin{equation}\label{eq:B.2}
 e_{n+2}\le e_n-\frac{c}{d\log d}.
\end{equation}
The sum of these decrements on either parity diverges, contradicting $e_n\ge0$.

\subsection{Uniform estimates for radial changes}\label{sub:B.3}

Assume \(U>0\) and set \(t=|x|^2\), \(D=\sqrt{d\log d}\).
For \(|s|\le1/4\), let \(\E_s\) denote normalized boundary expectation
tilted by \(e^{st}\), and write \(m_s=\E_s t\). At fixed outer radius
first remove the singular neighborhoods as in Lemma~\ref{lem:10.cutoffs}.
The perimeter tail bound in Section~\ref{sec:10} gives every polynomial
area moment with tilt $e^{st}$ for $s<1/2$ in each fixed dimension.
Thus we can remove the outer cutoff in the weighted tangential
divergence of \(e^{st}x^\top\), obtaining
\begin{equation}\label{eq:B.radial-identity}
 (1-2s)m_s=d-b\E_su-2s\E_su^2.
\end{equation}
At \(s=0\), this identity and \eqref{eq:B.contact-variation} imply
\begin{equation}\label{eq:B.radial-moments}
 \frac{b_0}{a-2}\le U\le\sqrt d,
 \qquad \E u^2\le\frac a2 U^2.
\end{equation}
For \(s\ge0\), the inequalities \(|\E_su|\le\sqrt{m_s}\) and
\eqref{eq:B.radial-identity} yield
\(m_s\le d/(1-2s)+C\sqrt d\). For \(s\le0\), they yield the reverse
bound with the same order of error. Integrating from zero, with the
orientation of the integral reversed when \(s<0\), gives
$\log\E e^{s(t-d)}\le C\bigl(|s|\sqrt d+ds^2\bigr).$
Exponential Markov bounds in both directions consequently give
\begin{equation}\label{eq:B.3}
 \Prb_{\partial E}(|t-d|\ge y)
 \le C\exp\!\left[-c\min\left(\frac{y^2}{d},y\right)\right],
 \qquad y\ge0,
\end{equation}
where \(\Prb_{\partial E}\) is normalized Gaussian boundary measure.

We now dilate \(E\) by a factor depending on two independent standard
Gaussian coordinates \(z=(z_1,z_2)\). The quadratic mode
\(z_1^2-z_2^2\) has mean zero and Gaussian eigenvalue two. Its exchange
symmetry cancels the cubic terms, while its eigenvalue cancels the leading
\(u^2\) contribution to the area change. What remains is a negative term
proportional to \(bU\), with a smaller controlled remainder.

Choose a smooth cutoff \(0\le\chi\le1\) equal to one on \([0,1]\) and
zero on \([2,\infty)\), and put
\begin{equation}\label{eq:B.two-coordinate-test}
 f(z)=(z_1^2-z_2^2)\chi\!\left(\frac{|z|}{\sqrt{40\log d}}\right),
 \qquad
 \eps=\frac{\delta}{\sqrt U\,D},
 \qquad
 \alpha(z)=\sqrt{1+\eps f(z)}.
\end{equation}
Here \(\delta>0\) will be fixed sufficiently small. For large \(d\), the
quantity under the square root is bounded away from zero. The functions
\(f\), \(f^3\) and \(f|\nabla f|^2\) are even under \(z\mapsto-z\)
and odd under interchange of the two coordinates. In particular, their
Gaussian means vanish. The degree-two Gaussian eigenfunction identity and
the tail beyond \(\sqrt{40\log d}\) give
\begin{equation}\label{eq:B.test-moments}
 \E_z f^2\longrightarrow4,
 \qquad
 \E_z\bigl(|\nabla f|^2-2f^2\bigr)=O(d^{-3}).
\end{equation}
We also have \(|\nabla f|\le C|z|\) and
\(|f|\le\min(|z|^2,160\log d)\).

The Gaussian area factor under a radial change is
\(W_s=(1+s)^{d/2}e^{-st/2}\). We need the uniform bounds
\begin{equation}\label{eq:B.4}
 \E\bigl[|\partial_s^j W_s|\,|u|^k\bigr]
 \le C D^j U^k e^{|z|^2/8},
 \qquad
 |s|\le\eps|f(z)|,\quad j=0,1,2,\quad k=1,2.
\end{equation}
To prove them, first note that
\[
 W_s\le e^{|s||t-d|/2},
 \qquad
 |\partial_s^j W_s|
 \le C W_s\bigl(\sqrt d+|t-d|+d|s|\bigr)^j.
\]
Fix a large constant \(A\). On \(|t-d|\le AD\), we have
\(d|s|=O(D)\). Choose \(\delta\) so that
\(A\delta/(2\sqrt U)\le1/8\), uniformly using the lower bound in
\eqref{eq:B.radial-moments}. The exponential factor is then at most
\(e^{|z|^2/8}\), and \(\E|u|^k\le C U^k\) proves the required bound
on this region.

On each dyadic band \(y\le|t-d|<2y\), \(y\ge AD\), use
\(|u|^2\le t\) and
\(|s|\le C\delta\sqrt{\log d/d}\). For sufficiently large fixed \(A\)
and \(\delta\le1\), the factor \(e^{|s|y}\) consumes at most half the
exponent in \eqref{eq:B.3}. Summing the band bounds
\[
 C(d+y)^3\exp\!\left[-\frac c2
                     \min\left(\frac{y^2}{d},y\right)\right]
\]
gives \(O(d^{-3})\) after increasing \(A\). Choose \(A\) first and then
\(\delta\). This proves \eqref{eq:B.4}.

\subsection{The gain from two additional coordinates}\label{sub:B.4}

Let
\[
 B(s)=\gamma_n(\sqrt{1+s}\,E),\qquad
 C(s)=\E W_s,\qquad
 \mathcal J(s)=C(s)-\frac bP\bigl(B(s)-v_n\bigr).
\]
Thus \(\mathcal J\) measures the area change after subtracting the linear cost of
the volume change. After pulling the volume integral back to $E$,
apply Gauss--Green to $x e^{-(1+s)|x|^2/2}$ with a radial cutoff and
let its radius tend to infinity. This and
\eqref{eq:B.radial-identity} at tilt \(-s/2\) give
\[
 B'(s)=\frac{P\E(W_su)}{2\sqrt{1+s}},
 \qquad
 C'(s)=\frac{\E[W_s(bu-su^2)]}{2(1+s)}.
\]
Consequently
\begin{equation}\label{eq:B.corrected-area-derivative}
 \mathcal J'(s)=-\frac{s}{2(1+s)}
       \E\!\left[W_s\left(u^2+\frac{bu}{1+\sqrt{1+s}}\right)\right].
\end{equation}

The even set
$F=\{(x,z)\in\R^n\times\R^2:x\in\alpha(z)E\}$
has mass \(v'=\E_zB(\eps f)\). On the reduced boundary of
$E\times\R^2$ the cofactor of the derivative of
\((x,z)\mapsto(\alpha(z)x,z)\) sends $(\nu,0)$ to
$\alpha^d(\nu,-u\nabla\alpha)$. Thus
\[
 \frac{P_\gamma(F)}P
  =\E_z\E\!\left[W_{\eps f}
                  \sqrt{1+u^2|\nabla\alpha|^2}\right].
\]
This diffeomorphism is locally bi-Lipschitz. Apply the area formula
on a compact exhaustion and use the preceding bounds for finiteness. Since
\(|\nabla\alpha|^2=\eps^2|\nabla f|^2/(4(1+\eps f))\), the inequality
\(\sqrt{1+x}\le1+x/2\) yields
\begin{align}
 \frac{P_\gamma(F)-P-b(v'-v_n)}P
 &\le \E_z[\mathcal J(\eps f)-1]
   +\frac{\eps^2}{8}\E_z\!\left[
       |\nabla f|^2\frac{\E(W_{\eps f}u^2)}{1+\eps f}\right]
       \notag\\
 &=-\frac{\eps^2}{8}bU\E_zf^2
   +\frac{\eps^2}{8}\E u^2\,
         \E_z\bigl(|\nabla f|^2-2f^2\bigr)
   +O(\eps^4D^2U^2).\label{eq:B.area-gain}
\end{align}
For the last equality, expand \(\mathcal J'(s)/s\), with its continuous value at
zero, and \(\E(W_su^2)/(1+s)\) through degree one. By \eqref{eq:B.4},
their second derivatives are bounded by \(CD^2U^2e^{|z|^2/8}\).
The cubic terms integrate to zero because \(f^3\) and
\(f|\nabla f|^2\) change sign when the two coordinates are interchanged.
All polynomial factors in \(z\) remain integrable against
\(e^{|z|^2/8}\diff\gamma_2(z)\), giving the displayed remainder.

The same estimate gives
\(|B''(s)|\le CPDUe^{|z|^2/8}\). Since \(\E_zf=0\),
\begin{equation}\label{eq:B.mass-shift}
 |v'-v_n|\le CP\eps^2DU=\frac{CP\delta^2}{D}.
\end{equation}
Thus \(v'\in J_0\) for large \(n\). Taylor's theorem on the fixed
interval \(J_0\), together with \(\psi'(v_n)=b\), gives the two-sided
remainder bound
\[
 \bigl|\psi(v')-\psi(v_n)-b(v'-v_n)\bigr|
 \le \tfrac12\|\psi''\|_{L^\infty(J_0)}|v'-v_n|^2
 \le \frac{CP^2\delta^4}{D^2}.
\]
In \eqref{eq:B.area-gain}, the first term is at most
\(-c\delta^2/D^2\). The middle term is \(o(\delta^2/D^2)\), by
\eqref{eq:B.radial-moments} and \eqref{eq:B.test-moments}, and the last
term is \(O(\delta^4/D^2)\). Finally,
\[
 \begin{split}
 e_{n+2}
 &\le I_{n+2}(v')-\psi(v')\\
 &\le e_n+P_\gamma(F)-P-b(v'-v_n)
       -\bigl[\psi(v')-\psi(v_n)-b(v'-v_n)\bigr].
 \end{split}
\]
The perimeters \(P\) have a positive lower bound on \(J_0\). Choosing
\(\delta\) small and then \(n\) large gives a decrease of order
\(D^{-2}=1/(d\log d)\), exactly the nonsummable scale required in
\eqref{eq:B.2}. This completes the moving-contact argument and proves
finite attainment at the full-measure set of lower-support masses in \((0,1/2)\).

\subsection{Passage to every mass away from one half}\label{sub:B.5}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:B.1}]
Consider any finite-dimensional minimizer attaining \(I_\infty(v)\) at
\(v>1/2\). First adjoin free coordinates to reach dimension at least
three, then adjoin one further Gaussian coordinate \(z\). The resulting
product still attains \(I_\infty(v)\), because products preserve both
mass and Gaussian perimeter. A local variation of this minimizer gives a
smooth upper support to \(I_\infty\). Concavity and symmetry of
\(I_\infty(v)+\sqrt\pi\,(v-1/2)^2/2\) therefore imply
\[
 \lambda=-b,\qquad b\ge\sqrt\pi\,(v-\tfrac12)>0.
\]

Use Heilman's product test \cite[Lemma~5.4]{ref15} with even mean-zero
speed \(u(z^2-1)\). The Gaussian eigenvalue of \(z^2-1\) is two, so after
dividing by \(\E_z(z^2-1)^2\), stability and \(Lu=2u-b\) give
$0\le Q(u)+2\E u^2=bU.$
These tests are justified by the even cutoffs of Lemma~\ref{lem:10.cutoffs}.
In the line factor, subtract its mean error times a fixed smooth even
unit-mean bump before passing to the limit. Equation~\eqref{eq:10.1}
rules out \(U=0\), since that would give \(u=0\), contrary to
\(Lu=2u-b\). Hence \(U>0\). The convexity and splitting argument in
Section~\ref{sub:B.1} applies and gives \eqref{eq:B.1} for the essential
dimension when it is at least two. The added coordinate directions
lie in the free factor, since translations along them preserve the
closed convex representative. Thus the conclusion descends to the
original minimizer.

The moving-contact argument and complementation give finite attainment on
a dense subset of \((1/2,1)\). On a compact subinterval \(K\) of this
interval, the pressure magnitude of every such minimizer is bounded below
by \(\sqrt\pi\,(\min K-1/2)>0\). The dimension bound, with dimension one included
separately, places all their convex factors in one fixed dimension \(N\).
Thus \(I_N=I_\infty\) on a dense subset of \(K\), and continuity gives
equality throughout \(K\). Existence in dimension \(N\) gives attainment
at every mass in \(K\). The preceding product test then classifies every
minimizer as a compact convex factor times a free factor, with the stated
dimension bound. Complementation proves the assertion below one half and
completes the proof.
\end{proof}

\section{Contact with a rescaled cylinder profile}\label{sec:paired}
\running{7.\enspace Rescaling the cylinder profile}

Write $I=I_\infty$, $c=1/\sqrt\pi$, $M=\tau_7$ and
$b_i(m)=R_i(m)-(i-1)/R_i(m)=-j_i'(m)$. We first work under the
assumption
\begin{equation}\label{outer}
 I=J\quad\text{on }[\tau_8,1).
\end{equation}
Section~\ref{out-section} proves \eqref{outer} independently.
Unlike \cite[Proposition~B.2]{vone}, we allow a deficit even at half mass.

\subsection{The two profiles}
For $P=I,J$ put $h_P(t)=P(t)/(1-t)$. On $[1/2,M]$ both profiles are
concave, and decrease to the right of half mass. For $I$ use
Section~\ref{sub:B.2}, and for $J$ use the concavity of each $j_i$.
At a crossing the left and right slopes of $J$ are respectively
$-b_{k+1}$ and $-b_k$, strictly ordered by Section~\ref{sub:8.1}.
At half mass $J(1/2)=c$ and $J'_+(1/2)=0$. Indeed Stirling's formula
gives $\rho_j(\sqrt{j-1}+s)\to c e^{-s^2}$ locally uniformly and
in $L^1$ (extend by zero and use unit mass). Thus for $m_j\to1/2$,
$R_j(m_j)=\sqrt{j-1}+o(1)$ and $b_j(m_j)\to0$. Now use the ordering
of the ranks and $j_j(1/2)\downarrow c$.

Appendix~\ref{app:digits} gives
\begin{equation}\label{anchor}
 .57428<M<.57430,\qquad J(M)>.549,\qquad b_8(M)<.38 .
\end{equation}
Since $I\le j_8$ with equality at $M$, the left derivative of $I$
there is at least $-b_8(M)$. Thus $P\ge J(M)$ and
$-.38<P'<0$ almost everywhere. In particular both ratios are strictly
increasing, since $h_P'=(h_P+P')/(1-t)>0$ almost everywhere and
the profiles are Lipschitz here.

\begin{theorem}[Selection of a crossing]\label{main}
Assume \eqref{outer}. For $2c\le h\le h_J(M)$ pair the masses
$v=h_I^{-1}(h)$ and $w=h_J^{-1}(h)$. If $I<J$ anywhere on
$[1/2,1)$, the largest ratio $\sigma=(1-w)/(1-v)$ is greater than one.
At any such maximum, $1/2<w<v<\tau_8$ and $w=\tau_k$ for some $k\ge9$.
For each minimizer $E$ at $v$, write $-b_E$ for its pressure. Then
\begin{equation}\label{pressurebracket}
 b_{k+1}(w)<b_E<b_k(w),\qquad J(w)-I(v)=h(v-w).
\end{equation}
\end{theorem}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=87pt,y=79pt,line cap=round,line join=round,font=\small]
\draw[ink,->] (0,0)--(3.26,0) node[right]{$1-m$};
\draw[ink,->] (0,0)--(0,1.43) node[right]{perimeter};
\draw[ink,line width=.5pt,densely dotted] (0,0)--(2.32,1.38095);
\draw[ink!55,very thin] (1.5,.89286)--(1.5,0) (2.1,1.25)--(2.1,0);
\foreach \x/\t in {1.5/{1-v},2.1/{1-w}}{
 \draw[ink,thin] (\x,0)--(\x,-.036);
 \node[ink,anchor=base] at (\x,-.16){$\t$};}
\foreach \a/\weight in {1/1.25pt,.714285714/.65pt}{
 \begin{scope}[scale=\a]
 \draw[moss,line width=\weight]
 (0,0) .. controls (.7,.62333) and (1.4,1.04) .. (2.1,1.25)
 .. controls (2.4,1.268) and (2.7,1.277) .. (3,1.277);
 \end{scope}}
\draw[black,line width=1.0pt] (1.18,.82156)
 .. controls (1.286667,.850966) and (1.393333,.874727) .. (1.5,.89286)
 .. controls (1.666667,.921193) and (1.833333,.935777) .. (2,.93661);
\draw[ink!65,very thin] (1.5,.89286) circle[radius=8pt];
\fill[ink] (1.5,.89286) circle(2pt) (2.1,1.25) circle(2pt);
\node[ink,anchor=north west] at (1.53,.81){$V$};
\node[ink,anchor=south east] at (2.09,1.25){$W$};
\node[moss] at (1.37,1.16){rank $k$};
\node[moss] at (2.67,1.415){rank $k+1$};
\node[moss,anchor=west] at (3.01,1.277){$J$};
\node[black,anchor=west] at (2.20,1.035){$I$};
\draw[black,thin] (1.96,.938)--(2.22,1.035);
\node[moss,anchor=west] at (2.13,.82){contracted $J$};
\begin{scope}[shift={(4.22,.68)},x=1pt,y=1pt]
\node[ink] at (0,57){near $V$};
\draw[ink,very thin] (0,0) circle(47);
\begin{scope}
\clip (0,0) circle(47);
\draw[moss,line width=.8pt] (-50,-52.5)
 .. controls (-33.333,-32.5) and (-16.667,-15) .. (0,0)
 .. controls (16.667,3) and (33.333,5.5417) .. (50,7.625);
\draw[black,line width=1.05pt] (-50,-37.625)
 .. controls (-33.333,-21.04167) and (-16.667,-8.5) .. (0,0)
 .. controls (16.667,8.5) and (33.333,12.95833) .. (50,13.375);
\draw[umber,line width=1.05pt,densely dashed] (-50,-28.75)
 .. controls (-33.333,-18.08333) and (-16.667,-8.5) .. (0,0)
 .. controls (16.667,8.5) and (33.333,15.91667) .. (50,22.25);
\end{scope}
\fill[ink] (0,0) circle(1.8pt);
\node[moss] at (-10,-26){$b_k$};
\node[moss] at (23,-7){$b_{k+1}$};
\node[umber] at (17,18){$b$};
\node[umber] at (-2,27.5){upper support};
\node[black] at (-33,-5){$I$};
\draw[black,thin] (-31,-10)--(-29,-18.7);
\end{scope}
\end{tikzpicture}
\caption{A hypothetical contact in exterior mass, drawn schematically.
Contraction by $1/\sigma$ sends $W=(1-w,J(w))$ to $V=(1-v,I(v))$.
Near $V$ the profile $I$ (black) lies between the contracted $J$
and the upper support obtained by varying a minimizer
(dashed in the inset). The slopes at the corner satisfy
$b_{k+1}(w)<b<b_k(w)$.}\label{fig:contact}
\end{figure}
\begin{proof}
This common interval lies in the range of $h_I$ by $I(1/2)\le c$ and
\eqref{outer}. If $I(m)<J(m)$ take $h=h_J(m)$, so $v>w=m$.
At a maximum, $h_I(v)=h_J(w)<h_J(v)$, whence $I(v)<J(v)$
and $v<\tau_8$. In Figure~\ref{fig:contact} the ray through $W$ meets the graph of
$I$ at $V$. Put $s(t)=1-\sigma(1-t)$, so $s(v)=w$.
For $t$ near $v$ (on the right if $w=1/2$), maximality gives
$(1-h_J^{-1}(h_I(t)))/(1-t)\le\sigma$. Hence
$h_J^{-1}(h_I(t))\ge s(t)$. Since $h_J$ increases,
\begin{equation}\label{lowercopy}
 I(t)\ge \sigma^{-1}J(s(t)),\qquad I(v)=\sigma^{-1}J(w).
\end{equation}
Take any minimizer $E$ at $v$ by Proposition~\ref{prop:B.1}, and
write $b=b_E$. Varying $E$ gives a smooth upper support to $I$ of
slope $-b<0$ by strict concavity and symmetry. If $w=1/2$, the
lower support in \eqref{lowercopy} has right derivative zero,
a contradiction. Thus $w>1/2$, and comparison on both sides gives
$J'_+(w)\le-b\le J'_-(w)$.
If equality holds on either side, say $-b=j_i'(w)$, take
$g(t)=\sigma^{-1}j_i(s(t))$ on that side and $r=R_i(w)$.
By \eqref{lowercopy}, $g$ touches $I$ from below and
\[
 I(v)g''(v)=J(w)j_i''(w)=-2+b/r,\qquad
 T(b,r)=(1-w)/J(w)=(1-v)/I(v).
\]
A minimizer at $v$ also minimizes in its own dimension, enlarged to
at least three by Gaussian products if needed. Since $g\le I\le I_n$,
Lemma~\ref{lem:one-sided} makes it round, contradicting the deficit.
Thus the slopes are distinct and the pressure is strictly intermediate.
\end{proof}

\subsection{The geometry at contact}\label{sub:contactdata}
\begin{definition}\label{def:contact}
A \emph{contact} is a minimizer attaining $I(v)$, of pressure $-b$,
paired with $w=\tau_k$, $k\ge9$, either at the maximum in
Theorem~\ref{main} with $v>w$, or at $v=w$ when $I=J$ on $[1/2,1)$,
with $b_{k+1}(w)<b<b_k(w)$.
\end{definition}

A round factor would have to
beat the envelope or have one of the two endpoint pressures.
In the contact estimates $n$ denotes the dimension of the compact factor. Put $d=n-1$,
$u=y\cdot\nu$, $U=\E u$, $q=|A|^2$ with $A$ the shape operator.
By Proposition~\ref{prop:B.1} and Lemma~\ref{lem:positive} the
factor is smooth and positively curved. All its Gaussian products
remain minimizing. Equations \eqref{eq:10.1} and \eqref{eq:B.rank-estimates}
and the dimension bound yield
\begin{equation}\label{geom1}
 \E q\le 1-b/U-2\Var(u)/U^2,\qquad U(U-b)\le n-1,
 \qquad bU\le2,\qquad(n+1)b^2\le4 .
\end{equation}
Indeed $U$ is at most the positive root of $r(r-b)=n-1$, which
is at most $\sqrt{n+1}$ for $b\le 2/\sqrt{n+1}$.

\begin{lemma}\label{lem:contactdata}
At either contact, $h=I(v)/(1-v)=J(w)/(1-w)$ determines a unique
$R>b$ by $T(b,R)=1/h$. Then
\begin{equation}\label{radiusbracket}
 R_k(w)<R<R_{k+1}(w),\quad R<U,\quad
 k<1+R(R-b)<k+1\le n\le4/b^2-1 .
\end{equation}
\end{lemma}
\begin{proof}
In reciprocal coordinates write
\begin{equation}\label{exterior}
 D(x,b)=T(b,1/x)=\int_0^\infty\!
 \exp\left[-bt-\frac{t^2}2-(1-bx)\int_0^t\frac{z}{1+xz}\,\diff z\right]\diff t.
\end{equation}
For $0<bx\le1$ we have $D_x>0>D_b$ by differentiation under
a Gaussian majorant. The exponent derivatives are
$\int_0^t z(b+z)/(1+xz)^2\,\diff z$ and $-\log(1+xt)/x$.
Both pairs $(1/R_i(w),b_i(w))$, $i=k,k+1$, give $D=1/h$.
Since $b$ is strictly intermediate, monotonicity brackets the unique
root between the two radii and puts $1+R(R-b)$ strictly between
the ranks. Nonconstant support makes the curvature bound in
Section~\ref{sub:10.3} strict by \eqref{geom1}, so $1/h>T(b,U)$
and $R<U$. Now $1+R(R-b)<1+U(U-b)\le n$.
\end{proof}

\subsection{A signed tube comparison}\label{sub:tube}
For $i=k,k+1$ let $\widehat R_i-(i-1)/\widehat R_i=b$,
$m_i=F_i(\widehat R_i)$ and $P_i=j_i(m_i)$.
The pressure bracket places $m_k<w<m_{k+1}$. Both profiles are
strictly decreasing between their respective tangency masses and $w$,
since their derivatives at the endpoints are negative. Thus
$P_k>J(w)>P_{k+1}$. Write the line through $(m_i,P_i)$ as
$C-\gamma(m-1/2)=a+\gamma(1-m)$. Here $\gamma>0$ denotes
the magnitude of its slope.
The two ratios $P_i/(1-m_i)=1/D(1/\widehat R_i,b)$ increase with
$i$, so $a>0$. In particular $0<\gamma<P_k/(1-m_k)<h$ by strict
increase of the rank-$k$ exterior ratio. The latter follows by
integrating $\rho_k(r+t)/\rho_k(r)$ over $t>0$, since the logarithmic
derivative of $\rho_k$ decreases strictly.

Strict concavity gives $P_i>J(w)+b(w-m_i)$. Interpolating at $w$
and using $v\ge w$ gives
\begin{equation}\label{surplus}
 C-\gamma(v-1/2)>J(w)-\gamma(v-w)=I(v)+(h-\gamma)(v-w)\ge I(v).
\end{equation}

Define $\psi(s)=(1+s)_+e^{-s}$ and
\[
 Y_K=\int_{\mathbb R}(C+\tfrac\gamma2\operatorname{sgn}t)
 e^{-bt-t^2/2}\prod_i\psi(t\kappa_i)\,\diff t.
\]
After integration over the boundary, $t>0$ accounts for the exterior mass exactly.
For negative $t$, every interior point has a nearest boundary foot, at a distance no larger than the first focal distance.
Integrating the nonnegative normal Jacobian up to that first focal distance counts it at least once. Beyond that distance the product of positive parts is zero.
The area formula consequently gives the interior mass as a lower bound for this integral.
Since both weights $C\pm\gamma/2$ are positive,
\[
 I(v)\E Y_K\ge(C+\gamma/2)(1-v)+(C-\gamma/2)v
 =C-\gamma(v-1/2)>I(v).
\]
At equal masses it is the two strict tangent inequalities that give
the surplus. Thus every contact satisfies $\E Y_K>1$.
Any independently proved upper bound $\E Y_K\le1$ at these contacts excludes it.
The pressure bracket comes from $w$, while the surface integral is evaluated at $v$.

\subsection{The large-pressure range}
\begin{corollary}\label{prop:knots}
At a contact with $b>1/4$, one has
$9\le k\le16$ and $n\le62$. For $k=9,10,11,12$ the respective
upper bounds for $n$ are $34,38,42,46$.
\end{corollary}
\begin{proof}
By \eqref{geom1}, $(n+1)b^2\le4$. Thus $n+1<64$.
By Lemma~\ref{lem:allrank-pressure},
\[
 \frac{1}{\sqrt k}<b<\frac{1+.413/k}{\sqrt k}.
\]
The upper bound is below $1/4$ for $k\ge17$. The lower bound
gives $n+1<4k$, hence $n\le4k-2$. Once $n\le48$, the initial
number of pairs and the number removed by these sharper bounds are
\[
 \sum_{k=9}^{16}(48-k)=284,\qquad
 (48-34)+(48-38)+(48-42)+(48-46)=32.
\]
\end{proof}

\begin{table}[ht]
\centering
\caption{Rational enclosures for the crossings. In the first four rows
$b_{k+1}(\tau_k)>b_0$. The last row yields
$b_{17}(\tau_{17})<.24568$.}\label{tab:bounds}
\begin{tabular}{@{}crrc@{}}
\toprule
$k$ & lower endpoint for $\tau_k$ & upper endpoint for $\tau_k$ & $b_0$\\
\midrule
9  & .564966709 & .564966719 & .33492\\
10 & .561438664 & .561438674 & .31766\\
11 & .558424322 & .558424332 & .30281\\
12 & .555810854 & .555810864 & .28985\\
17 & .546534 & .546537 & ---\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:bounds} records finer enclosures at individual crossings.
The corollary concerns the dimension of a minimizer at $v$.
The two cylinders on the envelope have mass $w$.

\section{Excluding both kinds of contact}\label{sec:assembly}
\running{8.\enspace Exclusion of contacts}
\begin{proposition}[Exclusion of nonround contacts]\label{assembly}
The profiles $I_\infty$ and $J$ agree on $[\tau_8,1)$, and only the
two adjacent ranks minimize at each of the first eight crossings.
At the later crossings neither type of contact in
Definition~\ref{def:contact} can occur.
\end{proposition}

Section~\ref{out-section} follows the winning cylinder from the slab
down to $\tau_8$. At each later crossing $\tau_k$ the dimension $n$
of a hypothetical minimizing factor can far exceed $k$.
Section~\ref{pr-section} excludes $0<b\le1/4$ in all dimensions.
For $b>1/4$ Corollary~\ref{prop:knots} leaves $9\le k\le16$,
$n\le62$, and Proposition~\ref{cp-proposition} gives $n\le48$.
The comparisons in Table~\ref{tab:routes} hold on whole regions of
continuous parameters. They contradict $R<U$ or $\E Y_K>1$
(Sections~\ref{sub:contactdata} and~\ref{sub:tube}), or give incompatible
bounds on the mean support or the displacement from a sphere.

\begin{table}[ht]
\centering
\caption{Contacts remaining after the dimension bound.
Of the 284 initial pairs, 32 violate $(n+1)b^2\le4$ by
Corollary~\ref{prop:knots}. The three groups contain 153, 78 and
21 pairs. The last column links to the proofs.}
\label{tab:routes}
\begin{tabular}{@{}lclc@{}}
\toprule
Ranks & Dimension $n$ & Comparison & Section\\
\midrule
$9,10$  & $10$--$34$ & Radial and moment estimates & \ref{lk-section}\\
$10,11$ & $11$--$38$ & Displacement and moving fields & \ref{lk-section}\\
$11,12$ & $12$--$42$ & Displacement and moving fields & \ref{lk-section}\\
$12,13$ & $13$--$46$ & Displacement and moving fields & \ref{lk-section}\\
$13,14$ & $14$--$48$ & Displacement and moving fields & \ref{lk-section}\\
\midrule
$14,15$ & $15$--$48$ & Moving fields and moment bounds & \ref{hk-fourteen}\\
$15,16$ & $16$--$48$ & Moving fields and moment bounds & \ref{hk-fifteen}\\
$16,17$ & $17$--$27$ & Moving fields & \ref{hk-sixteen}\\
\midrule
$16,17$ & $28$--$48$ & Regression and the exterior integral & \ref{lg-section}\\
\bottomrule
\end{tabular}
\end{table}

We work on the minimizing factor $K$ of dimension $n=d+1$.
Its mass is $v$. The reference cylinders have mass $w\le v$.
We keep the notation of Lemma~\ref{lem:contactdata}, with
$N=\E(\nu\otimes\nu)$ in matrix inequalities as in \eqref{r27}.
The first two groups in Table~\ref{tab:routes} use the projection
identity of Section~\ref{supp-trace}.

All products of an unrestricted minimizer with Gaussian lines are again
minimizers. In particular, if $f$ is odd on $\partial K$, the speed
$f(y)t$ in one additional coordinate $t$ is even and centered.
Product stability, first with smooth cutoffs and then by Gaussian
integrability, gives
\begin{equation}\label{spare}
 0\le \mathcal Q_{\partial K\times\R}(ft)
   =\E|\nabla f|^2-\E[|A|^2 f^2] .
\end{equation}
The cancellation
of the unit term in the Jacobi form uses $\E t^2=1$. On the original
factor ordinary stability instead gives
$\E|\nabla f|^2\ge\E[(1+|A|^2)f^2]$ for centered even $f$.
A prescribed-dimensional minimum alone would give no right to use
the extra coordinate.

\subsection{Quantitative loss in the exterior comparison}
Let $u=y\cdot\nu$, $U=\E u$, $A=d\nu$ and $q=\mathrm{tr}(A^2)$.
All surface expectations use normalized Gaussian area. We write
$a=1/U$, $x=1/R$, where $R$ is the comparison radius in Lemma~\ref{lem:contactdata}.
Then
\[
 b/2\le a<x,\qquad
 \Lambda:=1-ba-\E q\ge2a^2\Var(u).
\]
Both variation in the support and unequal curvatures cost part of
the same positive difference $x-a$. Write the integrand of $D(c,b)$
in \eqref{exterior} as $e^{-\Psi(c,t)}$.
Normalize the following density by its integral $N_0$ and write
$\omega$ for its mean,
\[
 \diff\mu(t)=\frac{t\,\diff t}{N_0(1+at)^2}
     \int_t^\infty e^{-\Psi(a,z)}\,\diff z,\qquad
 W(t)=\E\sum_i\frac{\kappa_i(\kappa_i-a)^2}{1+t\kappa_i}.
\]
Here $\kappa_i$ are the principal curvatures of $\partial K$.

\begin{lemma}\label{lem:debit}
At a contact,
\[
 \Lambda+\int tW(t)\,\diff\mu(t)<(b+\omega)(x-a).
\]
\end{lemma}
\begin{proof}
Using $\E H=U-b$ and expanding gives
\[
 \frac{1-ba}{1+at}-\E\sum_i\frac{\kappa_i^2}{1+t\kappa_i}
       =\frac{\Lambda+tW(t)}{(1+at)^2}.
\]
Multiply by $t$ and integrate from $0$ to $z$. The result is the
excess of the mean log exterior Jacobian over $-\Psi(a,z)$. Jensen's
inequality, $e^s\ge1+s$, and integration in $z$ give
\[
 D(x,b)-D(a,b)\ge N_0\left(\Lambda+\int tW(t)\,\diff\mu(t)\right).
\]
Differentiation gives $D_c(a,b)=N_0(b+\omega)$.

It remains to show strict concavity in $c\in[a,x]$. Write
$g=-\Psi_c$, $h=\Psi_{cc}$, and
$\langle f\rangle=\int_0^\infty f(t)e^{-\Psi(c,t)}\,\diff t$.
In the integral forms
\[
 g=\int_0^t\frac{z(b+z)}{(1+cz)^2}\,\diff z,\qquad
 h=2\int_0^t\frac{z^2(b+z)}{(1+cz)^3}\,\diff z
\]
Cauchy--Schwarz gives
\[
 2g^2\le h\int_0^t\frac{b+z}{1+cz}\,\diff z
       \le h(t\Psi_t+3bt)/4 .
\]
For the second inequality use $1-bc\ge0$ and bound the convex
reciprocal $(1+cz)^{-1}$ by its chord on $[0,t]$ in the integral
of $b+(1-bc)z/(1+cz)$. Substitution of $z=ty$ gives $th_t\le4h$.
Integration by parts therefore yields
$\langle t^2 h\rangle\le\langle t\Psi_t h\rangle\le5\langle h\rangle$.
It follows that
$2\langle g^2\rangle\le\tfrac14(5+3b\sqrt5)\langle h\rangle <2\langle h\rangle$
since $b<.38$. The integrands and their derivatives have Gaussian
tails. Thus $D_{cc}=\langle g^2-h\rangle<0$ and the tangent at $a$
gives the claimed strict upper bound.
\end{proof}

We cite \hyperref[sec:methodology]{archive} notes by identifier and,
where necessary, by phase or filename. Parameters are local to each
comparison. In particular $x$ later denotes an angular trace.

\begin{lemma}[Strict radii]\label{strict-radii}
For integers $2\le r\le9$, $r-1<R_r(m)^2<r+1$ whenever
$1/2\le m\le\tau_{r-1}$.
\end{lemma}
\begin{proof}
The lower bound follows from Lemma~\ref{lem:8.3}.
For the upper bound let
$y=10^{-7}(\lfloor10^7\sqrt{r+1}\rfloor-1)$.
The Taylor bounds in Appendix~\ref{app:digits} give, in the
order $r=2,\ldots,9$, the following lower bounds for
$10^4(j_r-j_{r-1})(F_r(y))$,
\[
  65,\quad 36,\quad22,\quad15,\quad10,\quad8,\quad6,\quad5 .
\]
For reproducibility, bisect $[1/2,5]$ 28 times. Keep a midpoint $z$
as the new lower endpoint if the upper bound for $F_{r-1}(z)$ is
less than the lower bound for $F_r(y)$, and as the new upper endpoint
otherwise. In each row the resulting lower endpoint is above
$\sqrt{r-2}$ and satisfies $F_{r-1}(z)<F_r(y)$.
Thus $\rho_{r-1}(z)$ bounds $j_{r-1}(F_r(y))$ from above.
Single crossing gives $\tau_{r-1}<F_r(y)$, as desired.
\end{proof}

\subsection{Proof of the exclusion proposition}\label{short-assembly}
\begin{proof}[Proof of Proposition~\ref{assembly}]
Section~\ref{out-earlier} starts the slab phase near one by bounding
the exterior hazard of every nonslab minimizer. On compact mass
intervals in $(1/2,1)$, Proposition~\ref{prop:B.1} gives a common
dimension. Milman's planar theorem handles dimension two.
Theorem~\ref{out-local-thm} and Lemma~\ref{strict-radii} continue
the comparison across each tie. Apply the support
and projection estimates of \archivefile{reports/outer-foundations.md}{\nolinkurl{outer-foundations}} and
\archivefile{reports/longpole.md}{\nolinkurl{longpole}} on the stable compact factor. Follow
Table~\ref{out-phases} in order, using equality at each upper endpoint
to start the next step. The comparisons in Lemma~\ref{outer-coverage}
for \eqref{out-contact-contract}
use \archivefile{reports/outer1.md}{\nolinkurl{outer1}}, \archivefile{reports/outer34.md}{\nolinkurl{outer34}} and
\archivefile{reports/outer34-aperture.md}{\nolinkurl{outer34-aperture}} for the first four phases,
\archivefile{reports/outer56.md}{\nolinkurl{outer56}} for the next two and \archivefile{reports/outer7.md}{\nolinkurl{outer7}},
\archivefile{reports/outer.md}{\nolinkurl{outer}} and \archivefile{reports/chi8.md}{\nolinkurl{chi8}} for the last two.
Proposition~\ref{out-assembly} gives \eqref{out-value}.

For either contact, Lemma~\ref{lem:contactdata} and Section~\ref{sub:tube}
give $R<U$ and the strict tube inequality. Section~\ref{pr-contact}
derives \eqref{pr-knot} from Lemmas~\ref{lem:contactdata}
and~\ref{lem:allrank-pressure} and the trace bound.
For $b\le1/4$, Lemma~\ref{pr-refine} sharpens the reciprocal radius bound.
Only the sign $\log((1-2(v-1/2))/(\sqrt\pi I(v)))=
\log(2/(h\sqrt\pi))\le0$ is needed. The differential identities and
angular comparison in \archivefile{reports/angular-foundations.md}{\nolinkurl{angular-foundations}} and
\archivefile{reports/shape.md}{\nolinkurl{shape}}, with T253's determinant in
\archivefile{replays/low/independent_checks.py}{\nolinkurl{replays/low/independent_checks.py}}, apply throughout.
The four intervals in Section~\ref{pr-entry} and the signs in
Section~\ref{pr-evidence} exclude $b\le1/4$ in every dimension.

For $b>1/4$ Corollary~\ref{prop:knots} gives $9\le k\le16$ and $n\le62$.
Section~\ref{cp-section} applies \eqref{r27} and Lemma~\ref{lem:debit}
in the three rows of \eqref{cp-inputs} (\archivefile{release/checks/cap/cap_verify.py}{\nolinkurl{cap_verify.py}}),
leaving $n\le48$. Use the spectral and inverse bounds in
\archivefile{reports/spectral.md}{\nolinkurl{spectral}}, \archivefile{reports/cayley.md}{\nolinkurl{cayley}} and \archivefile{reports/high-foundations.md}{\nolinkurl{high-foundations}}.
In \archivefile{src/V232.md}{V232}, $0<b<.38<2$. For reciprocal concavity use
\archivefile{src/RANK-R156-RECIPROCAL-CONCAVITY-AND-EXTERIOR-REVERSE.md}{\nolinkurl{R156}}.
Apply the corrected trace comparison in Section~\ref{supp-trace}
before discarding the positive remainder.

Proposition~\ref{lk-five} excludes 153 pairs. At $(9,10)$
Lemma~\ref{lk-direct} uses the shifted angular mean when $v>w$
and rigidity in the radial test when $v=w$. In the displacement
comparisons the positive difference $1/R-1/U$ comes from
\eqref{radiusbracket}, including at equal masses.
Lemma~\ref{hk-exclusion} excludes 78 more pairs and
Proposition~\ref{lg-exclusion} the last 21. This exhausts
Table~\ref{tab:routes}. Of the $\sum_{k=9}^{16}(48-k)=284$ pairs,
$n\le4k-2$ removes $14+10+6+2=32$. For $k=9,\ldots,13$ the
counts are $25,28,31,34,35$, then $34,33$ for $k=14,15$ and
$11+21$ for $k=16$. The ranges are disjoint and cover both contacts.
Section~\ref{sub:ties} now gives Theorem~\ref{thm:1.3}.
\end{proof}

\smallskip
\noindent\emph{Where the estimates are proved.}
Appendix~C concerns the projective-space argument and is independent
of this proof. For the comparisons just used, the following list
pairs each calculation with its auxiliary estimates.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
Section & Comparison & Appendices\\
\midrule
\ref{out-section} & Continuation through the first eight phases & D, O\\
\ref{pr-section}--\ref{cp-section} & Pressure and dimension bounds & E--G, P\\
\ref{lk-section} & Fixed sphere and centering estimates & H--I\\
\ref{lk-section}--\ref{hk-section} & Moving fields (Lemma~\ref{hk-frame-transfer}) and regression & J--K, Q--R\\
\ref{hk-section} & Central regions and tails & T--U\\
\ref{lg-section} & The last crossing in dimensions $28$ to $48$ & L--N, S\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Stability at a change of rank}\label{sec:open}
As the mass approaches a crossing from one side, the cylinder that
wins on the other side has vanishing deficit but stays a positive
distance from every minimizer. We therefore allow a comparison
cylinder of any rank and add its excess perimeter to the cost.
In the plane Z.~Liu \cite[Theorem~1.3]{plane} obtains such an
estimate across half mass by allowing complements as well.

\begin{corollary}[Near minimizers]\label{cor:near}
Fix $n\ge2$ and a compact interval $K\subset(1/2,1)$. There is a
constant $C_{n,K}<\infty$ such that every even set $E\subset\R^n$
of mass $m\in K$ admits a centered round cylinder $F$ of mass $m$ with
\[
 \gamma_n(E\triangle F)^2+P_\gamma(F)-J_n(m)
 \le C_{n,K}\big(P_\gamma(E)-J_n(m)\big).
\]
\end{corollary}
\begin{proof}
If no such constant existed, a sequence of counterexamples would have
deficit tending to zero, as one sees by testing the winning cylinder.
Local BV compactness and the Gaussian tail give a subsequence
converging in measure to a minimizer. At each approaching mass choose the
cylinder of the limiting rank and orientation. For rank $j\ge2$ the limiting radius
satisfies $j-1<R^2<j+1$. The lower bound follows from the median.
For $j\le9$ use Lemma~\ref{strict-radii} for the upper bound.
For $j\ge10$ use Lemma~\ref{lem:allrank-pressure} at $\tau_{j-1}$
and $(1+.413/(j-1))/\sqrt{j-1}<2/\sqrt{j+1}$.
Theorem~\ref{out-local-thm} now controls the squared distance after
rotation, also for slabs. Adding the nonnegative difference of the
cylinder perimeter and $J_n(m)$ gives the contradiction.
\end{proof}

On a fixed compact interval $K\subset(1/2,1)$ the winning ranks are
bounded independently of $n$. Both the compactness argument above
and the local comparison in Theorem~\ref{out-local-thm} use a fixed
ambient dimension. Can one choose $C_{n,K}$ independently of $n$?

\clearpage
\bookmark[level=0,dest=section.9]{II. Proofs of the comparison estimates}
\section{The outer cylinder phases}\label{out-section}
\running{9.\enspace The outer cylinder phases}

We prove the agreement on $[\tau_8,1)$ assumed in Theorem~\ref{main}.
Here we follow a single cylinder branch to its first possible loss of
minimality. The rescaled contacts of Definition~\ref{def:contact}
enter in Section~\ref{pr-section}. If the cylinder ceases to minimize
as mass decreases, compactness produces a competitor at the transition.
A local estimate uniform in mass separates it from the cylinder.
Pressure and dimension bounds then exclude it. Appendices~\ref{auouter-appendix}
and~\ref{supp-start} give the auxiliary comparisons.

\subsection{Local stability modulo rotations}\label{out-isolation}
\begin{theorem}[Local cylinder comparison]\label{out-local-thm}
Fix $N\ge2$ and $1\le k\le N$. Let $\mathcal R$ be a compact interval
in $(\sqrt{k-1},\sqrt{k+1})$ if $k\ge2$, or in $(0,\infty)$ if $k=1$.
Put
\[
K_R=B_k(R)\times\R^{N-k},\qquad
 \delta_R(E)=\min_{O\in O(N)}\gamma_N(E\mathbin\triangle OK_R).
\]
There exist $c,\eta>0$ depending only on $N,k,\mathcal R$ such that,
for every $R\in\mathcal R$ and every even set $E$ of finite Gaussian
perimeter with $\gamma_N(E)=F_k(R)$ and $\delta_R(E)<\eta$,
\begin{equation}\label{out-local}
P_\gamma(E)-P_\gamma(K_R)\ge c\,\delta_R(E)^2.
\end{equation}
\end{theorem}

For $k=N$ La Manna proves this locally uniformly on
$0<R<\sqrt{N+1}$ \cite[Theorem~1]{lamanna}. Z.~Liu states the planar
strip case \cite[Theorem~12.1]{plane}. The lower radius restriction
comes from quadratic variations in free coordinates.
We give the proof in Section~\ref{proof-local-cylinder},
p.~\pageref{proof-local-cylinder}.

\subsection{Continuation along a cylinder branch}\label{out-inputs}

On compact subintervals of $(1/2,1)$, Proposition~\ref{prop:B.1}
gives dimension-free minimizers in uniformly bounded effective
dimension. Their active factors are slabs or smooth compact convex
cores with $H=u-b$, $b>0$, for the outward normal. We use the ordered
crossings, Theorem~\ref{out-local-thm}, Milman's planar classification
\cite[Theorem~1.2]{ref20} and ordinary Gaussian isoperimetry.
Lemma~\ref{strict-radii} and the median bound give
\begin{equation}\label{out-strict-radii}
R_j(\tau_{j-1})^2<j+1\quad(2\leq j\leq9),\qquad
R_j(m)^2>j-1\quad(m\geq1/2).
\end{equation}
By monotonicity these strict inequalities persist throughout each
closed phase. Put $\tau_0=1$. For $1\le k\le8$, the \emph{contact
assertion} of Table~\ref{out-phases} is that at $m\in[\tau_k,\tau_{k-1})$
the effective core of any dimension-free minimizer with
\begin{equation}\label{out-contact-contract}
P=j_k(m),\qquad 0<b\leq b_k(m)
\end{equation}
is a centered ball of rank $k$, or also of rank $k+1$ at $m=\tau_k$.
Rank one means an interval, hence a slab after padding.

\begin{proposition}[Continuation through eight phases]\label{out-assembly}
Suppose the contact assertion following \eqref{out-contact-contract}
holds in each row of Table~\ref{out-phases}. Then
\begin{equation}\label{out-value}
I_\infty(m)=J(m),\qquad \tau_8\leq m<1.
\end{equation}
The only minimizing cores are the round winners, of rank $k$ in each
open phase and either adjacent rank at a crossing. Thus $I_N=J$ on
this interval for $N\ge8$.
\end{proposition}

\begin{table}[ht]
\centering\small
\caption{The first eight phases, in order of decreasing mass.
The last column links to the supporting calculations for each phase.}
\label{out-phases}
\begin{tabular}{@{}clll@{}}
\toprule
Rank & Lower mass, approximately & Higher contact dimensions & Phase entry\\
\midrule
1 & \(\tau_1\simeq.70626\) & \(3,4\); edge bound for \(n\geq5\) & \archivefile{src/S058-EXACT-SLAB-SWITCH-AND-OPEN-DISK-SIDE.md}{\texttt{S058}}\\
2 & \(\tau_2\simeq.646214\) & \(3\)--\(10\); edge bound for \(n\geq11\) & \archivefile{src/S080-ENTIRE-DISK-ARC-AND-BALL-ONSET.md}{\texttt{S080}}\\
3 & \(\tau_3\simeq.617635\) & \(4\)--\(16\) & \archivefile{src/S094-ENTIRE-BALL-CYLINDER-ARC-AND-RANK-FOUR-ONSET.md}{\texttt{S094}}, entire ball arc\\
4 & \(\tau_4\simeq.600585\) & \(5\)--\(22\) & \archivefile{src/S098-ENTIRE-RANK-FOUR-CYLINDER-ARC-AND-RANK-FIVE-ONSET.md}{\texttt{S098}}\\
5 & \(\tau_5\simeq.589089\) & \(6\)--\(28\) & \archivefile{src/S102-ENTIRE-RANK-FIVE-CYLINDER-ARC-AND-RANK-SIX-ONSET.md}{\texttt{S102}}\\
6 & \(\tau_6\simeq.580719\) & \(7\)--\(34\) & \archivefile{src/S107-ENTIRE-RANK-SIX-CYLINDER-ARC-AND-RANK-SEVEN-ONSET.md}{\texttt{S107}}\\
7 & \(\tau_7\simeq.574294\) & \(8\)--\(40\) & \archivefile{src/S110-ENTIRE-RANK-SEVEN-CYLINDER-ARC-AND-RANK-EIGHT-ONSET.md}{\texttt{S110}}\\
8 & \(\tau_8\simeq.569171\) & \(9\)--\(47\) & \archivefile{src/S112-ENTIRE-RANK-EIGHT-CYLINDER-ARC-AND-RANK-NINE-ONSET.md}{\texttt{S112}}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{From a deficit to a contact}\label{out-continuation}

Use normalized Gaussian surface average $\E$ on the core and set $d=n-1$,
\[
u=x\cdot\nu,\quad X=x-u\nu,\quad t=|x|^2,\quad
A=\diff\nu,\quad q=|A|^2,\quad U=\E u.
\]
The radius and exterior hazard of the rank-\(n\) pressure sphere are
\begin{equation}\label{out-pressure-radius}
r_n(b)=\frac{b+\sqrt{b^2+4(n-1)}}2,
 \qquad A_n(b)=\frac{\rho_n(r_n(b))}{1-F_n(r_n(b))}.
\end{equation}
By \eqref{eq:10.3},
\begin{equation}\label{out-hazard}
 P/(1-m)\le A_n(b).
\end{equation}
Equality requires $U=r_n(b)$, hence $\Var u=0$ by \eqref{eq:10.1}
and Cauchy for $H$, so the core is round. At fixed $b>0$, $A_n(b)$
increases strictly with $n$ since $r_n(b)$ increases and $T(b,\cdot)$
decreases. It increases strictly in $b$ by \eqref{eq:10.4}.

Suppose the $k$th phase holds just below $c=\tau_{k-1}$. If $I_\infty<j_k$
somewhere on $[a,c)$, $a=\tau_k$, continuity puts the supremum $m_*$
of deficient masses in $(a,c)$. Rotate and pad deficient minimizers
at $m_i\to m_*$ into one fixed space containing all comparison ranks.
Gaussian BV compactness, tightness and lower semicontinuity give a
limiting minimizer at $m_*$ with $P=I_\infty(m_*)=j_k(m_*)$.
The exact branch to the right gives $j_k(m_*+s)\le P-bs+o(s)$
by variation toward larger mass. Thus
\begin{equation}\label{out-contact-pressure}
 0<b\leq b_k(m_*),\qquad
b_k(m)=R_k(m)-\frac{k-1}{R_k(m)}.
\end{equation}

For $2\le n\le k$, \eqref{out-hazard} gives
\[
 \frac{P}{1-m_*}\le A_n(b)\le A_k(b_k(m_*))
 =\frac{j_k(m_*)}{1-m_*}.
\]
Thus $n=k$ and the core is round. Ordered comparisons handle slabs and
exclude higher round ranks in the open phase. Table~\ref{out-phases}
excludes the remaining nonround cores. But if the limit is $OK_{R_k(m_*)}$,
then $OK_{R_k(m_i)}$ converges to it within one compact radius window
by \eqref{out-strict-radii} (for slabs use Theorem~\ref{out-local-thm}). Applying \eqref{out-local} at $m_i$ gives
$P_i\ge j_k(m_i)$, a contradiction.

With the value established, the same right variation gives
\eqref{out-contact-pressure} throughout $[a,c)$ and the preceding
argument classifies the minimizers. At $a$ it leaves only the two round
ranks $k,k+1$. Any sequence of minimizers just below $a$ has, after
padding, rotation and extraction, one of these limits. Near the old
rank \eqref{out-local} gives $P\ge j_k>j_{k+1}$, and near the new rank
it gives $P\ge j_{k+1}$ with equality only for that cylinder. This
starts the next phase on a nonempty interval.

Free-line tests require dimension-free minimality, preserved by padding.
Whenever the winner fits in $\R^N$, $I_\infty\le I_N\le j_k=I_\infty$.

\subsection{Starting with the slab}\label{out-earlier}

For initialization, ordinary stability of a compact core of effective
dimension \(n\geq2\) gives
\begin{equation}\label{out-rank-cap}
b^2\leq\frac4{n+1},\qquad bU\leq2.
\end{equation}
For slabs $b=U$ is unrestricted. For $n\ge2$ the edge hazard
$A_n(2/\sqrt{n+1})$ decreases with $n$. Its reciprocal is
$\int_0^\infty W(s)e^{-s^2/2}\,\diff s$ with $r=\sqrt{n+1}$,
$W(s)=(1+s/r)^{r^2-2}e^{-rs}$. Indeed
\[
 \partial_r\log W(s)
 =s\int_0^1\frac{2-s^2t^2}{(r+st)^2}\,\diff t
 \ge s(2-s^2/3)\int_0^1\frac{\diff t}{(r+st)^2},
\]
since both factors decrease in $t$. The product of $W(s)$ with
the last integral decreases in $s$. The same covariance inequality
for the probability density $s e^{-s^2/2}$ gives a strictly positive
derivative of the reciprocal, since the mean of $2-s^2/3$ is $4/3$.
Differentiation on compact $r$-intervals is justified by the Gaussian tail.
Thus nonslab hazards are bounded, whereas Gaussian isoperimetry
\cite{borell,sudakov} gives $I_\infty(m)/(1-m)\to\infty$ as $m\to1$.
This proves S053's terminal slab interval. Apply the deficit argument
below any point of that interval. At $k=1$ the three direct tests in
Appendix~\ref{auouter-new} exclude ranks three and four.
The disk remains possible at the lower crossing.

\subsection{Excluding competitors at the first eight crossings}\label{out-joins}

\begin{lemma}[Coverage of the outer phases, computer-assisted]\label{outer-coverage}
Assume the inequalities in the phase entries of Table~\ref{out-phases}
and Appendices~\ref{auouter-appendix} and~\ref{supp-start} on the
domains specified below. Then the contact assertion following
\eqref{out-contact-contract} holds for all eight phases,
including their lower endpoints.
\end{lemma}

\begin{proof}
We first bound the dimensions and pressures that the tests must cover. Sections~\ref{out-eighth}--\ref{out-certificates}
justify the tests and the transfer to the exact crossing radii.
Write \(H_k(m)=j_k(m)/(1-m)\). On a mass interval \([s,t]\)
the pressure window needed at rank \(n>k\) is contained in
$\{b>0:A_n(b)\ge H_k(s),\ b\le\min(b_k(t),2/\sqrt{n+1})\}.$
Omit $b_k(t)$ for $t=1$. At the first omitted ranks
$5,11,17,23,29,35,41,48$ the differences $H_k(\tau_k)-A_n(2/\sqrt{n+1})$
are bounded below, respectively, by
\[
 10^{-9}(8585064,\ 9474298,\ 5792231,\ 3297090,\
 1725799,\ 713198,\ 38827,\ 1133364)
\]
by Appendix~\ref{auouter-verify}. Edge monotonicity excludes the tails.
Each finite list begins at $l$ with $A_n(l)<H_k(s)$ or at the exact
adjacent-sphere pressure with equality, and reaches the upper bound.

\smallskip
\noindent\emph{Slab and disk.}
For $k=1$ the planar theorem permits a disk only at the tie.
Consider the row $n=4$, $\tau_1\le m<1$. Since
$A_4(.848)<1.565<H_1(\tau_1)$, the hazard bound and
\eqref{out-rank-cap} give $.848<b\le2/\sqrt5<.895$.
The last row of Appendix~\ref{auouter-new} excludes this entire
interval on eleven radial subintervals. For $n=3$ the same argument
gives $.877<b\le1$, covered by the first two rows there. These tests
apply also on the disk arc since in either phase $m\ge\tau_2$ and
$P\le j_2(m)$.

For \(k=2\), in dimension three G073, S078 and S066 take us
through \(.712,.78,.896\) in order. In dimension four use V057
through \(.774\), V056 IV through \(.803\), V055 IV through
\(.831\), then T085 II through \(.848\).
The last three mass hypotheses hold because \(b\le b_2(m)\) and
the disk masses at pressures \(.774,.803,.831\) exceed
\(.655,.665,.67438\), respectively. T090 covers dimensions
five to seven with T089 V above \(.774\) in dimension five.
S076 covers dimensions eight to ten.

\smallskip
\noindent\emph{Third arc.}
In dimension four V060--V061 apply through \(m=.628\) for
\(b\le .638\). For \(b\ge .638\) the second row of V059 still
applies below that mass. Its pressure envelope is the maximum of
\(j_3(v)-b(1-v)\) over \emph{all} \(v\), and R085 and S081
supply the radius and support bounds there. Above \(m=.628\)
use both rows of V059. In dimension five use V063, V062 and T093
in mass order, changing at \(.628,.638\). For dimensions six
and seven use T095, T094 and T093, changing at \(.630,.638\).
In dimensions eight and nine change from V064 to S089 at \(.630\).
Use S083 in dimensions ten to fourteen, inserting G077 for
\(.530\le b\le .560\) in dimension ten, then G076 in fifteen
and sixteen.

\smallskip
\noindent\emph{Fourth through eighth arcs.}
Take the union of closed pressure strips for each dimension below.
Subscripts distinguish branches of repeated identifiers.
\[
\begin{array}{cl}
k & \text{effective dimension and comparison}\\
 4 & 5:\mathrm{V066},\quad 6:\mathrm{V069},\quad
       7\text{--}9:\mathrm{S097}_4,\\
   & 10\text{--}16:\mathrm{V067},\mathrm{G087}\text{--}\mathrm{G090},
       \quad17\text{--}22:\mathrm{G085}\\
 5 & 6:\mathrm{V070},\quad 7\text{--}9:\mathrm{S101},\quad
       10\text{--}28:\mathrm{G096},\ldots,\mathrm{G092}\\
 6 & 7:\mathrm{V072},\quad8\text{--}12:\mathrm{S105},\mathrm{S106},
       \quad13\text{--}20:\mathrm{G102},\mathrm{V073},\\
   & 21\text{--}34:\mathrm{G100},\mathrm{G099},\mathrm{G098}\\
 7 & 8\text{--}10:\mathrm{V074}\text{--}\mathrm{V076},\quad
       11\text{--}13:\mathrm{S094}_7,\quad
       14\text{--}40:\mathrm{G103}\text{--}\mathrm{G106}\\
 8 & 9\text{--}47:\text{Table~\ref{out-eighth-tests}}
\end{array}
\]
The totals are \(96,126,139,113,215\) strips. In the fourth arc,
G088 joins V067 at \(.470\) in dimension ten and fills
\([.455,.470]\) between the G087 strips in dimension fifteen.
G089 supplies \([.455,.490]\) between the G088 strips in
dimension thirteen. In the sixth arc V073 supplies
\([.410,.430]\) between the G102 strips in that same dimension.
In the seventh arc G105 treats dimensions fourteen and sixteen,
G106 treats fifteen and seventeen through twenty-eight.

\smallskip
\noindent\emph{The permitted sphere.}
Among higher ranks only $k+1$ permits equality at the lower crossing.
In \archivefile{src/G073-RANK-THREE-DISK-CONTACT-AND-EXACT-TIE.md}{G073}, $Y(r)$ is the radial multiplier of the divergence term
in (73.1). The diagonal numerator has a double zero at the true radius
$R=F_3^{-1}(\tau_2)$, since \(Y(R)=0\) and the comparison pressure is
\(\beta+(b-\beta)Y'(R)/j_3(\tau_2)\), with \(\beta=R-2/R\).
The sign check retains this factor before enclosing \(R\).
For the remaining ties Appendix~\ref{auouter-direct-knot} also
works at the true radius. Each test controls $(r-R)^2$ and
$r-u$ or $r^2-u^2$. Integration forces $r=u=R$.
Ordered profiles and the
same-rank argument complete the proof.
\end{proof}

\subsection{The eighth-phase aperture}\label{out-eighth}

Set
\[
a=\tau_8=.56917072221852764\ldots,\qquad
c=\tau_7=.57429374095852379\ldots.
\]
At a prospective contact with \(j_8\), the exact endpoint enclosures in
\archivefile{src/RANK-R121-123-CHI8-PROSPECTIVE-APERTURE.md}{R121--R123a} and V077 give
\begin{equation}\label{out-eighth-aperture}
 \frac{P}{1-m}>1.2804034,\qquad
 .95723<\frac Pm<.96920,\qquad 0<b<.37991.
\end{equation}
At \(n=48\) the pressure-edge radius is exactly \(7\), and directed
integration gives \(A_{48}(2/7)<1.279271\). Edge monotonicity excludes
all \(n\geq48\). For \(9\leq n\leq47\), the same integral gives
\(b>b_{0,n}\), from \(b_{0,9}=.35531\) to \(b_{0,47}=.28802\).
For the circumradius tests $r<L_n$ of R121--R123a, set
$T=\E x\nu^\top$, $N=\E\nu\nu^\top$, $C=3-\E q$.
Taking traces in \eqref{auouter-start} and using
$\E q\ge(U-b)^2/d$ gives \eqref{out-rank-cap}.
If the core contains $\pm L_ne$, then $u\ge L_n|\nu_e|$. Put
$y=\E\nu_e^2$ and $z=L_n\sqrt y$. Coordinate Cauchy and the
pressure monotonicity of Rank R094 in R093 (Appendix~\ref{auouter-poles}) give
\begin{equation}\label{out-radius-quartic}
b_{0,n}^2 I(I-By)-y(1-y)B^2\leq0,
 \quad I=1+2y,\quad B=3-\frac{(z-b_{0,n})^2}{d},\quad
y=\frac{z^2}{L_n^2}.
\end{equation}
We have $z^2\le\E u^2\le d+bU\le n+1$.
Since $T_{ee}>b_{0,n}/3$ and $L_n>3\sqrt3$, coordinate Cauchy gives
$z>b_{0,n}$. The 39 tests in Appendix~\ref{auouter-verify}
give a strict contradiction throughout this range.

For short supports put $s=x\cdot e$, $z=\nu\cdot e$, $p=P/m$ and
$(sM(s))'-s^2M(s)=1$. For odd polynomials $a,h$ we have
\begin{align}\label{out-short-support}
0=\E\bigl[&1+sa-a'+a'z^2-(ba+psM(s))z\notag\\
 &+z\{h''(1-z^2)-h'(s-bz)+qh\}\bigr].
\end{align}
Appendices~\ref{auouter-poles} and~\ref{auouter-verify} prove this
identity and exclude strips by testing its integrand on two triangles.
On $s\ge0$ take $h\ge0$, using $q\le L_n^2(1-z^2)$ for $z\le0$
and a lower bound on $q$ for $z\ge0$. Keep the distinct hypotheses of
\archivefile{src/RANK-R129-129B-TIGHTENED-SHORT-SUPPORT-ROWS.md}{R129, R129b},
R129c and R129d at each join.

For curvature take $a_*=1.2804034$, $r=r_n(b_1)$ at the upper
pressure bound, $q_0=d/r^2$, $\Delta=q_0-\E q$ and
\[
 \mathcal I(f)=\int_0^\infty f(t)e^{-rt-t^2/2}\,\diff t,\qquad
D(t)=1+t/r .
\]
Then R130 gives
\begin{equation}\label{out-curvature-tangent}
J_*\Delta+X_*(\Delta_+)^2
 \le a_*^{-1}-\mathcal I(D^d),\qquad
 \begin{aligned}
J_*&=\tfrac12\mathcal I(t^2D^{d-1}),\\
X_*&=\tfrac18\mathcal I((t^4+rt^3/d)D^{d-2}).
 \end{aligned}
\end{equation}
In the exterior tube integrand $e^{-bt-t^2/2}\E\prod_i[(1+t\kappa_i)e^{-t\kappa_i}]$ replace $b$ by $b_1$. The logarithm of each curvature factor is
convex in $\kappa_i^2$, with derivative $-t^2/(2+2t\kappa_i)$.
Two applications of Jensen give a lower bound with all
$\kappa_i=\sqrt{\E q/d}$. This function of $\E q$ has positive
decreasing second derivative. Taylor expansion at $q_0$, keeping
only the tangent on its right, proves \eqref{out-curvature-tangent}.

For $C_*>3-q_0$, strict excess at $\Delta=C_*-3+q_0$ gives $C<C_*$.
This handles 164 of 215 rows. For the other 51 use R123a with $b_0$
no larger than the lower pressure endpoint. Appendix~\ref{auouter-mills}
shows that $y=\lambda_{\min}(N)$ satisfies
$(2+y-ndy^2)^2-(3-2dy)^2\{y^2+4y(1-y)/b_0^2\}\le0 .$
The quartic is positive up to each required lower bound on $y$,
which forces the corresponding upper bound on $C$.

\subsection{The finite contact tests}\label{out-tests}

In each dimension the closed pressure intervals of
Table~\ref{out-eighth-tests} join up to $\min(.37991,2/\sqrt{n+1})$.
The pressure is constant, so one row governs the whole core.

\begin{table}[ht]
\centering\small
\caption{The 215 pressure intervals for the eighth phase. The cited notes
give the rational coefficients and parameter ranges.}
\label{out-eighth-tests}
\begin{tabular}{@{}clrl@{}}
\toprule
Core dimension & Primary entry & Pressure rows & Additional input\\
\midrule
9 & \archivefile{src/V077-CHI8-RANK-NINE-AND-EXACT-KNOT.md}{V077} & 2 & exact round tie at \(a\)\\
10 & V078 & 3 & shifted spectral price\\
11--14 & \archivefile{src/S097-CHI8-RANKS-ELEVEN-TO-FOURTEEN.md}{S097}, eighth arc & 9 & shifted spectral price\\
15--20 & V081 & 39 & R129 and R129b\\
21 & V082A & 10 & retained exterior divisor\\
22--25 & V082B & 48 & R129d and R130\\
26--32 & G115 and G116 & 55 & logarithmic price and hinge\\
33 & G113 & 7 & logarithmic price on three rows\\
34 & G110 & 7 & R129c\\
35--38 & G109 & 19 & enlarged derivative budget\\
39--43 & G108 & 12 & support-dependent angular fields\\
44--47 & G107 & 4 & radial angular fields\\
\bottomrule
\end{tabular}
\end{table}

We describe the common implication from these arrays to an exclusion.
Write \(r=|x|\), \(G=r^2-u^2\),
\(K=A(X,X)/(HG)\) where this is defined, and
\(L=r\rho_n(r)\). Convexity gives
\[
 0\leq K\leq1,\qquad
 \frac q{H^2}\geq K^2+\frac{(1-K)^2}{d-1}.
\]
At \(H=0\) the curvature terms vanish. At \(G=0\), use the trace
bound \(q\geq H^2/d\). Let \(\E_\sigma\) denote uniform angular
average. Radial projection gives
\(\E_\sigma f=P\E[uf/L]\). If
\(W=F_n(r)-m_0\) and \(\omega=m-m_0\), then
\(\E_\sigma W=\omega\).

For an even angular function \(\phi\), splitting degree two from the
higher even harmonics yields
\begin{equation}\label{out-angular-gap}
 \Var_\sigma\phi\leq
 \frac{\E_\sigma|\nabla_\sigma\phi|^2}{4(n+2)}+
 \frac{n+4}{2(n+2)}\|\Pi_2\phi\|_2^2.
\end{equation}
To estimate the projection, split $\phi=\alpha f_\zeta+Z$ with the
coefficients of the row in question. Up to an additive constant the
mixed observable in \archivefile{replays/outer56/V070-CHI5-RANK-SIX-AND-EXACT-KNOT.md}{V070} is
\[
 f_\zeta=(1-b\zeta)F_{n+2}(r)-\frac{\zeta r^2L}{nu}.
\]
For a traceless symmetric matrix $B$ put $Y_B(\omega)=\omega^\top B\omega$.
Gaussian divergence in the body gives
$n\E_\sigma[F_{n+2}(r)Y_B]=-P\,T:B$.
Radial projection and the drift equation for $x$ give
$\E_\sigma[(r^2L/u)Y_B]=P(I-N+bT):B$. Hence
\begin{equation}\label{auouter-observable}
 n\E_\sigma[f_\zeta Y_B]=-P(T-\zeta N):B,\qquad
 \|\Pi_2 f_\zeta\|_2^2=\frac{(n+2)P^2}{2n}
              \|(T-\zeta N)^\circ\|_{\mathrm F}^2,
\end{equation}
where the second identity uses the spherical fourth moment.
The two Loewner bounds on $T$ and the reciprocal trace constraint
bound the squared matrix norm by $\E\mathcal B(u)$ without assuming
that $T$ and $N$ commute.

For $Z$ we integrate by parts against degree-two harmonics, introducing
fields $\Psi,\psi$ and applying weighted Cauchy. The key metric bound is
\begin{equation}\label{out-metric}
u^2|\nabla_\sigma F|^2\leq
r^2G\bigl[(F_r+rKH F_u)^2+u^2H^2K(1-K)F_u^2\bigr].
\end{equation}
Appendix~\ref{auouter-operators} derives this from $A^2\preceq HA$ and
gives the angular comparison \eqref{auouter-angular} used in
\archivefile{replays/outer34/V069-CHI4-RANK-SIX-CONTACT-EXCLUSION.md}{V069}
and \archivefile{src/V071-SUPPORT-DEPENDENT-ANGULAR-TESTS.md}{V071}.

To it one adds signed radial divergences and nonpositive stability terms.
For a radial function \(F\), define
$\mathcal M(F)=\bigl[1-bu+(1-n/r^2)u^2\bigr]F-GF'/r.$
Then $\E[\mathcal M(F)/L]=0$. The same appendix derives the support
identity $\E[v(uq-H)+uD_\gamma v]=0$ for
$D_\gamma=\Delta_\Sigma-X\cdot\nabla_\Sigma$, the lower polygon for
$q$ used when $v\ge0$, and the corrections
\begin{equation}\label{out-extra-tests}
 \E[G-d(1-bu/2)]\leq0,
 \qquad \E[uG(2KH-b)]\leq0.
\end{equation}
The first uses ordinary stability, the second minimality after
adjoining a free line. With these terms and the lower polygon we
obtain $\E[Q_K/L]\le0$ at the geometric curvature ratio.
We distinguish two dimension ranges.

For \(15\le n\le47\) take \(m_0=.56917072\),
\(p_0=.55163529\), \(\sigma=.36251478\) and
\(p_\omega=p_0-\sigma\omega-\tfrac32\omega^2\).
The bounds \(j_8(m_0)<p_0\),
\(.36251478<b_8(m_0)<.36251480\) and
\(3<b_8'<3.43\) on \([m_0,\tau_7]\) give
\[
P\le p_\omega,\qquad
 .29\max(0,b_0-.36251480)\le\omega\le.005124 .
\]
The mass term \(L-u p_\omega+(b-\delta)u(W-\omega)\),
with the row's shift \(\delta\), contributes \(1-p_\omega/P\)
after division by \(L\) and averaging. Here
\(\E[u/L]=1/P\) and \(\E[u(W-\omega)/L]=0\).

For \(9\le n\le14\) the coefficients follow V072, equation (72.3).
Use \((m_0,p_0,\sigma)=(a,j_8(a),.36251479)\) at \(n=9\).
For \(n=10\) and \(11\le n\le14\), respectively, use
\(m_0=.56917072\) with \((p_0,\sigma)=(.55163529,.36251477)\)
and \((.55163530,.36251478)\).
Now \(P\le p_0-(\sigma+10^{-9})\omega-\tfrac32\omega^2\),
and the tabulated lower endpoint \(\omega_0\) satisfies
\(0\le\omega_0\le\omega\le .00513\).
The mass term is
$L-p_0u+d_bu W+(\sigma-d_b)u\omega +(\tfrac32-\theta)u(2\omega_0\omega-\omega_0^2).$
Here \(d_b\) is affine in \(b\), and \(\theta\) multiplies the
angular comparison. Denote its centering coefficient by \(C_0\).
The angular contribution after multiplication by \(P/L\) and
averaging is at most \(\theta(2C_0-1)\omega^2\). Indeed
\[
 \E_\sigma[2\phi W-W^2-2\omega(\phi-C_0W)]
 =2\operatorname{Cov}_\sigma(\phi,W)-\Var_\sigma W
     +(2C_0-1)\omega^2
 \le\Var_\sigma\phi+(2C_0-1)\omega^2 .
\]
The angular costs pay for the variance. When \(C_0=1\), the total
is at most \(-10^{-9}\omega-(\tfrac32-\theta)(\omega-\omega_0)^2\)
with \(0<\theta<3/2\). In the first V077 strip \(\omega_0=0\)
and \(\theta(2C_0-1)<1.3\), again giving the required slack.

On each linear piece of the curvature polygon the squared gradient
bound \eqref{out-metric} is convex in \(K\), so the comparison
is concave there. It suffices to check all vertices. The pressure
chord costs at most \(u(\kappa+L\ell v)(b_1-b_0)^2/4\), with
\(\kappa\ge0\) the row's pressure multiplier and \(\ell\) the
polygon ordinate. In the first mass treatment the coefficient of
\(\omega^2\) is at most \(3u/2\), so the mass chord costs at most
\(3u(\omega_1-\omega_0)^2/8\). The second treatment is affine in
\(\omega\). Mixed terms are bilinear. We therefore test all corrected
corners, keeping the same fields on the entire core.

\subsection{Exact signs, the true knot, and source conventions}
\label{out-certificates}

After clearing positive denominators we use the polynomial in \(r\)
and \(j\in[0,1]\) with \(u=h+j(r-h)\), or
\(u=r-j(r-h)\) in dimensions nine through fourteen.
Thus \(j=0\) denotes the diagonal in V077. G107 uses five integer
nodes for a quartic in \(j\), the remaining eighth-phase comparisons
nine nodes for degree at most eight. Exact interpolation determines the polynomial. For rounded-down node
values, negative weights instead use the upper bound, one rounding unit
higher. Bernstein coefficients and downward-rounded subdivision certify
whole rectangles. Test both endpoints of each affine mean-parameter
\(D\) piece, and check pressure and support joins separately.

The density and distribution functions are replaced by rational Taylor
polynomials with proved uniform errors. For the higher-dimensional
eighth-phase rows, the common error in each of \(L\) and \(1-F_n\) is
less than \(10^{-17}\). The cleared tests subtract a reserve corresponding
to \(10^{-6}\) before subdivision. The field and derivative bounds in
G107--G109, V081 and V082 account for the passage back to the exact
functions. For V081 use each row's actual R121 radius cap: the artificial common
radius \(29\) slightly exceeds one coefficient bound.

The first V077 row illustrates the need to preserve the double zero
at the permitted radius $R$. A convenient change of variables used
later, for a lower reference radius $R_0$ and floor $h<R_0$, is
\begin{equation}\label{out-knot-coordinates}
 \kappa=\frac{R-h}{R_0-h},\qquad
 r=h+\kappa(r_0-h),\qquad u=h+\kappa(u_0-h).
\end{equation}
For the first eight phases Appendix~\ref{auouter-direct-knot}
tests the true expression directly. In particular in the first
V077 row the former reserve in reference coordinates,
\begin{equation}\label{out-knot-reserve}
 10^{-6}((r_0-R_0)^2+r_0-u_0),
\end{equation}
can be dispensed with. The direct estimate at the true radius is
\begin{equation}\label{out-true-knot}
 Q\ge10^{-7}\big((r-R)^2+r-u\big).
\end{equation}
Since $\E[Q/L]\le-10^{-9}\omega/P$ we obtain $\omega=0$ and
$r=u=R$ everywhere, the rank-nine ball at $a$.

The \archivefile{VERIFIER-INDEX.md}{proof index} distinguishes the phase-specific entries with the
same numbers, in particular S094, S097 and the support bounds.

The tests above complete the contact comparisons used in
Lemma~\ref{outer-coverage}. With the local estimate proved below,
the continuation argument in Section~\ref{out-continuation}
therefore gives \eqref{out-value} by Proposition~\ref{out-assembly}.

\subsection{Proof of the local cylinder comparison}\label{proof-local-cylinder}
Convergence in measure need not give a graph. Its height is replaced
here by the signed displacement of mass along each ray.

\begin{proof}[Proof of Theorem~\ref{out-local-thm}]
If the assertion fails, choose $R\in\mathcal R$ and $E$ along a sequence
with $0<\delta_R(E)\to0$ and perimeter excess
$\le o(1)\delta_R(E)^2$. Suppress the index. Constants are uniform
in $R$. Write $K=K_R$, $\gamma=\gamma_N$ and
\[
x=(r\theta,z),\qquad \diff\gamma=f(r)\,\diff r\,\diff\pi,\qquad
f=\rho_k,\qquad f_0=f(R)=P_\gamma(K).
\]
Here $\pi$ is normalized area on $S^{k-1}$ times $\gamma_{N-k}$,
with equal weights on $S^0$ and with absent factors omitted.

\smallskip\noindent
\emph{Choosing the axis.}
Take a minimizing rotation by compactness and continuity in measure.
For $k<N$, integrating $(rf)'=(k-r^2)f$ gives the eigenvalues
$F_k(R)-Rf_0/k,F_k(R)$ of $\int_K xx^\top\,\diff\gamma$ on the two
factors. Replacing $K$ by $E$ costs at most $\sqrt{3\delta_R(E)}$
in operator norm by directional Cauchy--Schwarz. By the uniform gap
a rotation tending to the identity aligns the lowest $k$-dimensional
spectral subspace with the first $k$ coordinate axes.
Writing $A=E\mathbin\triangle K$, $u=\1_E-\1_K$, we have
\begin{equation}\label{loc-modes}
d=\gamma(A)\to0,\qquad
 \int u\,r\theta_i z_j\,\diff\gamma=0
 \quad(1\le i\le k,\ 1\le j\le N-k).
\end{equation}
Indeed the extra rotation changes $K$ by $o(1)$ uniformly by
compactness and null boundaries. Also $d\ge\delta_R(E)$.

\smallskip\noindent
\emph{Radial flux and tails.}
Set
\[
a=1+(k-1)/R^2,\qquad
 \Lambda=\begin{cases}\min(2k/R^2,2)&k\ge2,\\ 2&k=1.\end{cases}
\]
Choose $0<\beta<1/2$ so that $a+2\beta<\Lambda$ on $\mathcal R$.
Let $\tau=\min(|r-R|,1)$, $\Phi=\tau^2$, $e_r=(\theta,0)$ and
$X=\chi(r)(1-\beta\Phi)e_r$, where $0\le\chi\le1$ is smooth,
compactly supported in $(0,\infty)$ and one near $\mathcal R$.
Write $\nu,\diff\sigma_E$ for the outward normal and Gaussian perimeter
measure. Multiplying the test field by the Gaussian density in the BV
derivative formula \cite[Theorem~3.59]{afp} gives
$\int_E\operatorname{div}_\gamma Y\,\diff\gamma
=\int Y\cdot\nu\,\diff\sigma_E$, where
$\operatorname{div}_\gamma Y=\operatorname{div}Y-x\cdot Y$.
Compact smooth approximation and cutoffs with uniformly vanishing
gradients extend this to bounded locally Lipschitz fields with integrable
Gaussian divergence.

Put
\[
D=\int(1-X\cdot\nu)\,\diff\sigma_E,\quad
G=\int_A\tau\,\diff\gamma,\quad M=D+G,\quad
T=\int_A\Phi\,\diff\gamma .
\]
The field agrees with the normal of $K$ on its boundary.
Its Gaussian divergence is bounded and near $R$ equals
$(k-1)/R-R-(a+2\beta)(r-R)+O((r-R)^2)$.
Since $\int u\,\diff\gamma=0$ and $u$ has the sign of $r-R$ on $A$,
\begin{equation}\label{loc-flux}
P_\gamma(E)-P_\gamma(K)
 =D+\int u\operatorname{div}_\gamma X\,\diff\gamma
 =D-(a+2\beta)G+O(T).
\end{equation}
Thus $M\to0$ by $T\le G\le d$ and the assumed excess bound.

In fact $T=o(M)$. The Lipschitz multiplier in
$w=\Phi\1_A=\Phi\sgn(r-R)u$ vanishes on $\partial K$, has gradient
bounded by $2\tau$, and satisfies
$\beta\Phi\le1-X\cdot\nu$ on $\partial^*E$. Thus the Gaussian
total variation of $w$ is at most $D/\beta+2G$. Every positive superlevel
has mass at most $d$. Gaussian-weighted BV coarea on increasing balls
\cite[Theorem~3.40, (3.33)]{afp} and the Gaussian isoperimetric
inequality \cite{borell,sudakov} in the normalization of
\cite[(1)]{lamanna} give
\[
D/\beta+2G\ \ge\ \int_0^1 P_\gamma(\{w>s\})\,\diff s
 \ \ge\ T\inf_{0<v\le d} I_{\rm hs}(v)/v .
\]
For $v=\gamma_1([y,\infty))$ the half-space perimeter satisfies
$I_{\rm hs}(v)=\int_y^\infty s\,\diff\gamma_1(s)\ge yv$, so the
infimum diverges. Hence $\gamma(A\cap\{|r-R|\ge\eps\})\le
T/\eps^2=o(M)$ for fixed $0<\eps<1$.

\smallskip\noindent
\emph{Signed displacement.}
Fix $\eps>0$ small enough that $2\eps<\min(1,\min\mathcal R)$.
Take $0\le\zeta(r)\le1$ smooth, equal to one on $|r-R|\le\eps$
and zero for $|r-R|\ge2\eps$, with $|\zeta'|\le C/\eps$. Put
\[
q(\theta,z)=\int_0^\infty u\zeta f\,\diff r,\qquad
 \bar q=\int q\,\diff\pi,\qquad Q=\int q^2\,\diff\pi .
\]
Then $\|q\|_\infty\le C\eps$, $q(-\theta,-z)=q(\theta,z)$ and
$\bar q=o(M)$ by equal mass and the tail bound. By \eqref{loc-modes},
\[
 \left|\int q\theta_i z_j\,\diff\pi\right|
 =\left|\int u(\zeta-r/R)\theta_i z_j\,\diff\gamma\right|
 \le C_\eps \sqrt T\,\|(1+r)z_j\|_{L^2(\gamma)}=o(\sqrt M).
\]
Here $|\zeta-r/R|\le C_\eps\tau(1+r)$. Little-oh terms allow
fixed $\eps$. Constants multiplying its powers are independent of it.

We claim that
\begin{equation}\label{loc-ray}
G\le \frac{1+C\eps}{2f_0}Q+C\eps^2 D+o(M).
\end{equation}
Replace $\zeta$ by $\1_B$, $B=(R-\eps,R+\eps)$, to obtain $q_0$.
On a ray whose section is an initial segment $(R-\eps,s)$ up to null
sets, including the empty and full sections, put $h=|s-R|$. Then
$|q_0|=(f_0+O(\eps))h$ and its contribution to $G$ is
$(f_0+O(\eps))h^2/2$. Any other ray contributes at most $C\eps^2$.

To bound the measure of the latter rays, put $\nu_r=\nu\cdot e_r$.
In the coordinates $(r,\theta,z)$ on $B$ the signed radial derivative
of $\1_E$ against $\diff r\,\diff\pi$ is
$-(\nu_r/f)\,\diff\sigma_E$, by testing with $(g/f)e_r$.
Its positive part has mass at most $D/\inf_B f$ since
$(-\nu_r)_+\le1-X\cdot\nu$.
Hence $-\int_B\1_Eg'\,\diff r$ times $\diff\pi$, for
$g\in C_c^1(B)$, $0\le g\le1$, is bounded above by its projection.
The supremum obeys the same bound: take a countable dense family and
partition the base by successive finite maxima. A noninitial section
has Lebesgue points of values zero then one. Smooth cutoffs between
them show that the supremum is at least one. The exceptional rays
therefore have measure at most $CD$.
Finally $\int|q-q_0|\,\diff\pi=o(M)$ with both functions bounded.
Adding the exterior tail proves \eqref{loc-ray}.

\smallskip\noindent
\emph{A potential on the boundary.}
On the product with measure $\pi$ let
\[
L=R^{-2}\Delta_S+\Delta_z-z\cdot\nabla_z,\qquad
 |\nabla_*\psi|^2=R^{-2}|\nabla_S\psi|^2+|\nabla_z\psi|^2 ,
\]
omitting angular derivatives on $S^0$. Write $H_s=e^{sL}$. To test
against smooth fields only, take $0<t<b<\infty$ and put
$\psi=\int_t^b H_s(q-\bar q)\,\diff s$. Then
$-L\psi=H_tq-H_bq$. Uniformly in $t,b$ we have
\begin{equation}\label{loc-energy}
 \int|\nabla_*\psi|^2\,\diff\pi\le Q/\Lambda+o(M),
 \qquad \|\nabla_*\psi\|_\infty\le C\eps .
\end{equation}

Indeed, for $k\ge2$ the products of spherical harmonics of degree
$\ell$ and Hermite polynomials of total degree $p$ have eigenvalues
$\mu=\ell(\ell+k-2)/R^2+p$ for $-L$. These follow from the polar
Laplacian and the Hermite generating function
$\exp(v\cdot z-|v|^2/2)$. Completeness follows from spherical polynomial decomposition and density
of Gaussian polynomials: orthogonality to the latter makes the entire
Laplace transform vanish. Evenness leaves even $\ell+p$. Outside
constants and the mixed space $\langle\theta_i z_j\rangle$, the
eigenvalues are at least $\Lambda$. For $S^0$ the component means
agree. The angular constant pairs with even $p$, the sign with odd $p$,
and only $p=1$ is exceptional. The moment estimate makes the squared
mixed projection $o(M)$.
Each positive eigenvalue contributes its squared coefficient in $q$
times $(e^{-t\mu}-e^{-b\mu})^2/\mu$ to the energy, proving the first
bound. In particular $H_bq\to\bar q$ in $L^2(\pi)$ as $b\to\infty$.

For the second bound use $q$ itself. Differentiating its free average
at $e^{-s}z+\sqrt{1-e^{-2s}}\,y$ by Gaussian integration by parts
in $y$ costs $C\|q\|_\infty e^{-s}/\sqrt{1-e^{-2s}}$.
Each heat flow contracts the other gradient in supremum norm.
For spherical heat $h_s$, coordinate rotations commute with the flow
and their squared derivatives sum to $|\nabla_S h_s|^2$. Thus
$h_s^2+2sR^{-2}|\nabla_S h_s|^2$ is a subsolution. Starting at positive
time and passing to zero gives
$R^{-1}\|\nabla_S h_s\|_\infty\le\|h_0\|_\infty/\sqrt{2s}$.
For $s\ge1$, subtract the mean, apply the spectral gap until $s-1$,
then spend half a unit each on $L^2$-to-supremum smoothing and the
gradient to get $Ce^{-c_0s}\|h_0\|_\infty$. Smoothing follows by
Cauchy--Schwarz, since rotation invariance makes the sum of squared
basis functions at each degree equal its polynomially growing
multiplicity. Time integration proves \eqref{loc-energy}.

\smallskip\noindent
\emph{Tangential flux.}
The field
$Z=-\zeta\big((r/R^2)\nabla_S\psi,\nabla_z\psi\big)$
is tangent to the radial levels and has Gaussian divergence
$\zeta(H_tq-H_bq)$. Subtracting its zero flux on $K$ gives
\[
 \int Z\cdot\nu\,\diff\sigma_E=\int q(H_tq-H_bq)\,\diff\pi .
\]
By Cauchy--Schwarz the square of the left side is at most
$2D\int|Z|^2\,\diff\sigma_E$, since
$1-\nu_r^2\le2(1-X\cdot\nu)$ on the support of $Z$.

To estimate this boundary integral, write $W=|\nabla_*\psi|^2$.
Then $|Z|^2\le(1+C\eps)\zeta^2 W$. In $\int\zeta^2W\,\diff\sigma_E$
inserting $\nu_r$ costs at most $C\eps^2D$ by \eqref{loc-energy}
and $1-\nu_r\le2(1-X\cdot\nu)$. The signed integral is a radial flux,
so
\[
 \int\zeta^2 W\nu_r\,\diff\sigma_E
 =f_0\int W\,\diff\pi
 +\int u\big[(\zeta^2)'+((k-1)/r-r)\zeta^2\big]W\,\diff\gamma .
\]
In $B$ the last term costs at most $C\eps\int W\,\diff\pi$ by
radial integration. In the transition region it costs $o(M)$ by the
tail bound at fixed $\eps$. Consequently
\[
 \int|Z|^2\,\diff\sigma_E\le
 (f_0+C\eps)Q/\Lambda+C\eps^2D+o(M).
\]
Letting $t\downarrow0$, $b\to\infty$ in the pairing by $L^2$ convergence gives
$(Q-\bar q^2)^2\le 2D\big[(f_0+C\eps)Q/\Lambda+C\eps^2D+o(M)\big].$
Write $A_0=(f_0+C\eps)/\Lambda$. Since $\bar q^2=o(M)$ and $D\le M$,
the upper quadratic root gives
\[
Q\le A_0D+\sqrt{(A_0^2+C\eps^2)D^2+o(M^2)}+o(M)
 \le (2f_0/\Lambda+C\eps)D+o(M).
\]
By \eqref{loc-ray}, $G\le(1/\Lambda+C\eps)D+o(M)$. Choose $\eps$
so small that $(a+2\beta)(1/\Lambda+C\eps)$ stays uniformly below
one. Then $M\le C D+o(M)$, and \eqref{loc-flux} gives
$P_\gamma(E)-P_\gamma(K)\ge c_1 M$ for some $c_1>0$ eventually.
Finally $\gamma\{\tau\le s\}\le Cs$ for $s<1$, since $f$ is bounded.
Taking $s=d/(2C)$ gives $G\ge s(d-Cs)=d^2/(4C)$, contradicting
the choice of sequence.
\end{proof}

\section{Excluding contacts with \texorpdfstring{$0<b\le1/4$}{0 < b <= 1/4}}\label{pr-section}
\running{10.\enspace Small pressure magnitudes}

\begin{proposition}[Small pressures]\label{pr-exclusion}
At a contact in Definition~\ref{def:contact}, the magnitude
$b$ of the pressure satisfies $b>1/4$.
\end{proposition}

The pressure is $-b$. The identities in Sections~\ref{pr-contact}--\ref{pr-identities}
also apply above the cutoff $b=1/4$. We impose the cutoff in
Section~\ref{pr-repairs}. The exterior integral bounds the deviation from
a sphere. Regression locates directions in which this deviation makes
the fourth moments incompatible with stability. Lemma~\ref{pr-entrylemma}
separates four pressure ranges, the last requiring a projection
(Section~\ref{pr-bulk}). Appendices~\ref{aupress}, \ref{aupolar} and \ref{augrad} give
the scalar and parity estimates for Section~\ref{pr-terminals}.
Appendix~\ref{joint-pressure-comparisons} derives the initial bounds
and the simultaneous substitutions, including the two odd tests.
In the files of Section~\ref{pr-evidence}, $S_j$ means \texttt{S-OPTION-}$j$.
\subsection{Hypotheses at the contact}\label{pr-contact}
Write $m=v$ for the mass of the minimizer, $w=\tau_k$ for that
of the competing cylinders and $\delta=m-w$. At either contact
\[
 \delta\ge0,\quad h=\frac{J(w)}{1-w}=\frac{I(m)}{1-m},\quad
 I(m)=J(w)-h\delta,\quad \frac{I(m)}{m}\le\frac{J(w)}{w}.
\]
The last inequality is an equality at a tie. Even where the notes
assume $\delta>0$, we need only the hypotheses below. At $\delta=0$
the pressure bracket still excludes both spheres, so the support
varies and $R<U$ by Lemma~\ref{lem:contactdata}. The two tangents
still give strictness in \eqref{surplus}. Later, in the special case
$(k,n)=(9,10)$, we will use this distinction in
Section~\ref{lk-ten}. At a tie \eqref{eq:ten-shift} forces
pointwise equality and hence a sphere.
\begin{enumerate}
\item\label{pr-hyp-core}
The compact symmetric convex factor has smooth boundary in $\R^n$,
with $d=n-1$, position $Y$, outer normal $\nu$, positive tangent
shape $A=\diff\nu$, and $\Pi=I-\nu\nu^\top$. Extend $A$ by zero on
$\nu$. Set $u=Y\cdot\nu$, $q=|A|^2$ and use Gaussian surface probability
for $\E$. By Section~\ref{sec:assembly} and stationarity,
\begin{equation}\label{pr-stability}
 \tr A=u-b,\qquad
 \mathcal Q(f)=\E|\nabla f|^2-\E[(1+q)f^2]\ge0
 \quad(f\text{ even},\ \E f=0).
\end{equation}
The factor remains minimizing after adjoining a Gaussian coordinate,
so \eqref{spare} also holds.
\item\label{pr-hyp-knot}
Lemma~\ref{lem:contactdata}  gives
$1/2<w\le m<\tau_8$, $k\ge9$, $n\ge k+1$, $R<\E u$ and
$k<1+R(R-b)<k+1$. Its pressure bracket, the knot bounds in
Lemma~\ref{lem:allrank-pressure}  and the trace bound give
\begin{equation}\label{pr-knot}
 \frac1{\sqrt k}<b<\frac{1+.413/k}{\sqrt k},
 \qquad \frac b2\le a:=\frac1{\E u}< x_*:=\frac1R<b.
\end{equation}
Indeed $R(R-b)>k-1$ gives $R>\sqrt k$. For the lower bound on $a$,
put $B=ab$, $Q=\E q$. The support equation below gives $Q\le1-B$.
Taking the trace in \eqref{r27} gives $(d+3)B\le3-Q$, while
$da^2 Q\ge(1-B)^2$. Hence $a/b\ge(1-B)^2/[Q(3-3B-Q)]\ge1/2$.
\item\label{pr-hyp-exterior}
With the function $D(x,b)$ of Lemma~\ref{lem:debit}, the shared
hazard and the exterior normal coordinates give
\begin{equation}\label{pr-hazard}
 D(x_*,b)=\frac{1-m}{I(m)}=\frac{1-w}{J(w)}
 =\E\int_0^\infty e^{-bz-z^2/2}
       \prod_i(1+z\kappa_i)e^{-z\kappa_i}\,\diff z ,
\end{equation}
where $\kappa_i$ are the principal curvatures.
\end{enumerate}

Write $\mathcal L=-\Delta+Y^\top_{\rm tan}\nabla$ for the positive drift
operator, where $Y_{\rm tan}=\Pi Y$. The identities
$\mathcal L Y=Y-b\nu$, $\mathcal L\nu=q\nu$,
$\mathcal L u=(q-1)u+b$ follow by differentiating and using
\eqref{pr-stability}. With $p=au$, $P=p-1$, $v=\E P^2$ they imply
$\mathcal Q(P)=\Lambda-2v\ge0$, where $\Lambda=1-B-Q$.
Since $\E|Y|^2=d+b/a$, we have
\begin{equation}\label{pr-defect}
 D:=\E|\nu-aY|^2=da^2+B-1>0,\qquad
 \eps=b^2D,\qquad y=a/b\in[1/2,1).
\end{equation}
Indeed $D=0$ would give a sphere of radius $1/a$, contrary to
\eqref{pr-hazard} and strict increase of $D(x,b)$ in $x$. In what
follows $D$ without arguments always denotes this defect. Set
\[
 s=\sqrt q,\quad \theta=\tr(A^3)/q,\quad
 \Theta=\tr A(A-a\Pi)^2,\quad T=\E\Theta/b,\quad t=T/D .
\]
Also $T>0$, since $\Theta=0$ everywhere would force all the
principal curvatures to equal $a$.

\subsection{The two angular estimates}\label{pr-gauss}
Codazzi controls both curvature variation and the normal column of
$A$, with constants independent of dimension.

\begin{lemma}[Gauss and angular derivative]\label{pr-angular}
Let $\alpha=A/s$, $\chi=\tr\alpha^3$, $W=\alpha+\chi\nu\nu^\top$,
$K=|\nabla^\Sigma A|^2-|\nabla s|^2$ and
$G_0=|A^2-\theta A|^2$. For the intrinsic derivative in $K$ and the
ambient matrix derivative of $W$,
\begin{equation}\label{pr-prices}
 \E G_0\le .62\,\E K,\qquad
 \E q|\nabla W|^2\le (1+153/95)\E K\le2.611\,\E K .
\end{equation}
\end{lemma}
\begin{proof}
In a principal frame let $a_i=\kappa_i/s$, $C_{ijl}=\nabla_i^\Sigma A_{jl}$
and $g_i=\partial_i s=\sum_j a_j C_{ijj}$. The tensor $C$ is symmetric
in all three slots. Then
\begin{align}
 \E G_0&=-\E\mathcal P,\label{pr-comm}\\
 \mathcal P&=\sum_{ijl}[a_j(a_i+a_l)-a_l^2]C_{ijl}^2
 -\sum_i g_i^2-2\sum_i g_i\left(a_i\sum_j a_j^2 C_{ijj}-a_i^2g_i\right).
 \notag
\end{align}
To derive this, let $\operatorname{div}_\gamma$ be intrinsic Gaussian
divergence and integrate, for symmetric tangent tensors $H,L$,
\[
 \frac{\nabla_j H_{il}\nabla_l L_{ij}
 -(\operatorname{div}_\gamma H)_i(\operatorname{div}_\gamma L)_i}{q}
\]
with repeated indices summed. Integrating off $H$ gives the commutator
$-q^{-1}H_{il}[(\nabla_j-Y_{{\rm tan},j}),\nabla_l]L_{ij}$ and the
weight term
\[
 \frac{\partial_j q}{q^2}
 [H_{il}\nabla_lL_{ij}-H_{ij}(\operatorname{div}_\gamma L)_i].
\]
Subtract the expression for $(H,L)=(A^3,A)$ from that for
$(A^2,A^2)$. In the commutator the terms on the contracted slot and
the drift derivative cancel because $HL=A^4$ in both cases. The
Gauss equation on the other slot gives
$q^{-1}\sum_{ij}\kappa_i\kappa_j
 (\kappa_i^2\kappa_j^2-\kappa_i^3\kappa_j)=-G_0$.
Use $\operatorname{div}_\gamma A=0$,
$\operatorname{div}_\gamma A^2=\nabla q/2$ and
$\nabla_j(A^2)_{il}=(\kappa_i+\kappa_l)C_{jil}$. Moving the weight
term to the left yields \eqref{pr-comm}, after symmetrization.
Since $q|\nabla W|^2=K+2G_0+q|\nabla\chi|^2$, it suffices to prove
\begin{equation}\label{pr-twosigns}
 c_1 K+\omega\mathcal P-\delta q|\nabla\chi|^2\ge0,\qquad
 (c_1,\omega,\delta)=(.62,1,0),\ (153/95,2,1).
\end{equation}
For distinct indices the averaged coefficient in $\mathcal P$ is
at least $-1/3$ since $\sum a_i^2=1$. Group the remaining terms by
their singleton index $i$, including $iii$ in that group. Locally put
\[
 t_0=a_i,\quad h^2=1-t_0^2,\quad v_0=C_{iii},\quad
 r_j=a_j,\quad v_j=C_{ijj}\ (j\ne i),\quad
 R_1=\sum_{j\ne i} r_jv_j,\quad Z_1=\sum_{j\ne i}r_j^2v_j .
\]
Set $D_1=3c_1-\omega t_0^2$, $L_1=c_1+\omega(1-2t_0^2)$,
$N_1=t_0(L_1+\omega t_0^2)$. Substitution gives the block
\begin{align*}
 &c_1h^2v_0^2-2v_0(N_1R_1+\omega t_0^2 Z_1)
 +\sum_{j\ne i}(D_1+4\omega t_0r_j)v_j^2-L_1R_1^2-2\omega t_0R_1 Z_1\\
 &\hspace{22mm}{}-9\delta[t_0(t_0-\chi)v_0+Z_1-\chi R_1]^2 .
\end{align*}
For $h=0$ this is nonnegative. Otherwise use the probabilities
$r_j^2/h^2$, dropping the nonnegative terms with $r_j=0$. Send
$(r_j,v_j/r_j)$ to the endpoints $0,h$ in its first coordinate,
preserving its mean and keeping the second coordinate fixed. Replacing
the second coordinate by its conditional means $l_0,l_1$ can only
decrease the positive sum, whose weight is affine. With $w$ the
probability at $h$, the unchanged quantities are
\[
 \chi=t_0^3+wh^3,\quad R_1=h^2[(1-w)l_0+wl_1],\quad Z_1=h^3wl_1 .
\]
Thus after division by $h^2$ the matrix in
$(v_0,\sqrt{1-w}\,l_0,\sqrt w\,l_1)$ is
\[
 \begin{pmatrix}
 A_1&\sqrt{1-w}\,B_1&\sqrt w\,E_1\\
 \sqrt{1-w}\,B_1&F_1&\sqrt{w(1-w)}\,J_1\\
 \sqrt w\,E_1&\sqrt{w(1-w)}\,J_1&H_1
 \end{pmatrix}.
\]
Writing $f=t_0(t_0-wh)$, $l=h-\chi$, its entries are
\begin{align*}
 A_1&=c_1-9\delta h^2f^2,& B_1&=-N_1+9\delta h^2 f\chi,\\
 E_1&=-N_1-\omega t_0^2h-9\delta h^2fl,&
 F_1&=D_1-(1-w)h^2(L_1+9\delta\chi^2),\\
 J_1&=-h^2(L_1+\omega t_0h-9\delta\chi l),&
 H_1&=D_1+4\omega t_0h-wh^2(L_1+2\omega t_0h+9\delta l^2).
\end{align*}

For the first triple in \eqref{pr-twosigns} put $z=t_0^2$, $j=t_0h$,
$a_0=c_1+h^2+zh^4/c_1$, $e=1+j^2/c_1$ and $D_2=D_1+4j$.
Eliminating $v_0$ leaves diagonal entries
$D_1-(1-w)a_0$, $D_2-w(a_0+2ej+zj^2/c_1)$ and off-diagonal
$-\sqrt{w(1-w)}(a_0+ej)$. Now $D_1-a_0=2c_1-1-zh^4/c_1>0$
by $zh^4\le4/27$. Also $e<1.404$, $j\le1/2$ and $D_1\ge.86$, so
\[
 4-2e>zj/c_1,\qquad (4-2e)D_1>e^2 j .
\]
Hence the diagonal entries dominate $wD_1,(1-w)D_2$ and
$D_1D_2\ge(a_0+ej)^2$. This proves the first sign.

For the second triple let $P_*$ be the determinant, $r=t_0/h$ and
$M_*=1+r^2$. The following small polynomial check is T253. Expand
\[
 \frac{95^3}{4} M_*^5 P_*=\sum_{i=0}^3 w^i(1-w)^{3-i}P_i(r).
\]
For clarity, the coefficients are obtained by the determinant formula
\[
 A_1(F_1H_1-w(1-w)J_1^2)-(1-w)B_1^2H_1-w E_1^2F_1
       +2w(1-w)B_1E_1J_1 .
\]
Putting $h=M_*^{-1/2}$ gives a cubic in $w$ after cancellation.
\archivefile{replays/low/independent_checks.py}{\path{replays/low/independent_checks.py}} verifies the expansion and
these coefficient signs:
\begin{itemize}
\item $P_0=M_*(459+760r+269r^2)
 (4437z^3+16965z^2/2-865z/4+15/8)$, $z=r^2-3/2$.
For $z\le0$ the cubic and quadratic together are nonnegative.
For $z\ge0$ drop the cubic and use the negative discriminant.
\item The only negative monomials of $P_1$ are
$-5675395r^7-2004905r^8$. In $P_2$ they are
$-834030r^2-4432630r^8$. Replacing $r^7,r^8$ in the former by
$(2r^6+r^9)/3,(r^6+2r^9)/3$, and $r^2,r^8$ in the latter by
$(r+r^3)/2,(r^7+r^9)/2$, gives lower polynomials with nonnegative
coefficients and positive constant terms.
\item For $r>0$ put $v_1=r+1/r-2$. Then
\[
 \frac{P_3}{r^4(459+269r^2)}
 =115072+131439v_1+159878v_1^2+50031v_1^3+4437v_1^4 .
\]
At $r=0$ its original constant term is $459\cdot4437$.
\end{itemize}
Thus the determinant is positive on the connected parameter set
$r\ge0$, $0\le w\le1$. The matrix starts at
$\diag(c_1,2c_1-2,3c_1)$ at $(0,0)$, so it stays positive definite.
Integration of \eqref{pr-twosigns} proves \eqref{pr-prices}.
\end{proof}

\subsection{Stability, regression and the shared error}\label{pr-identities}
In matrix formulas $:$ is the Frobenius product, $|\cdot|$ its norm
and $\|\cdot\|$ the operator norm. Introduce
\begin{align*}
 M&=\E A,& N&=\E\nu\nu^\top,& Z&=\E A^2=\E q\nu\nu^\top,\\
 F&=\E Y\nu^\top=M+bN,& \Sigma&=\E YY^\top=I-N+bF,&
 C_0&=N-F\Sigma^{-1}F,\\
 J&=NF^{-1},& G&=J-aI,&
 \mathcal R&=Z-N+bJN .
\end{align*}
Pairing the drift equations gives these identities. Compactness and
positive curvature give $F,N,\Sigma,M\succ0$. Regression gives
$C_0\succeq0$. Put
\[
 c=\tr C_0,\qquad \Gamma=\Lambda+\tr\mathcal R=b\tr GFG^\top,
 \qquad (\lambda,\gamma,\kappa)=(\Lambda,\Gamma,c)/\eps .
\]

\begin{lemma}[Three distinct odd estimates]\label{pr-odd}
On this core the following forms are nonnegative for every odd scalar $h$,
with $m_h=\E h\nu$:
\begin{align}
 \mathcal U(h)&=\E(|\nabla h|^2-h^2)+b\,m_h^\top F^{-1}m_h,
    \label{pr-oddU}\\
 \mathcal E_o(h)&=\E(|\nabla h|^2-qh^2).\label{pr-oddE}
\end{align}
In particular $\mathcal R\succeq0$. If in addition the $(d+2)$nd odd
eigenvalue of $\mathcal L$, counting multiplicity, is greater than
$1+\sigma$, $\sigma>0$, then
\begin{equation}\label{pr-shift}
 \mathcal R\succeq\sigma C_0+
 C_0[bF^{-1}-b^2(bF+\sigma\Sigma)^{-1}]C_0\succeq\sigma C_0.
\end{equation}
\end{lemma}
\begin{proof}
If $m_h=0$, sum \eqref{pr-stability} on $h\nu_i$ to get
$\E(|\nabla h|^2-h^2)\ge0$. For general $h$ first subtract
$m_h^\top F^{-1}Y$ and use $\mathcal L Y=Y-b\nu$ (T244, \S1).
Taking $h=e\cdot\nu$ gives $e^\top\mathcal R e\ge0$.
For \eqref{pr-oddE} use instead the even speed $h(Y)t'$ on the product
with a Gaussian coordinate $t'$ as in \eqref{spare}. This is where the
minimization over dimensions matters.

For \eqref{pr-shift}, position spans a negative $n$-plane of
$\mathcal L-1-\sigma$ with Gram matrix $-(bF+\sigma\Sigma)$.
By the assumed eigenvalue bound its form-orthogonal complement is
positive. Projecting the residual $\nu-F\Sigma^{-1}Y$ off this plane
adds $b^2C_0(bF+\sigma\Sigma)^{-1}C_0$ to its form matrix
$\mathcal R-bC_0F^{-1}C_0-\sigma C_0$. Inverse order proves the last
inequality (T213, \S\S1--2).
\end{proof}

For even scalars use the nonnegative form
$\mathcal J(f)=\mathcal Q(f)+2\E f^2-B(\E f)^2 =\mathcal Q(f-p\E f)+2\E(f-p\E f)^2 .$
Here and below a vector or matrix argument means that the component
forms are summed. The intrinsic Simons equation
$\mathcal L A=(q-1)A+bA^2$ follows by substituting
$\nabla u=A\Pi Y$ in the Codazzi formula for $\Delta A$ (T223, \S3).
Thus $s\mathcal L s=(q-1)q+b\tr A^3-K$ and
\begin{equation}\label{pr-ground}
 \mathcal J(sV)=\E[q|\nabla V|^2+(b\tr A^3-K)|V|^2]-B|\E sV|^2 .
\end{equation}
This product rule applies to the ambient matrix $V=W$ of
Lemma~\ref{pr-angular}. For $V=\chi-\E\theta/\E s$ use also
$q|\nabla\chi|^2\le9(\chi^{4/3}-\chi^2)K\le4K/3$,
by projecting $\alpha^2$ off $\alpha$ and using
$\tr\alpha^4\le\chi^{4/3}$. These are the ground state estimates used
in T248 and R246-affine-center. The signed identity
$bT=\E[(A^2-\theta A):(A-a\Pi)]+\E[(\theta-a)(q-p+B)]$
follows by expansion. For $w_0=\theta-p\E\theta$ the second term is
$\mathcal Q(P,w_0)+\E Pw_0-v\E\theta+a\Lambda$.
Hence
\begin{equation}\label{pr-angle-start}
 bT\le\sqrt{.62\,\E K\,(D-\Lambda)}
     +\sqrt{(\Lambda-3v/2)\mathcal J(\theta)}+a\Lambda .
\end{equation}
The two terms in the last Cauchy estimate use
$\mathcal Q(P)=\Lambda-2v$ and $\mathcal J(\theta)=
\mathcal Q(w_0)+2\E w_0^2$. This derives the pressure-independent
inputs to the entry calculations.

For the spectral moment estimates put
$S=\Sigma^{1/2}$, $U=S^{-1}FS^{-1}$, $J_0=S^{-1}C_0 S^{-1}$.
In a $U$ eigenbasis with eigenvalues $\xi_i$,
\begin{equation}\label{pr-inverse}
 \Sigma^{-1}=I-bU+U^2+J_0,\qquad
 (\Sigma J_0)_{ii}=1-\Sigma_{ii}(1-b\xi_i+\xi_i^2)\ge0 .
\end{equation}
The inequality is inverse order since $b<2$.
For $I_0(\phi)=\tr\Sigma\phi(U)$,
\[
 I_0(1)=(1+D)/a^2,\qquad I_0(\xi)=1/a,\qquad I_0(\xi^2)=1-c.
\]
When $U\succeq gbI$ and $g>yc/D$, spectral Cauchy gives
\begin{equation}\label{pr-excess}
 r_g:=\frac{I_0((\xi-gb)(\xi-a)^2)}{bD}
 \ge\frac{D(g-yc/D)^2}{y-g(1+D)}.
\end{equation}
Indeed $I_0((\xi-gb)(\xi-a))=gD/y-c>0$, so $I_0(\xi-gb)>0$.
Writing $e_b=c/D=b^2\kappa$ and
$z_c=\tr(C_0F^{-1}C_0)/(bD)$, expansion of $\Gamma$ gives
\begin{equation}\label{pr-alpha}
 \alpha_g:=\gamma-g-r_g+(2-g)e_b
 =2(1-y)e_b+2\tr[(U-gbI)\Sigma J_0]/(bD)+z_c\ge0.
\end{equation}
This uses the diagonal weights in \eqref{pr-inverse} and does not
require commutation. The floor $U\succeq gbI$ in each application
follows by conjugating \eqref{r27} with $S^{-1}$, which yields
$(3-Q+b^2)U\succeq b(I+3U^2)$.
Thus for an eigenvalue $b\xi$ one has
$1\le(2+b^2(1+y+\lambda D))\xi-3b^2\xi^2 .$
The right side increases up to the proposed floor $g$.
For the first row, its upper bound at $g=.495$ is
$(2+.0324(2+.24\cdot.31))g-3(.0324)g^2=.9994527972<1 .$
Here $1+y\le2$ corrects the coefficient in \archivefile{src/T261.md}{T261}. The other floors follow by substitution in
Lemma~\ref{pr-entrylemma}.

The constant tangent predictor $L_0=M(I-N)^{-1}$ has error
\begin{equation}\label{pr-fit}
 \mathcal E:=\E|A-L_0\Pi|^2
 =c+\tr\mathcal R-b\tr\{C_0[F^{-1}+b(I-N)^{-1}]C_0\}.
\end{equation}
To see this, expand $\mathcal E=Q-\tr M(I-N)^{-1}M$ using
$M=F\Sigma^{-1}(I-N)-bC_0$. For $\Psi=A+\theta\nu\nu^\top$
and $\xi_0=(\theta I-L_0)\nu$, the tangent and normal columns are
orthogonal and $\E(A-L_0\Pi)=0$. Thus
\begin{equation}\label{pr-normal-fit}
 \Var\Psi=\mathcal E+\E|\xi_0|^2-|\E\xi_0\nu^\top|^2
 \ge\mathcal E+(1-\|N\|)\E|\xi_0|^2 .
\end{equation}
Thus $S_{13}$ and $S_{16}$--$S_{20}$ may combine the signed trace
and Cauchy estimates: both bound the same fluctuation.

For a symmetric constant matrix $H$ put $\Delta_A=\E(A/p)-M$,
$\Psi_2=\E(q/p^2)$. With $Z_0=A/p-L_0\Pi$, we have
$\Delta_A=-\E P Z_0+L_0\E(P\nu\nu^\top)$ and
$\E|Z_0|^2=\Psi_2-Q+\mathcal E-2 L_0:\Delta_A$.
Completing a square therefore gives for $\tau>0$
\begin{equation}\label{pr-polar}
 H:\Delta_A\le \tau(\Psi_2-Q+\mathcal E)
 +\frac v{4\tau}|H-2\tau L_0|^2
 +\E P\nu^\top(H-2\tau L_0)^\top L_0\nu .
\end{equation}
The expansion retains $-vH:L_0$ in T261. T264 drops this term
only with $H\succeq0$ and $\operatorname{Sym}L_0\succeq0$. The same
proof works with $U$ in place of $L_0$, changing $\mathcal E$
accordingly. T265 keeps $H=G^\top G$ even then. T267 uses the symmetric
multiplier $H-2\tau(U-aI/2)$, the skew part of $A/p-U\Pi$ and
$\tr\Delta_A=-b(\E p^{-1}-1)$ in this one square.

For its covariance use the following fourth moment (V272, \S1).
For constant $e$, put $\ell=\nu\cdot e/p$,
$h=p\ell^2$, $m_h=\E h$, $N_e=\E ph$. Expanding
$\mathcal Q(h-pm_h)\ge0$ gives
$\mathcal Q(h)\ge(B+2)m_h^2-4m_hN_e\ge-2N_e^2$.
Pairing the equation for $p\ell$ with $p\ell^3$ and that for $p$
with $p\ell^4$ gives
$3\E p^2\ell^2|\nabla\ell|^2=\E p^2(1-B/p)\ell^4$.
Thus $\mathcal Q(h)\le-2\E p^2\ell^4/3$, so
$\E(\nu\cdot e)^4/p^2\le3N_e^2$ at every pressure considered here.

\subsection{Exterior estimates}\label{pr-repairs}

\begin{lemma}[Reciprocal radius]\label{pr-refine}
Assume $b\le1/4$ and \eqref{pr-knot}. At the crossing selected in
Section~\ref{pr-contact}, one has
\[
 b\sqrt k<1+.312/k,\qquad
 x_*/b>(1+.812b^2+b^4/8)^{-1}.
\]
For $b\le .18,.20,.22,.25$ this gives, respectively,
$x_*/b>.971,.96618,.9618,.951$.
\end{lemma}
\begin{proof}
From $b\le1/4$ and \eqref{pr-knot}, $k\ge17$.
Use locally the notation of the crossing lemma in Appendix~\ref{sec:ranks-app}, with $u=k^{-1/2}$, $v=(k+1)^{-1/2}$,
$v\le w\le u$ and $T(w)\le t\le T(u)+.2u^3$.
Here $D(w,t)$ denotes its normalized density. The strip estimates
there give
\[
 D\ge1-u^2/6-.372u^4(1+.768u^2)>.988,\qquad Z\le.384u^3 .
\]
Use $|Z_w+\beta|\le.30u^6$, $\beta\le1/3+.068w^2$ and
$w^2\ge17u^2/18$ in its formula for $D_{wt}$. We obtain
$-D_{wt}\ge1-Z^2-2wZ-(2-w^2)(1/3+.068u^2+.30u^6)\ge1/3 .$
At $t=T(w)$, $D_w\le(.068+2/255)u^3$ by the same bound on
$\beta$ and $L\ge1/3-2w^4/15$ in that notation.
Since $T'>.327$ and $u-v>.478u^3$, the uniform average of $D_w$
at $T(u)+.154u^3$ is bounded above by
$u^3[.068+2/255-(.154+.327(.478)/2)/3]<0$.
The crossing thus occurs earlier by the lower bracket and single
crossing in Appendix~A. Consequently $b<u+2(.154)u^3/.988$.
Finally $R(R-b)<k$ gives
$bR<b^2/2+b\sqrt k+b^3/(8\sqrt k)$, as required.
\end{proof}

We first justify the order of the inverse estimates. By
Lemma~\ref{lem:debit}, convexity of $W$ there and T134, \S2,
\begin{equation}\label{pr-start}
 \Lambda+\omega W(P_*)<(b+\omega)b(1-y),
 \qquad .586<\omega\le\int t^2\,\diff\mu(t)/\omega<P_* .
\end{equation}
Here $W$ denotes the scalar function of that lemma. In fact
\eqref{aupress-mean} gives $\omega>.636$ in this range. The entry calculations use
\[
\begin{array}{c|rrr}
 b\le b_*&.18&.22&.25\\ \hline
 P_*&1.14&1.15&1.157\\
 m_*&.405&.379&.359\\
 w_*&2.7&3&3.2
\end{array}
\]
Indeed T134 bounds the last mean by
$1.5/\sqrt{2-5b_*\sqrt6/[6(1+b_*\sqrt6)]}$.
The trace bound \eqref{r27} and $1-Q<b_*^2+b_*P_*/2$
give $M\succ m_* bI$. A Gram inequality on
$A^{1/2}(A-aI)(I+tA)^{-1/2}$ and $A^{1/2}(I+tA)^{1/2}$ gives
$W(t)\ge \tr[(Z-aM)(M+tZ)^{-1}(Z-aM)] .$
If the largest generalized eigenvalue of $(Z,M)$ were at least $w_*$,
its summand would give
$W(P_*)/b\ge m_*(w_*-b_*y)^2/(1+P_* w_*) >(1+b_*/.586)(1-y)$
by substitution at $y=1/2$ and differentiation. This contradicts
\eqref{pr-start}. Thus $M-bZ\succ0$. Now
$\mathcal R\succeq0$ gives $Z\succeq(N^{-1}+bM^{-1})^{-1}$,
hence $N\preceq Z+bZ(M-bZ)^{-1}Z$.
Taking traces, substituting
$(1-B)Z=a(M-bZ)+(Z-aM)$ and using $\tr(Z-aM)=-\Lambda$ gives
$\Lambda\le b\,\tr[(Z-aM)(M-bZ)^{-1}(Z-aM)] .$
This is T250, \S1 and T134. It uses no sharp half-mass value or
prescribed ambient dimension.

The later lower bounds on $y$ use \eqref{pr-hazard} in the opposite
direction. Write
\[
 R_v(z)=\int_0^z\frac{r}{1+vr}\,\diff r,\qquad
 F_b(q,v)=\int_0^\infty e^{-bz-z^2/2-qR_v(z)}\,\diff z,\qquad
 D_b(v)=F_b(1-bv,v).
\]
Jensen with weights $\kappa_i^2/q$ gives
$D_b(x_*)\le\E F_b(q,\theta)$ by integrating the log Jacobian first.
For $q\le3$, $F_b$ is concave in its second variable (T249, \S2).
Indeed write $J_v,K_v$ for the same integrals as $R_v$ with integrand
squared and cubed. For integration against the density in $F_b$,
integration by parts on $J_v^2/R_v'$ gives
$(1+q)\int J_v^2\le2\int J_vR_v'\le(8/3)\int K_v$.
For the last step the change $r\mapsto r/(1+vr)$ has increasing
inverse Jacobian, so $K_v/J_v\ge3R_v'/4$. Thus
$q\int(qJ_v^2-2K_v)\le0$. For $q>3$ the estimates below use a
separate tail bound. The substitution $w^2=2R_a(z)$ in T263, \S2
has barriers $w+aw^2/3\le z\le w/(1-aw/3)$, the upper one only
where its denominator is positive.

\begin{lemma}[Exterior bounds used through $1/4$]\label{pr-derivlemma}
For $0\le v\le b\le.25$,
\begin{equation}\label{pr-derivative}
 D_b'(v)>.1316,\qquad D_b''(v)>-.45,\qquad
 .1668<-F_{b,q}(1-bv,v)<.234 .
\end{equation}
\end{lemma}
\begin{proof}
In the double integral for $D_b'(v)$ extract
$r(r+b)e^{-z^2}$ on $0<r<z$. The logarithm of the remaining factor
is bounded below by
$-bz-2vr+v^2r^2-\tfrac23 v^3r^3+ vz^3/3-v^2z^4/4+bv(z^2/2-vz^3/3)$
by the alternating polynomial bounds for the logarithm and reciprocal.
Use the exponential tangent at $-1/2$ and integrate. The result
decreases in $v$ (the only positive derivative term is at most
$3\sqrt\pi b^2/32<\sqrt\pi/12$, before the common factor).
At $v=b$ it equals
$e^{-1/2}\bigl[1/4-\sqrt\pi b/48-.3b^2 -53\sqrt\pi b^3/384-.3b^4\bigr]>.1316 .$
For $-F_{b,q}$ use $r$ instead of $r(r+b)$ and halve the three
terms involving $r$ in the logarithm. In addition retain
$bv^3z^4/4$, since
$z^2/2-(1-bv)R_v(z)\ge z^2/2-(1-bv)(z^2/2-vz^3/3+v^2z^4/4).$
The tangent at $-.3$ now gives, before multiplication by $e^{-.3}$,
\[
 \frac{15\sqrt\pi}{128}v^3b-\frac{v^3}{15}-\frac{v^2b}{6}
 -\frac{9\sqrt\pi}{128}v^2+\frac{3\sqrt\pi}{32}vb-\frac b4
 +\frac{1.3\sqrt\pi}{8}.
\]
It decreases in $b$ and at $.25$ is concave in $v$. Both endpoint
values give the stated bound. With $w^2=2R_v(z)$ one has
$w\le z$, $e^{-bz}\diff z/\diff w\le1$. Gaussian integration gives
the upper bound $\sqrt{\pi/2}/[2(2-bv)^{3/2}]<.234$.
Dropping the positive score square in $D_b''$ and using
$R_v'(z)\le w$ bounds the remaining integrand after substitution by
$(w^4/2+2bw^3/3)e^{-(2-bv)w^2/2}$. Hence
\[
 -D_b''(v)\le
 \frac{4b}{3(2-bv)^2}+\frac{3\sqrt{\pi/2}}{2(2-bv)^{5/2}}<.449 .
\]
The directed moment calculations are in
\archivefile{replays/quarter-extra/damping_interval.py}{\path{replays/quarter-extra/damping_interval.py}}.
\end{proof}

In T270 and T270a use Lemma~\ref{pr-derivlemma} and the following
two-sign bound in the proof of (270.2). After the preliminary
regression in those notes one need only treat $D\le.215$, so that
$a\sqrt d<1.105$ and $\theta\ge s/\sqrt d\ge as/1.105$.
Write $t_0=\sqrt{1-B}$, $L(q)=\int_0^\infty J_a(z)
 e^{-bz-z^2/2-qR_a(z)}\,\diff z$,
$K_s=q[L(t_0^2)-L(q)]/(q-t_0^2)$, extended by continuity.
On $0\le s\le.70$ the upper bound in T270, \S2 gives
$0\le K_s<.0873$. To replace $K_s$ by $.08$ in the mixed term
$-K_s(q-t_0^2)(\theta-a)$, when $\theta<a$ the extra coefficient
of $(s-t_0)^2(s+t_0)$ is at most
$.08(.25)(1-s/1.105)/(t_0-s)<.0274$.
When $\theta\ge a$ use $(K_s-.08)_+<.0074$ and Young's inequality.
The cost is at most $1.7(.0074)^2/.120$ in that coefficient plus
$.030(\theta-a)^2$. Adding the radial bound $.706(.20)$ in each
case gives a coefficient below $.170$. T270, \S2 covers
$[.70,t_0]$, $[t_0,1.105]$, $[1.105,\sqrt3]$ and $[\sqrt3,\infty)$.
Its last interval uses $F_b(q,\theta)\le F_b(3,\theta)$.

\subsection{Obtaining the bounds in each pressure interval}\label{pr-entry}
Apply \eqref{pr-shift} in the nine ranges $(b,d_{\max},\sigma)$ of
Appendix~\ref{aupress-gap} (R262-odd-gap, T266a, T268). There, the test of
G293, \S\S1--3 reduces the spectral gap to the matrix inequality
\eqref{aupress-radius} (293.1) and the sign of a cubic. At each application use
\begin{equation}\label{pr-dimension}
 d=\frac{1+D-yb^2}{y^2b^2}.
\end{equation}
\begin{lemma}[Bounds before the fourth-moment tests]\label{pr-entrylemma}
For the contact of Section~\ref{pr-contact}, let
$\mathbf z=(D,t,\gamma,\lambda,\kappa)$.
The middle column gives strict componentwise upper bounds.
The last column gives strict lower bounds for $y$.
\[
\begin{array}{c|c|c}
 b &\mathbf z& y\\\hline
 (0,.18]&(.20,.600,.575,.290,.986)&\max(.80,.971-D)\\
 {}[.18,.20]&(.188,.61,.585,.30,.50)&\max(.78,.966-.960D)\\
 {}[.20,.22]&(.216,.620,.604,.306,.46)&\max(.78,.9618-.992D)\\
 {}[.22,.25]&(.24,.63,.61,.31,.45)&\max(.78,.951-.827D)
\end{array}
\]
Moreover $1-y>\ell\gamma D$ with $\ell=.575,.607,.579,.583$,
respectively.
\end{lemma}
\begin{proof}
All rows use \eqref{pr-start}, \eqref{pr-angle-start} and
Section~\ref{pr-identities}. Appendix~\ref{joint-pressure-fits} gives
a direct check of the intermediate estimates. We list the successive admissible boxes,
including the dimension gates for \eqref{pr-shift}. A contraction
of boxes is justified as follows: for the fixed moments choose the
least $z\in[0,1]$ lying in the specified closed box. The initial
estimates give existence. Strictness on every possible active face
forces $z=0$. This argument varies no body.

\emph{Through $.18$.} Here $k\ge31$. Apply $S_{15}$, T259,
$S_{16}$, T260, R256-fit and R257-soft-square to obtain
$\mathbf z<(.264,.617,.604,.31,1.27)$.
This permits $S_{17}$ row A and T260c, hence $y>.80$.
Then $S_{18}$ gives the first four target bounds, after which
$S_{17}$ row B gives the bounds on $\kappa$ and $1-y$.
Finally use $S_{19}$--$S_{21}$. For $y>.971-D$, T260b covers
$D\le.167$. On $.167<D<.171$, $S_{21}$, \S4 uses
$\mathcal J(\theta)/\eps\le1.006$ and
$\E(\theta-a)^2/\eps\le.725$ to give $(x_*-a)/(bD)<.967$.
For $D\ge.171$, $y>.80$ suffices.

\emph{From $.18$ to $.22$ ($k\ge21$).} $S_{22}$ gives $d\le123$,
so $\sigma=.23$ is available. T262, T263 and $S_{23}$ then give
\[
 y>.675,\quad 1-y>.367\gamma D,\quad
 (D,\gamma,\lambda,\kappa)<(.427,.89,.539,1.22),\quad d\le95,
\]
allowing $\sigma=.30$. Continue separately:
\begin{itemize}
\item For $b\le.20$, $k\ge26$. R263-moving-cost with
$\beta=1.011/.487$ gives $\mathbf z<(.280,.65,.65,.33,.65)$.
$S_{24}$ and T263a give the second row's support bounds, whence
\eqref{pr-dimension} gives $d\le65$. G306--G307 with $\sigma=.40$
give $\kappa<.50$. R264-tightening, keeping the actual $\gamma$
in the reciprocal estimate, gives the remaining bounds.
\item For $b\ge.20$, R265-twin-polar gives
$\mathbf z<(.313,.655,.665,.34,.745)$. $S_{24\mathrm a}$ and
T263b row 1 give $1-y>.579\gamma D$, $y>.77$. Then $S_{25}$
gives $\kappa<.46$, R266-window gives the other four bounds,
and T263b row 2 gives the claimed $y$ bound.
\end{itemize}

\emph{From $.22$ to $.25$ ($k\ge17$).} $S_{28}$ gives $d\le83$,
permitting $\sigma=.34$ (or $.40$ if $d\le68$).
T269 and $S_{29}$ give
$\mathbf z<(.443,.82,.98,.60,1.123)$ and $1-y>.373\gamma D$.
T270a admits these ceilings and gives $y>.67$, hence $d<65$.
The scaled variable $(\sigma/.40)\kappa$ in $S_{29}$ is now
$\kappa$, giving $\kappa<.954$. R270-covariance and
R271-intersection give $\mathbf z<(.34,.69,.70,.37,.66)$.
The V271 reciprocal estimate used in R271, \S2 holds through
$D=.50$: for $j=1+D-B\in[.9375,1.50]$ its quadratic coefficient
is negative and
$1.5(2-j)+1.125B(2-j)^2/j<1.68<3/1.50$.

T270 row 2 gives $y>.76$, hence $d\le46$ and $\sigma=.49$.
For $S_{30}$ use $\sigma=.59$ when $d\le33$. Otherwise $D>.11$:
$d\ge34$, $D\le.11$ would give $y<.82$, whereas T270 at
$(Y,D_0,U,l)=(.82,.11,.69,.37)$ gives $y>.951-.866(.11)>.82$.
Thus $S_{30}$ applies and gives $\kappa<.45$, $1-y>.583\gamma D$.
R272-combination yields $D<.24$, $\gamma<.61$, $\lambda<.31$
and $\E s>.94$.

To finish, suppose $t\ge.63$, so $\lambda/t<.5$. In T269, \S2
set $(\rho,\eta,A,L)=(.5,.041,.066,.156)$ and
$c_*=(.24219)^2/(4L)$. Its coefficient is bounded by
\begin{align*}
 &\max_{z\ge0}\{Az^2+c_*[.7902(1-z^2)+.1163(.5+.731z)]\}\\
 &\qquad+\max\{.15625^2/(4A),(L+.708\eta)/2\}<.175 .
\end{align*}
Indeed $.731^2>.5/.9375$, $.708^2>.5$, and the quadratic has
negative leading coefficient. Evaluate its vertex. The first
inequality of (262.1) would then imply
$t\le\sqrt{2\lambda(1-\lambda/\gamma)}+.175\sqrt{\lambda t} \le\sqrt{.305}+.175\sqrt{.31t},$
whose right side is below $.629607$ at $.63$ and has derivative
below one thereafter. Hence $t<.63$ and T270 row 3 applies.
Under $y\le.78$ its preliminary regression forces $D<.153$.
Its linear estimate (valid to $D=.215$) then contradicts $y\le.78$.
Above $.215$ the same linear bound is weaker than $.78$.
\end{proof}

\subsection{From stability to a fourth-moment inequality}\label{pr-projection}
Put $L=a^2(|Y|^2-\E|Y|^2)$, $X=\Pi Y$, $\Xi=\E u\Theta$,
$J_s=y(\Xi+\Lambda-v)/D$, $c_s=1/(4y)$ and
\begin{equation}\label{pr-shell}
 s_0=\tfrac14(1-v/D)+\gamma/2-J_s .
\end{equation}
In the nonnegative form $\mathcal U\oplus\mathcal J$ define
\[
 \mathbf A=((1-c_s B-c_s L)\nu,(1+c_s B)P-c_s L),
 \qquad\mathbf D_h=(h\nu,h)
\]
for even $h$. Write $\mathcal D(f,h)=\E\nabla f\cdot\nabla h$,
$f=\nu^\top G\nu$ and
$\mathcal P_0(h)=\E[(q-1+B)h]-c_s\mathcal D(L,h)$.
Then
\begin{align}
 \|\mathbf A\|^2&=2\eps s_0,\qquad
 \langle\mathbf A,\mathbf D_h\rangle=2\mathcal P_0(h)+b\E fh,
 \label{pr-sum}\\
 \mathcal P_0(L)&=y\eps[\gamma-1/2+v/(2D)-2s_0+b^2\lambda].
 \label{pr-price}
\end{align}
For these expansions use
$\mathcal L L=2(L-BP)$,
$\mathcal D(L,L)=4a^2(D-v)$,
$\E L\nu\nu^\top=-B(N-aF)$ and
$\E qL=B\Lambda+2a^2(\Xi+\Lambda-v)$.
The last two follow by testing the rotation divergences on $YY^\top$
in T221, (221.2), and $\operatorname{div}_\gamma A^2=\nabla q/2$
against $X$ in T223, \S1. The two terms in $\E(q-1)L^2$
cancel between the forms (T246, (246.1)--(246.2)).
In particular $s_0\ge0$.

\begin{lemma}[Projection before Cauchy]\label{pr-quartic}
Let $e_i=S^{-1}v_i$ with $v_i$ orthonormal eigenvectors of $U$.
Assume $\sum_i e_i e_i^\top\preceq K_0 I$.
Write $r_i=Y\cdot e_i$, $n_i=\nu\cdot e_i$,
$\phi_i=r_i^2-1$, $V_i=\E\phi_i^2$, $A_i=\E r_i^2\phi_i^2$ and
$F_i=((1+j)y-\lambda D)V_i -2\E(\phi_i n_i^2)/b^2-j\E(\phi_i r_i n_i)/b .$
If $j\ge0$ and $|\mathcal P_0(h)|\le\sqrt{\eps}\,\eta
\sqrt{\mathcal D(h,h)}$ for every centered even $h$, then, for
$R_0=D/b^2$,
\begin{equation}\label{pr-fourth}
 \frac1{K_0 R_0}\sum_i\frac{[F_i]_+^2}{A_i}\le32
 \left[\frac{\eta^2}2+\frac{j^2}{32}
 +\frac{(2+j)^2 b^2\lambda}{64}
 -\frac j8(\gamma-.5-2s_0+b^2\lambda)\right] .
\end{equation}
\end{lemma}
\begin{proof}
For nonnegative weights $\omega_i$ put
$h=\sum_i\omega_i(\phi_i^2-V_i)$, $w_0=\sum_i\omega_i\phi_i r_i n_i$.
Here $\E r_i^2=1$ and $\mathcal L r_i=r_i-b n_i$. Expanding
$\mathcal Q(\phi_i)\ge0$ gives
\[
 \sum_i\omega_i[(y-\lambda D)V_i-2\E(\phi_i n_i^2)/b^2]
 \le-\mathcal P_0(h)/b^2+2\E P w_0/b .
\]
Subtract $\beta L$ from $h$, with $\beta=j/(8yb^2)$. The ambient
gradient before tangential projection has normal component $4w_0$.
Using $\nabla L=2a^2X$ gives
\begin{align*}
 \mathcal D(h-\beta L,h-\beta L)
 &\le16K_0\sum_i\omega_i^2 A_i-16\E w_0^2+j^2R_0/16\\
 &\quad -2j\sum_i\omega_i[yV_i-\E(\phi_i r_i n_i)/b]+2j\E P w_0/b .
\end{align*}
Use Young's inequality on $\mathcal P_0(h-\beta L)$ and
\eqref{pr-price} on the subtracted part. Complete
$-8\E w_0^2+(2+j)\E Pw_0/b\le(2+j)^2v/(32b^2)$.
Taking $\omega_i=[F_i]_+/(16K_0 A_i)$, using $2v\le\Lambda$
and dropping the favorable $v/(2D)$ gives \eqref{pr-fourth}.
The coordinates vary continuously over nontrivial intervals on the
positive core, so every $A_i>0$.
\end{proof}

For the left side put $x_i=\xi_i/b$, $\mu_j=\E r_i^j$ and
$h_i=\E r_i^3n_i/b$. Stationarity gives $\mu_4=3|e_i|^2-3\E r_i^2 n_i^2+b^2h_i$ and
\[
 \frac{\mu_6-5|e_i|^2\mu_4}{b^2}
 \le -5h_i^2+\mu_4 h_i+(\mu_6-\mu_4^2)/20 .
\]
For the second inequality, project $r_i^2n_i/b$ and $r_i^3$ off
$r_i$ in the sixth-moment recurrence and complete the square. This
keeps the covariance in $A_i=\mu_6-2\mu_4+1$. V281 projects the
fourth normal moment onto $1,\phi_i$ and, in \S1, extends both
bounds to rotated directions using their spectral variance.

To control the right side, put $T_h=\E h\nu\nu^\top$.
For parameters $p_0,d_0,q_0$, write $t'=2d_0+q_0$, $o=d_0+q_0$,
\begin{align*}
 \mathbf C&=\mathbf A-p_0\mathbf D_1+bt'(G\nu,f)-bo\mathbf D_f,\\
 \widehat f&=\big((1-p_0)f+b\nu^\top(t'GJ-oT_f F^{-1})\nu\big)^\circ ,
 \qquad h^\circ=h-\E h .
\end{align*}
Expanding the two forms as in G304, (304.1)--(304.3), gives for
centered even $h$
\[
 2\mathcal P_0(h)=\langle\mathbf C,\mathbf D_h\rangle-b\ell(h),
 \qquad \ell(h)=\E\widehat f h-q_0\mathcal D(f,h).
\]
In particular $G:(N-aF)=\Gamma/b$, so $\E f=bD\gamma$.
Thus in \archivefile{src/R260-full-gradient.md}{R260-full-gradient} one must read $\Gamma/b$ in the
contraction with $N-aF$.
If $N\preceq w_0F$, matrix Cauchy gives
$\tr(T_hF^{-1}T_h)\le w_0\E h^2$ and therefore
$\|\mathbf D_h\|^2\le(2+bw_0)\mathcal D(h,h)$.
The dual norm on centered even functions satisfies
\begin{equation}\label{pr-dual}
 \sup_h\{2\ell(h)-\mathcal D(h,h)\}
 \le q_0^2\mathcal D(f,f)-2q_0\E(f\widehat f)
       +\E\frac{\widehat f^2}{1+q}.
\end{equation}
Indeed translate by $h'=h+q_0 f^\circ$, use $\E\widehat f=0$ and
apply \eqref{pr-stability} to $h'$. Enlarging the remaining supremum
to all scalars gives the last term. Thus the negative cross term is
retained. The norm of $\mathbf C$ changes with the shear, whereas
\eqref{pr-price} still uses $s_0$.

\subsection{The projected test in the last interval}\label{pr-bulk}
Here $.22\le b\le.25$ and we use the last row of
Lemma~\ref{pr-entrylemma}. Put $g=.49$, $r=r_g$, $R_e=r+\alpha_g$
and $z=\sqrt D$. Then \eqref{pr-excess}--\eqref{pr-alpha} give
$r\ge.41D/(1-1.45D)$ and $R_e<.164$. G312, \S1 first gives
$\|\Sigma^{-1}\|\le1.08$ and $\|U\|\le a+.16$, without a reciprocal
estimate. T272 then gives
$\frac{G^\top G:\Delta_A}{bD} \le z(.01788+.0461r+.00724D).$
In particular (312.0) is available before using G312, \S2 or T271b.
Indeed the pointwise inequality
$p\Theta\ge2G:(A-a\Pi)A-p^{-1}\tr(GAG^\top)$ yields
\begin{equation}\label{pr-g297}
 J_s\ge\gamma-\mathcal N-2w_1+b^2y(\lambda-v/\eps)
            -G^\top G:\Delta_A/(bD)
\end{equation}
with $\mathcal N=\E|G\nu|^2/D$, $w_1=-G:\mathcal R/(bD)$.
This is G297, \S1 before expansion of $p^{-1}$.

\begin{lemma}[Cost of subtracting the quadratic]\label{pr-oddprojection}
For any subset of the axes with $g\le x_i\le.675$,
\[
 T_W:=\frac{a^2}{\eps}\sum_i\mathcal E_o(r_i)<.225 .
\]
If also $D\le.12,\ R_e\le.10$, then
$T_W\le .218+.41D-1.20R_e$.
\end{lemma}
\begin{proof}
The compression of $\Sigma^{-1}$ to the selected $U$-space is at
most the identity by \eqref{pr-inverse}, since
$\|J_0\|/b^2\le1.08\kappa D<.13<\min x_i(1-x_i)$ on this band.
Thus $\sum_i e_i e_i^\top\preceq I$. Set
$Z_1=L\nu-apY$, $r_v=1-v/D$, $M_1=\mathcal E_o(apY)/\eps$ and
$C_W=a^3\sum_i\E[(X\cdot e_i)(n_i-br_i/2)]/\eps$.
The product rule gives
$(\mathcal L-q)(apY)=a(BX-2\nabla p)$, a tangent field. Hence
\begin{align*}
 \mathcal E_o(ar_i,Z_1\cdot e_i)&=2a^3\E[(X\cdot e_i)(n_i-br_i/2)],\\
 \mathcal E_o(aY)/\eps&=y+(1+D-B)\lambda-2yJ_s,\\
 \mathcal E_o(aY,Z_1)/\eps&=-yr_v,\qquad
 \mathcal E_o(Z_1)/\eps=4y^2r_v+M_1 .
\end{align*}
For the first identity integrate $\mathcal E_o(ar_i,L n_i)$ by
parts. Its term $-2a^2\E r_i\,\partial_{e_i}p$ cancels against
the term from $apY$. For the last identity the cross term with
$L\nu$ vanishes. By V231, (231.5),
$\eps M_1=B(D-v)+(B-2)\E LP-\E LP^2$.
Since $\E LP=Bv+a^3\E A(X,X)\ge0$ and $L\ge-1-D$,
$M_1\le yr_v+(1+D)\lambda/2$.

Use \eqref{pr-oddE} on the complementary matrix
$I-\sum_i e_i e_i^\top$ applied as a quadratic weight to
$aY+\beta Z_1$. On the selected columns discard only the
nonnegative $\beta^2$ term. This gives
$T_W\le y+(1+D-B)\lambda-2yJ_s -2\beta(yr_v+2C_W)+\beta^2(4y^2r_v+M_1).$
Here $C_W\ge-.0345-.075\kappa$. In fact set
$V=\sum_{x_i\ge.5}(x_i-.5)^2 b^2y^2/D$ on the selected axes.
In $aX\cdot e_i=ar_i-pn_i$ the part with $p=1$ gives
$\sum_i[(x_i-.5)(y-x_i)b^2-e_i^\top C_0 e_i]y^2/D$.
For $x_i<.5$ use $\sum b^2(y-x_i)^2\le D$ by
\eqref{pr-inverse} and $I_0((\xi-a)^2)=D-c$.
For $x_i\ge.5$ use $y-x_i\ge.60(x_i-.5)$.
The sum of $e_i^\top C_0 e_i$ is at most $c$. Cauchy for the
part in $P$ now gives
$C_W\ge-.02174+.60V-.0625\kappa-.099\sqrt{V+.0625\kappa+.001},$
which suffices since $\sqrt u\le.125+2u$.

Taking $\beta=.20$ and $r_v>.99$ gives
$T_W\le y[1-2J_s-.99(.36-.16y)] +[1.02(1+D)-.0484y]\lambda+.8(.0345+.075\kappa).$
By \eqref{pr-g297}, G312, (312.1)--(312.4) and V276, (276.3)
with $\sigma=.40$, we have
\begin{align*}
 J_s&\ge .4437+.771R_e-.091\kappa+.088\lambda-.017D-.018z,\\
 \kappa&\le .693+.022R_e-1.627\lambda+.072D+.076z,\\
 \lambda&\le .274+.27R_e+.015D+.016z .
\end{align*}
Here $d<43$ by \eqref{pr-dimension}. The last inequality uses
$\lambda\le\gamma+.46^2(1.008)-.92J_s$ from T223, (223.1), with
the coefficient $.93625$ of $\gamma$ in (312.2) retained until the
substitution. Insert the three bounds in the displayed order.
The result is convex in $y$. At $.78$ and $1$, using
$R_e\ge.41D(1+1.45D)$, the upper bounds are respectively
$.21526+.05170z-.097z^2$ and $.22002+.06083z-.240z^2$,
both below $.225$.

In the smaller region $y>.85$ and $d\le33$. Using $S_{32}$ row B
and T272 in \eqref{pr-g297}, replace the first two bounds by
\begin{align*}
 J_s&\ge .4437+.795R_e-.089\kappa+.090\lambda-.018z-.003D,\\
 \kappa&\le .4831-1.077\lambda+.050z+.024D+.067R_e .
\end{align*}
The difference from the claimed upper bound is minimized in $y,R_e$
at endpoints, by concavity and affinity. At the four corners
$y=.85,1$, $R_e=0,.10$ it exceeds $.014-.057z+.075z^2>0$
($S_{33}$, \S1). This proves the lemma.
\end{proof}

In V282 take the whole span $g\le x_i\le g+.264(y-g)$.
The identity
$\mathcal P_0(\phi_i)=\Lambda-\mathcal E_o(r_i)+b\E P r_i n_i$
follows from the drift of $r_i$. Thus replacing $\phi_i^2-V_i$ by
$\phi_i^2-V_i-2\phi_i$ in Lemma~\ref{pr-quartic} incurs the odd
cost just estimated. For a plane of dimension $m_0$ with coordinate
vector $\mathbf r$, the spherical average over unit directions $e$
satisfies
\[
 m_0\,\overline{((e\cdot\mathbf r)^2-2)(e\cdot\mathbf r)e}
 =(3|\mathbf r|^2/(m_0+2)-2)\mathbf r .
\]
The sphere's second and fourth moments give this identity and the
gradient coefficient
$(.6+1.2/(m_0+2))\overline{\mu_6}-4\overline{\mu_4}+4$.
With common weight $q'/16$ the subtracted quadratic costs
$40q'T_W/y^2$ on the left of ten times \eqref{pr-fourth} with
$K_0=1$, as in V282, (282.2). The normalized trace is rotation-invariant. The body need not be
symmetric on this plane.

In particular $S_{33}$ compares the V283 singleton and block lower
bounds with (282.1) as refined in Appendix~\ref{pr-newcross}. Where the latter
is needed, $S_{33}$, \S\S2--4 bounds its numerator from below by a
positive quantity, ensuring the plane is nonempty. It uses the side
of the crossing on which the projected test is better. Taking the
maximum yields the following lower bounds on ten times the left
test, allowing the indicated alternative tests:
\begin{equation}\label{pr-bulk-lines}
 \begin{array}{c|l|l}
 &\text{within }D\ge.0676\ \text{or }R_e\ge.072&\text{lower bound}\\\hline
 {\rm I}&D\le.12,\ R_e\le.10 &9.30+19D-86R_e\\
 {\rm II}&D\ge.12\ \text{or }R_e\ge.10&12+16D-97R_e
 \end{array}
\end{equation}
Only the projected alternative needs the additional coordinate in
\eqref{pr-oddE}.

\subsection{Terminal comparisons}\label{pr-terminals}
In the four rows of Lemma~\ref{pr-entrylemma} take
$g=.495,.494,.492,.490$, respectively. Put $z=\sqrt D$, $r=r_g$,
$\alpha=\alpha_g$, $R_e=r+\alpha$. The files use $k=c/\eps$ for
$\kappa$. All decimals are rational.

Take ten times \eqref{pr-fourth} with $j=.31$ and $K_0=1$ on the
specified weak span. Let $L_*$ bound the resulting left side from
below, allowing the alternative tests of \eqref{pr-bulk-lines} in I and J.
By \eqref{pr-sum} and \eqref{pr-dual} the right side is at most
$\mathcal T+160(C_aX_0^2+C_bX_0)$, with $X_0^2=\E f^2/D$, $C_a<0$.
Maximizing in $X_0$ forces
\begin{equation}\label{pr-polynomial}
 \mathcal P=(-C_a)(L_*-\mathcal T)-40C_b^2\le0
\end{equation}
up to the G305 variance allowance of $.006$. Form the sum \emph{before}
substituting endpoints. Appendix~\ref{aupress-terms} gives all ten
domains A--J and the corresponding $L_*$, followed by the coefficients
and a Bernstein check on each full domain. We explain the substitutions
and the alternative endpoint tests here. Separate concavity permits
vertex tests. The remaining polynomials are checked on $0\le x\le1$
as in Section~\ref{sec:complete}.

\emph{A--B, $b\le.18$.} Use $S_{21}$, R260-full-gradient, corrected
T261, (261.1), and G305, (305.2)--(305.5), with tilted weak fit
$(aI-U)_+\sqrt{gb/U}$. Keep the signed Gram term and $-vH:L_0$
in \eqref{pr-polar}. The commutator costs less than $.11z_c$ in
Hilbert--Schmidt norm, covered by $z_c/2$ in \eqref{pr-alpha}
(G305, \S2).
We use G303's identities only, independently of its $.15$ contradiction. G305, \S4 allows $.006$ for replacing variance by
second moment with a possibly negative multiplier. Each nonempty
$r$ interval gives eight polynomials by concavity in $r,\alpha$
separately and affinity in $\lambda$, with $z=.45x$.

\emph{C, $.18\le b\le.20$.} Use V274--V274a and G308, \S\S1--3
(T264 and V276, (276.3), $\sigma=.40$), adding the normal constant
and subtracting the fourth-moment constant. G308, \S4 minimizes at
$\alpha=0$. Concavity in $r$ and affinity in $\lambda$ give four
tests at $z=.49x$.

\emph{D--G, $.20\le b\le.22$.} By \eqref{pr-dimension}, $d<50$,
so take $\sigma=.40$. For D--E use R267-gradient, T265, V276 and
G309, (309.1)--(309.4). Of the two V275 and V279 moment bounds,
use the larger-$D$ formula in D ($D\ge.0676$, $z=.26+.21x$),
multiplying \eqref{pr-polynomial} by $D$. In E ($D\le.0676$,
$R_e\ge.050$, $z=.26(1-x)$), replace $(r,\alpha)$ by $(R_e,0)$
before (309.3). This preserves $\gamma=.492+R_e-1.508b^2\kappa$
and increases the errors. G309 minimizes at $\alpha=0$ and the
remaining endpoints in D and E, giving eight tests.

Otherwise $D<.0676$, $R_e<.050$ and $\gamma<.542$. With $z=.26x$,
the four tests F (G310, \S1, $p_0=.17$) exclude $\lambda\le.16$.
Now $y>.8947$, hence $d\le32$ and T266a permits $\sigma=.595$.
G310, (310.1), T265 and V276 give $\kappa<.32$, allowing R269-tangent
and T267 for the derivative and reciprocal terms. The stronger moment
bound in Appendix~\ref{aupress-terms} gives the four tests G by
G310, \S\S3--4.

\emph{H, $.22\le b\le.25$, $D\le.0676$, $R_e\le.072$.}
Here $y>.895$, $d\le30$, and R274a-width with $\sigma=.60$ gives
$\kappa<.312$. G313, \S1 and G313b give $\|U\|\le a+.080\le.330$,
$\|\Sigma^{-1}\|\le1.030$, $\gamma\le.562$, permitting T271c.
Use V281 and project the output square of \eqref{pr-g297} onto the
tangent space. This retains $\E Z_f^\top(A/p)Z_f$ with
$Z_f=\Pi(\operatorname{Sym}G)\nu$, $\nabla f=2AZ_f$.
G311, (311.1), at $(1.82,.38,.61)$, G313, \S2 and G313b give a
discardable gradient coefficient below $-.042$. In G313, \S\S3--4
use G313b's $.112$ for the commutator and $S_{32}$'s
\[
 \kappa\le k_m(\max\{\lambda,.16\}),\qquad
 k_m(l)=.485-1.075l+.050z+.070D+.055R_e .
\]
Restore $\gamma=.49+R_e-1.51x\kappa$ with $x=b^2$.
Increase $\kappa$ first to $k_m(\max\{\lambda,.16\})$ at the
actual $x$, then increase $x$ to $1/16$. This works also below
$\lambda=.16$ since $k_m(.16)\ge.313$. At fixed $k_m(.16)$ the
derivative of $\mathcal T/160$ in $\lambda$ now exceeds $.066$
through $.16$, so use $\lambda=.16$ there. The four endpoint polynomials at
$z=.26x$ have decreasing lower bounds ending at $.101,.852$.

\emph{I--J, $.22\le b\le.25$, $D\ge.0676$ or $R_e\ge.072$.}
Use rows I and II of \eqref{pr-bulk-lines}, respectively. R273-reflection gives $\lambda>.085$ and
the gradient bound for J. In I, $S_{32}$ gives
$y>.85$, $\gamma\le.59$, $\|U\|\le a+.120$ and (312.4) gives
$\kappa\le.731-1.627\lambda$. Use T271b in I and T272 in J.
The gradient bound in I uses R275-tilted-reflection for $R_e\ge.05$
and R275a-below otherwise ($D\ge.0676$). Thus
$\|\nabla f\|_2/\sqrt D$ is at most $.072+.63R_e+.25D$ in I
and $.080+.75R_e+.31D$ in J. With $S_{32}$ these give G314, (314.1).

For the shear in G314, \S2 apply \eqref{pr-dual} with
$(p_0,d_0,q_0)=(.0713,.50,.17),(.08,.28,.11)$, respectively,
keeping $-ab\,t'oX_0^2$ from $GJ=aG+G^2$. After \eqref{pr-g297}
the coefficients of $w_1,\mathcal N$ are positive. By G314, \S3
the explicit slope in $b^2$ at fixed $\gamma$ is positive and the
remaining $\gamma$ slope negative. First raise $b^2$ to $1/16$,
then lower $\gamma$ to $.49+R_e-1.51k_m/16$ with the row's
$S_{32}$ bound $k_m$. Now \eqref{pr-polynomial} is affine in
$\lambda$ and concave in $R_e$. At $z=.347x,.490x$, respectively,
the eight endpoint polynomials scaled by $1000$ have positive
degree-eight Bernstein coefficients.

All regions include their common faces. Strict positivity after the
G305 allowance contradicts \eqref{pr-polynomial} throughout, proving
Proposition~\ref{pr-exclusion}.
\subsection{Proof files and exact comparisons}\label{pr-evidence}
The identifiers above refer to the mathematical calculations in
\archivefolder{src}{\path{src/}} in the proof package.
See \archivefile{src/CONTACT-PRESSURE-018-ASSEMBLY.md}{\texttt{CONTACT-PRESSURE-018-ASSEMBLY.md}}
and its counterparts numbered \archivefile{src/CONTACT-PRESSURE-020-ASSEMBLY.md}{020},
\archivefile{src/CONTACT-PRESSURE-022-ASSEMBLY.md}{022} and
\archivefile{src/CONTACT-PRESSURE-025-ASSEMBLY.md}{025}. The first covers
all $0<b\le.18$: it uses pressure-independent identities from
$S_{12}$--$S_{13}$, R253--R255 and G303, with its own constants,
not the separate 015 bootstrap or terminal contradiction.
Use \archivefile{replays/low/T256a.md}{\path{replays/low/T256a.md}} and, in \archivefolder{replays/medium}{\path{replays/medium/}},
T260a--c, T263a--b, T266a, V271--V276 (including V274a) and V279.
The matrix and exterior expansions are also given in
\archivefile{replays/medium/analytic-derivations.md}{\path{replays/medium/analytic-derivations.md}}. In particular, the
derivation of \eqref{pr-derivative}, the two signs in
Section~\ref{pr-repairs} and the last quadratic maximum in
Lemma~\ref{pr-entrylemma} give the bounds used here. They require
neither extrapolation of T260b nor the bound $K_s<.08$ on $s\le.70$.

The endpoint rule in Section~\ref{pr-terminals} leaves
$16+4+8+8+4+8=48$ univariate polynomial signs. The programs
\archivefile{replays/medium/certify_terminals.py}{\nolinkurl{medium/certify_terminals.py}} and
\archivefile{replays/quarter/independent_exact.py}{\nolinkurl{quarter/independent_exact.py}} under \archivefolder{replays}{\nolinkurl{replays/}}
check respectively the first 36 and last 12 signs. See
\archivefile{VERIFIER-INDEX.md}{\nolinkurl{VERIFIER-INDEX.md}} for the supporting tests.
The calculations check scalar inequalities after the variational
reduction. The reduction explains why these finite domains suffice.

\section{Bounding the effective dimension for \texorpdfstring{$b>1/4$}{b > 1/4}}\label{cp-section}
\running{11.\enspace Effective dimension}

\begin{proposition}[Dimension of the minimizing factor]\label{cp-proposition}
At a contact with $b>1/4$, the compact convex factor of the
minimizer at $v$ has dimension $n\le48$.
\end{proposition}

For $n\ge49$, Corollary~\ref{prop:knots} leaves $49\le n\le62$
and lower knot ranks $13\le k\le16$. Write $d=n-1$ and $x$ for
the reciprocal reference radius. At the common hazard the exterior
integral requires more curvature variation than stationarity allows.
Three quadratic tests prove this, with an extra regression estimate
for the normal at $k=16$ allowing noncommuting factors. Each covers
all fourteen dimensions by rational arithmetic in
\archivefile{release/checks/cap/cap_verify.py}{\nolinkurl{release/checks/cap/cap_verify.py}}.
\subsection{Pressure and moment bounds}\label{cp-moments}

\begin{lemma}\label{cp-strips}
At a contact of lower rank $k\in\{13,14,15,16\}$ the following
bounds hold in every admissible dimension. By
Corollary~\ref{prop:knots} these ranks exhaust the possibilities
when $b>1/4$ and $n\ge49$.
\[
\begin{array}{c|ccc}
 k& b_0\le b & b\le P & \text{strict lower bound for }x/b\\\hline
 16&.25083&.254&.965\\
 15&.25910&.262&.963\\
 13,14&.267&.283&.958
\end{array}
\]
In every row $b/2\le a=1/\E u<x<b$, where $u=Y\cdot\nu$.
\end{lemma}
\begin{proof}
At fixed hazard $D(x,b)$ is constant in the notation of
Lemma~\ref{lem:debit}. Its partial derivatives satisfy $0<D_x<-D_b$.
Indeed the integrand multiplier for $D_x$ is
\[
 \int_0^t\frac{r(b+r)}{(1+xr)^2}\,\diff r
 \le\frac{t^2}{2(1+xt)}(b+t).
\]
Since $\Psi_t\ge b+t$ for $bx\le1$, integration by parts bounds
$D_x$ by the integral of $t/(1+xt)$ against $e^{-\Psi}\diff t$.
This is strictly below $-D_b$, whose multiplier is
$\int_0^t(1+xr)^{-1}\diff r$. Thus $x'(b)>1$ throughout the chord,
where $x$ lies between the two reciprocal radii. At the upper
pressure endpoint $R_k^2>k$ by the radius enclosures below, so $x<b$ there and hence throughout.
Consequently $x/b$ increases. Its lower endpoint is
$1/(R_{k+1}^2-k)$.

B158 brackets the four masses in intervals of width $10^{-6}$ starting
at $.548023$, $.549663$, $.551483$, $.553517$ (ranks 16 down to 13).
At their endpoints, \texttt{ties} integrates the degree-79 and degree-80
Taylor bounds for $e^{-r^2/2}$ to enclose both radii. Beyond the density
modes, the same bounds at the radius endpoints certify the crossing
signs. Single crossing and monotonicity of $r-(j-1)/r$ then give the
pressure bounds. Lemma~\ref{lem:debit} gives the bounds on $a$.
\end{proof}

Use the boundary notation of Section~\ref{pr-contact} and the
even form $\mathcal J$ of Section~\ref{pr-identities}. Set
$s=|A|$, $\chi=\tr(A/s)^3$, $\theta=s\chi$, $m=\E s$, $y=a/b$,
$L=\Lambda/b^2$ and $\mathscr D=-\mathcal L$. Here $\kappa$
measures the intrinsic derivative cost $K$ of Lemma~\ref{pr-angular}:
\[
\begin{aligned}
 bT&=\E\tr A(A-a\Pi)^2,& V_A&=\E|A-a\Pi|^2=da^2-1+B-b^2L,\\
 b^2\kappa&=\E K,& b^2z&=\E|A^2-\theta A|^2,\\
 b^2 j&=\mathcal J(\theta,\theta),& b^2 r_J&=\mathcal J(s,s).
\end{aligned}
\]
\begin{lemma}[Signed projection and radial variation]\label{cp-radial}
The form $\mathcal J$ is positive semidefinite. With $t_*=\sqrt{1-B}$
and $H_*=\E(s-t_*)^2(s+t_*)/b^2$ we have
\begin{align}
 T&\le\sqrt{V_Az}+b\sqrt{Lj}+BL,\label{cp-projection}\\
 r_J&=T-\kappa+B(\Var(s)/b^2-L),&
 \Var(s)/b^2&\le(\sqrt L+\sqrt{r_J})^2/2,\notag\\
 \kappa&\le T-(1-B/2)r_J+B\sqrt{Lr_J}-BL/2,&
 H_*&\le L+\sqrt{Lr_J}.\label{cp-retained}
\end{align}
In particular $0\le\kappa\le T-(1-B)r_J$. For $0\le\sigma\le1$,
\begin{equation}\label{cp-diamond-price}
\begin{split}
 \Psi_\sigma&:=b^{-1}\E[(\theta-a)(1+\sigma(q-1))]\\
 &\le\sigma T+\frac{1-\sigma}{1-B}
 \left[\frac43\left(\sqrt{V_Az}+\frac b4\sqrt{Lj}\right)
                      -\frac{T-BL}3\right]-\frac{1-\sigma B}{1-B}BL .
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
We expand V117~\S1, R176~(176.1) and S98zzx~(X.2)--(X.3).
For $f^\circ=f-p\E f$, the equation
$(\mathscr D+1+q)p=2p-B$ gives
$\mathcal J(f,f)=\mathcal Q(f^\circ,f^\circ)+2\E(f^\circ)^2$,
and $\mathcal J(1,1)=\Lambda$. The Simons identity
$\mathscr D A=(1-q)A-bA^2$ follows by substituting $\tr A=u-b$
in $\Delta A=\nabla^2\tr A+(\tr A)A^2-qA$ and using Codazzi.
In particular $\mathscr D s=(1-q)s+K/s-bq\chi$, so for any even $f$
\begin{equation}\label{cp-ground}
 \mathcal J(sf,sf)=
 \E\{q|\nabla f|^2+(bs^3\chi-K)f^2\}-B(\E sf)^2.
\end{equation}
Use $f=1$ and $\E(q\theta)=a(1-B)+bT-2a\Lambda$.
The variance bound follows by writing $s-m=s^\circ+m(p-1)$
and using $m\le1$. Finally $H_*=t_*L-\mathcal J(s,1)/b^2$,
which gives \eqref{cp-retained} by Cauchy.

Put $R=\E[(A^2-\theta A):(A-a\Pi)]/b$, $D=\E\theta^\circ(1-p)/b^2$,
$Z_1=-\mathcal Q(\theta^\circ,1-p)/b^2$ and
$w=\Var(p)\E\theta/b^2\ge0$. The two positive forms give
$|Z_1|+2|D|\le\sqrt{Lj}$. Expanding
$b(T-R)=\E(\theta-a)(q-p+B)$ yields
$T=R+BL+b(Z_1-D-w)$ and proves \eqref{cp-projection}.
The identity for $\E(q\theta)$ now gives
\[
 \Psi_\sigma=\sigma T+\frac{1-\sigma}{1-B}[R+b(D-w)]
                        -\frac{1-\sigma B}{1-B}BL .
\]
The bracket equals
$4R/3-(T-BL)/3+b(Z_1+2D-4w)/3$.
Cauchy on $R$ proves \eqref{cp-diamond-price}.
\end{proof}

\subsection{One angular estimate for all dimensions under consideration}

\begin{lemma}\label{cp-angular}
For each pair $(\omega,c_\omega)=(2,1.611),(3.2,2.10),(9,5.59)$,
$\E q|\nabla\chi|^2/b^2+\omega z\le c_\omega\kappa .$
Consequently, for $\mu=\E(q\chi)/Q$,
\begin{equation}\label{cp-angular-budget}
 \sqrt j\le\mu\sqrt{r_J}+
 \sqrt{\frac{2}{2-1.25P}
   (c_\omega\kappa-\omega z+.766P H_*)}.
\end{equation}
\end{lemma}
\begin{proof}
Repeat the reduction \eqref{pr-comm}--\eqref{pr-twosigns} in
Lemma~\ref{pr-angular} with $(c_1,\omega,\delta)=(c_\omega,\omega,1)$
(G170~\S\S1--2, G173~\S2 and R269). It uses no pressure bound.
Thus $b^2z=-\E\mathcal P$, and distinct indices cost at most
$\omega/3<c_\omega$. In the singleton block write
$(t,v,R,Z,c)=(t_0,v_0,R_1,Z_1,c_\omega)$, $D=3c-\omega t^2$,
$L'=c+\omega-2\omega t^2$ and $N=t(L'+\omega t^2)$.
For $h=0$ the block is nonnegative. Otherwise the same conditional
averaging with $(U,V)=(l_0,l_1)$ gives the same quadratic form after
division by $h^2$, now with
$w=\sum_{j\ne i}(a_j/h)^3\ge1/\sqrt{d-1}\ge1/8$ by power means.
Take its leading minors in $(v,\sqrt{1-w}\,U,\sqrt w\,V)$. Under
$t=2u/(1+u^2)$, $h=(1-u^2)/(1+u^2)$, clearing powers $6,8,10$
of $1+u^2$ gives bidegrees $(12,2),(16,3),(20,3)$.
For the three pairs, \texttt{angular} splits $u\in[0,1]$ at
$.476,.420,.350$ and keeps $w\in[1/8,1]$. After rescaling, the
Bernstein transform $z^j\mapsto\binom ij/\binom nj$ gives all
minor coefficients above $1.35,1.92,5.58$, respectively. Thus the
blocks are positive definite.

Since $1/8\le\chi\le1$, either center $c'=\mu,\E\theta/m$ satisfies
$\chi(\chi-c')^2\le49/64<.766$. Use \eqref{cp-ground} with
$f=\chi-c'$ and $s^3\le1.25q+(s-t_*)^2(s+t_*)$, the latter by
$(s-2t_*)^2\ge0$ and $t_*\le1$. At the second center the left
side is at least $2\E qf^2$. As $\mu$ minimizes $\E qf^2$,
the resulting upper bound also holds for this moment at $\mu$.
Apply \eqref{cp-ground} there once more and the triangle inequality
for $\mathcal J$ to obtain \eqref{cp-angular-budget}.
\end{proof}

Both later comparisons use the same cancellation. For $h>0$, $\eta\ge0$,
Young's inequality and \eqref{cp-angular-budget} give
\[
 \sqrt{V_Az}+\eta b\sqrt{Lj}
 \le\frac{V_A}{2\omega h}
  +\frac h2(c_\omega\kappa+.766P H_*)
  +\frac{\eta^2b^2L}{h(2-1.25P)}+\eta b\mu\sqrt{Lr_J}.
\]
Indeed the two Young bounds contribute $\omega hz/2$ and
$-\omega hz/2$. We call this the cancellation bound below.

\subsection{Entering the three rows}\label{cp-entry}

Write $M=\E A$, $S=\E\nu\nu^\top$, $Z=\E A^2$,
$F=M+bS=\E Y\nu^\top$, $\Sigma=\E YY^\top=I-S+bF$.
Gaussian integration by parts with $\mathscr D Y=b\nu-Y$ and
$\mathscr D\nu=-q\nu$ gives these moments and
$Z=\E q\nu\nu^\top$, $\E qY\nu^\top=M$.

\begin{lemma}[Inverse comparison]\label{cp-inverse}
If $M\succeq gbI$ for $g>0$, then $Z\preceq cM$ for
$c=a+\sqrt{T/g}$. Whenever $Z\preceq cM$ and $bc<1$,
\[
 S\preceq cF,\qquad M\succeq b[2+(1-Q)/(1-bc)]^{-1}I,\qquad
 L\le T/(1-bc).
\]
If also $\operatorname{Sym}(SM^{-1})\succeq m_0 I$ for $m_0\ge0$, the last estimate
strengthens to
\begin{equation}\label{cp-paid}
 b^2T/(1-bc)\ge\Lambda+(1-B)^2(1+bm_0)^2\tr\mathcal R,\qquad
 \mathcal R=Z-S+bSF^{-1}S\succeq0 .
\end{equation}
\end{lemma}
\begin{proof}
By the Schur complement on $A^{1/2},A^{3/2}$,
$\tr (Z-aM)M^{-1}(Z-aM)\le bT$. In an eigenbasis of
$M^{-1/2}ZM^{-1/2}$ every squared deviation from $a$ has
weight at least $gb$. As in S98zze~\S1, for any odd vector field $f$
and $P_f=\E f\nu^\top$ we have
\begin{equation}\label{cp-odd}
 \E(|\nabla f|^2-|f|^2)+b\tr P_fF^{-1}P_f^\top\ge0 .
\end{equation}
Indeed apply ordinary stability componentwise to
$(f-P_f F^{-1}Y)\nu^\top$, then expand using the position drift.
Taking scalar projections of $\nu$ gives $\mathcal R\succeq0$.
Evaluate on generalized eigenvectors of $S$ against $F$ to get
$S\preceq cF$, then use \eqref{r27} to bound $M$.

For $\mathcal K(D)=[M(M-bD)^{-1}M-M]/b$ one has
$\mathcal K(Z-\mathcal R)=S$ since $M-b(Z-\mathcal R)=MF^{-1}M$.
The inverse tangent formula and scalar division give
\[
 \mathcal K(Z)-S\succeq FM^{-1}\mathcal R M^{-1}F,\qquad
 b\tr (Z-aM)(M-bZ)^{-1}(Z-aM)
 =\Lambda+(1-B)^2\tr(\mathcal K(Z)-S).
\]
The inverse difference has positive quadratic remainder. The trace
identity uses $\tr M=(1-B)/a$ and $\tr Z=1-B-\Lambda$.
Its left side is at most $b^2T/(1-bc)$. Finally
$FM^{-1}=I+bSM^{-1}$ and the symmetric-part floor give
\eqref{cp-paid}, with the factor order of R193a and R300.
\end{proof}

\begin{lemma}\label{cp-data}
For the three rows of Lemma~\ref{cp-strips}, let $Y_+,A_+,B_+,V,\mu_+$
bound $y,a,B,V_A,\mu$ from above and $m_-$ bound $m$ from below.
With $L\le\ell T$ and $\lambda>\sqrt\ell$, we may take
\begin{equation}\label{cp-inputs}
\begin{array}{c|rrrrrrrr}
 k&Y_+& A_+ &B_+&V&\mu_+&m_-&\ell&\lambda\\\hline
 16&.643&.162&.0405&.2661&.420&.940&.89&.944\\
 15&.602&.156&.0405&.1875&.390&.950&1.28&1.132\\
 13,14&.566&.152&.0405&.1191&.380&.950&1.26&1.123
\end{array}
\end{equation}
\end{lemma}
\begin{proof}
First, in the measure of Lemma~\ref{lem:debit} the mean of $t$
is below $.92$. Indeed, use the joint law proportional to
$t(1+at)^{-2}e^{-\Psi(z)}$ on $0<t<z$ and put $p_0(z)=az/(1+az)$.
The conditional mean is at most $2z/3$ by decreasing tilt.
Dilation of both variables, or integration by parts, gives
$\E z^j[z\Psi'(z)+2p_0(t)]=(3+j)\E z^j$ for $j=0,2$ under this law.
As $z\Psi'(z)\ge(2-p_0(z))z^2$, we get $\E z^4\le5\E z^2$, then
$\E z^2\le3/(2-p_0(\sqrt5))$ by Jensen under the $z^2$ weight.
Since $a<.283$, this proves $\omega<.92$. The starting bound for
the iteration now follows from Lemma~\ref{lem:debit}. Indeed,
$b^2L=\Lambda<(b+\omega)(x-a)$ and $b/2\le a<x<b$, so
$L<(1+.92/b)(1-y)\le(1+.92/b_0)/2$.
We use this upper endpoint in all three rows.

The trace of \eqref{r27} gives $(n+1)B\le2+b^2L$, hence
$V_A\le(2y-1)(1-B)-b^2(1-y)L.$
If $L\le L_+$ let $Y(l)=(2/b_0^2+l)/50$. Then
\begin{equation}\label{cp-trace-ceiling}
\begin{aligned}
 y&\le Y(L_+),& a&\le b_0Y(L_+),& B&\le(2+P^2L_+)/50,\\
 V_A&\le\max_{l=0,L_+}\{1-49b_0^2Y(l)+48b_0^2Y(l)^2\}.
\end{aligned}
\end{equation}
For $a$ use monotonicity of $2/b+bL_+$. For $V_A$ the preceding
bound increases with $y$ and decreases with $b$ on this range.
After substitution the quadratic is convex in $l$.

Iterate as in S98zzs~(S.3).
Put $v=.4$, $\omega=3.2$, $C=2.10/(4\omega v)$,
$H=.766P/(4\omega v)$. At current upper bounds $B_+,\mu_+,V$, set
\[
 J_+=H+B_++\frac{2\omega vP^2}{2-1.25P}
 +\frac{(H+P\mu_++CB_+)^2}{4C(1-B_+/2)}-\frac{Cb_0^2}{4}.
\]
The cancellation bound with $h=1/(2\omega v)$ and $\eta=1$,
followed by \eqref{cp-retained}, gives $(1-C)T\le vV+J_+L$:
retain $-CBL/2$ and complete the square in $\sqrt{r_J}$.

Start with $\mu_+=1$, $g=0$ and the ceiling $L_+$ above. At each
step compute \eqref{cp-trace-ceiling} and $Q_-=1-B_+-P^2L_+$, then
\[
\begin{aligned}
 g&\leftarrow\max\{g,Q_-/(3-Q_-)\},&
 T_+&=(vV+J_+L_+)/(1-C),& c&=A_++\sqrt{T_+/g},\\
 g&\leftarrow\max\{g,[2+(1-Q_-)/(1-Pc)]^{-1}\},&
 L_+&\leftarrow\min\{L_+,T_+/(1-Pc)\}.
\end{aligned}
\]
Also decrease $\mu_+$ to $[P(T_++Y(L_+))+4/27]/Q_-$ if smaller,
using the old $L_+$. This follows from $s^2\le s^3+4/27$ and
$\E(q\theta)\le b(T+y)$. These are \eqref{r27} and
Lemma~\ref{cp-inverse}. The function \texttt{bootstrap} checks
$J_+>0$, $Pc<1$ and the intermediate signs. Forty steps with outward
rounding to $10^{-7}$ give
\[
\begin{array}{c|rrrrrr}
 k&L<&T<&\mu<&c<&g>&Q>\\\hline
 16&.415&.313&.420&.970&.478&.932\\
 15&.279&.219&.386&.829&.481&.940\\
 13,14&.186&.149&.371&.706&.483&.944
\end{array}
\]
This is finite induction, not a convergence argument. The last two
rows give \eqref{cp-inputs} using \eqref{cp-trace-ceiling} and
$m^2\ge Q-P^2(\sqrt L+\sqrt{T/(1-B)})^2/2$.
For the first row the same calculation gives
\begin{equation}\label{cp-pre}
 y<.645,\quad a<.162,\quad B<.041,\quad
 da^2<1.30,\quad L\le1.33T .
\end{equation}
Here $da^2\le2y(1-B)+BL$. Lemma~\ref{cp-ratio}, using only
these preliminary bounds, improves this to $L\le.89(.313)$.
Equation~\eqref{cp-trace-ceiling} then finishes \eqref{cp-inputs}.
\end{proof}

\subsection{The extra normal test at ranks 16 and 17}

\begin{lemma}\label{cp-direction}
Under the preliminary bounds for $k=16$ just obtained,
$Z\preceq .73M$ and $S\preceq.73F$.
\end{lemma}
\begin{proof}
The Gram inequality
$\Sigma-FS^{-1}F=I-(2+b)M-(S-M)S^{-1}(S-M)\succeq0$
gives $M\preceq U I$ with $U=.445$. The Schur estimate in
Lemma~\ref{cp-inverse} implies
$\|Z\|_{\op}\le aU+\sqrt{U bT}<.261$.
Put $W=A/s+\chi\nu\nu^\top$ and $\bar W=\E(sW)/m$.
In ambient derivatives the tangent, mixed and normal blocks give
$q|\nabla W|^2=K+2|A^2-\theta A|^2+q|\nabla\chi|^2 .$
For any unit $e$ the function $(W-\bar W)e$ has norm at most one
since both matrices lie between $0$ and $I$. Apply
\eqref{cp-ground} to its entries, using $\omega=2$ in
Lemma~\ref{cp-angular}. With $x_0=\sqrt{r_J}$, we obtain
\[
 \E q|(W-\bar W)e|^2/b^2\le
 N=\frac{2.611(.313-.959x_0^2)+P(.415+.645 x_0)}{1.6825},
 \quad \Var(s)/b^2\le v_0=(.645+x_0)^2/2.
\]

Suppose $Ze=c_*Me$, $c_*\ge c=.73$. Write $t=e^\top Ze$,
$r=|Me|^2/t$. The $M^{1/2}e$ direction has weight $c_*r$ in the spectral estimate
of Lemma~\ref{cp-inverse}, so $r\le P(.313)/[c(c-.162)^2]<.338$.
Completing the tangent square gives
\[
 t\le b^2 N+\frac{|\E(sA)e|^2}{Q-\|Z\|_{\op}} ,
\]
since the quadratic in $\bar W e$ in
$\E|Ae-s\Pi\bar W e|^2$ has matrix $QI-Z$.
By Cauchy,
$|\E(sA)e|/\sqrt t\le m\sqrt r+\sqrt{\Var(s)(1-r)}$.
Use weights $.8,.2$ to square this bound. The chord
$M^2\preceq(U+gb)M-UgbI$, $g=.478$, bounds $b^2/t$.
Consequently, as in S98zzj~(J.1),
\[
 1\le\frac{PN}{gU}\left(\frac{U+gP}c-r\right)
 +\frac{(.932-P^2v_0)r/.8+P^2v_0(1-r)/.2}{.932-.261}.
\]
The second ratio increases with variance for $r<.8$ and decreases
with $Q$. At $r=0,.338$, \texttt{rank16} bounds the concave quadratic
in $x_0$ by $.96$. Affinity excludes intermediate $r$.
Lemma~\ref{cp-inverse} transfers the bound to $S$.
\end{proof}

\begin{lemma}[Tail in the normal test]\label{cp-tail}
Put $\epsilon=a^2$, $t=\epsilon|Y|^2$, $X=a(Y-u\nu)$,
$l=p-1$ and $J=2.89$. Then
\[
 \E|X|^2\le5T,\qquad
 \E(t-J)_+^i\le c_i\epsilon\E|X|^2,\quad
 (c_1,c_2,c_3)=(.00008,.000016,.000005).
\]
\end{lemma}
\begin{proof}
As above, use $|W-\bar W|^2\le4$ by positivity and $|W|^2\le2$.
Thus
$\E q|W-\bar W|^2/b^2\le (2.611\kappa+4P H_*)/1.6825 .$
The triangle inequality gives
$\sqrt{\Var(sW)}\le\sqrt{\E q|W-\bar W|^2}+\sqrt{2\Var(s)}$,
hence $\Var(sW)\le20b^2T$ by \eqref{cp-pre} and
Lemma~\ref{cp-radial}. In an eigenbasis $e_i$ of $\E(sW)$, weight each principal curvature
by the squared projection of $e_i$ and average. This spectral measure
has mass $\E\Pi_{ii}$ and mean $m_i=M_{ii}/\E\Pi_{ii}\ge gb$,
$g=.478$. Its total within-axis variance satisfies
$V_*\le\E|A-\Pi\E(sW)|^2\le\Var(sW)$.
The tangent remainder of $r(r-a)^2$ at $m_i$ is
$(r-m_i)^2(r+2m_i-2a)$. Summing gives
$T\ge gV_A-(2y-g)V_*$ (S98zzq~\S1).
Now $\E|X|^2=da^2+B-\E p^2\le V_A+\Lambda\le5T$.

For the tails (R242~\S1), take $\epsilon_0=1.30/(48-.646)>\epsilon$,
$\lambda=.975/(2\epsilon_0)$, $c=24/\lambda$, $H=1.69$.
Then $|\nabla t|^2=4\epsilon |X|^2$ and
$\mathscr D t/2=da^2+Bp-t\le-.975(t-c)$,
using $Bp\le.025t+.646\epsilon$. For $h(t)=(t-J)_+^i$ set
\[
 f(t)=\frac{e^{\lambda t}}{2\epsilon_0t^{24}}
       \int_t^\infty e^{-\lambda v}v^{23}h(v)\,\diff v\qquad(t\ge H).
\]
This upper-tail average of $h(v)/[.975(v-c)]$, with weights
$e^{-\lambda v}v^{23}(v-c)$, is nondecreasing and solves
$.975(t-c)f-2\epsilon_0tf'=h$. Extend it below $H$ by
$f(H)(t-c)_+/(H-c)$. Integrating the drift against $f$, with
$|\nabla t|^2\le4\epsilon_0t$ above $H$ and its actual value below,
gives $\E h\le2f(H)\epsilon\E|X|^2/(H-c)$.
The function \texttt{rank16} expands $v^{23}$ at $J$ and bounds
$e^{-\lambda(J-H)}$ by the reciprocal degree-50 exponential sum,
yielding $c_1,c_2,c_3$.
\end{proof}

\begin{lemma}\label{cp-ratio}
At $k=16$ the preliminary bounds imply $L\le.89T$.
\end{lemma}
\begin{proof}
Assume $L\ge.89T>0$. Lemma~\ref{cp-inverse} settles $T=0$.
Write $C=SF^{-1}$, $C_0=C-aI$, $\tau=.73P$.
The odd test R244~(244.2) and correlation R266~(266.1)--(266.3)
will give $\tr\mathcal R>.40\Lambda$.

First, with $m_0=.47b$, the required Euclidean bounds are
\[
 \operatorname{Sym}(SM^{-1})\succeq m_0 I,\qquad
 m_0 I\preceq\operatorname{Sym}C\preceq.86I.
\]
Indeed for $H=M,F$ put $D=H^{-1/2}SH^{-1/2}$ and $J'=H^{-1}$.
The position-normal Gram inequality and $M\succeq m_0 I$ give
$L'\preceq J'\preceq U'$ with
\[
 (L',U')=(D+D^{-1}+bI,I/m_0)
 \quad\text{or}\quad(D+D^{-1}-bI,(I-bD)/m_0)
\]
respectively. For $W=W(D)$ symmetric and $r>0$,
$4r\operatorname{Sym}(WJ')\succeq L'(W+rI)^2-U'(W-rI)^2$
by expanding the two squares in $J'-L'$. Use $W=D-m_0I$, $r=4m_0$.
After clearing positive factors, $(z-1)^2(9-z)$ bounds its sign,
where $z\in\operatorname{spec}(D/m_0)$ and
$z\le.73/[(1-\tau)m_0]<9$. For the upper bound use $H=F$,
$W=.86I-D$, $r=.17$. The ratio $L'/U'$ increases with $b$.
At $b=.25$ the quartic has positive Bernstein coefficients on
$[0,.32]$ and $[.32,.73]$. Congruence proves the claims
(\archivefile{src/R245-HERMITIAN-SQUARE.md}{\nolinkurl{R245-HERMITIAN-SQUARE.md}}, \S\S1--3).

Suppose now $D_0=1+\tr\mathcal R/\Lambda\le1.40$. Then
\[
 b\tr C_0FC_0^\top=\Lambda D_0,\qquad
 \Lambda=\E h+B\E(l^2/p),\qquad h=|\nabla\log p|^2.
\]
The second identity integrates $\mathscr D\log p=1-q-B/p-h$.
Set $\mu_0=.388$, $\zeta=.37$, $\eta=1/2$ and
\[
 f=-l[(1+\zeta l)\nu+\eta X],\qquad
 \nu+\mu_0 f=w\nu+\xi X,\quad
 w=1-\mu_0 l(1+\zeta l),\quad \xi=-\mu_0\eta l .
\]
Testing \eqref{cp-odd} with this odd field gives
\begin{align}
 \tr\mathcal R\ge{}&
 \E[(\mathcal H-1)h]+B\E\frac{(p-w)^2-l^2}{p}
 -2\mu_0 b\E f^\top C_0\nu-\mu_0^2 b\tr P_f F^{-1}P_f^\top,
 \label{cp-odd-tilt}\\
 \mathcal H={}&(w-pw')^2-2p^2(w'-\xi)^2-p^2(t-p^2)(\xi')^2 .\notag
\end{align}
To check the expansion, write the field as $v\nu+a\xi Y$,
$v=w-p\xi$. The first two terms of \eqref{cp-odd} become the mean of
$|\nabla v|^2+(q-1)v^2+t|\nabla\xi|^2-Bp\xi^2
+2\nabla(pv)\cdot\nabla\xi-2Bv\xi$.
Replace $(q-1)v^2$ by the log drift and expand the last term of
\eqref{cp-odd}, using $\mu_0f\cdot\nu=w-1$.

Set $v_0=2\E l^2/\Lambda\le1$ and $A_0=1+\mu_0(1-\zeta)$.
At $t=J$ the polynomial $(\mathcal H-A_0^2)/p^2$ is a quadratic
with positive leading coefficient and negative discriminant.
Also $(p-w)^2=(A_0+\mu_0\zeta p)^2 l^2$.
Projection onto the normal coordinates and $S\preceq.73F$ bound
the pure regression by $\mu_0^2\tau\E|f|^2$. For $t\le J$,
square completion bounds $|f|^2$ by
\[
 l^2\left[(1-\zeta)^2+\eta^2J+
 \frac{\zeta^2(1-\zeta)^2}{\eta^2-\zeta^2}\right].
\]
Denote half the bracket times $\mu_0^2\tau$ by $P_0$.
Above $J$ the additional term in $|f|^2$ is at most
$\eta^2t(t-J)_+$. As $h\le |X|^2/\epsilon$ by convexity,
$p^2|X|^2\le t^2/4$ and $\E |X|^2/\Lambda<90$,
the total tail loss divided by $\Lambda$ is at most
$90\mu_0^2\eta^2[(J^2c_1+2Jc_2+c_3)/4+\tau P^2(Jc_1+c_2)]<.0007.$

For the mixed term put $g_0=\nu^\top C_0\nu$,
$g=g_0-\E g_0$, $G=bg$, $H=abY^\top C_0\nu$, $W=(G+H)/2$,
$T_0=1-p$. These fields $G,H,W,T_0$ are centered. Expanding $f$ gives
\[
 b\E f^\top C_0\nu/\Lambda=e+(\eta-\zeta)b\E l^2g_0/\Lambda,\qquad
 e=\E T_0W/\Lambda .
\]
Using $g_0\le.86-a$, \eqref{cp-odd-tilt} implies
$\frac{\tr\mathcal R}{\Lambda} \ge A_0^2-1-.0007-(2\mu_0 e+.027v_0),$
since $P_0+\mu_0(\eta-\zeta)P(.86-.125)-A_0\mu_0\zeta/32<.027$.
With $d_W=\mathcal J(T_0,W)/\Lambda$, $q_W=\mathcal J(W,W)/\Lambda$,
Cauchy in $\mathcal Q$ and $2\E$ gives for $m_1=.027$
\begin{equation}\label{cp-reflection}
 2\mu_0 e+m_1 v_0\le
 \tfrac12[\mu_0 d_W+m_1+
 \sqrt{\mu_0^2 q_W+2\mu_0m_1 d_W+m_1^2}].
\end{equation}
Indeed add $\mathcal J$ and $2\E-\mathcal Q$ on $T_0,\mu_0W+m_1T_0$,
using $\mathcal J(T_0,T_0)=\Lambda$.

To prove $d_W<.161$, $q_W<.168$, write
\[
 \begin{aligned}
 \Gamma&=b^2\E|C_0\nu|^2/\Lambda,& X_1&=b^2\E g^2/\Lambda,\\
 Y_1&=b^2\tr C_0ZC_0^\top/\Lambda,& Z_0&=b^2\E qg_0^2/\Lambda,\\
 V_1&=b^2\E|C_0^\top Y|^2/\Lambda,& d_g&=-b\E qg/\Lambda .
 \end{aligned}
\]
Then $0\le X_1\le\Gamma\le\tau D_0$, $Y_1\le\tau(D_0-\Gamma)$,
$V_1\le1.018(D_0-\Gamma)/.47$ by the two operator bounds and
$\Sigma\preceq[1+b^2/(4(1-b^2))]I$, the latter by $S\succeq M^2$
from the Gram inequality. Since $\E g_0=\Lambda D_0/b$, substitution
of $Z=S-bCS+\mathcal R$ gives
\[
 d_g=\Gamma+B(D_0-1)-\Lambda D_0-b\tr(C\mathcal R)/\Lambda
 \le .18542(1.40)+(.041-.47/16)(.40)<.26424 .
\]
For centered $\psi$, $\mathcal J(T_0,\psi)=-\E q\psi$.
Thus $2d_W=d_g+BD_0<.26424+.041(1.40)=.32164$.

Set $c_0=\E g_0$, $v_g=\E qg^2$,
$U=\E|\nabla g|^2-v_g$, $Y'=Y_1\Lambda/b^2$.
The zero weighted divergence of $A(C_0-C_0^\top)\nu$ gives
$\E|\nabla g|^2\le4\E|AC_0\nu|^2$, also with $C_0^\top$.
Using $A^2\preceq q\Pi$ gives
$U+v_g\le4Y'-4v_g-8c_0\E qg-4c_0^2Q .$
Also $\mathscr Dg=2(C_0:A^2-qg_0)$ and
$|C_0:A^2|\le\sqrt q|\Pi C_0 A|$ give
$U\le2v_g+2c_0\E qg+Y'-(U+v_g)/4$.
Multiply the two inequalities by 7 and 20 and add, as in
S98zzf~(F.1). This gives $b^2 U/\Lambda\le1.5Y_1$ and
$b^2\E|\nabla g|^2/\Lambda\le1.5Y_1+Z_0$, using
$2.5d_g\le1.875D_0 Q$.

For $h_0=Y^\top C_0\nu$, the affine drift and the divergence
of $\Pi C_0\nu$ give, on centered $\psi$,
$\mathcal J(\psi,h_0)=2\E\nabla\psi\cdot\Pi C_0\nu+b\E\psi g .$
Indeed $(\mathscr D+1+q)h_0=2A:C_0+bg_0$ and
$\operatorname{div}_\gamma(\Pi C_0\nu)=A:C_0+bg_0-h_0$.
Since $\nabla h_0=\Pi C_0\nu+A C_0^\top Y$, Cauchy yields
\[
\begin{aligned}
 \mathcal J(G,G)/\Lambda&\le1.5Y_1+X_1,\\
 \mathcal J(G,H)/\Lambda&\le BX_1+2a\sqrt{(1.5Y_1+Z_0)(\Gamma-X_1)},\\
 \mathcal J(H,H)/\Lambda&\le a^2[2(\Gamma-X_1)+\sqrt{V_1(4Y_1-4Z_0+b^2 X_1)}].
\end{aligned}
\]
In the last line pair $C_0^\top Y$ with $2AC_0\nu+bg\nu$.
Combining the radicals by Cauchy eliminates $Z_0$ and gives
\[
\begin{aligned}
 q_W&\le (1.5Y_1+X_1)/4+BX_1/2+a^2(\Gamma-X_1)/2+\sqrt{U_1U_2},\\
 U_1&=a^2(\Gamma-X_1)+a^4V_1/4,\qquad U_2=2.5Y_1+b^2X_1/4.
\end{aligned}
\]
Replace the root by $(U_1/.051+.051U_2)/2$. The resulting bound
increases with $D_0$ and is affine in $(\Gamma,X_1)$. At $D_0=1.40$
its vertices $(0,0),(\tau D_0,0),(\tau D_0,\tau D_0)$ give
$q_W<.168$. With $d_W<.16082$, \eqref{cp-reflection} is below $.13042$,
forcing $\tr\mathcal R/\Lambda>.40$. The function \texttt{rank16}
certifies all these scalar tests.
Finally \eqref{cp-paid} gives
$L/T<[(1-\tau)(1+.40(1-.041)^2(1+.47/16)^2)]^{-1}<.89$.
\end{proof}

\subsection{Two bounds on the exterior integral}\label{cp-kernel}

Put $p_c(t)=t/(1+ct)$ and
\[
 I_c(t)=\int_0^t p_c(r)\,\diff r,\qquad
 g_c(q)=\int_0^\infty e^{-bt-t^2/2-qI_c(t)}\,\diff t,\qquad
 F_c(q)=\partial_c g_c(q),\qquad D(c)=g_c(1-bc).
\]
Primes on $g_c,F_c$ denote derivatives in $q$. All differentiations
below admit Gaussian bounds times polynomials. Set $f_1=F_a(1)$,
$\sigma=F_a'(1)/f_1$, $\delta=x/b-y$, $h=\E(s-1)^2(s+1)/b^2$.

\begin{lemma}\label{cp-exterior}
In the rows of \eqref{cp-inputs}, $0\le\sigma\le.275$,
$\delta_0<\delta<1/2$, $f_1>f_*$ and
\begin{align}
 \delta[(1-b^2)f_1+b(\beta-\rho\delta)]
 &\le [D(x)-D(a)]/b \label{cp-lower-kernel}\\
 &\le f_1\Psi_\sigma+b(.1738 L+.1325 h)-.046B^2/b.\label{cp-upper-kernel}
\end{align}
Here the constants are
\[
 \begin{array}{c|rrrr}
 k&\delta_0&f_*&\beta&\rho\\\hline
 16&.322&.102&.166&.094\\
 15&.361&.101&.165&.095\\
 13,14&.392&.098&.161&.097
 \end{array}
\]
\end{lemma}
\begin{proof}
The linear term in \eqref{cp-upper-kernel} changes sign, so it must
be retained. The function \texttt{kernel} certifies the bounds below
with the degree-eleven lower exponential polynomial at negative
arguments and $1.77245385<\sqrt\pi<1.77245386$.

\emph{The lower bound.}
Write $A_t=\int_0^t p_c^2$, $B_t=\int_0^t p_c^3$.
Jensen gives
\[
 I_c\ge\frac{t^2}{2(1+2ct/3)},\qquad
 t^2/2-I_c\ge\frac{ct^3}{3(1+.75ct)},\qquad
 A_t\ge\frac{t^3}{3(1+.75ct)^2}.
\]
Integrate the first bound against $e^{-bt-t^2/2-(1-bc)I_c}$ and
apply logarithmic Jensen relative to $t^2e^{-t^2}/2$, using the
second bound with $t^5e^{-t^2}$ weights. The normalized moments
$2/\sqrt\pi,3/2,4/\sqrt\pi,15/4$ give
\[
 -g_c'(1-bc)\ge
 \frac{\sqrt\pi}{8(1+2c(1.129)/3)}
 \exp\left[-1.129P+.75b_0c+
       \frac{(1-Pc)c(2.256)}{3(1+.75c(3.75)/2.256)}\right]>\beta .
\]
Check the sign on 128 equal intervals of $[b_0/2,P]$ by adverse
endpoints. The same argument with $t^3e^{-t^2}$ gives
\[
 f_1\ge\frac{\exp[-1.33P+3.323A_+/(3(1+.75 A_+\cdot6/3.323))]}
                  {6(1+.75 A_+\cdot1.33)^2}>f_* .
\]
Here the bound decreases with $a$, so $a$ has been replaced by $A_+$.

For $b/2\le c\le b$ put $w=\sqrt{2I_c}$, $J=\diff t/\diff w=w/t+cw$.
Comparison in this differential equation gives $t\ge w+cw^2/3$
and $J\le e^{2cw/3}$. Thus
$Je^{-bt-t^2/2}\le e^{-.675w^2}$, since
$2\sqrt{(b-2c/3)c/3}+bc/3>.175$ at both endpoints and hence between.
Also $B_t\le w^4/4$ by $p_c\le w$.
For the multiplier $A_t^2-2B_t$ of $\partial_{cc}g_c(1)$,
Jensen under $t^6e^{-t^2}$ and the preceding Gaussian bound give
(S98zza~(A.6))
\[
 \partial_{cc}g_c(1)\ge
 \frac{15\sqrt\pi}{144}\frac{e^{-1.806P}}{(1+.75\cdot1.806P)^4}
 -\frac{3\sqrt\pi}{16(1.175)^{5/2}}>-2\rho .
\]
Integrate $D'(c)=F_c(1-bc)-bg_c'(1-bc)$ from $a$ to $x$, using
$F_c(1-bc)\ge(1-b^2)F_c(1)$, to obtain \eqref{cp-lower-kernel}.
The $\delta$ bounds follow from Lemma~\ref{cp-strips}.

\emph{The two tangents.}
The exterior formula and Jensen for the concave function $-I_c$
with weights $\kappa_i^2/q$ give $D(x)\le\E g_\theta(q)$.
For $q\le9$, $g_c(q)$ is concave in $c$ (RANK-R156, \S1):
integration by parts gives
$(1+q)\int A_t^2e^{-V}\le\int (A_t^2/p_c)'_t e^{-V}$
for $V=bt+t^2/2+qI_c$. In
$[(20/9)B_t-(A_t^2/p_c)'_t]/p_c^4$ the coefficient of $(cp_c)^j$ is
\[
 \frac{2(j+1)(j-6)}{9(j+3)(j+4)}
 +\sum_{i=0}^j\frac{4}{(i+2)(i+3)(j-i+2)(j-i+3)} .
\]
The first two vanish and the others are positive by checking
$j=2,\ldots,5$. This proves the sign since $20q\le18(1+q)$.
For $s>3$, the tangent error at $a$ is at most
$.018(s-1)^2(s+1)$. Indeed
$g_\theta(q)\le g_s(q)\le2/s-b/s^2$ by integrating
$(1+st)e^{-(b+s)t}$, while
$g_a(q)\ge g_0(q)\ge1.188/s-b/s^2$ by $e^{-bt}\ge1-bt$.
Also $F_a(q)\le2q/[3(1+q)^2]$ from $A_t\le w^3/3$.
Use $.812/3+.164(2/27)<.288$.

For the second tangent write, as in S98zy~\S1,
\[
 F_a(q)=q\int_0^\infty u e^{-(1+q)u}W(u)\,\diff u,\qquad
 W=e^{-bt-t^2/2+u} A_t/(p_a u),\qquad u=I_a(t).
\]
The ratio $A_t/(p_au)$ is the mean of $z$ under
$z/(1-vz)^2$ weights on $[0,1]$, $v=ap_a(t)$. Its $v$-derivative
is the covariance with $2z/(1-vz)$, between $0$ and
$2(1-\E z)/(1-v)$. Since $\E z\ge2/3$, its logarithmic
$t$-derivative is at most $a/(1+at)$. Hence $W$ decreases and
$0\le\gamma=-u W'/W\le b(\sqrt{u/2}+au)+a(\sqrt2 u^{3/2}+au^2),$
using $\sqrt{2u}\le t\le\sqrt{2u}+au$.
For expectation $E_j$ under weights $u^je^{-(1+q)u}W(u)$,
integration by parts gives $(1+q)E_j u=j+1-E_j\gamma$.
Increasing moments are at most the corresponding gamma moments
without $W$. At $(a,b)=(.164,.283)$ these give upper bounds
$.55,.37$ for $E_1\gamma$ at $q=1,q\ge2$, respectively.
Thus $\sigma=E_1\gamma/2$ at $q=1$ is in $[0,.275]$.
Furthermore $F_a''$ has the sign of $qE_2 u-2$ and $F_a'$
that of $1-qE_1u$. Hence $F_a$ is concave until 2 and decreasing
thereafter. Its tangent at 1 is a global upper bound.

\emph{Combining the tangents.}
Apply the second tangent only to $\theta F_a(q)$, whose multiplier
is nonnegative. For $g_a-aF_a$, refine R187~\S\S2--3
(\archivefile{replays/angular/original/R187.md}{\nolinkurl{replays/angular/original/R187.md}}) as follows.
Put $w=\sqrt{2I_a(t)}$, $r=aw$, $T_0=t/w$, $J=1/T_0+r$.
Differentiation at fixed $w$ represents $g_a-aF_a$ as a Laplace
transform with factor $e^{-qw^2/2}$ and density
$e^{-bt-t^2/2}J[T_0^{-2}+w(b+t)(J-T_0)] .$
Indeed $rT_0'=J-T_0\ge0$ by the increasing solution $t/w$
(or $2I_a\ge t^2/(1+at)$), and $J-rJ'=J/T_0^2$.
This density is at most $e^{-.204w-w^2/2}$. To see this remove
$e^{-bw-w^2/2}$ and bound the remaining factor by
\[
 e^{-X}(Y_0+K_0 X),\qquad X=(T_0-1)w[b+(T_0+1)w/2],
 \quad Y_0=J/T_0^2,\quad K_0=\frac{2T_0J(J-T_0)}{T_0^2-1}.
\]
The differential equation gives $T_0\ge1+r/3+r^2/(36+6r)$
by substitution, with residual $2r^3/[(r+6)^2(r^2+6r+12)]$.
Both $Y_0,K_0$ decrease with $T_0$ at fixed $r$ when $J\ge T_0>1$.
Substitution and clearing denominators give $Y_0\le1$ and
$K_0\le1+1.05r$ through $.58$, $K_0\le1+2r$ everywhere.
For $r\le.58$, maximizing in $X$ bounds the log by
$(1.05r)^2/[2(1+1.05r)]\le.046w$ using
$(1+z)\log(1+z)-z\le z^2/2$. Above $.58$,
$X\ge rw(.25+w)/3>4r$, and $1+X+X^2/2$ suffices.

The $q$-tangent remainder of $e^{-qw^2/2}$ is nonnegative.
Use the degree-four upper Taylor polynomial of $e^{-.204w}$.
With $v=\sqrt{1+q}$ and $c=.204$ the integrated majorant is
$\sqrt{\pi/2}\,(v^{-1}+c^2v^{-3}/2+c^4v^{-5}/8) -cv^{-2}-c^3v^{-4}/3 .$
Its tangent remainder at 1 divided by $(s-1)^2(s+1)$ is below
$.1325$, and below $.1145$ for $s\ge3$, absorbing the preceding tail.
For explicit verification, the remainder of $v^{-j}$ divided by
$(q-1)^2$ equals
\[
 \frac{\sum_{i=0}^j \phi_i R^{j-i}v^i}{2R^{j+2}v^j(R+v)^2},
 \qquad R=\sqrt2,\quad
 \phi_i=2(i+1)\ (i<j),\quad\phi_j=j .
\]
Keep even $j$ exact and decrease $R$ to $1.4142$ for odd $j$.
With $v=(1+u^2)/(1-u^2)$, $s=2u/(1-u^2)$, the cleared differences
have positive Bernstein coefficients on the intervals cut at
$0,.25,.5,.72,1$, using the smaller bound on the last interval.

Finally $-g_a'(1)\le-g_0'(1)<.1738$ by $F_c'(1)\ge0$ for
$0\le c\le a$ and integration of the degree-six exponential bound
at $b=.22$. Also, using $M=8/(3\sqrt\pi)$ and Jensen with
$t^4e^{-t^2}$ as in R187~\S1,
\[
 \tfrac12 g_a''(1)\ge\frac{3\sqrt\pi}{64}
 \frac{\exp[-bM+aM^3/(3(1+.75aM))]}{(1+2aM/3)^2}>.046 .
\]
Since $g_a''$ decreases, retain this quadratic term when bounding
$D(a)=g_a(1-B)$ below. The linear term from $g_a$ then costs
at most $.1738\Lambda$. This proves \eqref{cp-upper-kernel}.
\end{proof}

\subsection{The three quadratic contradictions}\label{cp-contradictions}

\begin{proof}[Proof of Proposition~\ref{cp-proposition}]
Use the rows of \eqref{cp-inputs}. Take $r=\sqrt{r_J/T}$ for
$T>0$, and $r=0$ for $T=0$, when $L=r_J=0$.
For either angular pair with $\omega=3.2,9$ write
\[
 \begin{aligned}
 H&=\ell+\lambda r,\quad
 K_0=1-(1-B_+/2)r^2+B_+\lambda r-b_0^2\ell/4,\quad
 Z_\omega=c_\omega K_0+.766P H,\\
 A_{\eta,t}^\omega&=\tfrac12t_\omega Z_\omega
  +\frac{\eta^2P^2\ell}{t_\omega(2-1.25P)}
  +\eta P\mu_+\lambda r,\qquad t_\omega=3.2t/\omega .
 \end{aligned}
\]
Then
$\sqrt{V_Az}+\eta b\sqrt{Lj}\le V/(6.4t)+A_{\eta,t}^\omega T .$
Use the cancellation bound with $h=t_\omega$ and
\eqref{cp-retained}. Collect terms before substituting $L\le\ell T$:
only their combined coefficient is positive, since
$.766P>5.59b_0^2/4$.

Use $(\tau,t)=(.43,.43),(.41,.39),(.40,.37)$ in row order.
By \eqref{cp-projection},
$CT\le V$ for $C=6.4\tau(1-B_+\ell-A_{1,\tau}^{3.2})$.
The check below gives $C>0$, so $u_0=CT/V\in[0,1]$.
As in R189~\S2, use the other angular pair separately in
\eqref{cp-diamond-price}. Put
\begin{align*}
 E_0&=\frac{4V}{3(1-B_+)}
       \left[\frac C{6.4t}+u_0A_{1/4,t}^{9}\right]
       -\frac{u_0V(1-B_+\ell)}{3(1-b_0^2/2)},\\
 H_0&=u_0VH+Y_+\left[
       \frac{B_+C+u_0P^2(\ell+(\lambda+r)^2/2)V}{1+m_-}
       +\frac{u_0P^2\ell V}{1.979}\right],\\
 D_0&=\delta_0(1-P^2)C-\sigma u_0V-(1-\sigma)E_0.
\end{align*}
For the negative term use $T-BL\ge(1-B_+\ell)T\ge0$ and
$B\ge b_0^2/2$. Also
$h=H_*+y[1-m+b^2L/(1+t_*)]$, whence $Ch\le H_0$ by
Lemma~\ref{cp-radial}. The last term in \eqref{cp-diamond-price}
saves at least $.012 bL$ after multiplication by $f_1$,
since $f_*b_0/2>.012$. The lower bound
\eqref{cp-lower-kernel} increases with $\delta\le1/2$.
Together the two exterior estimates require
\begin{equation}\label{cp-terminal}
 f_1D_0+[\delta_0b_0(\beta-\rho\delta_0)+.046b_0^3/4]C
           -P(.1618\ell u_0 V+.1325H_0)\le0 .
\end{equation}

At the four corners $(u_0,\sigma)\in\{0,1\}\times\{0,.275\}$,
\texttt{terminal} recovers each quadratic from $r=0,1,-1$ and
completes its square on $\R$. The minima of $C$, $D_0$ and
\eqref{cp-terminal}'s left side at $f_1=f_*$ strictly exceed
\[
 \begin{array}{c|rrr}
 k&C&D_0&\text{left side at } f_*\\\hline
 16&1.068&.0887&.000666\\
 15&.856&.1371&.003421\\
 13,14&.790&.1923&.014781
 \end{array}
\]
Separate affinity gives these signs throughout the rectangle.
Since $D_0>0$, increasing $f_1$ only strengthens the contradiction.
This eliminates every $49\le n\le62$ on the same minimizing factor.
\end{proof}

\subsection{A projection identity for the next two sections}\label{supp-trace}
This calculation is independent of the bound $n\le48$.
In Sections~\ref{lk-section} and~\ref{hk-section} at ranks nine
through fourteen, the same regression error enters two projections.
Keeping both trace terms produces a square whose coefficient must
be checked before the square can be discarded.

Let $Y$ be position and set
\[
 \Sigma=\E YY^\top,\quad N=\E\nu\nu^\top,\quad
 F=\E Y\nu^\top,\quad M=F\Sigma^{-1},\quad
 C=N-F\Sigma^{-1}F,\quad \Delta=N-aF .
\]
Write $\Gamma=b\tr(\Delta F^{-1}\Delta)$, $m_0=\tr C$,
$m_1=\tr(MC)$ and $Q_C=\tr(CF^{-1}C)\ge0$.
Since $\tr\Delta=0$ and $NF^{-1}=M+CF^{-1}$,
\begin{equation}\label{trace-correct}
 \tr(M\Delta)=\Gamma/b+a m_0-m_1-Q_C .
\end{equation}
Indeed $\tr(CF^{-1}N)=\tr(CF^{-1}C)+\tr(C\Sigma^{-1}F)$,
and the last trace equals $m_1$ by transposition. The matrices
need not commute.

In the notation of V238, take $P=au-1$, $H=a^2(|Y|^2-\E |Y|^2)$,
$B=ab$, $H_j=H-(B+j)P$ and
$F_j=Y^\top(M-aI)Y+\frac{2a}{j+B}\nu^\top(\nu-MY).$
The term $-j\tr(M\Delta)$ in (238.1) therefore gains $jQ_C$.
With upper-comparison multiplier $\kappa$ and mixed coefficient
$2\zeta$, the lower residual loses $2\kappa\zeta jQ_C$.

Now put $J=NF^{-1}$ and
$\mathcal R=\E A^2-N+bNF^{-1}N$. The angular expansion includes
the cross term $2\tr((J-aI)\mathcal R)/b$. On each of the rows
in question, $\mathrm{Sym}(J)\succeq gbI$ and
$\mathcal R\succeq\sigma C$ by the numerical-range and odd
estimates of V233 and V236. Hence
$\tr((J-gbI)\mathcal R) \ge \sigma\tr((J-gbI)C)=\sigma(m_1-gb m_0+Q_C).$
This gain uses only the cross term. T231's normal-column estimate
uses the remaining squared residual. If $K$ multiplies the cross term,
the corrected necessary inequality is
\[
 0\ge \mathcal E_{\rm old}
     +\frac{2\sigma}{b}\left(K-\frac{b\kappa\zeta j}{\sigma}\right)Q_C .
\]
Here $\mathcal E_{\rm old}$ is the tested polynomial expression.
The multiplier is $K$, including rows using $K+\chi$ elsewhere.

Except in S99u, the row parameters have the form
\[
 C_0=2t(z+\beta)+(\alpha+1)^2+2z-1,\quad
 \kappa=\frac{c/(2B)+u_{\rm tr}-A_*\tau^2}{C_0},\quad
 \zeta=\frac{\sigma t q_0}{j/a+2a/(j+B)} .
\]
Since $z>1/2$, $j>0$ and $t>0$,
\[
 \frac{b\kappa\zeta j}{\sigma}
 <\frac{q_0(c+2Bu_{\rm tr})}{4(z+\beta)}.
\]
For S99u the same inequality holds with $t=1$,
$C_0=2(z+\beta)$, $A_*\tau^2=u_{\rm tr}=0$.
For the nonzero trace allowances use
$2Bu_{\rm tr}=\eta_{\rm tr}/(2\omega A_*ab)$ at the lower
endpoints of $a,b$. In particular the allowance $.00004$ in R229
and in the first and fourth rows of R236 must be included.

\begin{center}
\small
\begin{tabular}{@{}lc@{}}
\toprule
Rows & Lower bound for $K-b\kappa\zeta j/\sigma$\\
\midrule
S99u, S99w, R236, G286, G287 & $.462$\\
R229, R230, R232, R233 & $1.802$\\
V239, T234 & $1.88$\\
G277 & $.60$\\
\bottomrule
\end{tabular}
\end{center}
Here $g$ denotes the row's numerical lower bound on
$\operatorname{Sym}(J)/b$, in contrast to $3-\E q$ in the trace bound.
The first two lines use 20 and 15 substitutions from
\archivefile{reports/V238-early.md}{\nolinkurl{reports/V238-early.md}} and
\archivefile{reports/V238-middle.md}{\nolinkurl{reports/V238-middle.md}}. The rest use
\archivefile{reports/V238-fourteen.md}{\nolinkurl{reports/V238-fourteen.md}}. The program
\archivefile{release/checks/cap/trace_verify.py}{\nolinkurl{release/checks/cap/trace_verify.py}} reads all 40 parameter
rows, covering 36 dimension pairs with overlapping comparisons.
For V239 and T234, $K>2.01$ and the loss is below $1.52(1.96013)/24.8$.
For G277, $K>.6329$ and the loss is below $.9(.50013)/20$.
Thus $\mathcal E_{\rm old}\le0$ in every row, also when $Q_C=0$,
with unchanged scalar thresholds.

\bookmark[level=0,dest=section.12]{III. The finite list of crossings}
\section{The contacts at ranks nine through thirteen}\label{lk-section}
\running{12.\enspace Ranks nine through thirteen}

Fix a contact with $9\le k\le13$. By Lemma~\ref{lem:contactdata} the
compact factor is smooth, centrally symmetric, convex and even-stable,
with $n=d+1$, $u=y\cdot\nu$, $H=u-b$ and $b>0$. Extra-coordinate
tests require dimension-free minimality. Opposing displacement bounds
exclude most dimensions. Near the smallest dimension we use a radial
or moving-field test, splitting two cases by the excess $D_*$.

\subsection{Dimensions and notation}\label{lk-coverage}

Proposition~\ref{pr-exclusion} gives $b>1/4$. Corollary~\ref{prop:knots}
and Proposition~\ref{cp-proposition} then give the following ranges,
with $r\!:\!s$ denoting an integer interval.
\begin{equation}\label{lk-bands}
 (k,n)=(9,10\!:\!34),\ (10,11\!:\!38),\ (11,12\!:\!42),\
 (12,13\!:\!46),\ (13,14\!:\!48).
\end{equation}

Let $\E$ denote normalized Gaussian surface integration, extend the shape
operator $A$ by zero in the normal direction, and put
\begin{equation}\label{lk-moments}
 a=(\E u)^{-1},\quad D_*=da^2+ab-1,\quad
 \Lambda=1-ab-\E|A|^2,\quad L_{\rm c}=\Lambda/b^2,\quad
 T=b^{-1}\E\tr\bigl(A(A-a\Pi)^2\bigr),
\end{equation}
where $\Pi=I-\nu\nu^\top$.  Nonroundness gives $D_*>0$.
If $\Lambda=0$, centered support stability gives $\E(au-1)^2=0$,
forcing a centered ball. The same holds for zero normal-regression
error by \texttt{T223}.

\begin{proposition}[Five changes of rank]\label{lk-five}
Under the contact hypotheses above and the bound $n\le48$, none of the
$153$ pairs in \eqref{lk-bands} can occur.
\end{proposition}
\begin{proof}
For ranks $9$ through $13$ the columns below sum to $25,28,31,34,35$.
Section~\ref{lk-arithmetic} gives the sources.
\[
\begin{array}{l|rrrrr|r}
 \text{Comparison}&9&10&11&12&13&\text{Total}\\\hline
 \text{Radial (Lemma~\ref{lk-direct})}&1&0&0&0&0&1\\
 \text{Displacement (Lemma~\ref{lk-price})}&21&24&18&22&23&108\\
 \text{Field (Lemma~\ref{lk-moving})}&2&3&3&3&3&14\\
 \text{Residual (Lemma~\ref{lk-joint})}&1&1&9&8&9&28\\
 \text{Field to }D_*=.125\text{, then residual}&0&0&1&1&0&2
\end{array}
\]
\end{proof}

\subsection{One test in dimension ten}\label{lk-ten}
\begin{lemma}\label{lk-direct}
Neither type of contact occurs for $(k,n)=(9,10)$.
\end{lemma}
\begin{proof}
In this proof only, $R=R_{10}(w)$ is the sphere radius at $w=\tau_9$.
It is strictly larger than the comparison radius in \eqref{radiusbracket}. Write
$p=j_{10}(w)$, $h=p/(1-w)$, $\delta=v-w\ge0$ and $P=I(v)=p-h\delta$.
Appendix~\ref{app:digits} and \archivefile{release/checks/low/tie.py}{\nolinkurl{release/checks/low/tie.py}}
give $3.17213<R<3.17214$, $.3349259<b<.3409762$ and
\[
 P\le p<.553099,\qquad P/v\le p/w<.9791,\qquad h>1.2701.
\]
Appendix~\ref{auten} applies \texttt{S098T} and \texttt{B067}
using only the upper bound on $P/v$ for the absolute mixed term at short support, $b\ge.3332$
for long support and $P/(1-v)=h>1.2701$ for curvature. Thus with $r=|y|$,
$F=\E y\nu^\top$, $N=\E\nu\nu^\top$ and $\circ$ denoting trace removal,
\begin{equation}\label{lk-ten-aperture}
 2.27<u\le r<19.3,\quad 3-\E q<2.133,\quad
 \|(F-.76N)^\circ\|_F^2\le .0378\,\E|y-R\nu|^2 .
\end{equation}
The last estimate uses the lower matrix bound \eqref{r27} since its
coefficient in \texttt{B067} is negative.

Let $\E_0$ be uniform angular average, $L=r^{10}e^{-r^2/2}/384$
and $W=F_{10}(r)-w$. Radial projection gives
$\E_0 f=P\E[uf/L]$, so $\E_0 W=\delta$.
For the angular test $\phi$ in \texttt{R143}, completing the square gives
\[
 \E_0(2\phi W-W^2)
 \le\Var_0\phi+2\delta\E_0\phi-\delta^2 .
\]
To control the variance set $\zeta=.76$ and
$f=(1-b\zeta)(W-L/10+Rp/10)-\zeta(r^2L/u-R^2p)/10$.
Since $F_{12}=F_{10}-L/10$, $f-f_\zeta$ is constant.
Apply \eqref{auouter-observable} with $n=10$, $T=F$ and
$\E_\sigma=\E_0$. This gives
$\|\Pi_2 f\|_2^2=(12/20)P^2\|(F-\zeta N)^\circ\|_F^2$ at either mass.

The remaining positive even modes have eigenvalue at least $48$.
Appendix~\ref{auten} splits off $\alpha f$ and uses \texttt{V071}
on $\phi-\alpha f$ with \eqref{lk-ten-aperture} and $P<.553099$.
Only the completed square tests the mean, so \texttt{R143}, \S1 gives
$P\E[\mathcal A/L]\le2\delta\E_0\phi-\delta^2$.
In $P\E[Q/L]$ the terms $L-pu+d_buW$ give $P-p+d_b\delta$.
Divergences integrate to zero and minimizing over curvature vertices
only lowers the integral. Thus
\begin{equation}\label{eq:ten-shift}
 0\le P\E[\min Q/L]\le
 (d_b-h+2\theta\E_0\phi)\delta-\theta\delta^2 .
\end{equation}

The first inequality is the mass-independent test of Appendix~\ref{auten}
(\texttt{R143}, \S\S2--3). Concavity reduces each face to its vertices.
At the four vertices and two pressure endpoints, after the chord
correction, the $19{,}608$ tests on
19 directed cells (one reversed) give $10^{-6}[(r-R_0)^2+r-u]$ in reference coordinates.
Moving $R_0$ to $R$ about $2.27$ within $10^{-60}$ costs less than $10^{-7}$
times this defect, leaving strict positivity off the spherical diagonal.

Finally $0<\theta<.66$ and $d_b=\beta+(b-\beta)Y'(R)/p<.341$,
where $\beta=R-9/R$ and $0<Y'(R)/p<1$. To bound $\phi$ put
$s=4(r-R)/(r+3)$ and $A_8(s)=\sum_{i=0}^8a_i s^i$, $A_5(s)=\sum_{i=0}^5a_{23+i}s^i$,
using the normalized coefficients of \texttt{R143}. The field is
affine in $u$. At $u=r,2.27$ its values are respectively
\[
 sA_8(s),\qquad
 sA_8(s)+(R-2.27+5.27s/4)(1-s/4)^2 A_5(s).
\]
Their degree-nine Bernstein coefficients on each interval of length
$.1$ in $[-.7,2.9]$ are below $.576$ at both endpoints of the
$R$ interval. The rational tests are in \archivefile{direct-ten.py}{\nolinkurl{direct-ten.py}}.
Thus $d_b+2\theta\E_0\phi<.341+2(.66)(.6)<h$.
If $\delta>0$ this contradicts \eqref{eq:ten-shift}. At $\delta=0$
the test forces the sphere, whose pressure violates the strict bracket.
\end{proof}

\subsection{Opposing support bounds}\label{lk-opposed}

Return to the radius $R$ of Lemma~\ref{lem:contactdata}. Then
$x_{\rm ref}=1/R>a$, including
$v=w$. We obtain opposing bounds for $(x_{\rm ref}-a)/D_*$.

\begin{lemma}[Opposing displacement bounds]\label{lk-price}
There is no contact for $k=9,10$ and $n\ge k+5$, for
$k=11,12$ and $n\ge25$, or for $k=13$ and $n\ge26$ in
\eqref{lk-bands}.
\end{lemma}
\begin{proof}
With $F=\E y\nu^\top$ and $N=\E\nu\nu^\top$, write
$r=\tr(\E A^2-N+bNF^{-1}N)/b^2\ge0$ for the scaled normal
regression error of \texttt{T223}.
The angular comparison and the inverse comparison have the form
\[
 K T\le A_0D_*+J L_{\rm c}+c\sqrt{\omega D_*r},\qquad
 T\ge hD_*+qL_{\rm c}+\delta r,
 \quad \delta>0,\quad Kq>J.
\]
Completing the square in $\sqrt r$ gives
\begin{equation}\label{lk-shell}
 \frac{L_{\rm c}}{D_*}\le
 \frac{A_0+c^2\omega/(4K\delta)-Kh}{Kq-J}.
\end{equation}
Keep the same $r$ and reinsert the improved $D_*,a$ from the matrix
comparison into \eqref{lk-shell}. The signed
trace needs \emph{numerical-range} floors, in particular for $NF^{-1}$ in
\texttt{V233}, and the inverse comparison retains \texttt{R300}'s mean-shape
coordinate correction. Neither eigenvalue floors nor squaring a
noncommuting order would suffice.

One endpoint choice in the angular comparison merits explanation.
In \archivefile{src/R306.md}{\texttt{R306}}, (306.3), write
$r_a=C/(4\omega A_0)$ for the angular coefficient, distinct from $r$.
Put $B=ab$, $m=\E|A|$ and $X^2=\E(au-1)^2/\Lambda\le1/2$.
Before collecting the powers of $X$, keep together
\[
 (1-r_a)B(1-m^2X^2)
 +A_0b^2\bigl[\omega-1-\tau-(j\omega-\mathcal F)X^2\bigr]
 +\frac{(h+b\nu_+)^2}{4r_a}(1-2X^2),
\]
with $h,\nu_+$ as in that comparison. Here $0<r_a<1$, $m^2\le1-B$
and each row satisfies
$2(\omega-1-\tau)\ge\max(0,j\omega-\mathcal F)$.
Thus all three factors multiplying the increasing quantities are
nonnegative. First replace $B,b$ by $B_+,U$, then use $m\ge m_-$
in the negative term. The remaining square in (306.3) has
$\varepsilon>0$ and $4\alpha\varepsilon>\beta^2$ at these endpoints.
The sign of the isolated quadratic at the original $B,b$ is immaterial.

The final contradiction is with an exterior bound
\begin{equation}\label{lk-exterior}
 x_{\rm ref}-a<C_1D_*+C_2L_{\rm c}.
\end{equation}
The half-reflection in \texttt{R311} cancels the remaining
$T$ coefficient. In \texttt{R308} the different choice of reflection
leaves a nonpositive contribution after using $L_{\rm c}<.90T$.
The coefficient of $ab$ in $J_0$ is $k_0-r$ in the notation of
\texttt{V230}. It is positive in \texttt{R308}, where we use $B_+$,
and negative in \texttt{R311} and \texttt{R311a}, where we use $B_-$.
For example, at $k=13$ the three bands
$n=26$, $27\!:\!33$, $34\!:\!48$ give lower displacement ratios
$>.229,>.247,>.37$, whereas \texttt{R308} gives respectively
$<.228,<.231,<.241$.
In computing $\lambda=q_0 F'_a(q_0)/F_a(q_0)$, form the quotient
before rounding the moment bounds. For rows I and III of \texttt{R308},
the bounds for $F_a$ and $F_a-q_0F'_a$ give, respectively,
\[
 \lambda<1-.067660/.101836<.336,\qquad
 \lambda<1-.066977/.096922<.309 .
\]
Likewise at $k=11$ in \texttt{R311} use
$1-.065830/.098611<.333$.
For $k=11,12$, \texttt{S99i} gives $D_*<.235$, $a<.219$ and
$L_{\rm c}\le.45D_*$. The matching \texttt{R311} prices are $.238$ and
$.223$.  At $n=25$, \texttt{S99j} first uses the pressure clock on
$a>.241$.  Only after entering $a\le.241$ is the shell estimate
\texttt{G267} applied.  At $n=25$ the final bounds on $(a,D_*,L_{\rm c}/D_*)$ are
$(.22017,.230,.43910)$ and $(.22308,.259,.42075)$ for $k=11,12$.
They meet \texttt{R311a}, which gives
$(x_{\rm ref}-a)/D_*<.226,.206$, respectively. The opposite
inequalities in both dimension ranges follow by substituting
$x_{\rm ref}>.28806,.27685$.

The spectral splits also follow actual dimension.  In \texttt{B223}
the gap $.565$ is used only through $d=34$. The remaining $k=10$ dimensions
$n=36\!:\!38$ use $.500$.  In \texttt{B218} the split is at $d=35/36$,
using $.565$ and $.500$.  The $k=13$ band $d=25\!:\!32$ uses $.588$.
The lower-dimensional refinements use the appropriate rows of
\texttt{S99o0}. The index of the post-position mode is always
$d+2=n+1$.  Padding curvature slots does not change the drift dimension
or this index.

For $k=9,10$ we need three instances of the estimate in
\archivefile{replays/earlyhigh/G270-reference-repair.md}{\texttt{G270-reference-repair}}.
With $(C,\omega,\kappa,\lambda_{\rm shape},A_0)
=(2.78,4.89,.38,1.33,.30)$, the common \texttt{G267} comparison gives
\[
 1.526T\le .30D_*+J L_{\rm c}+W,
 \qquad J=.254, .254, .257
\]
for \texttt{S99m}, \texttt{R320} and \texttt{R322}, respectively.
Before rounding the bounds are $.253226728$, $.251282841$ and
$.256310050$, with positive square remainders. The final coefficients
in \texttt{S99m} are $.281,.253$. Starting with \texttt{R323}, split
at $b=.336$ and $.3188$. Use \emph{upper} bounds on the lower pressure
endpoints to bound $x_{\rm ref}$ from below. Each lower-pressure piece
has its own smaller physical $D_*$ ceiling. For $k=9$ in \texttt{R329}
this gives $.31524-.275>.2652(.15115)$ on the lower piece.

In \texttt{S99p} only the first projection of \texttt{V238} is
used.  In \texttt{S99q/s}, \texttt{T231}'s normal column replaces
the residual trace square. The middle cross term of \texttt{V238}, \S1, is still available.  In \texttt{S99u/w} the two covariances
are canceled in a single tilted support square. These rows use the
trace correction of Section~\ref{supp-trace}.  In addition,
\texttt{S99w} invokes the spare-line test \texttt{V231.5}, available
by \eqref{spare}.  The earlier comparison \texttt{S99u} needs only
ordinary stability.

For $k=9,10$ the triples bound $(a,D_*,L_{\rm c}/D_*)$ above.
A dash means that no extra excess bound is needed. The last column
bounds $s=(x_{\rm ref}-a)/D_*$ in rank order, low pressure first
within parentheses.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Interior, exterior & $k=9$ & $k=10$ & Upper bounds on $s$\\
\midrule
\texttt{S99k, R314}&$(.22521,.238,.49)$&$(.22521,.238,.49)$&$.296, .272$\\
\texttt{S99l, R315}&$(.23633,.252,.517)$&$(.23183,.256,.491)$&$.286, .255$\\
\texttt{S99m, R317}&$(.24247,.257,.486)$&$(.23683,.253,.461)$&$.274, .247$\\
\texttt{S99n, R319}&$(.246,.234,.474)$&$(.240,.230,.442)$&$.275, .244$\\
\texttt{S99o, R321}&$(.2515,.225,.489)$&$(.2452,.222,.460)$&$.278, .247$\\
\texttt{S99p, R323}&$(.258,\text{--},.479)$&$(.2509,\text{--},.467)$&$(.2600,.2704),(.2331,.2459)$\\
\texttt{S99q, R325}&$(.2622,.190,.474)$&$(.2541,.180,.440)$&$.2693,.2386$\\
\texttt{S99s, R327}&$(.268,.169,.441)$&$(.260,.166,.416)$&$.2746,.2431$\\
\texttt{S99u, R329}&$(.275,.153,.450)$&$(.266,.148,.418)$&$(.2652,.2755),(.2353,.2428)$\\
\texttt{S99w, R331}&$(.282,\text{--},.448)$&$(.273,\text{--},.420)$&$(.2500,.2588),(.2121,.2182)$\\
\bottomrule
\end{tabular}
\end{center}
In \texttt{R315} at $k=10$ the two excess ranges give $.249$
and $.255$, so the latter suffices. In \texttt{R323} at $k=10$
the improved low-pressure price requires $a\ge.248$. For
$a\le.248$ use $.2459$ and $D_*<.188$ on the entire pressure
interval. In every row compare $x_{\min}-a_{\max}$ with the upper
bound for $s$ times the smaller available excess ceiling, using
$D_*\le d a_{\max}^2+b_{\max}a_{\max}-1$ on each pressure part.
By \texttt{R216} the lower bounds for $x_{\rm ref}$ are $.31524$
and $.30074$. On the high-pressure parts they improve to $.3181009$
and $.3037788$, respectively, by the corrected \texttt{R323}.
For example, take the high-pressure part of \texttt{R323} at
$(k,n)=(10,19)$. The lower Taylor sum in Appendix~\ref{app:digits}
gives $F_{10}(3.166)>.56157>\tau_{10}$ by Table~\ref{tab:bounds}.
Thus $b<b_{10}(\tau_{10})<3.166-9/3.166<.324$, and
$.2459D_*<.2459\bigl(18(.2509)^2+.324(.2509)-1\bigr) <.05273<.3037788-.2509 .$
In each row the lower displacement strictly exceeds the upper one.
\end{proof}

\subsection{A moving field}\label{lk-frame}
\begin{lemma}[A single field on the boundary]\label{lk-moving}
No contact occurs in the four rows of the table below, including
the small-excess part of the two dimensions $d=k+3$ at $k=11,12$.
\end{lemma}
\begin{proof}
Use $N,F,\Sigma,K,H_0$ as in Section~\ref{hk-mechanism}, with $Y=y$.
Thus $\Sigma=I-N+bF$, $K$ is constant and $H_0$ is odd and orthogonal
to all position coordinates. Set
\begin{equation}\label{lk-radial-variables}\begin{gathered}
 B=b/a,\quad \epsilon=a^2,\quad p=au,\quad
 L=a^2(|y|^2-\E|y|^2),\quad X=a\Pi y,\\
 D_x=|X|^2=1+D_*+L-p^2,\quad r_0=1+BL/4.\end{gathered}
\end{equation}
In Lemma~\ref{hk-frame-transfer} (\texttt{S98zo}, \texttt{S98zr},
(zr.3), and \texttt{S98zzzb}) take
\[
 (\alpha,\sigma,\rho)=(.85,.90,.17),\quad
 \beta=\begin{cases}.16&9\le k\le12,\\ .17& k=13,\end{cases}
 \quad\phi=(r_0^{-2}-p^{-2})/(2\epsilon),\quad
 \eta=\min(L_+^q/H^{q-1},L_+).
\]
Only the odd test takes the $\sigma$ shift. Fix the spectral split
$\rho$ before any pointwise Young choice.
\begin{center}\small
\begin{tabular}{ccccc}
\toprule
$k$&$d$&$(q,H)$&centering allowance&modules\\
\midrule
$9,10$&$10\!:\!k+2$&$(4,1.60)$&$.021\E L^2$&\texttt{R333--337}, \texttt{S99z}\\
$11,12$&$k\!:\!k+2$&$(4,1.50)$&$.018\E L^2$&\texttt{T236}, \texttt{S99v}, \texttt{V245}\\
$11,12$&$k+3$, $D_*\le.125$&$(4,1.50)$&$.018\E L^2$&\texttt{T238}, \texttt{V245a}\\
$13$&$13\!:\!15$&$(5,1.30)$&$.014\E L^2$&\texttt{T235}, \texttt{S99t}, \texttt{V243}\\
\bottomrule
\end{tabular}
\end{center}
In that lemma $(Y,\mathsf B,\eps,r,X_*,Z,W)$ correspond to
$(y,B,\epsilon,r_0,X,W,D_x)$ here. In particular $\ell=L/\epsilon$,
$\mathcal Z=(p-1)/\epsilon-B\ell/4$ and $W=a\nabla\mathcal Z/p^2$.
To (zo.3) of \texttt{S98zo} add the zero-mean term
$-B\sigma p^2W\cdot K^{-1}\nu$ and subtract
$\epsilon\{\alpha\mathcal Q(p\phi)+\beta\mathcal Q(p\ell)\}$.
The weighted divergence of $p^2(L-\eta)\Pi y$ reserves $2\beta BD_*\E(pL)$
for centering. Here we use \eqref{spare} on each odd function
$py_i$. The extra Gaussian coordinate cancels the unit term in
the Jacobi form. This step uses minimality after taking products.

The original estimates \texttt{S98zzzc}, \S3 and \texttt{S98zzzp},
(P.3)--(P.5), using the bounds of \texttt{V247}, \texttt{V245},
\texttt{V245a}, \texttt{V243} in place of (P.1), charge at most
$.06619(.305)$, less than $.016$ in the two middle rows and less
than $.01313$ in the last, in units of $\E L^2$.
Appendix~\ref{aulow} proves the strict allowances directly.
No variance cutoff is needed, since zero variance forces a sphere.
Subtracting each allowance pointwise as a multiple of $L^2$ therefore
gives negative mean. The position-orthogonal gaps before local completion
are $1.676,1.690,1.690,1.688$, with $1.689$ sufficient in the central
and tail parts of \texttt{S99v}. Both \texttt{S99t} and \texttt{V243}
require the change of $\beta$.

For the joins, $W=AX/(ap^2)-BX/(2p^2)$ and differentiation gives
\[
 (\nabla H_0)^\top\nu=\Pi K^\top\nu+W+\frac{B}{2p^2}X,
 \qquad
 \Pi\nabla H_0X=\Pi KX-p\left(W+\frac{B}{2p^2}X\right).
\]
If $\|K-\kappa I\|\le m_K$, then
\begin{equation}\label{lk-column-constraint}
 |\Pi KX-\kappa X|^2+(X\cdot\Pi K^\top\nu)^2\le m_K^2D_x.
\end{equation}
Appendix~\ref{aulow} gives the two alternative completions.
In \texttt{V244} the longitudinal and perpendicular denominators are
$R+D_xv+s$ and $R+s$. For the polar estimate use the same Young
parameter at both spectral endpoints, since the form is concave in
each eigenvalue of $K^\top K$. For
$A_1|W_{\parallel}|^2+CW\cdot X+E_1$ check $A_1>0$,
$4A_1E_1\ge C^2D_x$ and a positive perpendicular coefficient.
If $D_x=0$ then $X=W=0$.

For $k=9,10$ the harder middle support interval uses \texttt{V246--248}.
Writing $Z=K^{-\top}W$ and $P_0=aH_0$, the exact relations
\begin{equation}\label{lk-bilinear}
 Z\cdot KX=Z\cdot(P_0+\nu/p)=W\cdot X
\end{equation}
preserve the coupling of the two columns.  The same field also contains
the zero-mean drift
\[
 -\operatorname{div}_{\gamma}
   [\lambda(L)(r_0-p)_+^2\Pi y],\qquad
 \lambda(L)=\begin{cases}.85,&L\le1.60,\\2.176/L^2,&L\ge1.60.
 \end{cases}
\]
If $x=(r_0-p)_+$, its two contributions are
$2\lambda xp^2W\cdot X$ and
$\{\lambda[L/\epsilon-B(p-1)]-2D_x\lambda'\}x^2$.
Both must be retained. In particular the drift cannot be set to zero
on the tail.  At fixed $(B,L,p)$, substitute
$D_*=D_x-1-L+p^2$ and scale tangent variables by $\sqrt{D_x}$.
After the two square completions, the only nonaffine dependence on
$D_x$ is a negative quadratic square.  The uneliminated matrix is
therefore concave in $D_x$.  A \emph{common} witness at both radius
endpoints suffices, even if the lower endpoint lies outside the physical
pressure locus.  Interpolating separately optimized Schur complements
would not be justified.

The first row of the table covers $L\le-.16$ by \texttt{S99y}. On
$[-.16,.25]$ the split is at $p=.95$.  On $[.25,1.60]$,
\texttt{V247}, \texttt{V248}, \texttt{T239a}, \texttt{T239} cover
successively $p\le.90$, $.90\le p\le1.18$, $1.18\le p\le1.35$,
and $p\ge1.35$.  The last program starts at $L=.58$ because
$p\ge1.35$ implies $L\ge1.35^2-1.235>.58$.
For the tail $L\ge1.60$ use \texttt{S99y}. On $p\ge1$ its drift
estimate uses $p-1\le\sqrt{L+1.235}-1<.429L$, by squaring at
$1.60$ and comparing derivatives thereafter.
The bounds $L>-1.12$, $p>.347$, and $p^2\le1.235+L$ cover the negative
and small-support edges.  \texttt{R335--336} provide the raw norm,
accretivity and shifted norm, and \texttt{T237} the bound on \emph{twice}
the projected inner product.  The old shifted bound at $1.34I$ also
follows from \texttt{R336} by the triangle inequality and need not be
independently assumed.

For $k=11,12$, \texttt{S99v} covers
$[-.28,.25]\times[.92,1.348]$ and
$[.25,.45]\times[1.015,1.15]$ in $(L,p)$. \texttt{V245} covers their
physical complement below $L=1.50$.  Here $L>-1.08$, $p>.35$,
$p<.96$ when $L\le-.28$, and $p<1.65$ below the tail.
For $k=13$, the central rectangles are
$[-.28,.35]\times[.83,1.348]$ and
$[.35,.50]\times[1.015,1.15]$. \texttt{V243} covers the complement
through $L=1.30$. In particular \texttt{T235} gives
$p>.255(1.42)>.362$, the lower endpoint of the complementary
program. Here $L>-1.041$ and $p<1.572$, with $p<.95$ for
$L\le-.28$.
All edges overlap, and the tails include both sides of $p=1$ and
$1/L=0$. The continuous Lipschitz tapers have no derivative atom, since
$\nabla L=0$ almost everywhere on a level set. Local completion parameters
are not differentiated. The lower bound is therefore nonnegative
throughout, contradicting its negative mean.
\end{proof}

\subsection{The intervening excess intervals}\label{lk-middle}

\begin{lemma}[Joint comparison]\label{lk-joint}
There is no contact for $k=9,10$ with $d=k+3$, for $k=11,12$
with $k+3\le d\le23$, or for $k=13$ with $16\le d\le24$.
\end{lemma}
\begin{proof}
The exterior calculation now supplies a necessary lower bound for
$L_{\rm c}$. The two-projection residual of \texttt{V239} is nonpositive,
with Section~\ref{supp-trace}'s correction in every projection.
For \texttt{R229--230} and \texttt{R232--233} the signs for
$\epsilon,k,-H_1,-V_1-abH_1$ permit the eliminations, and
$E_3>0$, $f_0,f_2>0$, $4f_0f_2-f_1^2>0$ control the remaining
inverse moment by a positive quadratic. These names refer to
local coefficients, with $k$ here the multiplier in the programs.
The contradiction reduces to
$D_*D_2+L_{\rm c}L_2>0$
against the nonpositive upper bound.  Each of these four programs
checks $L_2>0$. At $k=13$, $n=17$, Appendix~\ref{aulow}
gives $a<.269$. By \texttt{G281}, $D_*>.079$, so $a>.251$
since $16(.251)^2+.28194(.251)<1.079$. For $a\le.2519$ we have
$D_*<.087$ and \texttt{G281} gives $L_{\rm c}>.26D_*$.  \texttt{R229} treats the closed intervals
$[.251,.2519]$, $[.2519,.255]$, $[.255,.269]$, using that lower support
only on the first.  Its gap is $.682$.  The current Codazzi
\texttt{R227} is used with both multiplier derivatives and its trace
remainder. The change from angular coefficient $5$ to $4.98$ is a trade
of proved prices, not differentiation of a new multiplier.

For $k=13$, $n=18\!:\!25$, \texttt{G282} gives
\[
 x_{\rm ref}-a<.11489D_*+.19710L_{\rm c},\qquad
 D_*>.104,\qquad
 L_{\rm c}\ge .385(.104)\frac{.139-D_*}{.035}\quad(D_*\le.139).
\]
To see the source of the lower support, let $l$ be the lower
pressure bound, $d_0$ the least tangent dimension and
$\alpha(D)$ the positive root of $d_0\alpha^2+l\alpha=1+D$.
Then $a\le\alpha(D_*)$. If $x_{\rm ref}>x_-$ and
$x_{\rm ref}-a<eD_*+fL_{\rm c}$, $f>0$, then
$L_{\rm c}>[x_--\alpha(D_*)-eD_*]/f.$
For $d_0=17$ the right side exceeds $.390D_*$ at $.104$, is
positive at $.139$ and has derivative below $-1.159$ up to
$.139$. This proves both claims using the upper bound
$L_{\rm c}<.390D_*$ of \texttt{G282}. The argument in
\texttt{R232} below is identical with $d_0=k+4$.
In \texttt{R230}, $D_*D_2(D_*)$ is affine and $L_2$ decreases with
$D_*$.  Freeze the latter at $.145$.  Positivity at $.104$ with the
displayed support and at $.139$ without support proves the intervening
segment. Monotonicity covers $[.139,.145]$, followed by the second
comparison on $[.145,.358]$.  The smaller excess forces $d\le18$
before the gap $.670$ is used. The larger range uses $.630$ for $d\le24$.
\texttt{G283}'s moving-coordinate contraction is an alternative to the
degree-$41$ varying-moment test in \texttt{G282}, not a second exterior
credit.

For $k=11,12$, \texttt{R231} supplies the normal-pencil bound and
\texttt{G284--285} give, in the order $k=12,11$,
\[
 x_{\rm ref}-a<.1195D_*+.223L_{\rm c},\qquad
 x_{\rm ref}-a<.1239D_*+.251L_{\rm c}.
\]
For $k+4\le d\le23$ use $L_{\rm c}<.394D_*,.426D_*$,
respectively, from \texttt{G284}. The preceding root comparison
in \texttt{R232} gives $D_*>D_0$ and then the lower support
\[
 L_{\rm c}\ge e_0D_0\frac{D_m-D_*}{D_m-D_0},\qquad
 (D_0,D_m,e_0)=(.1086,.148,.382), (.1115,.159,.410).
\]
The affine argument applies up to $D_m$. Put $D_+=.15,.16$,
respectively. On $[D_m,D_+]$, $D_2(D_*)\ge D_2(D_m)>0$ and
$L_2(D_*)\ge L_2(D_+)>0$ by \archivefile{src/R232.md}{\texttt{R232}}, \S3, so no lower
support is needed there. The second comparison covers $[D_+,.24]$,
and the third extends to $.485$ or $.543$. The short regime forces $d\le17$ before the improved
gap $.676$ is invoked. The others use $.636$ for $d\le23$.

At the exceptional rank $d=k+3$, \texttt{R233} uses the two
closed intervals $[.125,.146]$ and $[.146,.24]$.  It keeps $D_*=(k+3)a^2+ab-1$ in \emph{all three}
coupled coefficients on both intervals. For $D_*\ge.24$ use \texttt{R232} III,
whose dimension assumption at this step is just $d\le23$.
For $D_*\le.125$, \texttt{T238}/\texttt{V245a} use the unchanged
moving field of Section~\ref{lk-frame}.  The exterior floors
$.08682$ for $(k,n)=(11,15)$ and $.08428$ for $(12,16)$ place
the actual excess inside the certified
$[.084,.140]$ window. The pointwise check in \path{anc/low/midlow/}
covers the larger lower range $0\le D_*\le.125$ directly.
Keep the exterior floors in the preliminary matrix estimates.
For $(k,n)=(11,15)$, Section~\ref{sec:methodology} shows how
\texttt{V245a} and \texttt{R233} meet at $D_*=.125$.
For the centering estimate the available lower bound is
$2-.426(.30731)^2=1.9597688002214$, so use $1.959$ in place
of $1.96$. In rows $11^+,12^+$ of Appendix~\ref{aushape}, write
$A_s=1.30^2-h_-h_+$ and $2\delta=2.60-h_--h_+$ as in
\archivefile{src/T238.md}{\texttt{T238}}, \S2.
Then $\gamma=A_s t_+-2\delta=-z_0$ lies in $(.0016,.0017)$
and $(.0141,.0142)$, respectively. For a unit vector $e$,
the spectral bounds on $\Sigma^{-1/2}M\Sigma^{-1/2}$ give
\[
 \|e^\top(M-1.30\Sigma)\Sigma^{-1/2}\|^2
 \le A_s\Sigma_{ee}-2\delta M_{ee}
 \le A_s(1-a_0^2x^2)+1.83\gamma .
\]
Here $x=\sqrt{N_{ee}}/a$, $\Sigma=I-N+tM$, and the positive sign requires $M_{ee}\le1.83$.
By \eqref{aushape-cov} and Cauchy,
$\|K-1.30I\|^2\le (A_s+1.83\gamma)(1+c^2/(s A_s a_0^2))/s<.990^2$.
The check in
\archivefile{replays/midlow/independent_checks.py}{\nolinkurl{independent_checks.py}}
uses this sign and the same centering floor.

At $k=9,10$, $d=k+3$, start with the covariance and operator bounds
of \texttt{R234}. In increasing $a$ use \texttt{R332}, \texttt{G286},
\texttt{G287}, then three intervals of \texttt{R236}. Their respective
right endpoints are
\[
\begin{array}{c|rrrrrr}
 9&.289&.291&.29215&.296&.302&.33289\\
 10&.279&.280&.2807&.284&.29&.31588 .
\end{array}
\]
All intervals include their endpoints.
The first and fourth rows of \texttt{R236}'s final table retain both
derivative corrections and the trace price in \texttt{R235}.
The angular tail in \texttt{G288} is paid by the \emph{same} signed
support covariance. The small angular price is not valid in isolation
on the unbounded tail.  The replacement of $-V_1>0$ by
$-V_1-abH_1>0$ uses the convexity identity of \texttt{T231}.  In detail, write
$P=au-1$, $v=\E P^2$, $h=\E LP$, where $L$ is the centered
radius variable in \eqref{lk-radial-variables}. Then
$h-abv=\tfrac12\E\nabla L\cdot\nabla P =a^3\E[(\Pi y)^\top A(\Pi y)]\ge0.$
For the first two earliest-knot intervals above the \texttt{R332}
cutoff, \texttt{G286--287} check the two endpoint signs
$\mathrm{gap}>0$ and
$\mathrm{gap}+D_* e L_2>0$ when $0\le L_{\rm c}/D_*\le e$.
For \texttt{R236} use $D_2>0$ and $D_2+eL_2>0$ over the
corresponding intervals, with its separate inverse moment test.
The upper bound $e$ comes from \texttt{R234} in every case.
This covers the last two rows of the count table.
\end{proof}

\subsection{Exact checks}\label{lk-arithmetic}
For $k=9,10$ keep each rank's pressure interval. The two dimension
columns identify the same calculations at different ranks.
\begin{center}\small
\begin{tabular}{@{}ccl@{\qquad}ccl@{}}
\toprule
$n$ at 9&at 10&Sources&$n$ at 9&at 10&Sources\\
\midrule
10&---&R143, \eqref{eq:ten-shift}&18&19&B233, R322, S99p, R323 amended\\
11--12&11--13&B247, S99z&19&20&B231, R320, S99o, R321\\
13&14&B246, R234, R332,&20&21&B230, R318, S99n, R319\\
&&G286--288, R236&21&22&B228, R316, S99m amended, R317\\
14&15&B243, S99w, R331&22--23&23&B225, S99l, R315\\
15&16&B241, S99u, R329&24--34&24--38&B223, R312--313, S99k, R314\\
16&17&B236, R326, S99s, R327\\
17&18&B234, R324, S99q, R325\\
\bottomrule
\end{tabular}
\end{center}
At $k=11,12$ use \texttt{B242} for $k+1\le n\le k+3$,
\texttt{B245} for $n=k+4$ and \texttt{B244} through $n=24$.
At $n=25$ use \texttt{B220, S99j, R311a}, then \texttt{B218, S99i, R311}
through $42,46$, respectively. At $k=13$ use \texttt{B238} for
$14\!:\!16$, \texttt{B239} at $17$, \texttt{B240} for $18\!:\!25$
and \texttt{B217, S99f/h, R308} for $26\!:\!48$.

After checking denominator signs, tensor Bernstein and interval
bounds on closed subdivisions certify central, tail and complementary
regions. Ratios of numerator controls to the denominator's origin
value measure sign margins only. Check the moment constants against
the required thresholds. Use rationals for all decimals, even when
halving a vanishing positive part. Warm starts only order the trials.
See \archivefile{VERIFIER-INDEX.md}{\nolinkurl{VERIFIER-INDEX.md}} and
\archivefile{release/checks/low/sources.csv}{\nolinkurl{release/checks/low/sources.csv}}.
The ancillary directory \path{anc/low/} gives a second calculation
for these five crossings. Its index lists the tests by rank and dimension.
The compact calculation at $k=9,10$ uses the last square completion
of Appendix~\ref{aulow}.

\section{The last three crossings in bounded dimension}
\label{hk-section}
\running{13.\enspace The last three crossings}

As in Section~\ref{lk-section}, $n=d+1$ is the essential dimension.
Use even stability on the compact factor and dimension-free
minimality in extra coordinates.
The pressure is $-b$. The mass brackets and Taylor estimates
of Lemma~\ref{cp-strips}, with the tighter B158 endpoints checked
in \archivefile{release/checks/windows.py}{\nolinkurl{release/checks/windows.py}}, give
\begin{equation}\label{hk-pressures}
\begin{array}{c|ccc}
 k&14&15&16\\ \hline
 b&(.26824,.27140)&(.25910,.26195)&(.25083,.25342).
\end{array}
\end{equation}
The finite checks use closed enlargements of these pressure intervals.
Section~\ref{lg-section} treats the remaining $16/17$ contacts,
those with $n\ge28$.

\begin{lemma}[The 78 bounded cases]\label{hk-exclusion}
No contact of Definition~\ref{def:contact} occurs for
$(k,n)=(14,15\!:\!48),(15,16\!:\!48)$ or $(16,17\!:\!27)$.
\end{lemma}
Moving fields exclude 28 pairs and incompatible defect or displacement
bounds exclude 50. All tests use $v,w$ from Section~\ref{sec:assembly}.

\subsection{A common pair of fields}\label{hk-mechanism}
Write $Y$ for position. Recall
\begin{gather}
 u=Y\cdot\nu,\qquad a=(\E u)^{-1},\qquad p=au,\qquad
 \eps=a^2,\qquad \mathsf B=b/a,\label{hk-variables}\\
 D_*=da^2+ab-1=a^2\E|Y-\nu/a|^2,\quad
 L=a^2(|Y|^2-\E|Y|^2),\quad
 W=1+D_*+L-p^2\ge0.\label{hk-physical}
\end{gather}
In the notes $D$ may denote $W$, distinct from $D_*$. In moment
estimates $L$ may denote $\ell_{\rm n}=L_{\rm c}=\Lambda/b^2$, with
\begin{equation}\label{hk-normal-defect}
 \Lambda=1-ab-\E|A|^2\ge2\E(p-1)^2.
\end{equation}
Even at $v=w$ we have $a<1/R$ and $D_*,\Lambda,\E L^2>0$.
Indeed, $R<U$ by Lemma~\ref{lem:contactdata}, and vanishing
of any of the three defects forces a centered sphere.

Use $T$ of \eqref{lk-moments}, set $N=\E\nu\nu^\top$, $F=\E A+bN$ and write
\[
 M=F/a,\quad R_{\rm n}=\tr(\E A^2-N+bNF^{-1}N),\qquad
 \Gamma=R_{\rm n}+\Lambda .
\]
Some moment calculations instead write $M$ for $\E A=F-bN$.
The useful normal regression is
\begin{equation}\label{hk-frame}
 \Sigma=\E YY^{\mathsf T},\qquad
 K=a^{-1}\E[(\nu/p)Y^{\mathsf T}]\Sigma^{-1},\qquad
 H_0=KY-\frac{\nu}{ap},\qquad \E H_0Y^{\mathsf T}=0.
\end{equation}
Combine the normal columns with the ordinary test
$(r^{-2}-p^{-2})/(2\eps)$, $r=1+\mathsf B L/4$, and the tapered
radial test, using the radial credit once. Appendices~\ref{auhigh} and~\ref{aushape} give the
centering and moment estimates.

Throughout the frame argument, $\alpha=.85$. The radial coefficient is
$\beta=.17$, except at $k=15$ where it changes to $.19$ for $21\le n\le25$
and $.21$ for $26\le n\le29$. Take $\sigma=.90$, except at $k=16$,
$17\le n\le20$, where $\sigma=.88$. With the switch $L_*$ given below,
$\eta=\min(L_+^5/L_*^4,L_+)$, except at $k=16$, $n=17,18$, where
$\eta=\min(L_+^4,L_+)$. Here $L_+=\max(L,0)$ and $L_-=\max(-L,0)$.

\begin{lemma}[From the test fields to a scalar sign]\label{hk-frame-transfer}
Let $\alpha,\beta\ge0$ and $\sigma$ be constants, let $\eta(L)$ be a
Lipschitz taper, and assume $p,r>0$ and $K$ invertible. Write
$\ell=L/\eps$, $X_*=a\Pi Y$, $z=(p/r^2-1/p)/2$,
$h=p^{-2}-p/r^3$, $Z=a\nabla((p-r)/\eps)/p^2$,
$\vartheta=2(\sigma-r^{-2})/\mathsf B$ and $\phi=z/(\eps p)$.
For $f=\phi,\ell$, set $m_i(f)=\E(p^if)$ and
$C(f)=2m_1(f)m_2(f)-m_1(f)^2$. Suppose
\begin{equation}\label{hk-signed-cost}
 2\eps\{\alpha C(\phi)+\beta C(\ell)\}
 -2\beta\mathsf B D_* \E(pL)<C_*\E L^2 .
\end{equation}
Then the following expression has negative expectation. This identity
also applies to the parameters of Section~\ref{lk-frame}.
\begin{align*}
 &|\nabla H_0|^2-(1-ab/p)|H_0|^2
 -a\mathsf B p^2r^{-3}H_0\cdot(\nabla H_0)X_*\\
 &+2|Z|^2+\mathsf Bp^{-2}X_*\cdot Z
 +\mathsf B\vartheta(p^2|Z|^2+\mathsf B X_*\cdot Z/2)
 -\mathsf B\sigma p^2 Z\cdot K^{-1}\nu\\
 &+\mathsf B(hX_*-\vartheta p^2Z)\cdot(\nabla H_0)^\top\nu
 -a\mathsf Bph H_0\cdot KX_*\\
 &+\alpha\{(2/\eps-\mathsf B/p)z^2-|Z+\mathsf B h X_*/2|^2\}\\
 &+\beta\{4p^3(L-\eta)X_*\cdot Z
 +\mathsf Bp(L-\eta)(L-2(p-1))\\
 &\hspace{4em}+p^2[\eta((2/\eps-\mathsf B/p)L-2\mathsf B D_*/p)
       -4\eta' W]\}-C_*L^2 .
\end{align*}
\end{lemma}
\begin{proof}
With $\mathcal D Y=b\nu-Y$, $\mathcal Dp=(1-q)p-ab$ and $q=|A|^2$,
\[
 (-\mathcal D-q)(pY)=-2\nabla(p-r),\qquad
 (-\mathcal D-q)\nu=0 .
\]
Hence $\E p^2 Z\cdot K^{-1}\nu=0$ by self-adjointness.
Appendix~\ref{auhigh-cancel} proves that the first three lines
integrate to zero by pairing the $pH_0$ equation with
$\nu(1-p^{-2}-\mathsf B\vartheta/2)/(2\eps)$ and using
$\mathrm d\vartheta/\mathrm dL=r^{-3}$ (\texttt{S98zo}, (zo.2)--(zo.3)).

Since $(\mathcal D+1+q)p=2p-ab$, ordinary even stability of
$p(f-m_1(f))$ gives
$-\mathcal Q(pf)\le 4m_1(f)m_2(f)-(2\E p^2+ab)m_1(f)^2 \le 2C(f).$
Expanding $-\eps\mathcal Q(p\phi)$ gives the expected value of the
$\alpha$ term before multiplication by $\alpha$. For the radial test
integrate $\operatorname{div}_\gamma(p^2(L-\eta)\Pi Y)$ using
$\mathcal D\ell=-2\ell+2\mathsf B(p-1)$. This gives the term in
braces multiplying $\beta$, in expectation, as
$-\eps\mathcal Q(p\ell)-2\mathsf B D_*\E(pL)$.
This proves the assertion by \eqref{hk-signed-cost}. Only the
identities of \texttt{S98zr}, (zr.3), are used here. The numerical
bounds below are specific to the present crossings.
\end{proof}

To pass to a scalar inequality, reserve part of the first gradient
term for the odd gap and apply Young's inequality to the mixed term
in the first line. Write $R_*,\tau_*>0$ for the remaining coefficients
of $|\nabla H_0|^2$ and $|H_0|^2$. Use the identities
\[
 (\nabla H_0)^\top\nu=\Pi K^\top\nu+Z+\frac{\mathsf B X_*}{2p^2},
 \qquad \Pi K^{-1}\nu=pX_*-ap\Pi K^{-1}H_0.
\]
In the two column terms use the first identity in proportion $U$
and the second in proportion $1-V$, where $U,V\in[0,1]$.
Completing squares in the normal row and in $H_0$ costs
\[
 \frac{(1-U)^2\mathsf B^2}{4R_*}|hX_*-\vartheta p^2Z|^2+
 \frac{\eps\mathsf B^2}{4\tau_*}
 |(1-V)\sigma p^3K^{-\top} Z-phKX_*|^2 .
\]
The mixed product in the last square uses $K^{-1}K=I$.
The tangential rows remain available at this stage.
After this integration by parts and the spectral split, a typical
pointwise lower form is
\begin{equation}\label{hk-schur}
 \mathcal A|Z|^2+\mathcal C X_*\cdot Z
       -\mathcal P|Z|+\mathcal E,
 \qquad |X_*|^2=W,
\end{equation}
where the stated centering charge has already been subtracted from
$\mathcal E$.  A sufficient sign is
$\mathcal P\ge0$, $\mathcal A>0$ and
$4\mathcal A\mathcal E\ge(\mathcal P+|\mathcal C|\sqrt W)^2$.
The polar comparison retains $K^\top K$ and its inverse in the second square.  Their eigenvalue costs cannot simultaneously take
opposite worst endpoints. For the explicit improvement of \texttt{V197},
\S1, let $Z_0\ge|\mathcal C|\sqrt W$, $G=\mathcal P+Z_0$.
If the endpoints of the spectrum of $K^\top K$ give lower coefficient
pairs $(\mathcal A,\mathcal E+e_1)$ and $(\mathcal A+a_1,\mathcal E)$
with $e_1,a_1\ge0$, one may add
\[
 \min\left\{4\mathcal A e_1,
   \frac{Z_0G^2a_1}{\mathcal A Z_0+G a_1}\right\}
\]
to $4\mathcal A\mathcal E-G^2$ when $Z_0>0$.
Indeed the coordinatewise cost with a minus sign is concave in the
eigenvalue, being a constant minus nonnegative multiples of the
eigenvalue and its reciprocal. Pay $\mathcal P|Z|$ by Young's inequality
with quadratic coefficient $\mathcal A\mathcal P/G$ (omit it for
$\mathcal P=0$), then minimize in each component of $Z$ at each
endpoint, distributing the constant with the squared components of the
unit direction of $X_*$. For $W=0$ any unit vector suffices.
Local Young parameters, supporting tangents and completion order may vary.
The differentiated fields must remain fixed.

Near the sphere, factor $z=z_1(p-r)$ and $h=-t_1z$ and test the
quadratic form in $(L,z)$, avoiding division by zero displacement. On the
tail, $\eta=L$ cancels the singular columns and $1/L$ compactifies the
remaining interval, including zero. Between these regions, use
\begin{equation}\label{hk-domain}
 p\ge p_0,\qquad L\ge p_0^2-1-D_0,\qquad
 p^2\le1+D_0+L
 \quad\text{if }D_*\le D_0.
\end{equation}
Discard rectangles only by necessary conditions. All joins retain the
frame, taper, spectral multiplier and centering debit. Lipschitz joins are
justified as in Section~\ref{lk-frame}.

The strict centering margin yields the integrated contradiction.
Positivity of $\E L^2$ and $\Lambda$ justifies the defect ratios.

\subsection{An inequality for the global defect}
\begin{lemma}[The complementary moment]\label{hk-cubic}
Let $P=I-N$, $A_0=\E A$, $U=\tr(\E A^2-A_0P^{-1}A_0)$, and
$y=a/b$. If $\operatorname{sym}(A_0P^{-1})\succeq gbI$ with $0<g\le y$,
then
\begin{equation}\label{hk-cubic-ineq}
 (gD_*/y-\Lambda-U)^2
 \le (1/y-b^2-db^2g)\,[T-g(D_*-\Lambda)+(2y-g)U].
\end{equation}
\end{lemma}
\begin{proof}
The map $Jv=\Pi P^{-1/2}v$ into square-integrable tangent fields
is an isometry. Write $C=J^*AJ\succeq gbI$ by similarity and
$B_0=J^*A^2J-C^2\succeq0$. Expanding
$(AJ-JC)^*A(AJ-JC)\succeq0$ gives
$J^*A^3J\succeq C^3+CB_0+B_0C$. Since
$\tr(PCB_0)=\tr(A_0P^{-1}P^{1/2}B_0P^{1/2})
\ge gb\tr(PB_0)=gbU$,
\[
 bT\ge\tr(PC(C-aI)^2)+2(gb-a)U.
\]
In a $C$-eigenbasis give $\lambda_i(C)-a$ weight
$P_{ii}(\lambda_i(C)-gb)$. From
$\tr P=d$, $\tr(PC)=(1-ab)/a$, $\tr(PC^2)=1-ab-\Lambda-U$,
the mass times $b$ is $1/y-b^2-db^2g$ and the first moment is
$gD_*/y-\Lambda-U$. The last display bounds the second moment by
$b$ times the bracket in \eqref{hk-cubic-ineq}. Cauchy's inequality
gives the result.
\end{proof}

For the high-dimensional comparisons below, put $l=\ell_{\rm n}/D_*$.
The same normal residual $R_{\rm n}$ controls $U$ and occurs in the
inverse-moment bound. Eliminate it as in \texttt{S98zzzy}, (Y.1),
using the first-coordinate tangent of \texttt{R193a} with the
row's constants. This gives affine bounds $U/D_*\le u(l)$ and
$T/D_*\le t(l)$ on a closed interval. If $b\le b_+$ and
$f(l)=g/y-b_+^2l-u(l)>0$, \eqref{hk-cubic-ineq} requires
$D_* f(l)^2\le(1/y-b^2-db^2g) [t(l)-g+gb_+^2l+(2y-g)u(l)] .$
The reductions of \texttt{S99d}, \S2, and \texttt{S98zzzx}, \S3,
lower $D_*$ first and then $d,b$ to their specified endpoints.
At a constant cutoff $D_*=K_*$ the right side $H(l)$ is affine.
To refute the inequality on $[0,e]$ test the two endpoint differences
and $K_*f(0)f(e)-(H(0)+H(e))/2$. These are its three Bernstein
coefficients. The moving cutoff at $n=26$, $k=14$, instead uses
four cubic coefficients after enclosing the reciprocal root.

\subsection{The crossing of ranks fourteen and fifteen}
\label{hk-fourteen}

For $n=15,16,17$, notes \texttt{V241}, \texttt{V242} and \texttt{S99r}
use one common frame.  Their simultaneous bounds include
\begin{equation}\label{hk-fourteen-inputs}
 1.004<\mathsf B<1.095,\quad p>.357,\quad D_*<.158,\quad
 \|K\|<2.21,\quad\|K^{-1}\|\le2.25.
\end{equation}
The coordinate-orthogonal odd gap exceeds $1.680$.
The switch $L_*=6/5$ gives $\eta=\min((5/6)^4L_+^5,L_+)$ and
centering cost below $.013\E L^2$, with no positive $D_*$ cutoff at $n=15$.

Within \eqref{hk-domain} the central rectangles have
$L\in[-.28,0],[0,.35]$ with $.83\le p\le1.348$, or
$.35\le L\le.50$ with $1.015\le p\le1.15$.
Below $L=6/5$ the complement is covered by \texttt{V242},
using $p<.94$ on $L\le-.28$ and $p<1.54$ throughout.
The tail starts at $6/5$.
Exact checks cover 75 central rectangles, the tail polynomial and all
12,853 exceptional leaves. The tail and exceptional sign margins exceed
$6.05\cdot10^{-9}$ and $1.0948\cdot10^{-5}$.

For the remaining dimensions put $c=1/R>.25785$ at the paired reference
mass. The defect bounds join as follows.
\begin{center}\small
\begin{tabular}{@{}c l l@{}}
\toprule
$n$&Contradictory necessary conditions&Sources\\
\midrule
18&$D_*>.0888$ and $D_*\le.0888$&G277, T234\\
19&$D_*>.110$ and $D_*\le.110$&G276, V239\\
20&$D_*>.130$ and $D_*\le.130$&G275, T232\\
21&$D_*>.148$ and exclusion of $D_*>.148$&G274, T230\\
22&$.162<D_*<.172$, $\ell_{\rm n}<.30D_*$&G272--273, R224\\
  &$c-a>.16191D_*$ but $c-a<.16144D_*$&\\
23&$D_*<.180$ but $D_*>.184$&V236, G272\\
24&$D_*<.203$ but $D_*>.203$&R223, G271\\
25&$D_*>.220$ but no $.220<D_*<.321$&G268--269\\
\bottomrule
\end{tabular}
\end{center}
Here \texttt{R221} supplies $0<D_*<.321$ for $14\le d\le24$.
In the $n=22$ row, $a<.230$ and $D_*<.172$ give
$(c-a)/D_*>(.25785-.230)/.172>.16191$, while (273.2) gives
$(c-a)/D_*<.109413+.173419(.30)<.16144$.

The normal-position regression error is kept in both inequalities until
elimination. In \texttt{T231}/\texttt{V239} we use the normal-column
estimate alone, since the squared-trace estimate uses the same residual.
Apply the trace correction of
Section~\ref{supp-trace} in \texttt{G277}, \texttt{T234} and
\texttt{V239}, including the repeated expansion in \texttt{V239}, \S4.
At $n=18$ use the signed covariance in \archivefile{src/T234.md}{\texttt{T234}},
including its $.35$ shift and the \texttt{R226} first-moment term.
At $n=19$ use the mean floor $.958$ in the first \texttt{V239} row.

For $n=26$, \texttt{S99g} keeps $\lambda=\ell_{\rm n}/D_*<.53$ in both
comparisons.  Its physical cubic gives
$D_*<.239-.066\lambda$, hence
$c-a>.11901D_*+.17420\ell_{\rm n}$, contradicting \texttt{G265}.
The ordinary angular center is established before this last comparison.
The earlier virtual center is not substituted for it.
For $n=27$, \texttt{S99e}/\texttt{V230}, row III, give respectively
$c-a>.209D_*$ and $c-a<.204D_*$.  Finally \texttt{S99d} gives lower prices
$.250D_*$ on $28\le n\le33$ and $.37D_*$ on $34\le n\le48$,
against the compatible \texttt{V229} upper prices $.247D_*$ and $.306D_*$.
For \texttt{V230}, row III, $a\in[.19,.212]$ and
$\ell_{\rm n}<.835T$ follow from \texttt{S99e}. For rows B and A of
\texttt{V229}, respectively, \texttt{S99d} gives $a<.2064,.186$,
$\mu<.277,.321$, $T/D_*<.668,.681$ and $\ell_{\rm n}/T<.93$.
The requisite lower bounds $a>.17,.14$ follow from $D_*>0$
at $d\le32,47$, respectively. Here, as in the next crossing,
\[
 q=|A|^2,\qquad \chi=\tr(A^3)/q^{3/2},\qquad
 \theta=\sqrt q\,\chi,\qquad \mu=\E(q\chi)/\E q,
\]
with $\chi=0$ at $q=0$. The ordinary center $\E\theta/\E\sqrt q$
in the reflected comparison is a different quantity.

\subsection{The crossing of ranks fifteen and sixteen}
\label{hk-fifteen}

Three frames handle the lower dimensions. $C$ is the charged coefficient
of $\E L^2$, and the tail starts at the listed endpoint.
\begin{center}\small
\begin{tabular}{c c c c c c l}
\toprule
$n$&$\mathsf B$&$p_0$&$D_0$&tail $L\ge$&$C$&Sources\\
\midrule
16--20&$(1.003,1.18)$&.298&.20&1.20&.018&S98zzzq, V219\\
21--25&$(1.085,1.28)$&.270&.284&1.20&.039&S98zzzs, V222a/b\\
26--29&$(1.16,1.345)$&.249&.326&1.30&.048&S98zzzu/v/w, V225a/b\\
\bottomrule
\end{tabular}
\end{center}
Check the closed rectangles, including the strict support endpoints. The central bands, split at $L=0$,
have $L$ intervals $[-.28,.35]$, $[-.20,.28]$, $[-.12,.24]$,
support floor $.83$ and ceilings $1.348,1.375,1.375$ respectively.
Continue from each right endpoint to $.50$ with $1.015\le p\le1.15$.
Use the exceptional checks with their individual support endpoints
on the remaining region below the tail, joining by \eqref{hk-domain}.

For $n=26$--$29$ there is also one fixed radial skew correction of zero
integral.  Its divergence proof does not divide by $\nabla L$ and remains
valid on level sets with positive measure.  The negative-sector comparison
\texttt{V225b} requires its local parameter to satisfy $U\ge.71$ wherever
$L<-.12$. The allowed choices obey this restriction.  Projected-column
improvements are used only with the verified sign of the cross term.
The polar and tangential Schur estimates give alternative bounds on
the same term.

Use the displacement identity of
\archivefile{src/V220-REVISED.md}{\texttt{V220-REVISED}},
\begin{equation}\label{hk-displacement}
 a^2(n-r_*)=D_*+(c-a)\frac{1+a/c-ab}{c},\qquad
 r_*=1+c^{-2}-b/c.
\end{equation}
For \texttt{V223} it suffices to bound the polynomial $P(r,e)$ on
physical states. Here $r^2=w/T$, $e^2=\ell_{\rm n}/T$, and
$w=J(\sqrt q,\sqrt q)/b^2$, with $J$ the augmented Jacobi form of
\texttt{V223}.  Its nonnegative angular energy $k_{\rm ang}$ satisfies,
on actual states,
\[
 0\le \frac{k_{\rm ang}}T
 \le1-.97r^2+.0585er-.0238e^2,
 \quad
 P=1.915(1-.97r^2+.0585er-.0238e^2)+.1941(e^2+er)\ge0.
\]
It increases as $e$ is raised from the physical value to $1.115$.
The denominator $H=3.2A^2-.1941e^2P$, with
$A=1-.0585e^2-.1048er$, decreases along this path and is positive at
its final endpoint.  This physical-state argument justifies the intended
upper-envelope comparison. Positivity at infeasible points such as
$(r,e)=(1.03,0)$ is neither true nor needed.
For the actual tilt in \texttt{T217}/\texttt{T218} use
$(1-t_i)k_i<.71$ with $C_{ii}<.81,.73$ in the specified eigenbasis,
without the unlisted $.66,.69$ product bounds. This gives
$C_2\le3.900373,3.643924$ and $C_t\le.365088,.355725$, respectively.

By \texttt{T212}, $\lambda_{d+2}^{\rm odd}>1.772-.00575d$
gives $1.653,1.634,1.611$ in the three bands. Use position compression
for $H_0$ and Appendix~\ref{auhigh-center} for centering, keeping the
same field in the central, shifted, tail and five exceptional checks.
In the last band $C_*=\min(.048,.06435D_*\mathsf B^4)$
in \eqref{hk-signed-cost} is fixed globally. Bound it from above on
each rectangle and by $.048$ on the tail without reusing odd energy.

For \texttt{V225a}, 667 rectangles give 274,002 rational leaves of depth
at most 22, with minimum sign $>1.00046\cdot10^{-5}$ in row 163.

The higher dimensions use a physical cubic and an exterior comparison of
the same $T$, $\ell_{\rm n}$ and normal error:
\begin{center}\small
\begin{tabular}{c c c l}
\toprule
$n$&lower $(c-a)/D_*$&upper $(c-a)/D_*$&Sources\\
\midrule
30--33&$>.225$&$<.224$&S99b, V228, row 3\\
34&$>.250$&$<.248$&S99a; V227, $.830$ row\\
35&$>.271$&$<.260$&S98zzzz; V226b, $.840$ row\\
36--48&$>.298$&$<.295$&S98zzzy; V226a\\
\bottomrule
\end{tabular}
\end{center}
For example, the first row has $.1897<a<.2005$,
$\mu<.270$, $\ell_{\rm n}/T<.857$ and $T/D_*<.692$.
These fit the \emph{third} \texttt{V228} row.  Using another row's price
would not suffice. For $n=34$, \texttt{S99a} supplies
$.18755<a<.18981$, $\mu<.280$ and $\ell_{\rm n}<.830T$.
For $n=35$, \texttt{S98zzzz} supplies $.1854<a<.1866$,
$\mu<.267$ and $\ell_{\rm n}<.84T$. For the last row,
\texttt{R302} gives $\ell_{\rm n}<.857T$ throughout, as required
by \texttt{V226a}. All four rows use $c>.2495$.

\subsection{The last crossing in dimensions 17 to 27}
\label{hk-sixteen}

Use the following enlargements of \eqref{hk-domain} with one frame
per dimension and taper switch $L_*$.
The last column pairs the suffix of \texttt{S98zzz} for the central
and tail estimates with the exceptional program. The $\mathsf B$
intervals apply to the exceptional checks.
\begin{center}\small
\begin{tabular}{@{}rccccccl@{}}
\toprule
$n$&$p_0$&$D_0$&$L_*$&$C_*$&$\mathsf B$&Central rectangles&Sources\\
\midrule
17&.32&.041&1&.019&$(1,1.05)$&80&b, V188--189\\
18&.26&.082&1&.018&$(1,1.081)$&157&c, V191\\
19&.3019&.12&1&.017&$(1.033,1.108)$&184&d, V193\\
20&.28&.156&1&.024&$(1.043,1.138)$&378&e, V195\\
21&.304&.188&$9/8$&.033&$(1.056,1.166)$&701&f, V197\\
22&.291&.217&$7/6$&.039&$(1.068,1.194)$&802&g, V199\\
23&.288&.248&$5/4$&.042&$(1.079,1.187)$&1561&h, V201\\
24&.279&.237&$5/4$&.041&$(1.107,1.208)$&1912&i, V203\\
25&.270&.249&$6/5$&.034&$(1.125,1.230)$&1778&j, V205\\
26&.271&.267&$6/5$&.038&$(1.1396,1.250)$&4992&k, V207\\
27&.264&.284&$6/5$&.040&$(1.1537,1.271)$&4619&l, V209\\
\bottomrule
\end{tabular}
\end{center}
The first two rows need no ratio split. The tail polynomials have verified
degrees at most $(12,8)$, within the elevated $(14,9)$ or $(14,10)$
Bernstein spaces. Appendix~\ref{app:sixteenth-tail} gives the reduction
and the subdivision.

The changes of taper and spectral weight have a geometric purpose.
For $n=21$, delaying the taper to $9/8$ avoids paying its full radial
derivative too early.  Its tail bound uses $\mathsf B\ge1.056$.
The older shortcut with $\mathsf B=1$ is not used.
From $n=22$ onward, a global multiplier
$m=\sqrt{.83}(1-cL_-^2)$ transfers energy from the odd gap to the inverse
square.  It must be differentiated:
\begin{equation}\label{hk-weighted-energy}
 \E m^2|\nabla H_0|^2
 =\E|\nabla(mH_0)|^2+\E(m\mathcal Dm)|H_0|^2,
\end{equation}
where $\mathcal D$ is the drift Laplacian.  The first derivative of $m$
matches at zero.  For $n=27$ the coefficient is $c=.35$, and the factor
$1-.35L_-^2$ is retained in the derivative term.  A constant spectral
fraction cannot replace this calculation.

To bound the $(n+1)$st odd eigenvalue from below, we impose $n$ linear
centering constraints on the span of the first $n+1$ odd eigenfunctions,
counted with multiplicity. Ordinary even stability applies to a nonzero
vector in their common kernel. This vector need not be an eigenfunction.
The position-plane compression is a matrix argument, using the exact
position drift and the negative position plane. It is not simultaneous
diagonalization. In dimension 22 the archived argument in \texttt{S98zzzg}, \S2,
uses $(\lambda,\beta_0)=(1.546,.86)$ from \texttt{R282}.
With $\Gamma<.0118$ from \texttt{S98zzzg}, \S1,
$\|aM\|<.465$ and $\Sigma\succ.837I$, \eqref{auhigh-loss} gives
\[
 q_0\le\frac{.25342^2\bigl[.0118+.14^2(.465)/(4\cdot.25083)\bigr]}
 {.837(.546)^2(1.546-.86)}<.007835331<.00784 .
\]
Replacing $.0118$ by $.0122$ in this estimate gives $.0079854\ldots$.
Independently, Appendix~\ref{fr-extra} with $D=d=21$ gives
$\lambda_{23}^{\rm odd}>1.65125$, and Appendix~\ref{fr-last}
obtains $q_0<.00384/(1.546-.86)<.00784$ without \texttt{R282}.
For $n=23$--$27$ the quoted losses
$.00562,.00653,.00751,.00628,.00695$ mean
$(\lambda-\beta_0)q_0$, not $q_0$. See Appendix~\ref{fr-last}
for the last two rows.

For the correction to the archived estimate put $u_0=1.375$, $d=21$, $T=u^2+.6|Y-u\nu|^2$, $\xi=.000125$, $\delta=.00038$,
\[
 D_2=\frac{14}{15}-\frac{\delta T^2}{.6u_0^2},\qquad
 \mathcal K=(.454T-2.40)(1-T/24)^2
             -[.0028+\delta(1+.546/2)]T^2.
\]
This $T$ is not the global curvature defect used above. $\mathcal K$
is the scalar denoted $K$, not $K_0$, in \texttt{R282}.
In the small-curvature case for $n=22$ in \archivefile{src/R282.md}{\texttt{R282}},
at the positive contact on the $16/17$ chord take $8\le T\le47$, $2\|A\|\le\sqrt T-b$, $r=\|A\|/u$,
$u\ge u_0$, $b\le.254$, $X=Y-u\nu$ and $h=T^{-1/2}$.
As in \texttt{R278}, \S2, Cauchy on the remaining principal
curvatures gives $q\ge(u-b)^2/d+u^2(r-1/d)_+^2$.
By convexity $\mathcal B=qI-2A^2+(\sqrt T-b)A\succeq qI$,
and $|\nabla\log u|^2\le Tr^2/.6$. Indeed, $\nabla u=AX$ and
$T=.6|Y|^2+.4u^2$ give $\nabla T=1.2X+.8uAX$. Hence
\[
 T^2|\nabla h|^2
 \le (1-u^2/T)(.6+.8u^2r+.16u^4r^2/.6)
 \le .6+.8u^2r+Tu^2r^2/15,
\]
where the last term uses $u^2(1-u^2/T)\le T/4$.
Dropping $\delta T^2q/2$ and using $|X|^2=(T-u^2)/.6$,
we bound (282.2) of \texttt{R282} below by
$\mathcal K+\xi T^3/.6-.6+Tu^2 B(r)$, where
\[
 B(r)=\frac{(1-.254/u_0)^2}{d}+(r-1/d)_+^2
 -\left(\frac{.8}{T}+\frac{.127\delta T}{u_0}\right)r
 -(1-D_2)r^2-\frac{\xi T}{.6}.
\]
This decreases up to $1/d$. Since $D_2>0$, completing the
square on $r\ge1/d$ gives $\min_{r\ge0}B(r)=
\mathcal Y/(u_0^2T^2D_2)$. Thus $\mathcal Y>0$ allows us
to use $u^2\ge u_0^2$, giving the lower bound
$\mathcal P/(TD_2)$, where
\begin{align}
 \mathcal Y={}&
 \left[\frac{(u_0-.254)^2}{d}+\frac{u_0^2}{d^2}
       -\frac{\xi u_0^2T}{.6}\right]T^2D_2
 -(u_0T/d+.4u_0+.0635\delta T^2)^2,\label{hk-r282}\\
 \mathcal P={}&(\mathcal K+\xi T^3/.6-.6)TD_2+\mathcal Y.\nonumber
\end{align}
The term $-\xi T/.6$ in $B$ is multiplied by $u_0^2$ in $\mathcal Y$.
This accounts for the missing factor in the archived formula.
One can check the corrected polynomials directly. For $Q$ of degree
$m$ on $[a,b]$ its $i$th Bernstein coefficient is
\[
 \binom mi^{-1}[z^i](1+z)^m Q\left(\frac{a+bz}{1+z}\right).
\]
Indeed, this substitution takes each Bernstein basis polynomial
to $\binom mi z^i/(1+z)^m$. On $[8,20]$ the smallest coefficients
of $\mathcal Y$ and $\mathcal P$ (degrees five and six) both have
index zero and exceed $2.40$ and $1.26$, respectively. On $[20,47]$
the indices are five and zero and the lower bounds are $5.93$ and
$13.51$. The downstream spectral constants are unchanged.

The normal-frame bounds likewise use the corrected noncommuting resolvent
of \archivefile{src/V200.md}{\texttt{V200}}. If $\Sigma=D+tQ$ and
$R_Q=Q^{1/2}(I+tQ^{1/2}D^{-1}Q^{1/2})^{-1}Q^{1/2}$, then
$K-K_0=(I-N-t\Delta)D^{-1}R_QD^{-1}.$
Both inverse factors are required.  The normal variance retained in the
base term pays its loss.  At $n=25$ the central proof charges $.034L^2$,
whereas the exceptional check pays the stronger $.036L^2$. The larger
payment there is conservative.  At $n=26,27$ the longitudinal tensor
completion spends the remaining tangential column only once.
In \texttt{V208}/\texttt{V209}, $1.505$ is the full shifted-norm radius
and $1.490$ bounds only its projected column. They are not interchangeable.

Starting from 370 rectangles each, \texttt{V207}/\texttt{V209} use
54,945/103,710 rational leaves, with Schur signs
$>1.0006\cdot10^{-5}$/$1.0003\cdot10^{-5}$. (The original \texttt{V207}
partition had 54,949 leaves.) Each rectangle is reconstructed from rational
endpoints and every division and parameter-dependent sign is checked.

\paragraph{Position modes.}
Use Appendix~\ref{auprojection} for the weighted bounds.
For R297, R299 and R303 the same drift equation also gives
$\|P_+Y\|\le b\|\nu\|/\sigma$ if the higher eigenvalues are at least
$1+\sigma$. Thus for $\Sigma\succeq s_0 I$,
$(P_-Y)^*(P_-Y)\succeq(s_0-b^2\|N\|/\sigma^2)I$.
The bracket is positive on the rows of
\archivefile{reports/15-aperture.md}{\nolinkurl{15-aperture}}.
Both spaces have dimension $n$, so the adjoint has the same lower
singular-value bound. Apply it to the first eigenfunction to start R281.

\subsection{Coverage of the finite checks}
\label{hk-verification}

\begin{proof}[Proof of Lemma~\ref{hk-exclusion}]
For $k=14$, $n=15$--$17$, for $k=15$, $n=16$--$29$, and for
$k=16$, $n=17$--$27$, use Lemma~\ref{hk-frame-transfer}.
For each central, shifted (\texttt{S98zzzw}) or exceptional
initial rectangle, merge the $\mathsf B$ intervals and check
all joins and both ends of the required ratio interval. For $k=16$ the tighter
upper bounds for $1+D_*$ on each band $[m,M]$ follow from
$1+D_*=(d+\mathsf B)b^2/\mathsf B^2 \le \min\{1+D_0,(d+m)(.25342/m)^2\}.$
Cut $[p_0^2-1-D_0,L_*]$ at every radial rectangle endpoint.
On a closed piece $[l,h]$, merge the support intervals of the
rectangles spanning that whole piece, beginning at $p_0$.
In every case the final connected interval reaches a point
$P$ with $P^2\ge1+D_0+h$. This covers \eqref{hk-domain}
including all seams. Appendix~\ref{app:central} checks the central
and shifted signs directly. The exceptional programs start from
$21$, $132+1034+700$ and $2019$ rectangles with ratio bands,
respectively. Below the switch the signs therefore apply everywhere.
Above it the analytic estimate covers $p\ge1$ and the compactified
polynomials cover $p_0\le p\le1$. Thus the integrated lower bound
is nonnegative, a contradiction.

For $k=14$, $18\le n\le25$, the two necessary conditions in
Section~\ref{hk-fourteen} have empty intersection in every row,
including equality at each split. For $26\le n\le48$ there and for
$k=15$, $30\le n\le48$, the lower bounds obtained from
Lemma~\ref{hk-cubic} strictly exceed the upper bounds for the
same $c-a$, since $D_*>0$. This accounts for $28+8+23+19=78$ pairs.
\end{proof}

The exact implementations for these three groups are listed under
\archivefolder{replays/tie14}{\nolinkurl{replays/tie14}}, \archivefolder{replays/tie15}{\nolinkurl{tie15}} and \archivefolder{replays/tie16}{\nolinkurl{tie16}}
in the proof index. They use the rational operations of
Section~\ref{lk-arithmetic}. Floating-point calculations may suggest
partitions or parameters. Every accepted sign here is rational.

\section{The last crossing in dimensions 28 to 48}\label{lg-section}
\running{14.\enspace The last crossing in dimensions 28 to 48}

Appendices~\ref{auentrance}, \ref{auminor} and~\ref{app:check-start} give the exterior bound,
Appendix~\ref{aulast} the shell, regression and parity calculations.
\begin{proposition}\label{lg-exclusion}
Neither contact of Definition~\ref{def:contact} can occur at the
$16/17$ crossing if $28\le n\le48$.
\end{proposition}

\subsection{Competing bounds}\label{lg-target}
When $\nu$ is close to $aY$, dimension bounds $y=a/b$ from above
and the exterior integral bounds it from below.
Use the notation of Sections~\ref{pr-contact} and~\ref{pr-identities},
in particular $a=1/\E(Y\cdot\nu)$ and $U=\Sigma^{-1/2}F\Sigma^{-1/2}$.
In terms of \eqref{hk-variables}--\eqref{hk-physical}, $y=1/\mathsf B$
and $D=D_*$. We return to the normalization $\eps=b^2D$ in place of
$\eps=a^2$ in Section~\ref{hk-section}. Thus
\[
 D=\E|\nu-aY|^2=da^2+ab-1,\quad d=n-1,\quad
 \eps=b^2D,\qquad (\lambda,\gamma,\kappa)=(\Lambda,\Gamma,c)/\eps .
\]
Thus $\Lambda=1-ab-\E q$, $c$ is the mean square error of the best
linear prediction of $\nu$ from $Y$, and $\Gamma=b\tr GFG^\top$
with $G=NF^{-1}-aI$. We use only stationarity, the common hazard
\eqref{pr-hazard} and stability \eqref{pr-stability}, \eqref{spare},
even at equal masses.
The radius bounds of Section~\ref{cp-section} give $x_*/b>.965$.
The rank-16 row of Appendix~\ref{check-hazard} gives
$b_-:=.25083<.25083684<b<.25341739<.25342=:b_+ .$
Write $Y_*(z)=(\sqrt{1+108(1+z)/b_-^2}-1)/54$. The restriction $d\ge27$
gives $y\le Y_*(D)$. The exterior integral gives the lower bound for $y$ through the inequality
\begin{equation}\label{lg-exterior}
 \frac{x_*/b-y}{D}\le
 \frac{.130(.88)/.935+.254\{\,.178\lambda+
 .196(\lambda+\sqrt{.88\lambda/.935})\,\}}{.134}.
\end{equation}
In particular $D\le.116$ and $\lambda\le.316$ would imply
$y>.965-1.34(.116)>.8$, whereas $Y_*(.116)<.8$.

The initial estimates in Appendix~\ref{app:check-start}, with the
six rank bounds in Appendix~\ref{auminor}, give
\[
 N\preceq .73F,\quad N\preceq .356 I,\quad
 da^2\le
 \begin{cases}
  1.330&y\le.78,\\
  1.325&.78< y\le.805,\\
  1.315&y>.805 .
 \end{cases}
\]
The trace used at small $y$ is $da^2\le 2y-ab(2y-\lambda D)$,
from $(n+1)ab\le2+\Lambda$. Thus $D<.381$ and
$.55<y<.89$, since $y\le Y_*(.381)$ and
$a>\sqrt{.935/47}>.14$ by $da^2>1-ab$.
R266 gives $\lambda D<.90T$. Apply R192, (192.2)--(192.5), using
$d\le47$ and the angular estimate of \archivefile{src/R271.md}{\nolinkurl{R271.md}}. In that notation
$T<.88D$ and the radial remainder satisfies
$H\le\lambda D+\sqrt{\lambda DT/.935}$. Here $a<b$, so
$q_0=1-ab>1-b_+^2>.9357>.967^2$. Thus $\sqrt{q_0}>.967$ in the
angular estimate. With this $q_0$,
the tangent at $q_0$ and the lower derivative bound in R192, \S3, give
$.134(x_*-a)\le .130 b(.88D)/q_0+ b^2(.178\lambda D+.196 H).$
This proves \eqref{lg-exterior}. The same comparison with the initial
bounds gives $x_*-a<.457D$ (R192, \S3). In particular $D>.097$,
since $Y_*(.097)<.965-1.823(.097)$ and $.457/b_-<1.823$.

\subsection{Four simultaneous bounds}
We use the odd spectral gap $\sigma=.40$. To extend the $d\le68$
row of T268 beyond $b=.25$, repeat the two squares of T266a
on $[.25083684,.25341739]$.
The five margins of T268, multiplied by $10^6$, exceed respectively
$19,892,453,17585,189$. For the remaining polynomial, clearing the
positive denominator and using the degree-20 Bernstein basis gives
21 quadratics with positive leading coefficients. Their minima after
division by the corresponding denominator coefficients exceed
$15\cdot10^{-6}$. The exact arithmetic is in \archivefile{gap.py}{\nolinkurl{gap.py}}.
This proves the required gap for every $d\le47$ under consideration.

Let $J_s$ be as in \eqref{pr-shell}, and put $Z_s=\gamma-J_s$.
Equation \eqref{pr-shift}, T223 and T225 give
\begin{equation}\label{lg-harmonic}
 \gamma\ge\lambda+\sigma\kappa,\qquad
 J_s^2\le2\lambda(1-\lambda/\gamma),\qquad
 \lambda\le (1+b_+^2/8)/4+Z_s .
\end{equation}
For the last bound use $J_s^2\le(1+b^2/8)(\gamma-\lambda)$
and complete the square. If $\gamma=0$, the zero diagonal in
T223, (223.1), gives $\Xi=0$ and hence $T=0$. This would force a sphere, contrary to
Lemma~\ref{lem:contactdata}. Thus $\gamma>0$.

In this section put $\beta=2.08$, $T_0=1.017$, $w=.73$.
Then $3-Q=2+b^2(y+\lambda D)<\beta$ and \eqref{r27} gives
$F\succeq bI/\beta$. Also
\[
 \|\Sigma\|\le T_0,\qquad \|\Sigma^{-1}\|\le1.306,
 \qquad U\preceq wI .
\]
The first bound follows from \eqref{pr-inverse}, the second from
$\Sigma\succeq I-(1-b_-/w)N$. For the third use
$F\Sigma^{-1}F\preceq N\preceq wF$.
If $y\le Y_0$, \archivefile{src/R255-opposite-gram.md}{\nolinkurl{R255-opposite-gram.md}}, (255.1), with
$wT_0\beta/b_-<9$ gives
$2b\,\operatorname{Sym}G\succeq-\zeta I$, where
$\zeta=2b_+^2(Y_0-1/(T_0\beta))$. Testing the square defining
$bT$ against $G$ and using $Z-aM=GM+\mathcal R$ gives
$bT\ge\tr GMG^\top+2G:\mathcal R \ge bD(1-b_+w-\zeta)\gamma .$
At $Y_0=.89$ this gives $\gamma<1.16$, whence
$\kappa\le\gamma/\sigma<2.9$. Also $\lambda<.90(.88)=.792$.

These bounds start Table~\ref{lg-iteration}. Regression improves $D$,
then even and odd tests improve $\gamma,\kappa,\lambda$, sharpening
the next regression estimate.

\begin{table}[htbp]
\centering
\caption{Upper bounds at one hypothetical contact. Read down each block in turn.
Step 35 contradicts Section~\ref{lg-target}.}\label{lg-iteration}
{\small
\begin{tabular}{@{}rrrrr@{\qquad}rrrrr@{}}
\toprule
$i$&$D$&$\gamma$&$\kappa$&$\lambda$&$i$&$D$&$\gamma$&$\kappa$&$\lambda$\\
\midrule
0 & .381000 & 1.160000 & 2.900000 & .792000 & 18 & .381000 & .813435 & .581037 & .416598\\
1 & .381000 & 1.160000 & 1.623935 & .792000 & 19 & .370820 & .784249 & .542101 & .399262\\
2 & .381000 & 1.160000 & 1.148812 & .705952 & 20 & .347594 & .755739 & .508798 & .384935\\
3 & .381000 & 1.160000 & 1.076103 & .659493 & 21 & .320271 & .727819 & .477899 & .371868\\
4 & .381000 & 1.157000 & 1.064100 & .651324 & 22 & .289222 & .701593 & .447471 & .359887\\
5 & .381000 & 1.152837 & .995717 & .647705 & 23 & .260359 & .677942 & .420743 & .349324\\
6 & .381000 & 1.138294 & .958167 & .634217 & 24 & .233875 & .657594 & .397520 & .340416\\
7 & .381000 & 1.118440 & .932741 & .619413 & 25 & .208341 & .640456 & .374893 & .332946\\
8 & .381000 & 1.095835 & .912256 & .602949 & 26 & .187632 & .626386 & .356417 & .326892\\
9 & .381000 & 1.071821 & .894250 & .586079 & 27 & .170699 & .615181 & .341439 & .322163\\
10 & .381000 & 1.046073 & .876093 & .568057 & 28 & .157114 & .606422 & .329314 & .318514\\
11 & .381000 & 1.018144 & .856864 & .548549 & 29 & .144569 & .599513 & .316898 & .315599\\
12 & .381000 & .989502 & .839775 & .529233 & 30 & .135631 & .594118 & .307937 & .313329\\
13 & .381000 & .961129 & .824684 & .510646 & 31 & .128889 & .590002 & .301371 & .311643\\
14 & .381000 & .933834 & .789543 & .493255 & 32 & .123793 & .586896 & .296430 & .310385\\
15 & .381000 & .905598 & .738785 & .474707 & 33 & .119955 & .584566 & .292689 & .309447\\
16 & .381000 & .875610 & .678946 & .454910 & 34 & .117076 & .582824 & .289863 & .308749\\
17 & .381000 & .844292 & .622728 & .434650 & 35 & .114921 & .581525 & .287736 & .308230\\
\bottomrule
\end{tabular}
}
\end{table}

\subsection{Centering the normal regression}
Suppose that $(D,\gamma,\kappa,\lambda)\le(D_0,\gamma_0,\kappa_0,\lambda_0)$
componentwise. Set $Y_0=Y_*(D_0)$ and update $\zeta$ accordingly.
Choose the largest positive multiple $g$ of $.001$ at most $1/2$ with
$1-g[2+b_+^2(1+Y_0+D_0\lambda_0)]+3b_+^2g^2>0 .$
Then $U\succeq gbI$ by the argument after \eqref{pr-alpha}. Put
\[
 e=b_+^2\kappa_0,\quad c_*=D_0 e,\quad
 r=g-Y_0 e,\quad \gamma_-=g-(2Y_0-g)e,\quad \delta=\gamma_0-\gamma_- .
\]
We apply this step only to bounds for which $r,\delta>0$, $c_*<1$,
$1.097g<Y_0<g+1/2$ and the divisions below have positive denominators.
The program checks these conditions each time. By
\eqref{pr-excess}--\eqref{pr-alpha},
\[
 \frac{r^2D}{Y_0-g(1+D)}\le r_g\le\gamma-\gamma_-\le\delta .
\]
Thus
\begin{equation}\label{lg-rank-update}
 D\le\frac{\delta(Y_0-g)}{r^2+g\delta},\qquad
 \gamma\ge\gamma_-+\frac{.097r^2}{Y_0-1.097g}=:\gamma_{\min}.
\end{equation}
We keep the second inequality for the odd estimate.

To locate the largest eigenvalue, translate the square in
\eqref{pr-excess} by $a\omega$, choosing $\omega\ge0$ with
$2r\omega+g\omega^2\ge\delta$. Expansion gives
$I_0((\xi-gb)(\xi-a-a\omega)^2) \le b[(Y_0-g)\omega^2+D(\delta-2r\omega-g\omega^2)].$
Given $\|\Sigma^{-1}\|\le K$, it follows that $\|U\|\le a+h$
whenever $h>b_+Y_0\omega$ and
$[h+b_-(.55-g)](h-b_+Y_0\omega)^2>b_+K(Y_0-g)\omega^2.$
Indeed the largest summand alone would violate the preceding bound.
Independently one may take $h=.59$, since $a>.14$ and $\|U\|\le w$.
Set $\rho=\min(w,b_+Y_0+h)$ and use \eqref{pr-inverse} with
$J_0\preceq c_*\Sigma^{-1}$ to replace $K$ by the smaller of $K$ and
$[1+\rho(\rho-b_-)_+]/(1-c_*)$. Starting with $K=1.306$, update $h,K$ twice.
For Table~\ref{lg-iteration} take an upper enclosure of the positive
root for $\omega$ and the first admissible $h$ on the $10^{-6}$ grid,
using $.59$ if the grid gives no improvement.

Write $L=F\Sigma^{-1}$, $J_*=\sqrt{T_0K}$ and $\eta=(J_*-1)\rho/2$.
Since $L=SUS^{-1}$, subtracting the midpoints of the spectral intervals
of $S,U$ in their commutator gives $\|L-U\|\le\eta$.
As $G=L-aI+C_0F^{-1}$,
$\|G\|\le m:=J_*\max\{h,b_+(Y_0-g)\}+\beta c_*/b_- .$
We need an affine upper bound $V(\gamma)$ for $\mathcal N=\E|G\nu|^2/D$.
Either of the following works. Use the one smaller at $\gamma_0$.
\begin{equation}\label{lg-normal}
 wb_+\gamma,\qquad
 g^2b_+^2+b_+(\rho+gb_+)(\gamma-\gamma_-)+em^2 .
\end{equation}
The first follows from $N\preceq wF$. For the second expand
$GF=(L-aI)F+C_0$ in $D\mathcal N=\tr GNG^\top$.
The pure term $I_0(\xi^2(\xi-a)^2)$ is at most
$D[g^2b^2+(\rho+gb)b r_g]$, and $\tr GC_0G^\top\le cm^2$.
For the other two terms use $\xi(\xi-a)\le\rho(\xi-gb)$ against
the nonnegative weights in \eqref{pr-inverse}, and
$\Sigma^{-1}\preceq\rho F^{-1}$. Together they cost at most
$\rho bD(\gamma-\gamma_--r_g)$ by \eqref{pr-alpha}
(R251-contraction, \S3).

\subsection{Two estimates for the same error}
We now bound $Z_s$ above by testing against a multiple of $G$.
The odd spectral gap bounds it below in terms of $\kappa$.
Subtracting the two estimates leaves a negative multiple of
$\gamma$, so the lower bound in \eqref{lg-rank-update} improves
the upper bound for $\kappa$.

For $u_0\in\{.78,.86,.97\}$ put $s_*=h/5$, $A_*=b_+Y_0$ and
\begin{align*}
 m_1&=\big[m^2/(8s_*)-(gb_- -\eta)/2\big]_+,\\
 f_*&=\max\{(A_*+2s_*)^2/4+2s_* A_*,
              h(A_*+h)-2s_*(h+2A_*)\}.
\end{align*}
Indeed $|\xi(\xi-a)-2s_*(\xi+a)|\le f_*$ on $[0,a+h]$ by the
vertex and the endpoints. The upper endpoint increases in $a$
because $h\ge4s_*$. Use the multiplier only if
$2u_0^2 b_+\lambda_0 m_1D_0\le u_0(2-u_0)$.

Let $V_0=V(\gamma_0)$. Define $A_0,A_1,P_*,C_*$ by
\begin{align*}
 A_0+A_1\gamma&=u_0(2-u_0)V(\gamma)
    +[(1-u_0)^2+u_0\zeta]\gamma+u_0^2b_+s_*(\kappa_0+\gamma),\\
 P_*&=u_0^2b_+m_1D_0(\beta\gamma_0-2V_0)
                    -u_0\zeta-.55b_-^2/2,\\
 C_*/u_0^2&=\sqrt{V_0}(J_* f_*+Kc_*)+
  2s_*(\rho+\eta+A_*)e\sqrt{D_0(K+\beta^2\kappa_0D_0)} .
\end{align*}
Then
\begin{equation}\label{lg-upper}
 Z_s\le A_0+A_1\gamma+P_*\lambda+C_*\sqrt{\lambda/2}.
\end{equation}
For $v=\E(p-1)^2$ the same estimate holds for $Z_s-v/(4D)$ with $P_*$ replaced by
$P_*-b_-^2/8$.

The estimate comes from
$p\Theta\ge 2u_0G:(A-a\Pi)A-u_0^2(G^\top G):A/p$.
Use \eqref{pr-polar} for $H=G^\top G$, $\tau=s_*$, with the general
fit $L$ in place of $L_0$ and its error $\E|A-L\Pi|^2$.
The estimate in \archivefile{replays/quarter/V271.md}{\nolinkurl{replays/quarter/V271.md}} extends to
$D\le.381$, since $j=1+D-ab\in[.935,1.381]$ and
$1.5(2-j)+1.125ab(2-j)^2/j<1.7<3/1.381 .$
Thus $\E(q/p^2)-Q\le\Lambda-Kv$, as $K\le1.306<3/1.381-1/2$.
In passing from (270.1) to (270.2) in
\archivefile{src/R270-covariance.md}{\nolinkurl{R270-covariance.md}}, keep
$u_0(2-u_0)\mathcal N$ together with
$-2u_0^2 b m_1D\lambda\mathcal N$ before inserting $V(\gamma)$.
The multiplier test makes the combined coefficient nonnegative.
Now $\beta\gamma-2V(\gamma)$ is increasing and its upper endpoint
is positive. This gives \eqref{lg-upper}. The last improvement uses
$v\le\Lambda/2$ in $-y(\Lambda-v)/D-v/(4D)$.

For the lower bound put
\begin{align*}
 \delta_*&=K^2T_0^{5/2}\rho\sqrt{c_*}/2,\\
 \psi&=(1-b_+^2\lambda_0/2)/8
 -\frac{KT_0}{16}\left(2b_+\sqrt{\lambda_0/2}
                    +\sqrt{\rho b_+\gamma_0}\right)^2,\\
 \mu&=(1-b_+^2/4)^2-\frac{\sigma b_+^2}{32}
             \left[2(1+b_+^2/4)(1+\delta_*)+b_+/2\right]^2 .
\end{align*}
The zero-shift estimate of V276, (276.3), gives
\begin{equation}\label{lg-lower}
 \tfrac12+2(Z_s-v/(4D))-\gamma=2s_0
 \ge \sigma(\mu\kappa-\gamma/2+\psi).
\end{equation}
Indeed $M_*=L:(N-aF)/(bD)\le\gamma+(Y_0-g)b^2\kappa$
by the same positive weights as in \eqref{pr-alpha}.
Writing $h_0=1-b^2/4$, $\tau=1+b^2/4$ and
$d_*=\tau+b^2/8$, the remaining linear term is at least
$h_0\tau b^2(1-2Y_0+2g)\kappa/(4d_*)\ge0$.
The left side is the combined odd and even cost in \eqref{pr-sum}.

\subsection{Closing the comparison}
\begin{proof}[Proof of Proposition~\ref{lg-exclusion}]
Write $M(p)=\max_{0\le x\le\lambda_0}(px+C_*\sqrt{x/2})$,
a quadratic maximization in $\sqrt{x}$. Combining \eqref{lg-upper}
with \eqref{lg-harmonic} gives
$\lambda\le A_0+A_1\gamma_0+(1+b_+^2/8)/4+M(P_*).$
For $\gamma$ put $t=\sqrt{\gamma_0/2}$.
The second inequality in \eqref{lg-harmonic} gives
$J_s\le t-(\lambda-\gamma_0/2)^2/(\gamma_0t)$.
Use the tangent to $\sqrt{\lambda/2}$ at $\gamma_0/2$ and complete
the square to obtain
\[
 \gamma\le t+A_0+A_1\gamma_0+P_*\gamma_0/2+C_*\sqrt{\gamma_0}/2
    +\tfrac14\gamma_0t\left(P_*+C_*/(2\sqrt{\gamma_0})\right)^2.
\]
Finally, put $r_0=1-\sigma/2-2A_1\ge0$ and $p_*=P_*-b_-^2/8$.
Combining \eqref{lg-lower} and the strengthened \eqref{lg-upper}
leaves a term $-r_0\gamma$. The lower bounds
$\gamma_{\min}$ and $\lambda+\sigma\kappa$ give respectively
\begin{align*}
 \sigma\mu\kappa&\le\tfrac12+2A_0-\sigma\psi
                           -r_0\gamma_{\min}+2M(p_*),\\
 \sigma(\mu+r_0)\kappa&\le\tfrac12+2A_0-\sigma\psi+2M(p_*-r_0/2).
\end{align*}
Here $\mu>0$ and $r_0\ge0$ are checked at each step.
The second estimate is useful while $\kappa$ is large. The first
becomes stronger as the dimension bound improves.

Take the minimum of each previous bound and all its improvements,
including \eqref{lg-rank-update}, then round up to six decimal places.
For clarity, to compute $M(p)$ use $p\lambda_0+C_*\sqrt{\lambda_0/2}$
unless $p<0$ and $C_*^2<8p^2\lambda_0$, in which case use
$-C_*^2/(8p)$. In the squared term of the $\gamma$ update one must
take the larger square from the two bounds on $1/\sqrt{\gamma_0}$.
The calculation in \archivefile{iterate.py}{\nolinkurl{iterate.py}} checks the sign conditions
at every step. Appendix~\ref{aulast-table} gives a second check of
Table~\ref{lg-iteration}. The program uses rational arithmetic, enclosing square roots
between consecutive multiples of $10^{-10}$. After 35 steps the
last row of Table~\ref{lg-iteration} gives the contradiction stated
after \eqref{lg-exterior}. More precisely $D\le.114921$ and
$\lambda\le.308230$ give $y>.81195$ from \eqref{lg-exterior},
whereas $y\le Y_*(.114921)<.79184$. Every step applies to both contacts.
\end{proof}

\section{Verifying the finite signs}\label{sec:complete}
\running{15.\enspace Verifying the finite signs}
All terminating decimals in the bounds are rational. On each axis of a
box substitute $l+(h-l)x$ for the variable in $[l,h]$. If
$f(x)=\sum_{j=0}^D a_jx^j$, its Bernstein ordinates
\[
 B_i=\sum_{j=0}^i a_j\binom ij\big/\binom Dj
\]
bound $f$ from above and below by their maximum and minimum.
Apply this in each variable, subdividing into closed boxes as needed.
When removing a vanishing factor, first verify the factorization
and its sign in the interior. On each zero face return to the
original expression to check equality and any strict conclusion. For affine branches it
suffices to check endpoints. Curved branches require a uniform
interpolation error, whose endpoints exchange roles under negative
weights.

The coefficient of $t^i$ in $(1+t)^Df(t/(1+t))$ is $\binom Di B_i$.
Thus we can clear positive denominators and work with integers.
For the prescribed degree and grid, \archivefile{replays/chi8/fast.py}{\nolinkurl{replays/chi8/fast.py}}
cancels the binomial factors in each radial quotient before rounding.
The three rank-six strips of V072 keep all nine columns of the
degree-eight interpolation.

For grid points $u/2^{32}$ and $v/2^{32}$ with $u,v$ integers, the
product in grid units lies between $\lfloor uv/2^{32}\rfloor$ and
$\lceil uv/2^{32}\rceil$. The checks
use wide products, test divisor signs and certify roots and rational
powers by integer comparisons. The guide \archivefile{VERIFIER-INDEX.md}{\nolinkurl{VERIFIER-INDEX.md}}
identifies the principal notes in \archivefolder{src}{\nolinkurl{src/}} and \archivefolder{reports}{\nolinkurl{reports/}}.

\subsection{How to check the computations}\label{sec:methodology}
The programs bound functions on whole parameter regions. Two collections
of files accompany the argument. The
\href{https://github.com/michaeliu4/symmetric-gaussian-isoperimetry/tree/c4a73b128488784d2da5e0927e191e3098b36150}{computation archive}
at \nolinkurl{github.com/michaeliu4/symmetric-gaussian-isoperimetry}
(revision \texttt{c4a73b128488}) contains the original programs, inputs,
supporting arguments and recorded outputs. The notes linked in
\S\S\ref{out-section}--\ref{sec:complete} supply part of the proof,
including the choices of test functions and the reductions to
inequalities on parameter intervals. Run the main checks with Python
3.12 and SymPy. Some further checks require python-flint or Node.js.

Where the notes differ from the formulas here, use the latter.
In particular, Section~\ref{pr-section} corrects the coefficient
in T261 and the gradient in R260, Section~\ref{lk-section}
gives the centering floor and the sign choice for T238, and
Section~\ref{hk-section} restores the factor $u_0^2$ in R282.
The table following Section~\ref{short-assembly} lists the
appendices for each comparison.

After \S\ref{pr-section} excludes pressure magnitudes at most $1/4$, \S\ref{cp-section} bounds the
dimension $n$ of the compact factor of a hypothetical minimizer by
48. Write $k$ for the lower rank at the reference crossing.
The file \archivefile{contact-ledger.csv}{\nolinkurl{contact-ledger.csv}} lists the 284 pairs $(k,n)$
with $9\le k\le16$ and $k<n\le48$. For each pair the column
\texttt{selected} identifies the calculation used here. Corollary~\ref{prop:knots}
excludes the 32 pairs marked \texttt{cap}. Table~\ref{tab:routes} (p.~\pageref{tab:routes})
assigns the remaining 252 pairs to three groups.

\begin{center}
\begin{tabular}{@{}llrl@{}}
\toprule
Section & Lower rank $k$ & Pairs & Where to start in the archive\\
\midrule
\ref{lk-section} & $9$ to $13$ & 153 & \archivefile{release/checks/low/sources.csv}{\nolinkurl{release/checks/low/sources.csv}}\\
\ref{hk-section} & $14$, $15$, or $16$ ($n\le27$ if $k=16$) & 78 & \archivefile{release/checks/high/sources.csv}{\nolinkurl{release/checks/high/sources.csv}}\\
\ref{lg-section} & $16$, with $n\ge28$ & 21 & \archivefile{reports/regression16.md}{\nolinkurl{reports/regression16.md}}\\
\bottomrule
\end{tabular}
\end{center}
For example, take $k=11$ and $n=15$. Here $d=n-1=k+3$ and the
cap test does not apply. The low-rank index sends this pair to
\texttt{B245}. For $D_*\le.125$ the exterior bound gives
$.08682<D_*\le.125$, inside the interval $[.084,.140]$ used in
\texttt{V245a}. The next test, \texttt{R233}, starts at $.125$.
Thus the change of test leaves no interval unchecked at that
endpoint. For the actual bounds on these intervals see
Section~\ref{lk-section}.
\par

For a first check, run \texttt{python3 -B verify.py -{}-last} from
the root of the archive with Python assertions enabled. This checks the list and runs the two
rational calculations in \S\ref{lg-section}. The first program,
\archivefile{gap.py}{\nolinkurl{gap.py}}, bounds the odd spectral gap. The second,
\archivefile{iterate.py}{\nolinkurl{iterate.py}}, applies the inequalities of that section
35 times. Let $-b$ be the pressure and $\E$ the normalized Gaussian
surface average on the compact factor. For $y=1/(b\E[x\cdot\nu])$,
the last row of Table~\ref{lg-iteration} gives $y>.81195$ by the exterior
integral and $y<.79184$ by the dimension bound (\S\ref{lg-target}).

Omitting \texttt{-{}-last} adds tests for the earlier sections.
For $(k,n)=(9,10)$ the extended check runs \archivefile{direct-ten.py}{\nolinkurl{direct-ten.py}}.
Run \archivefile{release/checks/low/tie.py}{\nolinkurl{release/checks/low/tie.py}} separately.
See \mbox{\archivefile{VERIFIER-INDEX.md}{\nolinkurl{VERIFIER-INDEX.md}}} for the other checks
for this pair.

Neither invocation of \archivefile{verify.py}{\nolinkurl{verify.py}} regenerates every certificate.
\archivefile{CHECKS.md}{\nolinkurl{CHECKS.md}} and \archivefile{REPLAY.md}{\nolinkurl{REPLAY.md}} distinguish fresh
calculations from checks of recorded outputs. The reductions in
\S\S\ref{sec:paired}--\ref{lg-section} and the accompanying proof
notes explain why the regions tested cover every possible contact.

For Section~\ref{lk-section} and Appendices~O--U, extract the
\href{https://hexagonmath.org/src/2612.03860v2}{source ZIP of Hexagon 2612.03860v2}.
Keep its \nolinkurl{main.tex} beside \nolinkurl{anc/} since two checks
read that file. From the extracted root run
\texttt{python -I -B -X utf8 anc/prepare.py}.
Then follow \nolinkurl{anc/README.md} to install the dependencies.
From \nolinkurl{anc/} run \texttt{python -I -B -X utf8 run.py} and
\texttt{python -I -B -X utf8 fields/run\_fields.py}.
The first command performs 51 checks. The second runs eight programs
for Section~\ref{hk-section}. The programs named in Appendices~O,
P and Q--R are in \nolinkurl{outer/}, \nolinkurl{pressure/} and
\nolinkurl{frames/}, respectively. In particular, \nolinkurl{frames/gap.py}
is distinct from the archive program used in Section~\ref{lg-section}.
Appendices~T and U use \nolinkurl{fields/tails/} and
\nolinkurl{fields/central/}.

For ranks $9$ through $13$ also run
\texttt{python -I -B -X utf8 low/verify.py}.
The 31 jobs include the moving fields, the moment estimates and the
joint comparisons. Match \path{low/index.csv} with
\archivefile{release/checks/low/sources.csv}{\nolinkurl{release/checks/low/sources.csv}}
by rank and effective dimension. The programs share numerical
parameters with the archive. Their subdivisions may differ, as may
the square completions in Appendix~\ref{aulow}.

\running{References}

\appendix
\bookmark[level=0,dest=appendix.A]{IV. Auxiliary proofs and data}

\section{Ordering the adjacent crossings}\label{sec:ranks-app}
\running{A.\enspace Ordering the crossings}
\subsection{The Gamma distribution at its mean}\label{sub:8.2}
For every real rank $k\ge4$ we will find a mass at which it uniquely
minimizes the perimeter among real ranks at least four. Single crossing
then orders the integer crossings. Start at radius $\sqrt{k}$: if
$G_x,f_x$ are the distribution function and density of a unit-rate Gamma
variable of shape $x=k/2$, then $F_k(\sqrt{k})=G_x(x)$.

Terminating decimals denote rational numbers. For $r>0$, let
$t_-<0<t_+$ solve $e^t-1-t=r$. Following Berg and Pedersen
\cite[(6) and Proposition~3.1]{ref6}, with $\xi(r)$ denoting their
function at $1+r$, put
\[
 \xi(r)=\frac1{1-e^{t_-}}-\frac1{e^{t_+}-1},\qquad c_0=\frac8{135}.
\]
\begin{lemma}\label{lem:8.2}
The continuous extension has $\xi(0)=2/3$, and, for $r>0$,
\[
 0<\xi'(r)\le c_0,\qquad
 \xi'(r)\ge c_0\max\{1-r/3,\,1-2r/21-.08r^2\}.
\]
\end{lemma}
\begin{proof}
Put $w=(t_+-t_-)/2$, $h=w\coth w-1$ and
$v=(w^2-h^2)/h=3-g$. Then
$e^{t_\pm}=w(\coth w\pm1),\quad r=h+\log(\sinh w/w),\quad \xi=2/v,\quad 2<v<3.$
The first bound on $v$ follows from $\sinh w>w$. The second follows
by expanding $w^2+w\sinh w\cosh w-2\sinh^2w$, whose even
coefficients from degree six onward are positive. Moreover,
\[
 wh'=h(v-1),\qquad wr'=hv,\qquad r\ge3h/2,
\]
with expansions
\[
 h=\frac{w^2}3-\frac{w^4}{45}+O(w^6),\quad
 v=3-\frac{2w^2}{15}+O(w^4),\quad r=\frac{w^2}2+O(w^4).
\]
Thus $Y=\diff\xi/\diff r$ starts at $c_0$. Dots denoting $h$-derivatives,
\begin{align*}
 h(v-1)\dot g&=2h(1-g)-gv,\\
 Y&=\frac{2(v-1)\dot g}{v^3}
   =\frac{4(1-g)}{v^3}-\frac{2g}{hv^2},\\
 (2-g)h\dot Y&=\frac{4(2-g)(1-g)}{v^3}-(5+4gh/v)Y.
\end{align*}
The positive forcing term in the last equation is at most $5c_0$,
since $(1-g)/(3-g)^3$ decreases on $(0,1)$. Scalar comparison gives
$0<Y\le c_0$, hence $\dot g\le27c_0/4=2/5$ and $g\le2h/5$.

Both lower bounds follow from the same comparison. For
$q_1(h)=1-h/2$ and $q_2(h)=1-h/7-.18h^2$, the function $c_0q_i$
is a subsolution wherever $q_i\ge0$ if
\[
 \frac{4(2-g)(1-g)}{v^3}
 \ge c_0\bigl[(2-g)hq_i'+(5+4gh/v)q_i\bigr].
\]
On that range $0\le h\le2$. The left side decreases in $g$, while
the right side increases: its derivative is
$c_0h(-q_i'+12q_i/v^2)\ge0$. It therefore suffices to set $g=2h/5$.
The differences, multiplied by $v^3$, satisfy respectively
\begin{align*}
 4h-\frac{16}5h^2+\frac{3712}{3375}h^3
 -\frac{896}{5625}h^4+\frac{704}{84375}h^5
 &\ge h(4-3.2h+.77h^2)>0,\\
 \frac{1068}{875}h^2-\frac{91768}{118125}h^3
 +\frac{38704}{118125}h^4-\frac{168352}{2953125}h^5
 +\frac{256}{78125}h^6
 &\ge h^2(1.22-.78h+.327h^2-.058h^3)\\
 &\ge h^2(1.22-.78h+.21h^2)>0
\end{align*}
for $0<h\le2$. Both final quadratics have negative discriminant.
Comparison is valid at the singular initial point: on an interval
where $Y-c_0q_i<0$ its derivative is positive, contradicting its
zero initial value. Finally $r\ge3h/2$ and monotonicity of $q_i$
give the stated bounds. Positivity handles the range $q_i<0$.
\end{proof}

Dividing a Gamma variable by its shape $x$ and taking logarithms gives density
$xf_x(x)e^{-x(e^t-1-t)}$. Subtracting the two half-line integrals gives
\begin{equation}\label{eq:8.1}
 W=\frac{G_x(x)-1/2}{f_x(x)}
  =\frac12\int_0^\infty e^{-s}\xi(s/x)\,\diff s,
 \qquad \frac13<W\leq\frac13+\frac{4}{135x}.
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:8.3}]
These bounds are due to Chen--Rubin~\cite{ref9} and
Berg--Pedersen~\cite[Proposition~3.5]{ref6}. Put $x=n/2\ge1$. For $0<s<x$,
\[
 \frac{G_x(x)-G_x(x-s)}{f_x(x)}
 =\int_0^s e^y(1-y/x)^{x-1}\,\diff y.
\]
At $s=x(1-e^{-1/(3x)})$, the integral is at most $x(e^{s/x}-1)\leq1/3$.
Here we used $\log(1-u)\leq-u$ and $1-e^{-u}\leq\log(1+u)$ in their
respective domains. At $s=1/3$, the logarithm of the integrand is at least
$(y-y^2/2)/x$, by
\[
 \log(1-u)\geq-u-\frac{u^2}{2(1-u)}
 \quad\text{and}\quad x-1\leq x-y.
\]
Thus the integral is at least $1/3+4/(81x)>W$. The two comparisons with
\eqref{eq:8.1} bracket the unit-rate Gamma median $t_n/2$.
\end{proof}

\subsection{Moving the rank}\label{sub:8.3}
For real $k\ge4$ put
\[
 u=k^{-1/2},\quad z=u^2\le1/4,\quad x=k/2,\quad t=\sqrt\pi(m-1/2),
\]
\[
 D=\sqrt\pi j_k(m),\quad Z=R_k(m)-\sqrt{k}.
\]
Subscripts denote partial derivatives at fixed other coordinate. The
reference mass $b(u)=\sqrt\pi(F_k(\sqrt{k})-1/2)$ satisfies
$Z(u,b(u))=0$. We seek the first zero $t=\theta(u)$ of $D_u$ in
$(b,b+.31u^3)$, with
\begin{equation}\label{eq:8.target}
 D_{ut}(u,\theta(u))<-\frac13,\qquad D_{uu}(u,\theta(u))>0.
\end{equation}
Then $\theta'>0$, and single crossing will make this local minimum
in $u$ the unique global minimum.

At fixed $u$, differentiation of the quantile and its density gives
\begin{equation}\label{eq:8.flow}
 Z_t=1/D,\qquad
 D_t=Q(u,Z)=-2Z+\frac{u(Z^2-1)}{1+uZ}.
\end{equation}
In particular, $D_t(u,b(u))=-u$. To control the starting values, put
\[
 A=D(u,b(u)),\qquad L=-\frac{(\log A)'}{u},\qquad
 \beta=\frac{b'}{A},\qquad \eps=\beta-L.
\]
Primes denote total $u$-derivatives along $t=b(u)$, and subscripts
$z$ denote derivatives in $z=u^2$. The chain rule and \eqref{eq:8.1} give
\[
 D_u(u,b)=A'+ub'=Au\eps,\qquad b=AuW,\qquad A=\sqrt\pi f_x(x)/u.
\]
Binet's integral for the Stirling remainder $-\log A$ gives
\[
 L=4\int_0^\infty se^{-s}\frac{B(2zs)}{2zs}\,\diff s,
 \qquad B(y)=\frac{1}{e^y-1}-\frac1y+\frac12.
\]
Here $-\log A=\int_0^\infty e^{-xy}B(y)\,\diff y/y$, and
\[
 \frac{B(y)}{y}=2\sum_{j\geq1}(y^2+4\pi^2j^2)^{-1}.
\]
Convexity in $y^2$ bounds this decreasing sum between
$1/12-y^2/720$ and $1/12$. Thus
\[
 0.325\leq\frac13-\frac{2}{15}z^2\leq L\leq\frac13,
 \qquad L_z\leq0,\qquad 0.95<A\leq1,
\]
where the bounds on $A$ follow by integration from $u=0$.

Set $h_i=\int_0^\infty s^ie^{-s}\xi'(2zs)\,\diff s$. Lemma~\ref{lem:8.2}
gives
$i!c_0\bigl[1-\tfrac23(i+1)z\bigr]\leq h_i\leq i!c_0.$
Integration by parts and differentiation in \eqref{eq:8.1} yield
$W=1/3+zh_0$, $W_z=h_1$, and $z(h_1)_z=h_2-2h_1$. Hence
\begin{align*}
 \beta&=(1-zL)W+2zh_1,\\
 \beta_z&=2h_2-(1+zL)h_1-(L+zL_z)W.
\end{align*}
In particular,
\begin{equation}\label{eq:8.2}
 \frac13<\beta\leq\frac13+0.0695z,
 \qquad 0<\eps<0.103z,
 \qquad \beta_z>-0.086.
\end{equation}
Indeed, $(\beta-1/3)/z$ lies between
\[
 c_0\left[\frac56\frac{11}{12}+\frac43\right]-\frac19
 \quad\text{and}\quad 3c_0-\frac{0.325}{3}.
\]
Also $\eps/z\leq0.0695+(2/15)z$ and
$\beta_z\geq2c_0-(13/12)c_0-(1/3+c_0/4)/3=-5/81$.

Apply $\partial_u+A\beta\partial_t$ along $t=b(u)$ to \eqref{eq:8.flow}:

\begin{align*}
 Z_u&=-\beta,& D_u&=Au\eps,& D_{ut}&=-\Omega,\\
 Z_{uu}&=-2u\beta_z+u\eps\beta,
 &&\Omega=1-(2-z)\beta>\frac13.
\end{align*}
Moreover,
$D_{uu}=A\bigl[(1-zL)\eps+2z(\beta_z-L_z)+\Omega\beta\bigr] >0.95(1/9-0.043)>0.064.$
Thus $D_u>0$ and \eqref{eq:8.target} hold initially. On
$b\leq t\leq b+0.31u^3$, we have $D>0.92$ and $0\leq Z\leq0.34u^3$.
Indeed, until a first contact with $0.92$, \eqref{eq:8.flow} gives
$Z\leq(0.31/0.92)u^3$ and $D_t\geq-u-2Z$. Integrating the latter inequality
excludes such a contact.

Continue until the first zero of $D_u$, the right endpoint, or the first
failure of either inequality $D_{ut}<-1/3$ and $D_{uu}>0$. On this interval,
$0\leq D_u\leq0.103u^3$. Integrating the first and second $u$ derivatives
of $Z_t=1/D$ gives
\begin{align*}
 \beta\leq-Z_u
 &\leq\beta+\frac{0.31\cdot0.103u^6}{0.92^2}
 <\frac13+0.072z<0.352,\\
 Z_{uu}
 &\leq-2u\beta_z+u\eps\beta
       +\frac{0.31\cdot2\cdot0.103^2u^9}{0.92^3}
 <0.183u.
\end{align*}
Now
\[
 Q_u=-\frac{1-Z^2}{(1+uZ)^2},\qquad
 Q_Z=-1-\frac{1-z}{(1+uZ)^2},
\]
so
$D_{ut}\leq-1+Z^2+2uZ+(2-z)(1/3+0.072z)<-1/3,$
using $Z^2+2uZ\leq(0.34^2/16+0.68/4)z$. Moreover,
$Q_{uu},Q_{ZZ}\geq0$ and $Q_{uZ}=2(Z+u)/(1+uZ)^3$. It follows that
\begin{align*}
 D_{uut}
 &=Q_{uu}+2Q_{uZ}Z_u+Q_{ZZ}Z_u^2+Q_ZZ_{uu}\\
 &\geq-4(Z+u)\cdot0.352-2\cdot0.183u>-1.9u.
\end{align*}
Therefore $D_{uu}>0.064-1.9\cdot0.31u^4>0$. Neither derivative inequality
can fail. Since $0.103<0.31/3$, the first zero occurs before the right
endpoint. The implicit function theorem gives a smooth function $\theta$
with
\[
 b(u)<\theta(u)<b(u)+0.31u^3,
 \qquad \theta'(u)=-\frac{D_{uu}(u,\theta(u))}{D_{ut}(u,\theta(u))}>0.
\]

For fixed $u<1/2$ and small $\delta>0$, single crossing says that
$D(u+\delta,t)-D(u,t)$ changes sign once, from positive to negative. Since
$D_{ut}(u,\theta(u))<0$, the difference has opposite signs at points
arbitrarily close to either side of $\theta(u)$ for all sufficiently small
$\delta$. Letting $\delta$ decrease to zero gives
\[
 D_u(u,t)\geq0\quad(t<\theta(u)),\qquad
 D_u(u,t)\leq0\quad(t>\theta(u)).
\]
These signs extend to $u=1/2$ by continuity. Since $\theta$ is strictly
increasing, for $t=\theta(u)$ the function $D(\,\cdot\,,t)$ is nonincreasing
up to $u$ and nondecreasing thereafter on $(0,1/2]$. The strict inequality
$D_{uu}(u,\theta(u))>0$ makes the minimum strict locally. Any other point
lies beyond a nearby point with a strictly larger value, so monotonicity
makes the global minimum unique. This also holds when $u=1/2$.

\subsection{The first crossings}\label{sub:8.4}
Write $m_k=1/2+\theta(k^{-1/2})/\sqrt\pi$ for $k\geq4$. In particular,
$m_4<1-3e^{-2}+\frac{0.31}{8\sqrt\pi}<0.616.$
The rational brackets in Table~\ref{tab:8.brackets} show that rank two
beats ranks one and three at mass $.670$, rank three beats two and four
at $.630$, and rank four beats three at $.616$.
\begin{table}[!htbp]
\centering
\caption{Rational brackets for the first ranks. In every row,
$r<R_k(m)<r+0.00002$. The last column encloses $j_k(m)$.}
\label{tab:8.brackets}
\begin{tabular}{@{}rrrr@{}}
\toprule
$m$ & $k$ & $r$ & interval for $j_k(m)$\\
\midrule
$0.670$ & $1$ & $0.97410$ & $(0.49645,0.49649)$\\
$0.670$ & $2$ & $1.48906$ & $(0.49137,0.49141)$\\
$0.670$ & $3$ & $1.85192$ & $(0.49253,0.49257)$\\
$0.630$ & $2$ & $1.41013$ & $(0.52174,0.52177)$\\
$0.630$ & $3$ & $1.77303$ & $(0.52086,0.52090)$\\
$0.630$ & $4$ & $2.06772$ & $(0.52122,0.52126)$\\
$0.616$ & $3$ & $1.74638$ & $(0.52959,0.52962)$\\
$0.616$ & $4$ & $2.04108$ & $(0.52954,0.52957)$\\
\bottomrule
\end{tabular}
\end{table}

For verification, let $c_k=\sqrt{2/\pi},1,\sqrt{2/\pi},1/2$ for
$k=1,2,3,4$, respectively, and use
$0.79788455<\sqrt{2/\pi}<0.79788457$. Lower and upper bounds for $F_k(y)$
are
\[
 c_ky^k\sum_{i=0}^d\frac{(-y^2/2)^i}{i!(k+2i)},
 \qquad d=17,18,
\]
obtained by integrating the Taylor bounds for the exponential. At the two
endpoints they give $F_k(r)<m-0.000002$ and
$F_k(r+0.00002)>m+0.000002$. To bound the density at the same radii, replace
$y^k$ by $y^{k-1}$ and omit the divisor $k+2i$. Each radius interval lies
above the density mode $\sqrt{k-1}$, so the density decreases throughout it.
This proves the last column.

The same calculation with 35 and 36 in place of 17 and 18 gives
the rounded values in Section~\ref{sec:intro} and Figure~\ref{fig:three}.
For the crossings, compare the two densities at the masses half a
unit in the last place to either side of each printed value.
The rational bounds are reproduced by \archivefile{illustration.py}{\nolinkurl{illustration.py}}.

The table and single crossing give
$\tau_1>0.670>\tau_2>0.630>\tau_3>0.616>m_4>\tau_4.$
For $k\geq5$, the unique minimum at $m_k$ among ranks at least four gives
$\tau_{k-1}>m_k>\tau_k$. The bounds $b=AuW$ and
$0<\theta(u)-b(u)<0.31u^3$ give $m_k\to1/2$. Hence the integer crossings
decrease to $1/2$. Chaining the adjacent comparisons proves
Proposition~\ref{prop:8.1}.

\subsection{Pressures at the later crossings}\label{sub:allrank-pressure}

\begin{lemma}\label{lem:allrank-pressure}
For an integer $k\ge9$ put $u=k^{-1/2}$. At the crossing $\tau_k$ we have
\[
 u<b_{k+1}(\tau_k)<b_k(\tau_k)<u+.413u^3,
 \qquad b_k(\tau_k)-b_{k+1}(\tau_k)<.17u^3,
 \qquad \tau_k-\tfrac12>.184u.
\]
In particular, at a contact with $w=\tau_k$ in
Definition~\ref{def:contact}, every minimizer attaining $I_\infty(v)$
has pressure $-b$ with
$1/\sqrt{k}<b<(1+.413/k)/\sqrt{k}$.
\end{lemma}

\begin{proof}
In the coordinates of Appendix~\ref{sub:8.3},
$-D_t(w,t)=b_{w^{-2}}(m)$ at $t=\sqrt\pi(m-1/2)$. We bracket the
crossing by integrating $D_w$ over $[(k+1)^{-1/2},k^{-1/2}]$.

\smallskip\noindent\emph{Initial derivative.}
Lemma~\ref{lem:8.2} gives
$\xi'(2x)\ge c_0(1-4x/21-.32x^2)$ for $x\ge0$.
Put $s=w^2\le1/9$ and write $T(w)=b(w)$ for the reference mass
coordinate in Appendix~\ref{sub:8.3}. Integrating the new inequality gives
\[
 h_0\ge c_0(1-4s/21-.64s^2),\qquad
 h_1\ge c_0(1-8s/21-1.92s^2).
\]
Retaining one more term in the partial fractions for $B(y)/y$ gives
$B(y)/y\le1/12-y^2/720+y^4/30240$, since
$1/(1+a)\le1-a+a^2$ for $a\ge0$. Hence
\[
 \tfrac13-\tfrac{2}{15}s^2\le L
 \le\tfrac13-\tfrac{2}{15}s^2+\tfrac{16}{63}s^4
 \le\tfrac13-.13s^2.
\]
Using $\beta=(1-sL)(1/3+sh_0)+2sh_1$, we obtain
\[
 \tfrac1{15}-.11s
 \le\tfrac1{15}-\tfrac8{105}s-.262s^2
 \le \frac{\beta-1/3}{s}
 \le 3c_0-L/3<.068.
\]
For the lower bound use $L\le1/3$ and the bounds for $h_0,h_1$.
Since $1\ge A\ge e^{-s/6}\ge1-s/6$ and $\eps=\beta-L$, it follows that
\begin{gather*}
 \tfrac13+.05s\le\beta\le\tfrac13+.068s,\qquad
 .327<T'=A\beta<.343,\\
 \tfrac1{15}w^3\le D_w(w,T(w))=Aw\eps<.083w^3.
\end{gather*}
For the last line use $\eps/s\ge1/15+.02s$ and
$\eps/s\le.068+2s/15$.

\smallskip\noindent\emph{Variation with mass.}
Put $v=(k+1)^{-1/2}$, $z=u^2$ and
\[
 \Delta=u-v=\frac{u^3}{1+z+\sqrt{1+z}},
 \qquad .46u^3<\Delta\le u^3/2,\qquad
 t_1=T(u)+.2u^3.
\]
On $v\le w\le u$, $T(w)\le t\le t_1$, we claim
\begin{equation}\label{eq:allrank-strip}
 .97<D\le1,\qquad 0\le Z\le.384u^3,\qquad
 .305<-D_{wt}\le\tfrac13+z/4 .
\end{equation}
Indeed $t_1-T(w)<.372u^3$. Until a first contact with $D=.97$,
\eqref{eq:8.flow} gives $Z\le.372u^3/.97$ and $-w-2Z\le D_t<0$,
so $D\ge1-z/6-.372z^2(1+.768z)>.97$.

Starting at $Z_w=-\beta$, continue under $|Z_w|\le.35$. Since
\[
 -D_{wt}=\frac{1-Z^2+(1-w^2)Z_w}{(1+wZ)^2}+Z_w,
\]
we have $|D_{wt}|\le1.7$ and $|D_w|\le(.083+1.7\cdot.372)u^3$.
Integrating $Z_{wt}=-D_w/D^2$ yields
$|Z_w+\beta|\le.372(.083+1.7\cdot.372)u^6/.97^2<.30z^3$,
which preserves the continuation bound. The numerator above is
positive. Bounding the reciprocal square between $1-2wZ$ and $1$ gives
\begin{align*}
 -D_{wt}&\ge1-Z^2-2wZ-2(1/3+.068z+.30z^3)>.305,\\
 -D_{wt}&\le1-(2-s)(1/3+.05s-.30z^3)
 \le\tfrac13+\tfrac7{30}z+.05z^2+.60z^3\le\tfrac13+z/4.
\end{align*}

\smallskip\noindent\emph{Bracketing the crossing.}
At fixed $w$ the pressure magnitude above $T(w)$ is
\[
 -D_t=w+Z\left(1+\frac{1-w^2}{1+wZ}\right).
\]
This increases from $w$ to infinity. Choose $t_0$ with
$-D_t(v,t_0)=u$ and put $Z_0=Z(v,t_0)$.
Then $0<Z_0<\Delta$, so $v(v+Z_0)\le vu\le z$.
The parenthesis lies between $2-z$ and $2$. As $\diff t=D\,\diff Z$
and $D(v,t)\le A(v)\le1$ above $T(v)$, we have
$t_0-T(v)\le\Delta/(2-z)<t_1-T(v),$
where $t_1-T(v)\ge.327\Delta+.2u^3$. Now \eqref{eq:allrank-strip}
gives $t_0-T(v)\ge.97\Delta/2>T(u)-T(v)$.

Write $\langle\cdot\rangle$ for the uniform average over $v\le w\le u$.
Then $\langle T(w)-T(v)\rangle$ and $\langle T(u)-T(w)\rangle$ are
both at least $.327\Delta/2$. Also
$\langle w^3\rangle=(u+v)(u^2+v^2)/4\ge2\Delta$, since
$u^2-v^2=u^2v^2$. Integrating \eqref{eq:allrank-strip} from $T(w)$
and averaging gives
\begin{align*}
 \langle D_w(w,t_0)\rangle
 &\ge\Delta\left[\tfrac2{15}
 -(\tfrac13+z/4)\left(\tfrac1{2-z}-.327/2\right)\right]>0,\\
 \langle D_w(w,t_1)\rangle
 &\le .083u^3-.305(.2u^3+.327\Delta/2)<0.
\end{align*}
The first sign follows at $z=1/9$, the second from $\Delta>.46u^3$.
Thus single crossing gives $t_0<t_*=\sqrt\pi(\tau_k-1/2)<t_1$.
Since $T(0)=0$ by continuity, $t_*>T(u)>.327u>.184\sqrt{\pi}\,u$.
Monotonicity gives $b_{k+1}(\tau_k)>u$, and
$Z(u,t_*)\le.2u^3/.97$ gives $b_k(\tau_k)\le u+.4u^3/.97$.
The pressure difference is the integral of $-D_{wt}(w,t_*)$ in $w$,
hence lies between zero and $(1/3+z/4)\Delta<.17u^3$ by
$\sqrt{1+z}\ge1+.48z$. This proves the three bounds.
For a contact, apply \eqref{pressurebracket}. When $v=w$, any
other minimizer has its pressure in the closed interval by first
variation, and the bounds on the two endpoints are strict.
\end{proof}

\section{Numerical bounds at six crossings}\label{app:digits}
\running{B.\enspace Bounds at six crossings}
To verify Table~\ref{tab:bounds} and \eqref{anchor}, write
\[
 c_i=\frac{2^{1-i/2}}{\Gamma(i/2)},\qquad
 \rho_i(r)=c_i r^{i-1}e^{-r^2/2}.
\]
The degree-$79$ and degree-$80$ Taylor polynomials bound $e^{-x}$
from below and above for $x\ge0$. Multiplication by $c_ir^{i-1}$
and integration give
\[
 c_i\sum_{j=0}^{79}
 \frac{(-1)^j r^{i+2j}}{2^j j!(i+2j)}
 \ \le F_i(r)\le\\
 c_i\sum_{j=0}^{80}
 \frac{(-1)^j r^{i+2j}}{2^j j!(i+2j)}.
\]
For even $i$, $c_i$ is rational. For odd $i$, it is
$\sqrt{2/\pi}/(i-2)!!$. Enclose $\pi$ with the alternating arctangent
series and Machin's identity, and verify by squaring that
$.79788456080286535587989211986876 <\sqrt{2/\pi}< .79788456080286535587989211986877.$
The polynomial sums below are positive, so directed normalization
preserves their inequalities.

At each endpoint mass in Table~\ref{tab:bounds}, these CDF bounds
give rational brackets for $R_k$ and $R_{k+1}$ beyond their density
modes $\sqrt{i-1}$. The densities decrease there, so their values at
the extreme radii certify $j_k-j_{k+1}>0$ at the lower mass and
$j_k-j_{k+1}<0$ at the upper mass. The five positive gaps exceed
\[
 2.94\cdot10^{-11},\quad2.40\cdot10^{-11},\quad
 2.10\cdot10^{-11},\quad1.86\cdot10^{-11},\quad3.06\cdot10^{-9}.
\]
Since $r\mapsto r-(i-1)/r$ is strictly increasing, the lower radius
at the lower mass gives each $b_0$ bound. At the upper mass for $k=17$,
the radius upper bound is $4.124722434772$, which gives the required
upper pressure. For \eqref{anchor}, bisect $[2,5]$ at the masses $.57428$ and
$.57430$ for ranks seven and eight, using the same bounds. After
$45$ bisections at each mass, the lower bounds for $j_7-j_8$ at
the first and $j_8-j_7$ at the second exceed $1.2\cdot10^{-7}$ and
$5.48\cdot10^{-8}$, respectively. At the second mass,
$j_8>.54973$ and $b_8<.37993$. Monotonicity gives \eqref{anchor}.

\section{A max--min comparison in real projective space}\label{sub:11.3}
\running{C.\enspace A comparison in projective space}
Chen \cite[Proposition~2.1 and Lemmas~2.3, 2.4, 3.1 and 4.1]{ref10} obtains the
unrestricted value from a classification in real projective space.
In this comparison, the first $n$ coordinates on the sphere of radius
$\sqrt N$ converge in law to $\gamma_n$. The extra perimeter factor
$\sqrt{1-(x\cdot\nu)^2/N}$ tends to one on bounded sets.
The proposed antipodal minimizers are defined by a bound on the
squared length of a coordinate projection. For a uniform point on
the sphere this squared length divided by $N$ has a Beta distribution.
At a limiting mass above
one half, stability keeps one block dimension bounded. Along a subsequence
on which it is fixed, the limit gives a round Gaussian cylinder or its complement.
Our proof does not use this implication. We explain the difficulty
with the classification argument in the preprint \cite{ref30}.

\subsection{The Clifford torus}\label{sub:projective}
The issue arises in the proof of the projective classification in
Viana's preprint \cite[Lemmas~4.1--4.2, pp.~8--10]{ref30}. We use
that version's notation and sign convention in this subsection.
Let $N$ be a unit normal, $A=-\diff N$, and let $\mathcal I$ be the
index form per unit area, summed over components for a vector field.
In the two-dimensional case put $M=SO(4)\times S^3$ and
\[
 \Phi_{a,b}=-(x\cdot a)x+(N\cdot a)N+(x\cdot b)N,\qquad
 \mathcal F(\varphi,a,\beta)=\mathcal I(\Phi_{a,b},\Phi_{a,b}),
 \quad b=\beta\varphi a.
\]
For the inclusion $\iota:M\to M\times\R$ at height zero, set
\[
 m_1=\sup_{f\simeq\iota}\ \min_{f(M)}\mathcal F.
\]
The preprint's Lemma~4.2 asserts that at each critical point, for
positive mean curvature, $\Phi_{a,b}$ has zero mean. At $\beta=0$
the angular derivatives in $\varphi$ vanish identically, and the
radial derivative tests only $\varphi a$. The following example occurs
at the max--min level itself.

\begin{proposition}\label{prop:torus}
For the antipodal quotient of the Clifford torus
$S^1(1/\sqrt3)\times S^1(\sqrt{2/3})\subset S^3$, the volume-preserving
index form is nonnegative, yet $m_1=-1/12$ per unit area. A critical
point at this level has $\E\Phi_{a,b}\ne0$.
\end{proposition}

\begin{proof}
Write $x=(ru,sv)$ with $u,v\in S^1$, $r^2=1/3$ and $s^2=2/3$.
Take $N=(-su,rv)$. The principal curvatures are $\sqrt2,-1/\sqrt2$,
so $\tr A=1/\sqrt2>0$ and $|A|^2+2=9/2$.
Nonconstant Fourier modes on the quotient have $i+j$ even and
$i^2/r^2+j^2/s^2\ge9/2$, proving stability.

With normalized area,
\[
 S=\E(NN^\top-xx^\top)=\tfrac16\diag(1,1,-1,-1),\qquad
 \E(Nx^\top)=-\sqrt2\,S.
\]
The index formula \cite[Lemma~4.1]{ref30} now gives
\[
 \mathcal F=\tfrac12 a^\top Sa-\sqrt2\,a^\top Sb+b^\top Sb
           =(b-a/\sqrt2)^\top S(b-a/\sqrt2).
\]
At $\beta=0$ the minimum is $-1/12$, so $m_1\ge-1/12$.
Fix $\varphi_*\in SO(4)$ with $\varphi_*e_3=e_4$. Then
$\mathcal F(\varphi_*,e_3,\beta)=-1/12-\beta^2/6.$
For every admissible $f$, its projection to $M$ is homotopic to the
identity of this closed connected manifold and hence surjective by
degree. Thus $f(M)$ meets this vertical line, proving the reverse bound.
At $(\varphi_*,e_3,0)$ the derivative along $S^3$ vanishes since $e_3$
is an eigenvector of $S$. The other derivatives vanish by the two
preceding formulas, yet $\E\Phi_{e_3,0}=Se_3=-e_3/6$.
\end{proof}

This contradicts the balance assertion of the preprint and its
deduction of $m_1=0$ from stability. The torus itself belongs to the
classified family. The example therefore leaves the classification
and \eqref{eq:1.3} undecided by this argument. We make no claim about
the corresponding passage in the published version.

\section{Auxiliary comparisons for the first eight changes of rank}
\label{auouter-appendix}
\running{Auxiliary comparisons for the outer phases}
At a permitted sphere the degree-two projection must cost zero.
We derive the matrix bounds that enforce this, then verify the
support and curvature tests in Table~\ref{out-eighth-tests}.

Throughout, the compact factor is smooth, positively curved and
centrally symmetric, $H=u-b$, $b>0$, and the even volume-preserving
second variation is nonnegative. We specify where stability after
adjoining a line is needed. Use $T=\E x\nu^\top$, $N=\E\nu\nu^\top$,
$Q=\E q$, $C=3-Q$, $D=(1-Q)/b$, $U=\E u$ and $d=n-1$ as in
Section~\ref{out-eighth}. Thus $D$ here is a number. By
\eqref{eq:10.1}, \eqref{eq:B.rank-identities} and \eqref{r27},
\begin{equation}\label{auouter-start}
 D\ge U^{-1}+\frac{2\Var(u)}{bU^2},\qquad
 T=\E A+bN,\qquad CT\succeq b(I+2N).
\end{equation}

\subsection{From two matrices to scalar tests}
\label{auouter-matrix}

\begin{lemma}\label{auouter-tensor}
Let $0<b_0\le b\le b_1<2$ and $B=T^{-1/2}NT^{-1/2}$. Then
\[
 \tr(TB)=1,\qquad \tr(TB^2)\ge D,\qquad
 l(B)\preceq T\preceq g(B),
\quad l(z)=\frac1{D+2/b_0-2z},\quad g(z)=\frac1{z+1/z-b_1}.
\]
In particular $3z+1/z\le D+2/b_0+b_1$ on the spectrum of $B$.
\end{lemma}
\begin{proof}
For a fixed vector $v$, put $w=T^{-1}Nv$ and
$f=v\cdot\nu-w\cdot x$. Then $f\nu$ is even with mean zero.
Summing its componentwise stability inequalities cancels $qf^2$ and gives
$0\le\E(|\nabla f|^2-f^2) =v^\top(\E A^2-N+bNT^{-1}N)v.$
Indeed $\E xx^\top=I-N+bT$ by integration by parts, and the mixed
term before substituting $w$ is $2v^\top(T-\E A)w$.
Taking traces gives $\tr(NT^{-1}N)\ge D$.
The other trace is $\tr N=1$. Both $N$ and $T$ are positive definite.
The Schur complement of $N$ in the covariance of $(x,\nu)$ gives
$TN^{-1}T\preceq I-N+bT$. Conjugate this and the last bound in
\eqref{auouter-start} by $T^{-1/2}$ to get
$B+B^{-1}-bI\preceq T^{-1}\preceq (D+2/b)I-2B.$
Substituting the endpoints and inverting proves the claim.
\end{proof}

Write $\eta=(U_c-\zeta)/n$ for a chosen center $U_c>0$ and shift
$\zeta$. The following form includes
\archivefile{replays/outer34/V067-CHI4-COMPLETE-RANK-TEN-CONTACT-EXCLUSION.md}{V067, (67.2)}.
Suppose for every $z>0$ with $3z+1/z\le D+2/b_0+b_1$ one has
\begin{align}
 n\Lambda\big(y(1-\zeta z)-\eta\big)^2
 &\le A_0+A_1(ny-U_c)+A_2(D-D_c) \notag\\
 &\qquad+\gamma(D)(nyz-1)-\delta(nyz^2-D),
 \qquad y=g(z),\label{auouter-scalar}
\end{align}
where $\Lambda>0$ and $\delta\ge0$. Then
\begin{equation}\label{auouter-payment}
 \Lambda\left(\|(T-\zeta N)^\circ\|_F^2+\frac{(U-U_c)^2}{n}\right)
 \le A_0+A_1(U-U_c)+A_2(D-D_c).
\end{equation}
At $y=l(z)$, $yz$ is affine in $y$ and $yz^2$ is affine plus
$1/(4y)$. Thus left minus right is convex in $y$. At both endpoints
of the admissible $z$ interval, $l=g$, so the test holds also at $l$. For affine $\gamma$
and fixed $z$, test \eqref{auouter-scalar} only at the endpoints
of the allowed $D$ interval.

Work in a $B$-eigenbasis and set $K=I-\zeta B$.
The quadratic term is
$\tr(T-\zeta N)^2=\sum_{ij}K_iK_jT_{ij}^2\le\tr Y^2$ for
$Y=|K|^{1/2}T|K|^{1/2}$. Since
$\tr[(Y-|K|l(B))(|K|g(B)-Y)]\ge0,$
we have $\tr Y^2\le\sum_i K_i^2[(l_i+g_i)T_{ii}-l_i g_i]$.
Keep the sign in the linear term $-2\eta\sum_i K_iT_{ii}$.
Interpolate the scalar tests at $T_{ii}$, sum and divide by $n$.
Both traces in Lemma~\ref{auouter-tensor} now give \eqref{auouter-payment}.

For a comparison radius $R>0$ one can instead use
$\eta=(R-\zeta)/(R^2-bR+1)$ and $U_c=\zeta+n\eta$.
If
\[
 \frac{((\zeta+\eta)z/R-\eta)^2}{1-bz+z^2}\le M
\]
on the spectral interval, then
\begin{equation}\label{auouter-knot}
 \|(T-\zeta N)^\circ\|_F^2+\frac{(U-U_c)^2}{n}
 \le M\E[G+(u-R)^2].
\end{equation}
Indeed take both pressure endpoints equal to $b$. The scalar test
here is $(y(1-\zeta z)-\eta)^2\le M[1-(2R-b)y+(R^2-1)zy]$.
At $y=g(z)$ cancel the factor $(1-Rz)^2$ by continuity.
At $l$ use convexity as before. Summing gives the result since
$\E r^2=d+bU$. This proves the estimate used at the double zero in
\archivefile{replays/outer56/V070-CHI5-RANK-SIX-AND-EXACT-KNOT.md}{V070}.
If $R>\zeta$, then $U_c$ lies above its tangent $V_b$ at $b_0$.
Consequently $-(U-U_c)^2\le 2\xi(U-V_b)+\xi^2$ for $\xi\ge0$,
giving the affine correction in
\archivefile{replays/outer7/V075-CHI7-RANK-NINE-SIGNED-TRACE-CREDIT.md}{V075, (75.1)}.

\subsection{Paying for the projection with the support variance}
\label{auouter-log}

Suppose $A_2\le0$ in \eqref{auouter-payment} and
$D\ge\E J_0(u)+c\Var(u)$, where $0\le -c A_2\le\Lambda/n$.
Subtract the trace square in \eqref{auouter-payment} and use
$\Var(u)=\E(u-U_c)^2-(U-U_c)^2$. It follows that
\begin{equation}\label{auouter-price}
 \Lambda\|(T-\zeta N)^\circ\|_F^2\le\E\mathcal B(u),\qquad
 \mathcal B(u)=A_0+A_1(u-U_c)+A_2[J_0(u)+c(u-U_c)^2-D_c].
\end{equation}
For $U\le R_*$ one can take $c=2/(b_1 R_*^2)$ and
$J_0(u)=2/U_c-u/U_c^2$ by \eqref{auouter-start}.

For the logarithmic estimate assume $u\ge b_1$ and put
$J=d+(R_*+b_1)^2$, $a=\exp(\E\log u)$. Stability of $\log(u/a)$ gives
\[
 b(D-\E(1/u))=\E\frac{D_\gamma u}{u}
 =\E|\nabla\log u|^2\ge\E[(1+q)\log^2(u/a)].
\]
Here $D_\gamma u=(1-q)u-b$. Since $a\le U\le R_*$,
$(u+a)^2\le(u+R_*)^2\le J(1+q)$ by $dq\ge(u-b_1)^2$.
Using $|\log(u/a)|\ge 2|u-a|/(u+a)$ proves the assertion with
$J_0(u)=1/u$ and $c=4/(b_1J)$.

For the refinement in
\archivefile{replays/outer/G112-LOW-SUPPORT-GEOMETRIC-MEAN-PREMIUM.md}{G112},
suppose $u\ge h\ge R_*/3$ and $C\le C_*\le3$.
Then
\[
 a\ge A_*:=\frac{(n+2)b_0}{C_*}
       \left(1-\frac{C_*-2-b_0/R_*}{2}\right).
\]
Indeed $\log x\ge x-1-(x-1)^2$ on $x\ge1/3$ by differentiation.
Apply this at $u/U$, then use $e^s\ge1+s$ and \eqref{auouter-start}.
Let $h<a_0<A_*$, $k_0\ge0$ and
$\Delta=d-(u-b_1)(R_*+b_1)$. If on $[h,a_0]$ one has
$4u(A_*-u)^2[\Delta^2+2d(A_*-u)^2/3] \ge k_0 J d(a_0-u)(R_*-u)^2(u+R_*)^2 ,$
add $k_0(a_0-u)(R_*-u)^2/(b_1u)$ to $J_0$.
To see this, $\log^2(u/a)\ge4z^2(1+2z^2/3)$ for $z=(u-a)/(u+a)$
by the series of $\operatorname{arctanh}$. Also
$J[1+(u-b_1)^2/d]=(u+R_*)^2+\Delta^2/d$.
After subtracting $4(u-a)^2/J$ from $(1+q)\log^2(u/a)$ there remains at least
\[
 \frac{4(u-a)^2}{Jd(u+R_*)^2}
 \left(\Delta^2+\frac{2d}3(u-a)^2\right).
\]
Divide the original nonnegative energy by $b_1$ before this subtraction.
On $[h,a_0]$ use $a\ge A_*$, and beyond $a_0$ the added term is nonpositive.
\subsection{The angular and radial integrands}
\label{auouter-operators}

For $Z=\phi-\alpha f_\zeta$ put $t=r^2$, $V=u\psi\nabla_\sigma r$.
The radial parametrization
$\vartheta\mapsto r(\vartheta)\vartheta$ sends $V$ to $r^3\psi X/u$.
Indeed $\nabla_\sigma r=r\vartheta-r^2\nu/u$ by the normal equation.
The angular area element on the surface is proportional to
$ur^{-n}$ times surface area. Differentiating the density-weighted
field $r^{3-n}\psi X$ and dividing by $ur^{-n}$ therefore gives
\[
 \operatorname{div}_\sigma V
 =r\psi(du-tH)+\frac{G}{u}(2r\psi+t\psi_r+r^3KH\psi_u).
\]
Here one uses $\nabla r=X/r$, $\nabla u=AX$ and
$\operatorname{div}X=d-uH$ on the surface.
A surface gradient $g$ pulls back to $r[g-\nu(g\cdot X)/u]$.
For $g=p X/r+sAX$ the squared length after pulling back and
multiplying by $u^2$ is bounded by
$\mathcal G(p,s)=tG[(p+rKHs)^2+u^2H^2K(1-K)s^2],$
since $|AX|^2\le H A(X,X)$. In particular this proves
\eqref{out-metric}. With $0<\mu<1$ set
\[
 \mathcal R=
 \frac{(Z+2n\Psi+\operatorname{div}_\sigma V)^2}{1-\mu}
 +\frac{2n}{\mu u^2}\mathcal G(\Psi_r-u\psi,\Psi_u).
\]
For a unit degree-two harmonic $Y$ integrate the scalar in the first
square against $Y$, adding $(V-\nabla_\sigma\Psi)\cdot\nabla_\sigma Y$.
The two extra pairings vanish in sum because $-\Delta_\sigma Y=2nY$.
Cauchy's inequality with weights $1-\mu,\mu$ gives
$\|\Pi_2Z\|_2^2\le\E_\sigma\mathcal R$. For radial tests one can
replace $G/u$ by
\[
 \frac Gu+\frac{r(u-h)(r-u)(u-z_0)^2}{hz_0^2u}
\]
wherever its coefficient in an upper bound is nonnegative,
provided $r\ge u\ge h>0$ and $z_0>0$.

If $\E\mathcal B\ge\|(T-\zeta N)^\circ\|_F^2$, $P\le\bar p$
and $\lambda>1$, then
\begin{align}
 \Var_\sigma\phi
 &\le\E_\sigma\left[
 \frac{\mathcal G(\phi_r,\phi_u)}{4(n+2)u^2}
 +\frac{(n+4)\lambda}{2(n+2)(\lambda-1)}\mathcal R\right]
 +\frac{(n+4)\lambda\alpha^2}{4n}P\bar p\,\E\mathcal B .
 \label{auouter-angular}
\end{align}
Apply \eqref{out-angular-gap} and \eqref{auouter-observable},
splitting the square of the projection of $\alpha f_\zeta+Z$ with
weights $\lambda$ and $\lambda/(\lambda-1)$. Adding a constant to
$f_\zeta$ does not affect $\Pi_2 f_\zeta$. Replace $P^2$ by $P\bar p$
only after averaging, since $\E\mathcal B\ge0$ but $\mathcal B$ may
change sign.

The radial divergence also permits a function $Y=Y(r,u)$.
Indeed $-\operatorname{div}_\gamma(YX/L)$, multiplied by $L$, equals
$[1-bu+(1-n/t)u^2]Y-G(Y_r/r+KH Y_u).$
This gives all three radial terms on taking
$Y=Y_0(r)+(r-u)Y_1(r)+(r-u)^2Y_2(r)$.
The curvature multiplier uses
$\E[v(uq-H)-v'KHG/r]=0$ by integrating $-vD_\gamma u$.
For $v\ge0$ one may replace $q$ by
$H^2\max\{1/d,(1-2K)/(d-1),(1-1/(4d)-K)/(d-1)\}.$
Use the tangents to $K^2+(1-K)^2/(d-1)$ at $1/d,0,1/(2d)$,
respectively, and take $K=1/d$ if $G=0$.

To prove the first correction in \eqref{out-extra-tests},
diagonalize $T$ and write $t_i=T_{ii}>0$. Test ordinary stability
with the centered fields $x_i\nu-t_i u e_i/U$. Since
$(D_\gamma+1+q)u=2u-b$, the result is
\[
 0\le -bt_i+\frac{4t_i}{U}\E(x_i\nu_i u)
    -\left(\frac bU+\frac{2\E u^2}{U^2}\right)t_i^2.
\]
Divide by $t_i$ and sum to get $2\E u^2\ge(n+1)bU$. Now
$\E G=d+bU-\E u^2$ gives the claim.

For the second correction assume minimality after adjoining a line.
Testing with the extra coordinate times any odd vector field $f$
gives $-\E[f\cdot(D_\gamma+q)f]\ge0$. Apply this to
$f=\alpha(t)ux+\beta(t)\nu$ with $\beta'=-t\alpha'$.
The fields $ux,\nu$ have images $(2A-bI)X,0$ under $D_\gamma+q$.
The cross derivatives cancel since
$\nu\cdot\nabla(ux)=ux\cdot\nabla\nu$.
Consequently
\[
 0\le\E[4t(\alpha')^2G^2+\alpha^2u(bG-2A(X,X))]
  =\E[\alpha^2G(t-n-1)+4(t(\alpha')^2-\alpha\alpha')G^2].
\]
The equality follows by integrating
$\operatorname{div}_\gamma(\alpha^2GX)$.
Taking $\alpha=1$ gives the second correction. With $n=3$,
$\alpha=t^{-1/4}$ and $\alpha=t^{-1/2}$ respectively give the
S078 and G073 tests. In either case replacing
$G^2/t$ by $4(r-u)^2$ increases the upper bound for the
nonnegative integral. The negative of that bound can be added to
the radial comparison.

\subsection{Bounding a long axis}
\label{auouter-poles}

Let $Me$ be a farthest point. For the small ranks, positive
curvature and $A\preceq(M-b)I$ give
\begin{equation}\label{auouter-roll}
 u\ge Mz+\frac{1-z}{M-b},\qquad z=|\nu\cdot e|.
\end{equation}
Along each great circle of normals from $e$ the support $h$ satisfies
$h''+h\ge1/(M-b)$ by the principal radius bound. Integrate against
the sine kernel with initial data $(M,0)$ and use symmetry.
For $M\ge M_0>b_0$ the bound with $b=b_0$ increases with $M$
when $z\ge[1+(M_0-b_0)^2]^{-1}$. Thus for
$0<\eta<\min(M_0,1/(M_0-b_0))$ and
$(c-\eta)/(M_0-\eta)\ge [1+(M_0-b_0)^2]^{-1}$,
$(u-c)^2\ge((M_0-\eta)z-(c-\eta))_+^2.$
To estimate the left side, eliminate $Q$ between
\eqref{auouter-start} and $dQ\ge\Var(u)+(U-b)^2$:
$(2d+U^2)\Var(u)\le dU^2-dbU-U^2(U-b)^2.$
As a quadratic in $b\le b_1$ the right side exceeds its value at
$b_1$ by at most $[d/2-U(U-b_1)]_+^2$, by completing the square.
This last term matters in a few of the small-rank rows.

For larger ranks take $y=\E\nu_e^2$, $z=L_n\sqrt y$ and
$I=1+2y$ as in \eqref{out-radius-quartic}. If $M\ge L_n$ then
$\|u\|_2\ge z$ and $C\le C_b$ for
$C_s=3-(z-s)_+^2/d$. The covariance inequality and
\eqref{auouter-start} give
$y(1-y)\ge T_{ee}^2-byT_{ee} \ge b^2 I(I-C_b y)/C_b^2 .$
Indeed $T_{ee}\ge bI/C_b\ge by$. For $d\ge4$, $z^2\le d+2$,
$y\le.08$, the last expression increases with $b$.
Its derivative has the sign of
$2(I-C_b y)C_b-(2I-C_b y)bC'_b$, which is positive since
$C_b\ge1.5$, $bC'_b\le .75$ and $I-C_b y\ge1-y$.
Thus the substitution $b=b_0$ needs only the lower bound on $M$.

For the short-axis test \eqref{out-short-support}, put
$\Phi(s)=sM(s)=e^{s^2/2}\int_0^s e^{-t^2/2}\,\diff t$.
Gaussian divergence of $\Phi(s)e$ in the body gives
$\E[p\Phi(s)z]=1$ with $s=x\cdot e$, $z=\nu\cdot e$.
On the surface $D_\gamma s=-s+bz$, $D_\gamma z=-qz$ and
$|\nabla s|^2=1-z^2$. Integrate $D_\gamma$ of a primitive of $a$,
then pair $D_\gamma z$ with $h(s)$ by self-adjointness.
Adding gives \eqref{out-short-support}.
In the sector $s\ge0$, $z\le0$, one has
$u\le M\sqrt{1-z^2}$ and hence $q\le H^2\le M^2(1-z^2)$.
All signs in this substitution use $h(s)\ge0$ for $s\ge0$
in the tested range.
\subsection{Two estimates of the exterior integral}
\label{auouter-mills}

For the retained exterior term of
\archivefile{src/R114-115-CHI6-SHARP-SUPPORT-AND-HAZARD-PRICES.md}{R115},
let $r=r_n(b)$ and $Q_*=d/r^2$. Write
$w_r(t)=e^{-rt-t^2/2}(1+t/r)^d$. We have $Q\le Q_*$ by
\eqref{auouter-start} and $U\le r$. Jensen's inequality, with
weights proportional to $\kappa_i$, gives for $s\ge0$
\[
 \E\sum_i\frac{\kappa_i^2}{1+s\kappa_i}
 \le\frac{Q}{1+sQ/(U-b)}
 \le\frac{Q}{1+sQr/d}.
\]
The derivative of $x/(1+sxr/d)$ is at least $(1+s/r)^{-2}$
on $[0,Q_*]$. Integrate the resulting difference from the sphere
against $s\,\diff s$ on $[0,t]$. Since the logarithmic derivative
of $(1+s\kappa)e^{-s\kappa}$ is $-s\kappa^2/(1+s\kappa)$,
Jensen's inequality for the exponential and $e^x\ge1+x$ give
\[
 \frac{1-m}P\ge \int_0^\infty w_r(t)
   \left(1+(Q_*-Q)\frac{t^2}{2(1+2t/(3r))^2}\right)\diff t .
\]
Here the average of $s$ with weight $s\,\diff s$ equals $2t/3$.
Both kernels decrease in $r$ for $d\ge2$, since the logarithmic
derivative of the second divided by $t$ is
$-1-d/[r(r+t)]+4/[r(3r+2t)]<0$.
An upper bound $\widehat r$ can therefore replace $r$ in both
kernels. In solving for $Q$ also use $Q_*\ge d/\widehat r^2$.
For $d\ge6$ a lower polynomial bound follows on putting $x=t/\widehat r$:
\begin{align*}
 &(1+x)^6-(1+2x/3)^2
 (1+14x/3+25x^2/3+184x^3/27+11x^4/5)\\
 &\hspace{25mm}=4x^4/405+46x^5/1215+x^6/45 .
\end{align*}
This proves the required integral bound independently of the
intermediate estimates cited in R115.

For the eighth phase one can test a proposed ceiling $C_*$ directly.
If $C\ge C_*$ then $Q\le3-C_*$. Choose a rational
$k_*\ge\sqrt{(3-C_*)/d}$ and put $r=b_1+dk_*$.
The same Jensen argument in the curvature squares as in
\eqref{out-curvature-tangent}, followed by monotonicity, gives
\begin{equation}\label{auouter-direct}
 \frac1{1.2804034}>\frac{1-m}P
 \ge\sum_{i=0}^d\binom di k_*^i J_i(r),\qquad
 J_i(r)=\int_0^\infty t^i e^{-rt-t^2/2}\,\diff t .
\end{equation}
Integration by parts gives $J_0=(1-F_1(r))/\rho_1(r)$, $J_1=1-rJ_0$ and
$J_{i+1}=iJ_{i-1}-rJ_i$ for $i\ge1$.
In 164 of the 215 rows the sum in \eqref{auouter-direct} exceeds
$1/1.2804034$ by more than $2.77\cdot10^{-6}$ on taking $k_*$
rounded upward to $18$ decimal places.

The other 51 use the normal moment $y=\lambda_{\min}(N)$.
Lemma~\ref{auouter-tensor} and \eqref{auouter-start} give
$D\le(C/b)\sum_i f(m_i)$ where $m_i$ are the eigenvalues of $N$
and $f(z)=z^2/(1+2z)$. Thus
$C[1-d f(y)-f(1-dy)]\le2$ by convexity.
The expression in brackets increases up to $1/n$.
If it reaches $2/C_*$ at $s$, it suffices to prove $y>s$.
Indeed, coordinate Cauchy and the bound $T_{ee}\ge b(1+2y)/C$
along a least eigenvector give
\[
 1-d f(y)-f(1-dy)\le\frac2C
 \le\frac{y+\sqrt{y^2+4y(1-y)/b_0^2}}{1+2y}.
\]
Clearing positive factors and squaring gives the quartic of
Section~\ref{out-eighth}. Its left side is positive up to an upper
bracket for $s$ in each of these rows. To check this, start with
$[0,1/n]$, bisect 48 times, and denote the right endpoint by $v$.
For the quartic $p$ all coefficients of
$(1+t)^4p(v/(1+t))$ are positive.

\subsection{Reproducing the input bounds}
\label{auouter-verify}

Here are details of an independent arithmetic check of the inputs to
Table~\ref{out-eighth-tests}. The final pointwise signs also require
the angular fields of that table.

\emph{Crossings and radii.}
Use the series in Appendix~\ref{app:digits} through orders 219 and
220, with the two arctangent series in Machin's formula taken through
indices 110 and 111. If $x,y$ are candidate crossing radii for ranks
$k,k+1$, set $\delta=10^{-66}$, $\epsilon=10^{-74}$. At each
$Y=y\pm\delta$, bracket $F_{k+1}(Y)$ between the values of $F_k$
at $x\pm\delta-\epsilon$ and $x\pm\delta+\epsilon$, using the same
sign as for $Y$. The densities decrease there. Compare
$\rho_{k+1}(Y)$ with the two endpoint densities of rank $k$.
The difference is negative at the lower trial and positive at the upper.
This gives the eight hazard gaps of Section~\ref{out-joins}.
For each of the 39 pairs $(b_{0,n},L_n)$ in
\archivefile{src/RANK-R121-123-CHI8-PROSPECTIVE-APERTURE.md}{R121},
the difference $1/A_n(b_{0,n})-1/1.2804034$ exceeds $6.8\cdot10^{-8}$.
Substitute $y=z^2/L_n^2$ in \eqref{out-radius-quartic}. On the
quarter-unit intervals from $1/4$ through $\sqrt{n+1}$, including
the last interval in full, all degree-12 Bernstein coefficients
exceed $.000126$. Since $b_{0,n}>1/4$ this covers the required interval.

\emph{Short supports.}
A row consists of $b_+,h_*$ and the coefficients
$10^{10}(A_1,\ldots,A_{10},H_1,\ldots,H_5)$ in R122 and
\archivefile{src/RANK-R129-129B-TIGHTENED-SHORT-SUPPORT-ROWS.md}{R129--R129b},
\archivefile{src/RANK-R129C-TIGHTER-SUPPORT-RANKS-26-34.md}{R129c},
\archivefile{src/RANK-R129D-SUPPORT-RANKS-21-25.md}{R129d}.
Assume the body lies between the planes $s=\pm h_*$ perpendicular to
an axis. Write $t=s/h_*$ and take in \eqref{out-short-support}
\[
 a(s)=s\left(1+\sum_{i=1}^{10} A_i t^{2i}\right),\qquad
 h(s)=\sum_{i=1}^6 H_i t^{2i+1},\qquad H_6=-\sum_{i=1}^5 H_i .
\]
For $0\le t\le1$ by symmetry, check positivity of $h/[t^3(1-t^2)]$
as a polynomial in $t^2$. Use $b\ge b_-$, $M^2\le M_2$ and
$q\ge q_+$ for $z\ge0$ as follows.
\[
\begin{array}{lrrrr}
 & \text{rows}& b_-& M_2& q_+\\ \hline
 \text{R122}&10&.288&2304&0\\
 \text{R129, R129a}&6&.315&820&0\\
 \text{R129b}&11&.307&1080&0\\
 \text{R129c}&11&.297&1560&0\\
 \text{R129d}&5&.320&1080&.17
\end{array}
\]
In the last line $n\le25$ and $b_+\le.335$. First use R129b
at $.335$ to obtain $u\ge2.44$, whence
$q\ge(2.44-.335)^2/24>.17$.

At each pressure endpoint substitute $p=.96920$ for $z\ge0$,
$p=.95723$ for $z\le0$, and respectively $q=q_+$ or
$q=M_2(1-z^2)$. Each substitution decreases the integrand.
For $M(s)$ in \eqref{out-short-support} use
$\sum_{i=0}^{10}s^{2i}/(2i+1)!!$, multiplying the last term by
$8/5$ on the positive side because $h_*^2/23<3/8$.
Use $(t,|z|)=(x,xy)$ and $(xy,x)$ on $[0,1]^2$.
Division by $x^2$ leaves polynomials in $(x^2,y)$ of bidegrees
at most $(14,9)$ and $(14,24)$ respectively. On the unit square test
Bernstein coefficients for positivity, bisecting failed blocks in
alternating directions. All paths end within 30 bisections. By
affinity in pressure this proves positivity throughout each strip
off $s=z=0$, hence near a supporting point, a contradiction.

\emph{The preceding phase.}
The same test applies to the 113 strips for $k=7$ with
\archivefile{src/R117-119-CHI7-SUPPORT-AND-CURVATURE-APERTURE.md}{R117--R119}.
Replace the hazard floor by $1.2913448$, the bounds on $p$ by
$.94221,.95724$ and the short-support parameters by
$b_-=.309$, $M_2=1849$, $q_+=0$. There are 33 radius tests
and 12 short-support rows. The direct integral excludes 78 proposed
curvature thresholds, and the normal quartic handles the other 35.

In these three uses of \eqref{auouter-knot}, test only the two
endpoints in $z$. With $c=(\zeta+\eta)/R$ the derivative has sign
$(cz-\eta)[2c-b\eta+(2\eta-bc)z]$, both coefficients in brackets
being positive.
\[
\begin{array}{cc|ccccc}
 k& n&R&\zeta& z_{\min}&z_{\max}&M\\ \hline
 7&8&R_8(\tau_7)&.74&.179&1.86&.043\\
 7&9&3.021&.77&.177&1.88&.0394\\
 8&9&R_9(\tau_8)&.75&.15&2.1&.044
\end{array}
\]
For $k=7$ use the respective pressure floors $.3799,.37266$,
followed by $.38,.39,.40,.41,.411$. The five successive upper
bounds on $C$ are $(2.134,2.170,2.206,2.241,2.245)$ and
$(2.150,2.186,2.221,2.256,2.259)$.
For $k=8$ use $.35531,.37,.38$ with bounds $2.170,2.204$.
Each follows from the same integral or quartic test.
On each strip $[l,h]$ the bound $3z+1/z\le h+C_*/l$
puts $z$ in the indicated interval. In the numerator retain
$cz-\eta=\zeta z/R+(z/R-1)\eta$ when evaluating its endpoints.
Bounding $c$ and $\eta$ independently loses accuracy.

\section{Pressure comparisons and the odd spectral gap}\label{aupress}
\running{Pressure comparisons and the odd spectral gap}

We derive the exterior estimate for Section~\ref{pr-repairs} and
the spectral gaps of Section~\ref{pr-entry}. The latter use only
stationarity, convexity and stability on even functions of mean zero.
\subsection{The two exterior means}
For the measure $\mu$ of Lemma~\ref{lem:debit} and $a<b\le b_*\le1/4$,
\begin{equation}\label{aupress-mean}
 .636<\omega=\int t\,\diff\mu
 \le\frac{\int t^2\,\diff\mu}{\omega}
 \le\frac{3/2}{\sqrt{2-5p_*(\sqrt6)/6}},
 \qquad p_*(z)=\frac{b_*z}{1+b_*z}.
\end{equation}
For the lower bound compare $\mu$ with the probability density proportional
to $t e^{-t/2}\int_t^\infty e^{-z^2-z/4}\,\diff z$.
The ratio of the two densities increases. Indeed
$e^{t/2}/(1+at)^2$ increases, and the ratio of the tail integrals is the
conditional mean on $[t,\infty)$ of an increasing function, since
$\Psi_z(a,z)\le2z+1/4$. It suffices to compute the smaller mean.
Write $F(c)=\int_0^\infty e^{-z^2-cz}\,\diff z$,
$G(c)=(1-cF(c))/2$ and $H(c)=(F(c)-cG(c))/2$.
Integration first in $t$ gives that mean as
\[
 4-\frac{H(3/4)}{2A_0},\qquad
 A_0=F(1/4)-F(3/4)-G(3/4)/2.
\]
The Taylor polynomials of degrees 15 and 16 for $e^{-cz}$,
integrated against $e^{-z^2}$, give
\[
 .77387270<F(1/4)<.77387272,\qquad
 .60782514<F(3/4)<.60782516.
\]
Use the initial moments $\sqrt\pi/2,1/2$, the recurrence
$M_{j+2}=(j+1)M_j/2$ and $1.77245385<\sqrt\pi<1.77245386$.
These intervals give the stated strict inequality.

For the upper bound take expectation $E_*$ with density proportional to
$t^2(1+at)^{-2}e^{-\Psi(a,z)}$ on $0<t<z$. Its first marginal is
$t\,\diff\mu(t)/\omega$. Given $z$, the density in $t$ increases,
while its ratio to $t^2$ decreases. Thus
$z/2\le E_*(t\mid z)\le3z/4$ and $2E_*(p(t)\mid z)\ge p(z)$,
where $p(z)=az/(1+az)$ is concave. Dilating both variables gives
$E_* z^j[z\Psi_z+2p(t)]=(4+j)E_*z^j\quad(j=0,2).$
Since $z\Psi_z\ge(2-p(z))z^2$, we obtain $E_*z^4\le6E_*z^2$,
and hence $E_* z^2 p(z)\le p(\sqrt6)E_*z^2$ by Jensen with
weight $z^2$. Interpolation gives $E_*z\ge E_*z^2/\sqrt6$, so
\[
 E_*p(z)\ge \frac{a(E_*z)^2}{E_*z+aE_*z^2}
 \ge \frac{p(\sqrt6)}6 E_*z^2 .
\]
The identity at $j=0$ now gives \eqref{aupress-mean}. For
$b_*=.18,.22,.25$ its upper bounds are below $1.14,1.15,1.157$.
Since $W$ is decreasing and convex, Jensen with the first marginal
gives $\int t W(t)\,\diff\mu(t)\ge\omega W(P_*)$.
This proves \eqref{pr-start} before taking an inverse involving $M-bZ$.

\subsection{A single test for the nine dimension bounds}\label{aupress-gap}
In this subsection $D$ denotes an upper bound for $d$, and $B,C,P$
are numerical parameters. Let $Y$ denote position, $X=\Pi Y$,
$u=Y\cdot\nu$, $y=|Y|^2$. Choose a row of the two arrays below.
We claim that for $b_0\le b\le b_1$, $d\le D$,
the $(d+2)$nd odd eigenvalue of $\mathcal L$ exceeds $1+\sigma$.
These arrays use the parameters of
\archivefile{src/R262-odd-gap.md}{R262},
\archivefile{replays/medium/T266a.md}{T266a} and
\archivefile{src/T268.md}{T268}.
\[
\begin{array}{r|cc|rrrrrrr}
 D&b_0&b_1&\sigma&r&H&\alpha&j&v&\rho\\\hline
 65&.18&.22&.40&.939&.239&.0284&.029&.181&1.011\\
 95&.18&.22&.30&.960&.196&.016&.0222&.166&1.0086\\
130&.18&.22&.23&.960&.166&.0091&.0175&.151&1.0068\\
 32&.20&.22&.595&.874&.331&.048125&.07875&.34&1.0185\\
 87&.22&.25&.34&.950&.216&.022&.024&.175&1.01025\\
 68&.22&.25&.40&.939&.239&.0284&.029&.181&1.0114\\
 46&.22&.25&.49&.905&.290&.039&.049&.240&1.0141\\
 33&.22&.25&.59&.875&.334&.048125&.07875&.34&1.018\\
 30&.22&.25&.60&.865&.334&.048125&.07875&.34&1.0185
\end{array}
\]
Here $B=L/D$ except in rows $32,30$, where $B=L/(D+4)$.
\[
\begin{array}{r|rrrrrr|cc}
 D&L&C&\omega&N&S&P&V_1&V_2(k)\\\hline
65&.01256&.025&2.017&.133&.152&.03175&N^2&N^2\\
95&.01046&.0164&1.82&.112&.126&.02570&N^2&N^2\\
130&.00837&.0116&1.647&.096&.106&.02055&N^2&N^2\\
32&.01665&.069&1.86&.18&.25&.04123&.0305&.055-.012k\\
87&.01160&.0205&1.93&.12&.138&.02848&N^2&.0181-.004k\\
68&.01256&.025&2.017&.133&.152&.03175&N^2&N^2\\
46&.01470&.042&2.00&.145&.210&.03750&N^2&N^2\\
33&.01570&.068&1.86&.18&.25&.04206&.0305&.056-.011k\\
30&.01665&.070&1.86&.18&.25&.04140&.0305&.055-.012k
\end{array}
\]

Put $\lambda=1+\sigma$, $m=1-\sigma$ and
\[
 R=\max\{1/H,(\sqrt y+ru)/(1+r)\},\qquad
 h=1/R,\qquad T=y-\alpha|X|^2 .
\]
We first deduce the claim from the following tangent matrix inequality,
in which scalar terms multiply the identity:
\begin{equation}\label{aupress-radius}
 mh^2-|\nabla h|^2+h^2(q-2A^2+(\rho R-b)A)
 \succeq P-BT+\omega(h^2-C)^2 .
\end{equation}
Suppose the first $d+2$ odd eigenvalues were at most $\lambda$.
There is a linear combination $f$ of their eigenfunctions with
$\E f^2=1$ for which $V=h\nabla f+\rho f\nu/4$ has mean zero,
since this imposes at most $d+1$ linear conditions. The field $V$
is even, so $\mathcal Q(V)\ge0$. Write $g=(\lambda-\mathcal L)f$.
The intrinsic weighted Ricci tensor is $I-bA-A^2$ by the Gauss
equation. Commuting the gradient through the intrinsic drift, then
adding the normal part of the ambient derivative of $\nabla f$, gives
\[
\begin{split}
 \mathcal Q(h\nabla f)={}&-\E h^2\nabla f\cdot\nabla g\\
 &+\E\big[(|\nabla h|^2-(m+q)h^2)I+h^2(2A^2+bA)\big](\nabla f,\nabla f).
\end{split}
\]
All identities hold for Lipschitz $h$ by approximation.
Also $\mathcal Q(f\nu)=\E f(\mathcal L-1)f$ and
$\mathcal Q(h\nabla f,f\nu)=-2\E h A(\nabla f,\nabla f)$
by the normal drift. Apply \eqref{aupress-radius} and complete the
square in $(h^2-C)\nabla f$ to obtain
\[
 0\le\frac{\rho^2}{16}\E f(\mathcal L-1)f
       +\E(BT-P)|\nabla f|^2
       -C\E\nabla f\cdot\nabla g+\frac{\E|\nabla g|^2}{4\omega}.
\]
Testing $\mathcal L y/2=y-d-bu$ against $f^2$ and $fg$ gives
\[
\begin{split}
 \E T|\nabla f|^2={}&d\E f\mathcal L f+\E bu f(\lambda f-g)\\
 &+\E X\cdot[(2\sigma f-g)\nabla f-f\nabla g]
       -\alpha\E |X|^2|\nabla f|^2 .
\end{split}
\]
Add the zero term $j\E[(d+bu-u^2-|X|^2)f^2+2fX\cdot\nabla f]$.
Use the negative squares in $uf$, $Xf$ and $|X||\nabla f|$
against the three products with $b[(\lambda+j)f-g]$,
$2v\nabla f-\nabla g$ and $2(\sigma+j-v)f-g$, respectively.
The result is diagonal in the eigenbasis. Replacing $d$ by $D$
in the positive cost, we find that a convex combination of
$\mathcal F(\theta)$ for $0\le\theta\le\lambda$ is nonnegative, where
\[
\begin{split}
 \mathcal F(\theta)={}&\rho^2(\theta-1)/16-P\theta
  -C\theta(\lambda-\theta)+\theta(\lambda-\theta)^2/(4\omega)\\
 &+B\left[D(\theta+j)+
 \frac{b_1^2(\theta+j)^2+\theta(\theta-\lambda+2v)^2}{4j}
 +\frac{[\theta-\lambda+2(\sigma+j-v)]^2}{4\alpha}\right].
\end{split}
\]
The checks below give $\mathcal F(\lambda)<0$ and
$[\mathcal F(\lambda)-\mathcal F(\theta)]/(\lambda-\theta)>0$,
a contradiction.

\subsection{The radius inequality}
On the constant part $h=H$, $u\le R$ and $T\ge u^2\ge b_0^2$.
For any principal curvature $\kappa$, $q\ge\kappa^2$ and
$0\le\kappa\le u-b\le R-b$. Thus it suffices that
$mH^2-\omega(H^2-C)^2+Bb_0^2-P>0 .$
On the other part use the local variables
\[
 \begin{aligned}
 t&=h^2,\quad k=uh,\quad F=1+r(1-k)=h\sqrt y,\\
 Z&=(1-k)(F+k)=h^2|X|^2/(1+r),\quad
 z=k^2+(1-\alpha)(1+r)Z=tT,\\
 s&=k-bh,\qquad l=h\|A\| .
 \end{aligned}
\]
Then $bh\le k\le1$, $0\le l\le s$ and $z\ge1$ since
$(1-\alpha)(1+r)>1$ and $F\ge1$. From $\nabla u=AX$ and
Cauchy on the other principal curvatures,
\[
 |\nabla h|^2\le\frac{Z}{1+r}(t/F+rl)^2,\qquad
 tq\ge l^2+\frac{(s-l)^2}{D-1}.
\]
On a slot with curvature $\kappa$ the extra term
$(\rho-bh)h\kappa-2(h\kappa)^2$ is at least
$\min(0,(\rho-bh)l-2l^2)$. With zero as the minimum, minimize the
preceding quadratic lower bound for $tq-|\nabla h|^2$ over all $l$.
On the interval where the second term is the minimum, the combined
quadratic is concave, since $D/(D-1)<2$. Its lower endpoint is
covered by the zero case. The other endpoint is $l=s$.

At $l=s$ in the second case, $k\ge1/2$. Writing $\epsilon=\rho-1$,
the difference in \eqref{aupress-radius} is at least
$\Phi(t)+(1-k)\Psi$, with
\[
 \Phi(t)=B/t+mt-\omega(t-C)^2-P+\epsilon(1-b_1\sqrt t),
 \qquad \Psi=s-\epsilon-\frac{F+k}{1+r}(t/F+rs)^2.
\]
Indeed $(\rho-k)s=(1-k)(s-\epsilon)+\epsilon(1-bh)$.
The expression $\Psi$ is separately concave in $k,h,b$ on
$[1/2,1]\times[0,H]\times[b_0,b_1]$. The factor being squared
is positive and convex in each variable, and increasing in $k$,
as is the affine factor $F+k$. We therefore test only the corners.
For $\Phi$ obtain a quadratic lower bound $\Phi_*$ by using
\[
 \sqrt t\le(N+t/N)/2,\qquad
 1/t\ge1/V_1-(t-V_1)/V_1^2+(t-V_1)^2/(V_1^2 H^2).
\]

It remains to check the zero case. Write
$A=1+r-r^2 Z$ and $U=DA+r^2 Z$ locally. Both are positive since
$Z\le1+r$ and $r<1$. Minimization over $l$ gives
\[
 tq-|\nabla h|^2\ge
 \frac{A s^2-2Zrt s/F-D Zt^2/F^2}{U}.
\]
In this numerator replace $s^2$ by $p_2$ and $ts$ by $p_1$, where
\[
 p_2=k^2-b_1k(S+t/S)+(2b_1-b_0)b_0t,\qquad
 p_1=kt-b_0(3St-S^3)/2 .
\]
Indeed $s^2-p_2\ge(b-b_0)(2b_1-b-b_0)t$ by $k\ge bh$ and
$2h\le S+t/S$. The tangent to $t^{3/2}$ at $S^2$ gives $ts\le p_1$.
Multiplying the resulting difference in \eqref{aupress-radius} by
$tM$, $M=UF^2$, yields the first line below. Subtraction of the
nonnegative term in the second line cancels its cubic term in $t$:
\[
\begin{split}
 Q(k,t)={}&M[Bz+t(mt-\omega(t-C)^2-P)]
       +t(AF^2p_2-2ZrFp_1-D Zt^2)\\
          &-(\omega M+DZ)(H^2-t)(t-V_2(k))^2 .
\end{split}
\]
This is of degree at most six in $k$ and two in $t$.

\subsection{Rational verification}
Write $Q=a_0+a_1t+a_2t^2$. For any polynomial $p$ of degree at
most six set
\[
 [p]_i=\sum_{j=0}^{\min(6,i)}
  [k^j]p\,\binom ij/\binom{20}j,\qquad 0\le i\le20 .
\]
These are its Bernstein coefficients on $[0,1]$. Below, $\min q$
for a quadratic $q=A'+B't+C't^2$ means $A'-(B')^2/(4C')$
with $C'>0$. For each row the six numbers in order are
\[
\begin{gathered}
 -\mathcal F(\lambda)/\lambda,\qquad
 \min_\theta\frac{\mathcal F(\lambda)-\mathcal F(\theta)}{\lambda-\theta},
 \qquad mH^2-\omega(H^2-C)^2+Bb_0^2-P,\\
 \min_{\rm corners}\Psi,\qquad \min_t\Phi_*,\qquad
 \min_{0\le i\le20}\frac{[a_0]_i-[a_1]_i^2/(4[a_2]_i)}{[M]_i}.
\end{gathered}
\]
Their integer parts after multiplication by $10^7$ are
\[
\begin{array}{r|rrrrrr}
 D&1&2&3&4&5&6\\\hline
 65&428&8167&4478&38338&3572&381\\
 95&426&5367&3126&67819&2188&169\\
130&206&3325&2508&251220&1781&67\\
 32&387&8252&1006&7593&11709&76\\
 87&350&19854&9990&136401&1351&16\\
 68&236&8865&4504&114893&1940&160\\
 46&1499&10591&18616&114088&3756&412\\
 33&124&7226&1723&12502&5817&8\\
 30&532&9037&340&141204&16406&372
\end{array}
\]
For a short way to reproduce the last column evaluate $Q(k,t)$
at $t=0,1,-1$ to recover $a_0,a_1,a_2$. For each of these and
$M$, polynomial interpolation from $k=j/6$, $0\le j\le6$, gives
\[
 p(k)=\sum_{j=0}^6\binom{6k}{j}\sum_{l=0}^j
 (-1)^{j-l}\binom jl p(l/6).
\]
Substitution in $[p]_i$ gives $[M]_i,[a_2]_i>0$ in all $9\cdot21$
cases and the indicated minima. Thus the coefficient quadratics are
positive on $\R$ and their Bernstein sum is positive on the full strip.
This proves \eqref{aupress-radius} and the claimed eigenvalue bounds.

\subsection{Domains of the last pressure tests}\label{aupress-terms}

We check Section~\ref{pr-terminals} on whole parameter regions,
using the projection, gradient, reciprocal and moment bounds cited there.
For each bound $\kappa\le K$, $b\le b_*$ and $1-y>\ell\gamma D$,
let $e=b_*^2K$. In \eqref{pr-alpha} we have
$\gamma\ge g-(2-g)e$. Thus \eqref{pr-excess} gives
\[
 r_g\ge \frac{D(g-e)^2}{1-g}
     \left(1-\frac{g+\ell[g-(2-g)e]}{1-g}D\right)^{-1}.
\]
The denominator in parentheses is positive by
$y-g(1+D)>0$. Writing $Z(p,q)=pD+qD^2$, this proves the lower
endpoints below by $1/(1-t)\ge1+t$. For example, at $g=.494$,
$K=.50$, $b_*=.20$, the leading coefficient is
$.474^2/.506>.444$ and the relative slope exceeds $1.53$.
The upper bounds use $r_g+\alpha_g=\gamma-g+(2-g)b^2\kappa$ or
the indicated split in that sum.

In the second part of G310, the lower moment estimate also changes.
Since $\kappa<.32$, put $e=.32(.0484)$ and $l=(.492-e)^2/.508$.
The following detail explains how the strong axes enter the
$m=43$ comparison of
\archivefile{replays/medium/V275.md}{V275, \S3}.
Write $x=\xi/b$, $g=.492$, $u=(x-y)_+$ and
$q_0=6.73-8.53D-27.04D^2$. Give the axes the probability weights
$I_0((x-g)\,\cdot\,)/I_0(x-g)$ of \eqref{pr-inverse}, denoting
expectation by $E_*$. By \eqref{pr-excess} and its proof,
\[
 E_*u\ge\frac{y(g-ye)D}{y-g(1+D)}\ge.906D .
\]
The first bound uses only the first moment of $x-y$ and positivity
of the weights. For the second use $y\le1$ and
$(g-e)/(1-g)>.906$. The functions $u$ and
$u^2/(y-g+u)$ have nonnegative covariance. Consequently
\[
 \frac{I_0(u^2)}{I_0((x-g)u^2)}
 =\frac{E_*[u^2/(y-g+u)]}{E_*u^2}\le\frac1{y-g+E_*u}.
\]
After subtracting the full linear bound on all axes, the contribution
recovered on $x>y$ is therefore at least
\[
 \frac{I_0([43(x-g)-q_0]u^2)}{D/b^2}
 \ge\left(43-\frac{q_0}{y-g+.906D}\right)
       \frac{(g-e)^2D}{y-g(1+D)}
 \ge\frac{(29.75+30D)lD}{1-1.47D}.
\]
The first inequality uses Cauchy on $u$ with the same weights.
For the second, the middle expression decreases in $y$ since
$43(y-g+.906D)>2q_0$ by the support bound. Insert
$y\le1-.2555D$ by $1-y>.579\gamma D$ and use
$q_0\le(13.25-30D)(.508+.6505D)$ by multiplication.
Combining this with the weak-axis estimate in V275, \S\S1--2,
gives a lower bound
\[
 \frac{(6.73-8.53D-27.04D^2)(1-e)-43R_e+
       (29.75+30D)lD/(1-1.47D)}{1.013}-.70(1.33)(1.22)e .
\]
Here $R_e\ge r_g$. The constant exceeds $6.523$, the linear
coefficient in $D$ exceeds $4.836$, and
$(29.75(1.47)+30)l>27.04(1-e)$. Thus
$6.52-42.45R_e+4.83D$ is admissible.

Use letters A through J for the ten boxes. Let $z=\sqrt D$, and
write $r=r_g$ in A--D and $r=R_e$ in E--J. The corresponding
excursions $\alpha$ are $\alpha_g$ in A--D and zero thereafter.
Set $r_0=Z(.424,.60)$, $r_1=Z(.434,.64)$.
\[
\begin{array}{cl|c|c|cc|c}
 & &z&\lambda&r_{\min}&r_{\max}&\alpha_{\max}\\\hline
 A&G305 &[0,.45]&[0,.29]&r_0&r_0+.03&.129\\
 B&G305 &[0,.45]&[0,.29]&r_0+.03&.129&.129\\
 C&G308 &[0,.49]&[0,.31]&Z(.444,.65)&.147&.147\\
 D&G309 &[.26,.47]&[0,.306]&r_1&.152&.152-r\\
 E&G309 &[0,.26]&[0,.306]&.05&.152&0\\
 F&G310 &[0,.26]&[0,.16]&r_1&.05&0\\
 G&G310 &[0,.26]&[.16,.306]&Z(.446,.665)&.05&0\\
 H&G313\mathrm b &[0,.26]&[.16,.31]&Z(.433,.63)&.072&0\\
 I&G314 &[0,.347]&[.085,.31]&0&.10&0\\
 J&G314 &[0,.49]&[.085,.31]&0&.164&0
\end{array}
\]
In H, use the replacement $\lambda\leftarrow\max\{\lambda,.16\}$
in Section~\ref{pr-terminals}. A box is needed only where its
endpoints are ordered. The polynomial tests below allow any endpoint
ordering. Put $L_0=6.455-42.45r+4.43D$. The moment bound $L_*$ is
\[
\begin{array}{c|l@{\qquad}c|l}
 A,B&6.358-42.617r+3.54D&G&6.52-42.45r+4.83D\\
 C&6.51-42.54r+5D&H&6.54-43r+4.09D\\
 D&1.20L_0-.437(.0484)/D&I&9.30+19D-86r\\
 E,F&L_0&J&12+16D-97r .
\end{array}
\]

\subsection{Coefficients for the combined square}

All symbols in this subsection denote scalar parameters in the last
comparison. In particular $b$ is now the pressure \emph{endpoint},
$B=b^2$, and $k$ is the upper substitution for $\kappa$.
In H first increase $\kappa$ at the actual pressure, then raise
the squared pressure to its upper endpoint. Set
\[
 t=2d+q,\quad o=d+q,\quad j=.31,\quad
 m=m_*+m'D,\quad m_0=1+tB-p,\quad
 a_1=c(1+\tau),\quad a_2=(1+1/\tau)/4 .
\]
The constants for the two parities are as follows.
\[
\begin{array}{c|cccccccccc}
 &b&g&d&q&p&\tau&c&y&u&n\\\hline
 A&.18&.495&.55&.24&0&.095&1.032&.032&0&.069\\
 B&.18&.495&.28&.265&0&.135&1.032&.032&0&.069\\
 C&.20&.494&.68&.235&.0525&.12&1.04&.040&0&.079\\
 D,E&.22&.492&.36&.16&.0675&.20&1.05&.046&.031&.087\\
 F&.22&.492&.36&.16&.17&.20&1.05&.046&.031&.087\\
 G&.22&.492&.75&.24&.048&.105&1.034&.034&.035&.087\\
 H&.25&.49&1.08&.39&.061&.10&1.044&.043&.042&.099\\
 I&.25&.49&.50&.17&.0713&.175&1.050&.050&.041&.099\\
 J&.25&.49&.28&.11&.08&.35&1.058&.058&.037&.099
\end{array}
\]
Use the following constants for the dual norm and the unmodified
angular estimate. The entries $\beta_0,\beta_1$ will enter as
$\beta_0-\beta_1 D$.
\[
\begin{array}{c|cccccccc}
 &m_*&m'&\delta&\beta_0&\beta_1&\beta_2&i_0&i_1\\\hline
 A,B&.509&.29&.69&.610&.5&.28&.185&.104\\
 C&.513&.29&.72&.607&.5&.15&.30&.123\\
 D,E,F&.513&.30&.72&.6045&.5&.163&.36&.137\\
 G&.513&.30&.72&.6045&.5&.115&.22&.137\\
 H&.517&.30&.66&.60&.5&.10&0&.141\\
 I&.517&.31&.69&.60&.4135&-.125&0&.153\\
 J&.517&.31&.75&.60&.4135&-.125&0&.153
\end{array}
\]
Write $z_0=z-.42z^3$. Define $k$, the width $V$ and the gradient
bound $W$ by
\[
\begin{array}{c|l}
 & k\\\hline
 A,B&.590+.275r+.321D+.760z_0-(1.63+1.183z)(.29-\lambda)\\
 C&.61-1.48\lambda+.043D+.051z\\
 D,E,F&.629-1.546\lambda+.060D+.053z-.229r\\
 G&.454-1.01\lambda+.035D+.036z-.060r\\
 H&.485-1.075\lambda+.05z+.070D+.055r\\
 I&.4831-1.077\lambda+.024D+.050z+.067r\\
 J&.565-1.319\lambda+.032D+.061z+.035r
\end{array}
\]
\[
\begin{array}{c|lll}
 & V&W&N_1\\\hline
 A,B&.092+.38r+.370D&.052+.52r+.20D&.095+.39r+.21\alpha\\
 C&.104+.45r+.21D&.064+.56r+.20D&.108+.42r+.27\alpha\\
 D,E,F&.112+.25r+.211D&.063+.82r+.40D&.111+.48r+.254\alpha\\
 G&.112+.15D&.052+.60r+.22D&.109+.40r\\
 H&.128+.17D&0&.01504+.114r\\
 I&.128+.243D&.072+.63r+.25D&.01507+.123125r+.003D\\
 J&.183&.080+.75r+.31D&.01546+.131375r+.003D
\end{array}
\]
In H the combined gradient coefficient is negative, so its
contribution has already been omitted. Set
\[
 \gamma=g+r+\alpha-(2-g)Bk,\qquad
 w=B(1-g+\beta_2D)(\gamma-\lambda).
\]
For the next two terms use the array below, with $\widehat N=N-g^2 B$.
\[
\begin{array}{c|l}
 &\widehat N\\\hline
 A,B&.0693r+.0369\alpha+Bk(V^2+1.05BD-.545B)\\
 C&.090r+.053\alpha+.030Bk\\
 D,E,F&.104r+.055\alpha+.015Bk\\
 G&.087r-.007Bk\\
 H&.114r-.008Bk\\
 I&.123125r+.00183Bk\\
 J&.131375r+.0155Bk
\end{array}
\]
\[
\begin{array}{c|l}
 &E\\\hline
 A,B&.0007+.009z+.015r-.011(.29-\lambda)z\\
 C&.001+.012z+.020r\\
 D,E,F&z[.01293+.0308r+.00495D-.019(.31-\lambda)]\\
 G&z(.008+.032r+.004D)\\
 H&z(.0114+.0334r+.00508z)+.00352D\\
 I&z(.01284+.034r+.00525z)\\
 J&z(.01788+.0461r+.00724D)
\end{array}
\]

Two substitutions remain. In A retain the mixed estimate in G305.
With $u_1=.505Bk-\alpha/2$, set
\[
\begin{aligned}
 Z_1={}&1.752+.973r+.422D+1.518z_0+1.10\lambda\\
      &-(.18+2.6z_0)(.29-\lambda)-2(k+\gamma-\lambda),\\
 A_0={}&1.33(1-2D)(r-r_0)+.00058-1.48(.44u_1-.0484Bk),\\
 M_0={}&.256\alpha+B(.056+.28D)(\gamma-\lambda)+.00016+.00056D\\
 &+.09[.087Z_1+A_0/.348+.1995(1.1r+.024z)+.179(.495+1.53r)z].
\end{aligned}
\]
Replace $w$ by $.55(M_0-u_1)+.45w$ in A only.
Let $e_a=e_b=e_c=0$ except in H. In H set
$C=a_1+j/2$, $\Omega=(.140+1.2r+.17D)/2$ and
$T_0=.0022+.455\Omega^2$. The projection in G313b replaces
$E$ by
\[
 E-.38N+T_0(k+g+r-\lambda-.234+.01D)
   +\frac{3(.61)^2 N_1^2 D+1.30^2\Omega^4 n^2}{.0088}
   +.226zN_1 .
\]
In this row put
\[
 e_a=C(.38+T_0/.0484),\qquad
 e_b=CT_0(.044)z/.0484,\qquad
 e_c=a_2(2qm_0-m_0^2m_*)(.0198)D .
\]

In A--G put $H=VN_1$, $I=(m_0+i_0)(V+i_1D)+2btV^2$, $J=0$.
In H--J use
\[
 H=1.733zN_1+nV^2+c_1D,\qquad
 I=m_0(V+i_1D)+bt(V^2+c_2D),\qquad J=bo c_3z ,
\]
with $(c_1,c_2,c_3)=(.001,.003,1.22)$ in H and
$(.004,.004,1.50)$ in I and J. The common formulas with $R=btH$
are now
\[
\begin{aligned}
 s={}&1/4-\gamma/2+N+2w-B\lambda(\beta_0-\beta_1D)+E,\\
 S_0={}&s+p[(p/2-1)\gamma+2\lambda-tN]-2dw+q(N-B\gamma/2)\\
       &+\tfrac12[t^2BV^2(\gamma-\lambda)+(d^2+o^2)W^2],\\
 C_a={}&a_1[-o(1-p)+t^2(B+D)/2+yo^2-uto]\\
       &+a_2[m_0^2m-2qm_0+\delta nJm_0]+e_a,\\
 C_b={}&a_1[qbn/2+t^2nV+oR]+a_2[\delta n(Im_0+JR)+2(m_0m-q)R]+e_b,\\
 E_s={}&a_1S_0+a_2[q^2W^2+R^2m+\delta nIR]+e_c,\\
 \mathcal T={}&320\left[\frac{E_s}2+\frac{j^2}{32}
   +\frac{(2+j)^2B\lambda}{64}-\frac j8(\gamma-.5-2s+B\lambda)\right].
\end{aligned}
\]
In particular the shell term uses $s$, not $S_0$. For the sign test
form $P=(-C_a)(L_*-\mathcal T)-40C_b^2$. In A and B subtract
$.006$ from $P$. In D multiply the \emph{whole} polynomial by $D$,
cancelling the denominator in $L_*$.

Here is a direct verification on boxes. Affinely parametrize $z$ and
$\lambda$ on their displayed intervals, then put
$r=r_{\min}+h(r_{\max}-r_{\min})$ and
$\alpha=\alpha_{\max}l$, $0\le h,l\le1$. In particular in D one
uses $\alpha=(.152-r)l$. The two polynomials $-C_a,P$ are affine
in $\lambda$. At its endpoints their respective degrees in the
remaining three variables are at most $(26,6,2)$ by multiplication.
Indeed $r$ has degrees at most $(4,1,0)$ and $\alpha$ at most
$(4,1,1)$. The highest powers of $r$ in H come from the product
of $T_0$ and $\Omega^4$.
Expand in the tensor product Bernstein basis of these degrees.
The integer parts of $10^6$ times the least coefficients, taking
both endpoints in $\lambda$, are
\[
\begin{array}{c|rrrrr}
 &A&B&C&D&E\\\hline
 -C_a&293974&419440&274516&123676&264059\\
 P&47688&168090&39491&2243&81531\\\hline
 &F&G&H&I&J\\\hline
 -C_a&299195&709119&996096&253044&88142\\
 P&173707&70674&152286&17321&27578
\end{array}
\]
For example, to compute the entries, apply the interpolation and
binomial formulas above along each coordinate in turn, replacing
both the interpolation degree and Bernstein degree by the degree of
that coordinate. A constant coordinate may be omitted. All coefficients
are positive, so the combined scalar comparisons exclude the whole
regions, including their common faces. The original endpoint
expressions are recorded in
\archivefile{replays/medium/G305-replay.py}{G305},
\archivefile{replays/medium/G308-replay.py}{G308},
\archivefile{replays/medium/G309-replay.py}{G309},
\archivefile{replays/medium/G310-replay.py}{G310},
\archivefile{replays/quarter/G313b-replay.py}{G313b} and
\archivefile{replays/quarter/G314-replay.py}{G314}.

\section{From the two parities to the scalar square}\label{aupolar}
\running{The two parities}
In Section~\ref{pr-projection} write $q_A=|A|^2$, $p_A=au=1+P$
and $\mathcal D(h)=\mathcal D(h,h)$. Keep the actual pressure $b$
and moments until the last step. The row parameters are $d,q,p$,
and $B_*=b_*^2$ at the upper endpoint is $B$ in Appendix~\ref{aupress}.
\subsection{An exact translation of the test}
Set $\mathbf B=(G\nu,f)$, $f=\nu^\top G\nu$ and
\[
 X^2=\E f^2/D,\quad W_f^2=\mathcal D(f)/D,\quad
 \mathcal N=\E|G\nu|^2/D,\quad w=-G:\mathcal R/(bD).
\]
The equalities $GF=N-aF$, $GN=NF^{-1}N-aN$ imply that
$GF,GN,GM$ are symmetric. All products below retain their order.
Together with \eqref{pr-sum}, the following identities determine
the Gram matrix of $\mathbf A,\mathbf B,\mathbf D_1,\mathbf D_f$
in $\mathcal U\oplus\mathcal J$:
\[
\begin{aligned}
 \langle\mathbf B,\mathbf D_h\rangle
  &=\mathcal D(f,h)+bGJ:T_h-ab\E f\E h,\\
 \langle\mathbf D_g,\mathbf D_h\rangle
  &=2\mathcal D(g,h)+b\tr(T_gF^{-1}T_h)-ab\E g\E h,\\
 \|\mathbf B\|^2
  &=\tr(G\mathcal R G^\top)+\mathcal D(f)+\E(1-q_A)f^2-ab(\E f)^2,\\
 \mathcal P_0(f)
  &=G:\mathcal R-bD\mathcal N+b\Gamma/2+(b^2/2)\E Pf,\\
 \langle\mathbf A,\mathbf B\rangle&=\mathcal P_0(f)+G:\mathcal R .
\end{aligned}
\]
Indeed, applying $\mathcal L$ to $G\nu$ gives $q_A G\nu$.
The resulting term in $q_A-1$ cancels the potential of the even
form in the first identity. For the fourth use
\[
 \E(q_A-1+ab)f=G:\mathcal R-bD\mathcal N,\qquad
 \mathcal D(L,f)=-2ab(\Gamma/b+\E Pf)
\]
by the drift of $L$ and $G:(N-aF)=\Gamma/b$. For the last
identity apply the drift to $G\nu$ in the odd part and to
$(1+c_s ab)P-c_s L$ in the even part. The terms in
$L(q_A-1)f$ cancel, and the odd regression term is
$bD\mathcal N+ab(1-c_s ab)\E f$.

Set $t=2d+q$, $o=d+q$ and
$\mathbf C=\mathbf A-p\mathbf D_1+bt\mathbf B-bo\mathbf D_f$
as in Section~\ref{pr-projection}. The four pairings of
$\mathbf D_1$ with $\mathbf A,\mathbf D_1,\mathbf B,\mathbf D_f$
are $\epsilon(\gamma-2\lambda),\Gamma,bD\mathcal N,b\E f^2$,
respectively. Direct expansion gives
\[
\begin{aligned}
 \frac{\|\mathbf C\|^2}{2\epsilon}
 ={}&s_0-p(\gamma-2\lambda+t\mathcal N)+p^2\gamma/2-2dw
       +q(\mathcal N-b^2\gamma/2)-o(1-p)X^2-\frac{qb\E Pf}{2D}\\
 &+\frac{t^2}{2D}[\tr(G\mathcal R G^\top)+\E(1-q_A)f^2]
     +\frac{d^2+o^2}{2}W_f^2-\frac{ab d^2}{2D}(\E f)^2\\
 &+\frac{bo^2}{2D}\tr(T_f F^{-1}T_f)-\frac{bto}{D}GJ:T_f .
\end{aligned}
\]
This also gives the first-order terms of the shear
\archivefile{src/G304.md}{G304} with the additional constant from
\archivefile{src/G308.md}{G308, \S3}.

Suppose
$\|G\|\le V$, $\|\nu^\top G^2\nu\|_2\le H\sqrt D$,
$N\preceq w_0 F$ and $v\le n^2D$.
Cauchy gives $\tr(T_fF^{-1}T_f)\le w_0 \E f^2$, since
$\E(\nu^\top L F^{-1/2}\nu)^2\le w_0 |L|^2$
for any constant matrix $L$. Also
\[
 q_A\ge\frac{(1-ab+P)^2}{1-ab+D}\ge1-ab-D+2P .
\]
Thus $\E(1-q_A)f^2/D\le(B_*+D)X^2+2nVX$.
Use $GJ=aG+G^2$, $\mathcal R\succeq0$ and
$\tr\mathcal R=b^2 D(\gamma-\lambda)$.
If $y\ge b_*w_0/2$ and $u\le ab$ are the row constants, we obtain
\[
 \frac{\|\mathbf C\|^2}{2\epsilon}\le
 S+[ -o(1-p)+t^2(B_*+D)/2+yo^2-uto]X^2
   +[qb_*n/2+t^2nV+b_*toH]X .
\]
Here $S$ is $S_0$ in the scalar arrays with
$(s_0,\mathcal N,W_f)$ in place of $(s,N,W)$ and the actual $b^2$
in the negative term $-qb^2\gamma/2$. Keep the actual $b^2$ also in
$t^2b^2V^2(\gamma-\lambda)/2$. In H raise $\kappa$ before
increasing $b^2$ as in Section~\ref{pr-terminals}.

\subsection{The reciprocal dual}
For centered even $h$ put
$\mathscr T h=(\nu^\top T_hF^{-1}\nu)^\circ$.
This operator is self-adjoint on that subspace and
$0\preceq\mathscr T\preceq w_0 I$ by the same Cauchy bound.
Using $\E f=bD\gamma$ and $T_1=N$ gives
\[
 \widehat f=\mathscr B f^\circ+bt(\nu^\top G^2\nu)^\circ,\qquad
 \mathscr B=(1-p+bta-bo\E f)I-bo\mathscr T.
\]
With $m_0=1-p+tB_*$, suppose
$\mathscr B\succeq l I$ and $ml>q$. Then
$\mathscr B\preceq m_0 I$, so $mx^2-2qx$ increases on this
spectral interval. Put $R=b_*tH$. The spectral theorem and Cauchy give
\[
\begin{aligned}
 \|\widehat f\|_2/\sqrt D&\le m_0X+R,\\
 (m\E\widehat f^2-2q\E f\widehat f)/D
 &\le(m m_0^2-2qm_0)\Var(f)/D
       +2(m m_0-q)RX+mR^2 .
\end{aligned}
\]
Only A, B and H require attention when using $X^2$ in place of
$\Var(f)/D$. In A and B the coefficient is at least $-.008$
and $b\gamma\le.104$, so the extra cost is at most $.00009D$.
In H the cost is at most $(2qm_0-.517m_0^2)(.0198)D$ since
$(.25\cdot.562)^2<.0198$.

The trace inequality also gives
\begin{equation}\label{aupolar-price}
 (1+q_A)^{-1}\le m+\delta|P|.
\end{equation}
Indeed put $A_0=1-ab$, $x=A_0+P\ge0$.
Relative to $1/(1+A_0-D)$ the increase of
$(A_0+D)/(A_0+D+x^2)$ is nonpositive for $P\ge0$.
For $P<0$, after division by $|P|$, it is at most
\[
 \frac{x+A_0}{(1+A_0-D)(A_0+x^2)}
 \le \frac{x+1-B_*}{(2-B_*-D)(1-B_*+x^2)}.
\]
Here $x\le1$, so the fraction decreases with $A_0$.
Use $m(2-B_*-D)\ge1$ and
$4h(h-1)(1-B_*)\ge1$ for $h=\delta(2-B_*-D)$.
The former needs the two endpoints of $D$ by concavity,
the latter only its upper endpoint.

If $\|\widehat f\|_\infty\le I+J X$, the extra term in
\eqref{aupolar-price} costs at most
$\delta n(I+J X)(m_0X+R)$ in \eqref{pr-dual} divided by $D$.
Finally Cauchy in the two parities and Young with $\tau$ give
\[
 \eta^2\le a_1\,\frac{\|\mathbf C\|^2}{2\epsilon}
            +\frac{a_2}{D}
             [q^2\mathcal D(f)-2q\E f\widehat f+
                    \E(\widehat f^2/(1+q_A))].
\]
Here $a_1=(1+\tau)c$, $c\ge1+b_*w_0/2$ and $a_2=(1+1/\tau)/4$.
Inserting both estimates gives the coefficients of
$X^2,X,1$ of Appendix~\ref{aupress} prior to the substitutions
for $s_0,w,\mathcal N,\gamma,W_f$. The extra cost in A and B
after multiplication by $160(-C_a)$ is at most
$160(.684)(2.882)(.00009)(.2025)<.006$.

\subsection{The scalar and matrix bounds in the dual}
For clarity the following are sufficient inputs.
Here $N_+=\|N\|_{\rm upper}$, $F_+=(b\|F^{-1}\|)_{\rm upper}$,
$D_+$ and $\gamma_+$ are upper bounds, and $l$ is the lower
spectral bound for $\mathscr B$.
\[
\begin{array}{c|rrrrrr}
 &D_+&\gamma_+&w_0&N_+&F_+&l\\\hline
 A,B&.20&.575&.35&.095&2.036&.94\\
 C&.188&.585&.40&.13&2.05&.82\\
 D&.216&.604&.41&.14&2.06&.86\\
 E&.0676&.604&.41&.14&2.06&.86\\
 F&.0676&.542&.41&.14&2.06&.78\\
 G&.0676&.542&.301&.085&2.06&.86\\
 H&.0676&.562&.342&.112&2.07&.80\\
 I&.12&.59&.40&.172&2.071&.80\\
 J&.24&.61&.461&.172&2.071&.80
\end{array}
\]
The matrix bounds are the inputs of G305, \S2, G308, \S1,
G309, \S1, G310, \S2, G313b and G314, \S1, respectively.
Each row satisfies $1-p-b_*o(w_0+i_1D_+)\ge l$,
$m_* l>q$, $b_*\gamma_+\le i_1$ and $b_*w_0/2\le y$.
The bound $\sqrt{v/D}\le n$ follows from $v/D\le b^2\lambda/2$.
The lower bound $ab\ge u$ follows from $a/b$ by using the lower
pressure endpoint. In G, H and I use $a/b>.8947,.895,.85$
respectively.

In A--G, $\mathcal N\le N_1^2$ gives $H=VN_1$. Since
$-\|f^\circ\|_\infty N\preceq T_{f^\circ}
 \preceq\|f^\circ\|_\infty N$,
$\|\mathscr T f^\circ\|_\infty \le2\|f^\circ\|_\infty\sqrt{N_+ w_0 F_+/b}.$
This follows by factoring $T_{f^\circ}$ through $N^{1/2}$ and
using $N\preceq w_0F$. Thus $2o\sqrt{b_*N_+w_0F_+}\le i_0$
gives $\|\widehat f\|_\infty\le I$ as stated.

For H--J split $G=T+K$ into its symmetric and skew parts and put
$\mathcal N_s=\E|T\nu|^2/D$. Since $GN$ is symmetric,
\[
 \mathcal N_s=\mathcal N+\tr(KNK^\top)/D,\qquad
 \nu^\top G^2\nu=|T\nu|^2-|K\nu|^2.
\]
Take $|K|\le k_sD$, $k_s=.048$ in H and $.126$ in I and J.
The bounds on $N$ and on $\mathcal N$ then give
$\mathcal N_s\le N_1$ in the scalar array. In H use
$.49^2/16+.112(.048)^2(.0676)<.01504$. In I and J the
skew correction is below $.003D$.
The fourth moment at the end of Section~\ref{pr-identities},
applied to the rows of $T$, gives
$\big\||T\nu|^2/p_A\big\|_2\le\sqrt3 D\mathcal N_s .$
Use $|T\nu|^2\le |T\nu|^2/p_A+P_+V^2$ and
$\||K\nu|^2\|_2\le k_s^2D^2\sqrt{N_+}$. These give the
stated $H$. The range of $\nu^\top G^2\nu$ has length at most
$V^2+k_s^2D^2$. Finally, by Cauchy on a fixed unit direction,
\[
 \|\mathscr T f^\circ\|_\infty\le
 zX\left(\sqrt{\|\Sigma^{-1}\|+F_+^2\kappa D}+
                         z\sqrt{N_1}\right).
\]
Indeed $F^{-1}NF^{-1}=\Sigma^{-1}+F^{-1}C_0F^{-1}$ and the
subtracted mean $\E f^\circ f$ is at most $DX\sqrt{N_1}$.
The parenthesis is below $1.22$ in H and $1.50$ in I and J
using $(\|\Sigma^{-1}\|,\kappa)\le(1.03,.32),(1.07,.46)$
respectively. This proves $\|\widehat f\|_\infty\le I+JX$.

\subsection{Why row H requires no separate gradient estimate}
Here is the projected square of
\archivefile{src/G311.md}{G311}. Write
$Z=\Pi T\nu$, $C=\Pi U\Pi$, $L=A-C$, $p'=\max(1,p_A)$ and set
$\rho=.330$, $\theta=1.82$, $\mu=.38$, $\xi=.61$.
Use $gbI\preceq U\preceq\rho I$ and
$|Z|\le\Omega$ by the half-width of $T$. Write
$\mathcal A^2=\E|L|^2/\epsilon$. In the deterministic square of
\eqref{pr-g297} replace $G$ by $\Pi T$ in the test.
The mixed term does not change since $(A-a\Pi)A$ is symmetric
and tangent. The quadratic term becomes
$T^2:\E(A/p_A)-\E Z^\top(A/p_A)Z .$
Since $GM$ is symmetric, $T^2:M=G^\top G:M+\tr(K M K^\top)$.
The reciprocal term now uses $T^2:\Delta_A+\tr(K M K^\top)$.
This explains the need for the symmetric version of
\archivefile{src/T271c.md}{T271c}. It remains to account for
the gain from $Z$.

As $\nabla f=2AZ$, it suffices to bound
$\E Z^\top(A/p_A-\theta A^2)Z/(bD)$ from below. Positivity of $A$
allows $p_A$ to be increased to $p'$ in the first term. Expansion
then gives the pointwise lower bound
\[
 Z^\top(C-\theta C^2)Z-\frac{P_+}{p'} Z^\top C Z
   +\langle (I/p'-2\theta C)Z,LZ\rangle-\theta|LZ|^2 .
\]
The first term is at least $b\mu|Z|^2$ by concavity on $[gb,\rho]$,
and $\E|Z|^2=D(\mathcal N_s-X^2)$.
The fourth moment above gives
$\E(|Z|^4/(p')^2)\le3D^2\mathcal N_s^2$.
Moreover, on the tangent space,
\[
 \|I-2\theta p'C\|\le
 \max\{\xi,2\theta\rho-1+2\theta\rho P_+\}
 \le\sqrt{\xi^2+1.30^2 P_+^2}.
\]
The last bound follows by Cauchy since
$(2\theta\rho-1)^2/\xi^2+(2\theta\rho)^2/1.30^2<1$.
Cauchy on the two middle terms now bounds the normalized expression
from below by
\[
 \mu(\mathcal N-X^2)-.226zN_1
 -\mathcal A\sqrt{3\xi^2 N_1^2D+1.30^2\Omega^4 n^2}
 -\theta b\Omega^2\mathcal A^2 .
\]
Here $\rho\sqrt{3v}/b\le\rho\sqrt{3(.31)/2}\,z<.226z$.
For the residual, orthogonal projection gives
$\epsilon\mathcal A^2=\E|A-U\Pi|^2-\E|\Pi U\nu|^2.$
The predictor bounds in
\archivefile{src/G313b.md}{G313b} are
\[
 \begin{aligned}
 \E|A-U\Pi|^2/\epsilon&\le\kappa+\gamma-\lambda+.001,\\
 \E|(U-aI)\nu|^2/\epsilon&>.235,\qquad
 \|(G-U+aI)\nu\|_2<.022D .
 \end{aligned}
\]
Consequently $\mathcal A^2\le
\kappa+g+r-\lambda-.234+(X+.022z)^2/.0484$.
Use Young with coefficient $.0022$ on $\mathcal A^2$ in the
preceding lower bound. This gives precisely the additions to $E$,
$e_a$ and $e_b$ in H after replacing $\kappa$ by its upper bound.
The coefficient of $s_0$ in the full upper comparison divided by
$160$ is $a_1+j/2$. Thus the coefficient left on $W_f^2$ is at most
$a_1(d^2+o^2)/2+a_2 q^2-(a_1+j/2)\theta/(4b)<-.042 .$
Dropping this term proves that one can set $W=0$ in that row.

\subsection{The first three gradient bounds}

We give the gradient calculation in A--C, following
\archivefile{src/R260-full-gradient.md}{R260} and G308.
Take $h=(\|U\|-a)_+$, $K_0=\|\Sigma^{-1}\|$, $s_*=\|\Sigma\|$,
$c_0=\tr C_0$. In this subsection $r=r_g$. The following pairs
of constants refer to A--B together and C, respectively:
\[
\begin{array}{c|cc}
 & A,B&C\\\hline
 (b_*,g,e)&(.18,.495,.032)&(.20,.494,.020)\\
 (K_+,s_+,h_+)&(1.098,1.009,.119)&(1.10,1.011,.135)\\
 (m_1,m_2,m_3,m_4)&(.083,.37,.366,.37)&(.10,.44,.21,.21)\\
 (l,L,\eta)&(.183,.091,2.10)&(.202,.1012,2.23)\\
 (u_1,u_2,\psi)&(.926,.75,.54)&(.948,.75,.48)
\end{array}
\]
Here $c_0\le eD$ by the entry bounds, $s_*\le1/(1-b^2/4)<s_+$
by \eqref{pr-inverse}, and $b\|F^{-1}\|\le3-Q$ by \eqref{r27}.
We have $r\le .1281,.147$ respectively from \eqref{pr-alpha}
using $b^2\kappa\le .0324(.986),.020$.
The top eigenspace of $U$ has weight at least $1/K_0$ in $I_0$.
Thus $h^2\le K_0D$, $h^3\le bK_0Dr$ and
$K_0(1-c_0)\le1+(b+h)h$. Using the square first gives
$K_0<1.65$, then the cube gives $K_0<K_+$ by substitution.

For $0\le\omega\le1$ with $h\ge b\omega$, keeping just the top
eigenvalue in $I_0((\xi-gb)(\xi-a-a\omega)^2)$ gives
\[
 \frac{[h+b(y_0-g)](h-b\omega)^2}{bK_+}
 \le (1-g)\omega^2+D(r-u_1\omega-u_2\omega^2)
\]
where $y_0=.80,.78$ is a lower bound on $a/b$. Expand using
\eqref{pr-excess} and its proof, with $2(g-e)\ge u_1$ and
$g+.575\gamma\ge u_2$. At $h=h_+$, $b=b_*$, $\omega=.126,.14$
respectively, the left side exceeds $(1-g)\omega^2$ and the
coefficient of $D$ on the right is negative. Increasing $h$ or
decreasing $b$ only increases the left side, so $h<h_+$.
Now take $\omega=\psi h$ to get
$r\ge u_1\psi h+u_2\psi^2h^2+P_h h^2/D,\quad P_h=(h/b_*+y_0-g)(1-b_*\psi)^2/K_+-(1-g)\psi^2 .$

Let $B_0=SUS^{-1}$ and $T=\operatorname{Sym}G$.
Since $[\Sigma^{-1},U]=[J_0,U]$, solving the Sylvester equation
for $[S^{-1},U]$ gives
\[
 \|B_0-U\|\le s_*K_0\|U\| c_0/4\le m_1 c_0,\quad
 |B_0-B_0^\top|\le s_*^2K_0^2\|U\| c_0\le m_2 c_0 .
\]
Indeed, centering both factors at their spectral midpoints gives
$\|[J_0,U]\|\le \|J_0\|\|U\|/2$. The inverse Sylvester map costs
at most $\sqrt{s_*}/2$ by the integral formula following
\eqref{r27}. For the second estimate use
$S^{-1}[\Sigma,U]S^{-1}$ and the Hilbert--Schmidt bound
$|[J_0,U]|\le\|U\|\,|J_0|$ in a $U$ eigenbasis.
From $G=B_0-aI+C_0F^{-1}$ and
$L_0=B_0-bC_0(I-N)^{-1}$ it follows that
\[
 \begin{aligned}
 \|G\|&\le\max\{(1-g)b,h\}+m_3D,\qquad \|L_0\|\le l+h,\\
 \operatorname{osc}T&\le L+h+m_4D,\qquad
 |G-G^\top|\le(m_2+F_+/b)c_0 .
 \end{aligned}
\]
Here $\operatorname{osc}$ means spectral width. Use the trace norm
$c_0\|F^{-1}\|$ as a width bound for the symmetric correction.
By symmetry of $GN$,
$\E|T\nu|^2=\E|G\nu|^2+\E|(G-G^\top)\nu|^2/4$.
The last term is below $(\E f)^2$, since
$N_+(m_2b_*+F_+)^2\kappa^2/4<\gamma^2$.
Thus $\E|\Pi T\nu|^2\le D\mathcal N$.

Expand $D\mathcal N$ as
$I_0(\xi^2(\xi-a)^2)+2\tr((B_0-aI)B_0C_0) +\tr(C_0\Sigma^{-1}C_0)+\tr(GC_0G^\top).$
The first term is at most
$(gb)^2(D-c_0)+b[(1+g)b+h]rD$ by factoring
$\xi^2-(gb)^2$. The second is at most $2h(b+h)c_0$ by the
nonnegative diagonal weights in \eqref{pr-inverse}. Inserting the
norm bounds gives $\mathcal N\le V_0$, with
\[
 V_0=\begin{cases}
 .00797+.01152h+.096h^2+.18(.2691+h)r+.005D,& A,B,\\
 .00981+.008h+.060h^2+.20(.2988+h)r+.002D,& C.
 \end{cases}
\]
In $\nabla f=2AT\nu$ split $A=L_0\Pi+(A-L_0\Pi)$.
Subtract the spectral midpoint from $T$ in the second term only,
since $(A-L_0\Pi)\nu=0$. By \eqref{pr-fit},
$W_f\le\eta V_0+(l+h)^2/\eta+ b_*(L+h+m_4D)\sqrt{\kappa+\gamma-\lambda}.$
In C use $b_*\sqrt{\kappa+\gamma-\lambda}\le.211$.
In A and B use the S20 bound on $\kappa$ in G305, \S2,
before the substitution of $b_*^2$ for $b^2$. Dropping its negative
term after combining with $-\lambda$ gives
\[
 \sqrt{\kappa+\gamma-\lambda}
 \le\sqrt{.875+.275r+.321D+.76z}
 \le .9375+.1375r+.1605D+.38z<1.16.
\]
Use $1.16$ on $m_4D$ alone, and bound
$.0684(L+h)z$ by $.016D+.0684^2(L+h)^2/.064$.

Subtract these upper bounds from the desired $W$ in the array
of Appendix~\ref{aupress}. This gives $C_1+A_1r+B_1D$, with
$A_1,B_1$ positive decreasing affine functions of $h$. Hence it is
at least
$C_1+A_1(u_1\psi h+u_2\psi^2h^2)+2h\sqrt{A_1B_1P_h}.$
For $2\sqrt{A_1B_1P_h}$ use the affine lower bounds
$.111+1.373h$ and $.157+1.46h$, respectively. Check by squaring
at $0,h_+$. The radical is concave since four times its second
derivative divided by the radical equals
$-(a'-b')^2-2p'(a'+b')-(p')^2$ for
$a'=-A_1'/A_1$, $b'=-B_1'/B_1$, $p'=P_h'/P_h$.
The resulting cubic has Bernstein coefficients above $.00147$
and $.00128$, respectively, on each of eight equal subintervals
of $[0,h_+]$. This proves $W_f<W$.

\section{Gradients from the symmetric fit}\label{augrad}
\running{Gradients from the symmetric fit}
For the positive gradient bounds $W$ in Appendix~\ref{aupress},
use the tilted reflection of
\archivefile{src/R275-tilted-reflection.md}{R275} in D (including E
and F), I and J, and scalar normal stability in G. Only the total
excess $r=r_g$ in \eqref{pr-excess} enters. We may enlarge it to
$R=r+\alpha_g$.
\subsection{Inputs and spectral bounds}
In the following tables $B$ is the upper endpoint of $b$, $b_0$
its lower endpoint, $y_0$ a lower bound for $y=a/b$. The subscript
$+$ denotes an upper bound. Write $c=\tr C_0=b^2\kappa D$,
$z=\sqrt D$, $w_f=\|\nabla f\|_2/z$.
\[
\begin{array}{c|ccccccccc}
 & b_0&B&g&y_0&D_+&\gamma_+&\lambda_+& R_+ &\kappa_+\\\hline
 D&.20&.22&.492&.78&.216&.604&.306&.152&.46\\
 G&.20&.22&.492&.8947&.0676&.542&.306&.05&.32\\
 I&.22&.25&.49&.85176&.12&.59&.31&.10&.312\\
 J&.22&.25&.49&.78&.24&.61&.31&.164&.46
\end{array}
\]
Use the contact bounds of G309 and G314, in particular
$1-y\ge .575\gamma D$. In G we use $\lambda\ge.16$ by \archivefile{src/G310.md}{G310, \S1}.
The bounds on $\kappa$ in G and I are proved below, starting
from D and J respectively.
In both refinements use the lower bounds $.9618-.992D$ and
$.951-.827D$, respectively.

Put $h=(\|U\|-a)_+$, $\rho=B+h$, $e=B^2\kappa_+$,
$L=(1-g)B$, $j=\max(L,H)$, with $H$ as follows.
\[
\begin{array}{c|cccccccccc}
 & H&K&T&\beta& n&\theta&p&s&o&w\\\hline
 D&.14&1.06&1.013&2.055&.137&.48&.45&.10&3.42&1.064\\
 G&.06&1.022&1.013&2.055&.081&.60&.57&.113&3.35&.702\\
 I&.12&1.049&1.016&2.071&.142&.45&.423&.167&3&.717\\
 J&.153&1.07&1.016&2.071&.172&.45&.415&.110&2.94&1.07
\end{array}
\]
Here $w$ bounds $\kappa+\gamma-\lambda$.
We have $U\succeq gbI$, $b\|F^{-1}\|\le\beta$ by \eqref{r27}
and the test after \eqref{pr-alpha}. Also $\|\Sigma\|\le T$ since
$T>(1-B^2/4)^{-1}$. We claim
\begin{equation}\label{augrad-top}
 h<H,\quad \|\Sigma^{-1}\|\le K,\quad
 \|N\|\le T\rho^2+c<n,\qquad
 r\ge ph+(s+oh)h^2/D .
\end{equation}

For D and J translate the square in \eqref{pr-excess} by $a\omega$
with $\omega=.142,.156$, respectively. The integral after division
by $b$ is bounded by
$(1-g)\omega^2+ D\{r-2(g-e)\omega-(g+.57\gamma)\omega^2\}.$
The braces are negative by $r\le\gamma-g+(2-g)e$, tested at
$\gamma_+$. If $h\ge H$ the top atom alone exceeds the first term.
Indeed its contribution is at least
$(h/b+y-g)(h-by\omega)^2(1-eD_+)/[1+(B+h)h],$
by the inverse estimate of Appendix~\ref{aupolar}. This increases
with $h$, since $(h-by\omega)^2/[1+(B+h)h]$ does, and decreases
with $b$. At $H,B$ replace the final fraction
by $1/K$, then check $y=y_0,1$ by log concavity. Thus $h<H$
and the same inverse estimate gives $K$.
Now translate by $\omega=\theta h$ and retain the top atom when
$h>0$. The three coefficients on the right of \eqref{augrad-top}
can be taken as
$2(g-e)\theta,\quad (y_0-g)(1-B\theta)^2/K-(1-g)\theta^2,\quad (1-B\theta)^2/(BK).$
In G the D estimate first gives $h<.066$, hence $K\le1.022$
as an inverse bound. The new translation then gives $h<.06$.
In I the J estimate already gives $h<.12$ at $R\le.10$,
so the new inverse bound holds even with $\kappa\le.46$.
Use the improved $\kappa$ only for the final translation and $n$.

\subsection{The refinement for I}
Here we detail the pressure step of
\archivefile{src/R274a-width.md}{R274a}, using the narrower
reciprocal bound \archivefile{src/T271b.md}{T271b} and the
zero-shift odd regression \archivefile{src/V276.md}{V276, (276.3)}.
These are inputs to this step. Write $s_0$ for the scalar in
Appendix~\ref{aupolar}, $X_0=y(\Xi+\Lambda-v)/D$,
$w_0=-G:\mathcal R/(bD)$ in this subsection.
With $\kappa\le.46$ the Sylvester bounds below give
$\|G\|<.157$ and
$w_0\le b^2(.51-.125D)(\gamma-\lambda)$.
For the latter use
$\operatorname{Sym}(C_0F^{-1})\succeq-\beta c I/(8b)$, since
$(A_1+A_2)^2-(A_1+A_2)\succeq-I/4$ for two positive contractions
and $A_i^2\preceq A_i$. The coefficient of $D$ is at most
$(.11B+\beta/8).46-.575(.44658)<-.125$.

In the expansion of $D\mathcal N$ in Appendix~\ref{aupolar}
bound $\xi(\xi-a)$ in the mixed term by its chord on $[gb,\rho]$.
By \eqref{pr-alpha} the resulting coefficients of $r,\alpha_g$
in $\mathcal N$ are bounded by $B(\rho+gB)\le.123125$.
The coefficient left on $c/D$ is at most
$.157^2+1.049(.02875)(.12)-(.49^2+.98(.36))(.0484)<0 .$
Thus $\mathcal N\le g^2b^2+.123125R$.
Set $E=z(.01284+.034R+.00525z)$ from T271b.
The square \eqref{pr-g297} and $2v\le\Lambda$ give
\[
\begin{aligned}
 X_0&\ge\gamma-\mathcal N-2w_0+b^2y\lambda/2-E\\
    &\ge.93625\gamma-.01501-.136R+.088\lambda-.01467z,\\
 s_0&\le.25-\gamma/2+\mathcal N+2w_0-b^2(.60-.4135D)\lambda+E\\
    &\le.26501-.43625\gamma-.10125\lambda+.136R+.01284z+.01125D .
\end{aligned}
\]
Indeed the cost multiplying $b^2$ is positive in each comparison
even at $\gamma=.44658,\lambda=.31$. Set $b^2=1/16$ there.

Compare the lower bound for $X_0$ with
$\sqrt{2\lambda(1-\lambda/\gamma)}$ from T223.2.
For $\gamma\ge.44658,\lambda\le.15$ the derivative of this
root in $\gamma$ is
$\lambda^2/(\gamma^2\sqrt{2\lambda(1-\lambda/\gamma)})$.
It is below $.26$, and below $.16$ for $\lambda\le.113$.
The derivative in $\lambda$ exceeds $.6$.
Thus the difference increases with $\gamma$ and decreases with
$\lambda$.
At $\lambda=.113$, $\gamma=.44658+R$ the difference exceeds
$.0021+.62R-.01467z>0$, using $R\ge.41D$ by \eqref{pr-excess}.
Hence $\lambda>.113$.
Use V276 with shift zero and $\sigma=.60$ from T268, since
$(1.12-.85(.22)^2)/(.85\cdot.22)^2<31$.
In its notation $\delta<.013$, $\Psi>.111$ by
$K=1.049,T=1.016,\rho\le.37,v/D\le.31/32$.
The mixed trace $M_*\le\gamma+.51b^2\kappa$ by \eqref{pr-alpha}.
The coefficient retained on $\kappa$ exceeds
$(1-1/64)^2-\{.006+.60[2(1.016)(1.013)+.125]^2/32\}/16>.962.$
Thus $.2886\kappa+.0333\le s_0+.15\gamma$. Substitution gives
\[
 (.2886-.28625(.094375))\kappa
 \le.26501-.0333-.28625(.49)-.10125\lambda
          +.01284z-.15025R+.01125D .
\]
Completing the square gives $\kappa<.312$. For $R\ge.05$ compare
again at $\gamma=.49+R-.094375(.312)$ and $\lambda=.15$.
The difference is above $.004$ at $R=.05,z=.347$ and increases
with $R$. Hence $\lambda>.15$ and the last display gives
$\kappa<.292$. Substitution into
$\kappa+\gamma-\lambda=.49+R-\lambda+(1-1.51b^2)\kappa$
gives $w=.717$ in both ranges.

\subsection{The refinement for G}
Assume the pressure cut $\lambda\ge.16$ and use the D bounds with
$D\le.0676$, $R\le.05$, $\gamma\le.542$.
The preceding argument gives $h<.066$ and $\|U\|\le.286$ before
any further bound on $\kappa$. As in I the chord on $[gb,.286]$
gives $\mathcal N\le g^2 b^2+.087R$, since
$(.112+.211(.0676))^2+1.06(.46)B^2(.0676) -[g^2+2g(.894-g)](.20)^2<0 .$
The same positive contraction estimate gives
$w_0\le b^2(.508+.163D)(\gamma-\lambda)$.
By \archivefile{src/T265.md}{T265, (265.1)}, \eqref{pr-g297}
and $2v\le\Lambda$, we obtain
\[
\begin{aligned}
 s_0\le{}&.25-\gamma/2+.087R+z(.01293+.0308R+.00495D)\\
 &+ B^2[g^2+(1.016+.326D)(\gamma-\lambda)
                               -(.6045-.50D)\lambda].
\end{aligned}
\]
Indeed $y\ge.959-D$, and the bracket is positive already at
$\gamma=.458,\lambda=.306$, permitting the substitution of $B^2$.

In \eqref{pr-joint-shift} take $\omega=.15$ and gap $.595$ from row 32
of Appendix~\ref{aupress}, since
$(1.0676-.04(.8947))/(.20\cdot.8947)^2<33$.
Its $\delta<.046$ and $\Psi>.115$ follow from
$K=1.06,T=1.013,\rho\le.286,v/D\le.153 B^2$.
The negative square coefficient divided by $b^2$ has magnitude below
$.595(1.15)^2[2(.8621)(1.046)+.11]^2/[32(.85)^4]<.173 .$
With $M_*\le\gamma+.51b^2\kappa$, the remaining coefficient on
$\kappa$ exceeds $1.1379^2-(.173-.044)B^2>1.286$. This gives
$1.286\kappa+.114 \le(2/.595)s_0+(.575+.3225/.595)\gamma-(.60/.595)\lambda .$
Write $a_1=2/.595$ and $a_2=-a_1/2+.575+.3225/.595+
1.016 B^2 a_1<-.398$. On substitution use $\gamma\le.542$ in
the $D$ coefficient and
$\gamma\ge.492+R-.0729872\kappa$ in $a_2\gamma$.
Dividing by $1.286+.0729872a_2>1.25692$ gives
$\kappa\le.454-1.01\lambda-.060R+.036z+.035D<.32 .$
Indeed before division the upper numerator is
\[
\begin{aligned}
 &(.25+g^2B^2)a_1+ga_2-.114-
 [a_1(1.016+.6045)B^2+.60/.595]\lambda\\
 &+[a_2+a_1(.087+.03080(.26))]R+.01293a_1z\\
 &+a_1[B^2(.326(.542)+.174(.306))+.00495(.26)]D.
\end{aligned}
\]

\subsection{Two moments and the missing normal component}
Write $V=\operatorname{Sym}G$, $B_0=SUS^{-1}$,
$X=\|f\|_2/z$, $\rho=B+h$, $x=gB$. We use
\[
\begin{array}{c|ccccccccc}
 &a_0&d_0&m&l&\delta&\sigma_0&t_0&u&H_0\\\hline
 D&.10&.42 &.211&.216&.030&.083&.227&.20&.013\\
 G&.10&.301&.147&.148&.018&.055&.185&.16&.0122\\
 I&.10&.43 &.164&.166&.024&.064&.212&.20&.015\\
 J&.11&.48 &.242&.245&.039&.098&.259&.22&.015
\end{array}
\]
As in Appendix~\ref{aupolar}, $TK\rho/4<a_0$ and
$T^2K^2\rho<d_0$ give
$\|B_0-U\|\le a_0 c$ and $|B_0-B_0^\top|\le d_0 c$.
Hence $\|G\|\le\max(L,h)+mD$, $\operatorname{osc} V\le L+h+lD$
using $m\ge a_0e+B\beta\kappa_+$ and
$l\ge 2a_0e+B\beta\kappa_+$.
In the skew estimate we use
$|G-G^\top|\le(d_0+.708\beta/b)c$. Indeed the squared
Hilbert--Schmidt norm of the commutator of a rank-one orthogonal
projection with $F^{-1}$ is twice a variance, at most half the
squared spectral width. Sum over $C_0$.

Define $z_0=a_0 e D_+$ and the two affine bounds
\[
\begin{aligned}
 N_*={}&x^2+(1-2g)B^2e+2Bhe+3h^2e+B(\rho+x)r+N_dD,\\
 N_d={}&Ke^2+m(2j+mD_+)e+n(d_0 B+\beta)^2(\kappa_+ B)^2/4,\\
 X_*={}&x^4+2h\rho^3e+(\rho+z_0)^2e j^2
              +B(\rho+x)(\rho^2+x^2)r+Z D,\\
 Z={}&K^2 T\rho^2(1+2j\rho T)e^2+
                  (\rho+z_0)^2 e m(2j+mD_+).
\end{aligned}
\]
Then
\begin{equation}\label{augrad-pair}
 \|\!V\nu\|_2^2/D\le N_*<.21^2,\qquad
 \|UV\nu\|_2/z\le\sqrt{X_*}+.21a_0 eD+\sigma_0\rho^2z .
\end{equation}
For the first bound repeat the expansion in Appendix~\ref{aupolar}.
The pure spectral term uses the chord of $\xi^2$ on $[gb,\rho]$.
Keep $-(gb)^2 c$ and use
$\max((1-g)b,h)^2-(gb)^2\le(1-2g)B^2+h^2$.
The last term in $N_d$ pays for the skew square.
For the second bound write $\|B_0G\nu\|_2^2$ as the sum
$\tr\Sigma U[U(U-aI)+J_0]^2U+\tr(B_0GC_0G^\top B_0^\top).$
The pure term uses the chord of $\xi^4$. In each mixed term
commute one outer $U$ past $\Sigma$ to get
$\tr\Sigma U^3(U-aI)J_0\le\rho^3hc$ by the diagonal weights
of \eqref{pr-inverse}. The error is at most
$T^2\rho Kc\cdot\rho^2jKc$ since
$|[U,\Sigma]|\le T^2\rho Kc$.
The $J_0^2$ term costs $T\rho^2 K^2 c^2$ and the second trace
at most $(\rho+z_0)^2(j+mD)^2 c$. This gives $D X_*$.
The changes from $B_0$ to $U$ on $V\nu$ and from $G$ to $V$
under $B_0$ give the two remaining terms of \eqref{augrad-pair},
since $\|N\|\le\rho^2(T+\kappa_+D_+)$ and
$(1+z_0/B)\sqrt{T+\kappa_+D_+} (d_0B+.708\beta)\kappa_+B/2\le\sigma_0 .$

For the residual set $R_0^2=\E|A-\Pi U\Pi|^2/D$.
The symmetric fit gives
\begin{equation}\label{augrad-res}
 R_0\le B\sqrt w\le t_0,\qquad
 R_0^2\le Q_0-Q_1r+(X+\delta z)^2 ,
\end{equation}
where $Q_0=B^2[w-g^2(1-e)]+Bj(.16e)^2D_+$,
$Q_1=2gb_0^2$. Here are the details of the commutator estimate
in \archivefile{src/V272.md}{V272, \S2}. For $Y=[S,U]$ the divided
differences of $t^{-1/2}$ give
$|Y|\le T^{3/2}K(L+H)|C_0|/2\le.16|C_0| .$
Indeed $[\Sigma^{-1},U]=[J_0,U]$ and $\operatorname{osc} U\le L+H$.
For polynomials $P$ put $I_c(P)=\tr\Sigma J_0P(U)$.
Using $N=I-\Sigma+bF$, $M=F-bN$ and
$\tr FP(U)=I_0(\xi P)-Y:[S,P(U)]/2$, one gets
\[
\begin{aligned}
 \tr NP(U)&=I_0(\xi^2P)+I_c(P)-bY:[S,P(U)]/2,\\
 \E|A-U\Pi|^2
 &=b^2D(\kappa+\gamma-\lambda)-b\tr C_0F^{-1}C_0\\
 &\hspace{1em}+(1-b^2)|Y|^2+bY:[S,U^2]/2 .
\end{aligned}
\]
In the second identity expand the square using the first, with
$\tr NF^{-1}N=I_0(\xi^3)+2I_c(\xi)+\tr C_0F^{-1}C_0$.
The last two terms cost at most $(1+B\rho)(.16)^2|C_0|^2$,
less than the available coefficient $b_0/(T\rho)$.
Projection subtracts $\E|\Pi U\nu|^2$ exactly. For
$\E|(U-aI)\nu|^2$ use $P=(\xi-a)^2$ above. The tangent to
$\xi^2$ at $gb$ gives a lower bound
$(gb)^2(D-c)+2gb^2rD-Bj(.16c)^2 .$
Finally, $\|\nu^\top(U-aI)\nu-f\|_2\le
 c(a_0+\sqrt{K+\beta^2\kappa_+D_+})\le\delta D$ by
$F^{-1}NF^{-1}=\Sigma^{-1}+F^{-1}C_0F^{-1}$.
This proves \eqref{augrad-res}.

\subsection{The two scalar comparisons}
Define $A_*=H_0+.228h$ except in G, where $A_*=H_0+.20h$,
and set $F_*=(L+h)/(2u)$. In $\nabla f=2AV\nu$ split off
$\Pi U\Pi$. Center $V$ on the residual only. Its cost is bounded by
$t_0 lD+F_*[u^2+Q_0-Q_1 r+(X+\delta z)^2].$
In D, I and J use $q=.18$, $t=1.11$ and write
$2\Pi=(1-q)I+[(1+q)I-2\nu\nu^\top]$.
The image of $V\nu$ under the bracket has squared norm in mean at
most $D[(1+q)^2N_*-4qX^2]$. Young's inequality after applying $U$
gives cost at most
$(1+q)[tN_*+\rho^2/(4t)]-\eta X^2$ with $\eta=4tq/(1+q)$.
Put $F_+=(L+H)/(2u)<\eta$. Completing the square against
the residual costs at most $\eta F_+\delta^2D/(\eta-F_+)$.
For the other term use \eqref{augrad-pair}, a tangent to the square
root and Young's inequality on $z$. The resulting upper bound on
$w_f$ is
\[
\begin{aligned}
 &t_0lD+F_*(u^2+Q_0-Q_1r)+\eta F_+\delta^2D/(\eta-F_+)
     +(1+q)[tN_*+\rho^2/(4t)]\\
 &\quad +(1-q)[(A_*+X_*/A_*)/2+.21a_0eD]
       +.037D+(1-q)^2\sigma_0^2\rho^4/.148 .
\end{aligned}
\]

For G assume $w_f\ge W=.052+.60r+.22D$.
We have $\|f-\E f\|_\infty\le.122$ by the positive contraction
estimate above, since
\[
 -L-(a_0e+\beta B\kappa_+/8)D\le f\le h+mD,\qquad
 0\le\E f=bD\gamma\le.121D .
\]
For $X_c^2=\operatorname{Var} f/D$, stability and
$|A|^2\ge1-ab-D+2P$ give
$w_f^2\ge1.884X_c^2-.0211X_c$ using $v\le.153 b^2D$.
Substitution gives $X_c\le.73w_f+.0061$ for $w_f\ge.052$.
Write $F(v')=\sqrt{(.73v'+.0061)^2+.121^2D}$, so that
$X\le F(w_f)$. Since $\Pi V\nu=V\nu-f\nu$ and
$2|\Pi U\nu|\le L+h$, \eqref{augrad-pair} and the residual give
\[
\begin{aligned}
 w_f\le{}& A_*+X_*/A_*+.42a_0eD+2\sigma_0\rho^2z
                 +(L+h)F(w_f)\\
 &+t_0lD+F_*[u^2+Q_0-Q_1r+(F(w_f)+\delta z)^2].
\end{aligned}
\]
To reduce to $W$, first use the \emph{square root} in
\eqref{augrad-res} on the $L+h$ width, before taking its tangent.
The resulting right side divided by $w_f$ decreases, since
$Q_0-Q_1r>0$ and $F(w_f)/w_f$ decreases. Thus the displayed
inequality holds with $W$ in both places.
Here $W\le.097$ and $F(W)<.084$. In the linear term use
$F(W)\le .73W+.0061+.01465D/(.0878+.42h)$
by \eqref{augrad-top}. In the square use the chord of
$(.73W+.0061)^2$ on $[.052,.097]$, add $.01465D$ and use
$.084$ on the mixed term. Finally replace $2z$ by $.21+D/.21$.

\subsection{Checking the signs}
Subtract the indicated upper bound from the row target $W$.
Multiply by $A_*$, and in G also by $.0878+.42h$.
Write the resulting expression as $C+Q r+P D$.
Both $Q,P$ are positive. By \eqref{augrad-top} and the
arithmetic--geometric mean inequality, it suffices to prove
\[
 J+2h\sqrt{QP(s+oh)}>0,\qquad J=C+phQ .
\]
On each of 64 equal closed subintervals of $[0,H]$ check the
degree-12 Bernstein coefficients (Section~\ref{sec:complete}) of
$P,Q$ and either $J$ or $4h^2QP(s+oh)-J^2$ for positivity.
All four degrees are at most 12.
In order D, G, I, J the direct test on $J$ works on
$8,27,1,1$ intervals respectively and the squared test works on
all remaining intervals. Thus $w_f<W$ in each case.

\section{The fixed sphere at the nine--ten crossing}\label{auten}
\running{The fixed sphere at the nine--ten crossing}

In \eqref{eq:ten-shift} use the actual perimeter $P$ and mass $v$.
Thus $P/v\le .9791$ and $h=P/(1-v)>1.2701$, even when $v\ne w$.

\subsection{The interval and the matrix estimate}
Set $h_0=2.27$. If the body lies in the strip $|s|=|y\cdot e|\le h_0$,
put $z=\nu\cdot e$, $x=s^2/h_0^2$ and $a=sA(x)$.
The coefficients of $10^8 A$, starting at degree zero, are
\[
\begin{gathered}
100000000,\ 96835679,\ 85137761,\ 168415850,\ -630492665,\\
1831034570,\ -2857355478,\ 2292923861,\ -748037677.
\end{gathered}
\]
Write $D=A+2xA'$, $C=h_0^2A+(1-D)/x$ and
$M(s)=\sum_{i\ge0}s^{2i}/(2i+1)!!$.
Since $(sM)'-s^2M=1$, \eqref{out-short-support} with the second
odd polynomial zero gives
$0=\E\{xC+Dz^2-s[bA+(P/v)M(s)]z\}.$
For $M_+$ take the terms through $i=11$ and $1.3$ times term 12.
The subsequent ratios are at most $h_0^2/27$, so $M\le M_+$.
The degree-24 Bernstein coefficients of $A,D$ on $[0,1]$ are at least
one. Those of $4CD-h_0^2(.341A+.9791M_+)^2$ on the four quarters exceed
$.01154$. The integrand is therefore positive off $s=z=0$, a contradiction.

For the other end take $L_n=19.3$, $b_{0,n}=.3332$, $d=9$ in
\eqref{out-radius-quartic}. We have $L_n>3\sqrt3$ and
$11/L_n^2<.08$. The possible values of $z$ there lie between $.3332$
and $\sqrt{11}$. On $[i/4,(i+1)/4]$, $1\le i\le13$, the left side has
degree-12 Bernstein coefficients greater than $.0001218$.
This excludes $r\ge19.3$ by Appendix~\ref{auouter-appendix}.
In \eqref{out-curvature-tangent} take $a_*=1.2701$ and
$r_1=3.1753412$, so $r_1-9/r_1>.341$. At this radius
\[
 \mathcal I(D^9)>.78418154,\qquad
 .14230905<J_*=\tfrac12\mathcal I(t^2D^8)<.14230906 .
\]
For instance expand the powers and use $m_i=\mathcal I(t^i)$,
$m_1=1-r_1m_0$, $m_{i+2}=(i+1)m_i-r_1m_{i+1}$, with
$m_0=e^{r_1^2/2}(\sqrt{\pi/2}-\int_0^{r_1}e^{-x^2/2}\,\diff x)$.
Truncate both series at order 100 with twice the first omitted term
as error and use 40 decimal places for $\pi$.
Dropping the nonnegative quadratic term gives
$3-\E q\le 3-9/r_1^2+(1/1.2701-.78418154)/.14230905<2.130<2.133$.

In the proof of Lemma~\ref{auouter-tensor} put
$T=F=\E y\nu^\top$, $N=\E\nu\nu^\top$, $Z=F^{-1/2}NF^{-1/2}$.
Then $\E yy^\top=I-N+bF$ and
$Z+Z^{-1}-bI\preceq F^{-1}\preceq (2.133/b)I-2Z .$
In particular $3z+1/z<6.743$ and $.159<z<2.09$ on the spectrum.
Put $d_0=R^2-bR+1$, $\eta=(R-.76)/d_0$,
$\xi=(1+.76(R-b))/d_0$ and $V=\xi\nu-\eta y$. Then
$\E[(y-R\nu)V^\top]=F-.76N-\eta I$. To bound
$\E VV^\top$ by $.0378I$, conjugate by $F^{-1/2}$.
Since $.0378-\eta^2<0$, the upper bound on $F^{-1}$ suffices if
$(.0378-\eta^2)(2.133-2bz) -b\{(\xi^2-\eta^2)z+b\eta^2-2\xi\eta\}\ge0.$
Multiply by $d_0^2$. At the two endpoints in $z$ the degree-$(4,3)$
Bernstein coefficients in $(R,b)$ on
$[3.17213,3.17214]\times[.3332,.341]$ exceed $.08620$ and $.03248$,
respectively. Affinity fills the interval. Cauchy applied to
$\E\langle y-R\nu,BV\rangle$ for traceless $\|B\|_F=1$ now proves
\eqref{lk-ten-aperture}.

\subsection{An explicit angular field}
Let $t=r^2$, $X=y-u\nu$, $G=t-u^2$, $H=u-b$ and $K=A(X,X)/(GH)$,
where $A$ here denotes the second fundamental form. Take $K=1/9$
if $G=0$. Put $s=4(r-R)/(r+3)$, $e=1-s/4$ and write
$[a_i:a_j]=\sum_{k=i}^j a_k s^{k-i}$, and similarly for $c$. Use
\[
\begin{aligned}
 \phi&=s[a_0:a_8]+(r-u)e^3[a_{23}:a_{28}],\\
 \Psi&=s[a_9:a_{15}]-R^3(b-\beta)a_{16}/20+(r-u)e^4[a_{29}:a_{34}],\\
 \psi&=e^5[a_{16}:a_{22}]+(r-u)e^6[a_{35}:a_{40}],\\
 \alpha&=a_{41},\quad \lambda=a_{42},\quad\theta=c_{57},\quad\mu=.7,\\
 Y&=[c_0:c_{15}],\quad \eta=[c_{16}:c_{31}],\quad
 v_1=[c_{32}:c_{42}]=.0003s^2,\quad w_1=[c_{43}:c_{54}].
\end{aligned}
\]
Here $\eta$ is a new radial field. The vectors $10^{12}a$ and
$10^{17}c$ in order, starting at index zero, are
{\footnotesize
\begin{verbatim}
881414900892  -124932726303  -471190463068  57462329154  164910735127
49669359772  -120237258488  46707816273  -5733851389  -32450311636
14400162626  -4645598239  2962815453  -1399630372  260043056  -11161377
-690005173  1466034188  -5206952159  4217993226  -552442054  -650583669
183892835  -29455483764  -84218408007  -25575186011  208454306313
-128075149229  21760755096  997791821  5094951093  -4129821792  1566214385
-718504640  154615657  -688874691  -635737473  1101616137  -901001968
381667585  -57757112  91870404945  15079388572115

0  28346021041814947  2671154842513862  -34155307461649064  -18153967435709476
28565876980608028  23855255937712508  -13286659026527372  -19541593583231121
2100621067632831  14587380037313399  -3810942834824388  -5111928348724694
3577370663020747  -874743920561913  76989984037448  1076079406532320
5812232292470051  -2085307563694711  -10124316114726294  4683490327803512
4473286664257158  3250189425723126  -8653945527160524  -4664437067835374
20526002479612466  -21114905068256086  11304480486395970  -3383601667982764
512211728187888  -22148482547788  -1833459609831  0  0  30000000000000  0  0
0  0  0  0  0  0  296063081784619  241642732001924  -232036054445420
646709866391277  74507565281662  -2174423493892127  2087886085533768
-114544391058566  -818962168372920  501974011574445  -123027353187039
11245844581018  0  0  65932796468696850
\end{verbatim}
}

Apply \eqref{auouter-angular} with $n=10$, $Z=\phi-\alpha f$
for $f$ in the proof of \eqref{eq:ten-shift} (so $f-f_{.76}$ is constant), $\bar p=.553099$ and
$\mathcal B=.0378\{G+(u-R)^2\}$ by \eqref{lk-ten-aperture}.
With $\mathcal G$ as in Appendix~\ref{auouter-operators}, put
\[
 \mathcal D=u\{\phi-\alpha f+20\Psi+r\psi(9u-tH)\}
             +G(2r\psi+t\psi_r+r^3KH\psi_u).
\]
Thus $\mathcal D/u$ is the scalar in the first square of $\mathcal R$.
Using $\E_0 g=P\E[ug/L]$ gives
\[
\begin{aligned}
 u\mathcal A={}&u^2(2\phi W-W^2)-\mathcal G(\phi_r,\phi_u)/48\\
 &-\frac{14\lambda}{24(\lambda-1)}
 \left\{\frac{\mathcal D^2}{1-\mu}
      +\frac{20}{\mu}\mathcal G(\Psi_r-u\psi,\Psi_u)\right\}\\
 &-uL\,\frac{14}{40}\lambda\alpha^2(.553099)(.0378)
       \{G+(u-R)^2\}.
\end{aligned}
\]
Only the first line sees the change of mass.

\subsection{Four vertices and two pressures}
For radial $B$ put $M(B)=[1-bu+(1-10/t)u^2]B-GB'/r$.
Set $\ell=q/H^2$ initially and take
\[
\begin{aligned}
 Q={}&L-pu+d_buW+M(Y)+(r-u)M(\eta)+(r-u)^2M(w_1)\\
 &+(\eta+2(r-u)w_1)G(KH-1/r)\\
 &+L\{v_1(\ell uH^2-H)-v_1'KHG/r\}+\theta\mathcal A .
\end{aligned}
\]
These are the radial and curvature corrections of
Appendix~\ref{auouter-operators} with $(Y_0,Y_1,Y_2,v)=(Y,\eta,w_1,v_1)$.
Replace $\ell$ by the lower polygon there for $d=9$ (tangents at
$0,1/18,1/9$), decreasing $Q$.
On each face $\mathcal D$ is affine in $K$ and $\mathcal G(p,s)$
is convex in $K$ (quadratic coefficient $tG^2H^2s^2$). It suffices to test
\[
 (K,\ell)=(0,1/8),\quad (1/36,17/144),\quad (1/12,1/9),\quad (1,1/9).
\]
For fixed $K$ the only adverse pressure curvature is that of
$Lv_1\ell u H^2$. A lower bound is given by interpolation at
$b=.3332,.341$ of
$Q_c=Q-(.341-.3332)^2Lv_1\ell u/4$.
At $u=r=R$ both $Q_c$ and its diagonal derivative vanish.
Indeed $M(Y)$ contributes $R(\beta-b)Y'(R)$ to the derivative,
cancelling $Rp(d_b-\beta)$, and the shift of $\Psi$ makes
$\mathcal D=0$ there. All other costs vanish to second order along
the diagonal.

\subsection{The finite sign calculation}
Use the rational numbers
{\footnotesize
\begin{verbatim}
R0 = 3.172133329552519447744005107223852035369477214469347502255162
x0 = 3.00404876582308672639343720488576356304821849320395029130115632081557652
w0 = 0.5649667139089184201019305535519995376231925073347194081405560589841954
\end{verbatim}
}
At $r_i=R_0+i10^{-60}$, $i=0,1$, bracket $F_9^{-1}F_{10}(r_i)$
by $x_0+i10^{-60}\pm10^{-66}$. Substitution in the integrated
exponential series through orders 139 and 140 gives opposite
distribution gaps of absolute value $>5.52\,10^{-67}$.
The corresponding differences of densities (ten minus nine),
in units of $10^{-63}$, lie in $(-2.050,-2.048)$ and $(1.297,1.298)$,
respectively. For the odd normalizing factor enclose $\pi$ by the
alternating arctangent series in Machin's formula through 100 terms.
Hence $R_0<R<R_0+10^{-60}$, and $|F_{10}(R_0)-w_0|<10^{-60}$.

For the polynomial calculation replace $R$ by $R_0$. The directed
cells, with the seed after the semicolon, are
\[
 (2.27,2.6\,;2.1),\quad(R_0,2.6\,;R_0),\quad(R_0,3.5\,;R_0)
\]
and $(y-.5,\min(y+.5,19.3)\,;y)$ for integers $4\le y\le19$.
For each seed $y$ round the following to the nearest $10^{-75}$,
taking $W_0(R_0)=0$,
\[
 g_0(y)=\frac1{384}\sum_{j=0}^{m}\frac{(-y^2/2)^j}{j!},
 \qquad W_0(y)=\frac{y^{10}}{384}\sum_{j=0}^{m}
 \frac{(-y^2/2)^j}{(10+2j)j!}-w_0 ,
\]
where $m=139$ for $y<4$ and $849$ otherwise. Recompute $p=R_0^9g_0(R_0)$
and $\beta=R_0-9/R_0$. With $g_{-1}=0$, take
$j g_j=-y g_{j-1}-g_{j-2}$ for $1\le j\le37$ and
$g_*=\sum_{j=0}^{37}g_j(r-y)^j$. At $y=R_0$ only, floor the coefficients
in powers of $r$ to units of $10^{-100}$ and restore the value and
first derivative by the linear Taylor polynomial of the discarded part.
Take $L_*=r^{10}g_*$, $W_*=W_0(y)+\int_y^r z^9g_*(z)\,\diff z$.

Substitute these two polynomials, $u=r-j(r-h_0)$, $0\le j\le1$,
and $T_*=(r-R_0)^2+r-u$. Test
$t(r+3)^{24}u(Q_c-10^{-6}T_*)\ge0$
in bidegree $(128,8)$ in $(r,j)$. These degrees follow on clearing
denominators in the displayed formula for $Q$, since $L_*,W_*$ have
degree at most 47 and $u f$ is affine in $u$.
For an exact recipe, on each directed cell $[l,m]$ transform a power
$r^k$ at index $i$ to
\[
 \sum_a\frac{\binom ia\binom{128-i}{k-a}}{\binom{128}k}
 m^a l^{k-a}.
\]
This is positive even on the reversed cell. Apply the same formula
in $j$ with degree eight and endpoints zero and one, and bisect in
$j$ by successive averaging until all nine ordinates are nonnegative.
The $19\cdot2\cdot4\cdot129=19\,608$ tests require depth at most two.
The only imposed zeros are $i=0,1$ at $j=0$ on the two knot cells
for each pressure and vertex, by the exact cancellation above.
One can equivalently interpolate from the nine integers $j=0,\ldots,8$
before the transform. If flooring in units of $10^{-192}$, use the
upper endpoint before multiplying by a negative weight, and round
each average down. These are the two computations in
\archivefile{release/checks/low/knot_ten.py}{\nolinkurl{knot_ten.py}}
and \archivefile{replays/ten/R143-rank-ten-knot-directed-replay.py}{\nolinkurl{R143-rank-ten-knot-directed-replay.py}}.

\subsection{Transferring the strict bound}
Compare first with $g(r)=g_0(R_0)\exp((R_0^2-r^2)/2)$ and its integral
$W(r)=\int_{R_0}^r z^9g(z)\,\diff z$. For the seeds below 4 one has
$y<3.18$. In both ranges the first omitted exponential term divided
by $384$ is below $10^{-120}$. The seed errors are less than
$10^{-70}$ for $g$ and $10^{-59}$ for $W$. On the half-unit cells
the recurrence amplifies the former by at most $\exp(19/2+1/8)$,
by taking absolute coefficients of $\exp(-yx-x^2/2)$.
Fourier inversion bounds the 38th derivative of $e^{-r^2/2}$ by
the 38th Gaussian moment $37!!$. Thus the Taylor contribution for
$L$ is bounded, up to a factor $1+10^{-69}$, by
\[
 \frac{19.3^{10}\,37!!}{384\cdot38!\,2^{38}}<1.07\,10^{-24}.
\]
For $W$ integrate the same error with one less power of $r$.
On the two knot cells use $3.5^{10}(.573)^{36}$ instead of
$19.3^{10}/2^{38}$ after extracting $(r-R_0)^2$. The rounding with
value and slope restored costs less than $10^{-70}(r-R_0)^2$ by
summing the second derivatives of the discarded monomials.
Both errors are below $2\,10^{-24}$, with the additional factor
$(r-R_0)^2$ on the knot cells. Elsewhere $|r-R_0|>.32$.

Use \eqref{out-knot-coordinates} with $h=h_0$. Since $\kappa>1$,
the triangle is covered. Vary $\kappa,g(R)$ from $1,g_0(R_0)$ by at
most $2\,10^{-60}$ each, with $g(r)=g(R)e^{(R^2-r^2)/2}$,
recomputing $p,\beta,W$. On complex polydiscs of radius $10^{-6}$
in these parameters and $r_0,u_0$, including the diagonal restriction,
$|p|>.45$, $\Re r,\Re u>2$, $|r|,|u|<20$, $|\Im r|<.001$.
Maximizing the Gaussian times the tenth power on the straight
segment gives $|L|<3$ and $|W|<25$. With $|s|<2.9$, $|s'|<1$,
$|e|<1.18$ and $|r-u|<18$, summing absolute coefficients gives
\[
\begin{array}{c|rrr}
 &\phi&\Psi&\psi\\ \hline
 \text{value}&1200&8&5\\
 \partial_u&32&.34&.20\\
 \partial_r&2700&14&12
\end{array}
\]
as strict upper bounds. For instance the $u$ derivative of $\phi$
costs at most $1.18^3\sum_{i=0}^5|a_{23+i}|2.9^i$.
The four radial fields and their derivatives are below $5\,10^5$.
Substitution gives $|\mathcal D|<10^8$ and derivatives in $L,W$
less than 10. The sum of the absolute $L,W$ derivatives of $Q_c$
is below $10^{14}$ and $|Q_c|<10^{25}$. Thus the polynomial errors
cost at most $10^{-8}T_*$.

Write $F(r_0,u_0)=Q_c$ in reference coordinates and $D(s)=F(s,s)$.
For either parameter $\tau$, Cauchy's estimates with $M=10^{25}$,
$\varrho=10^{-6}$ give $|\partial_\tau\partial_{u_0}F|\le M/\varrho^2$
and $|\partial_\tau D''|\le 2M/\varrho^3$. Since
$D(R_0)=D'(R_0)=0$ identically in the parameters, integrating twice
on the diagonal and once transversely bounds the change by
$4\,10^{-60}\{10^{43}(r_0-R_0)^2+10^{37}(r_0-u_0)\} <10^{-9}T_*$
away from the zero, where $T_*$ now uses reference coordinates.
This proves $Q\ge9\,10^{-7}T_*$ at every vertex and pressure.

\section{The crossings of ranks nine through thirteen}\label{aulow}
\running{Ranks nine through thirteen}
\subsection{Centering without a lower bound on the excess}
Use Appendix~\ref{auhigh-center} with Section~\ref{lk-frame}'s notation.
The following centering argument avoids a spectral estimate on
$\Lambda/D_*$. We enlarge the bounds of \texttt{S99z}, \texttt{T236},
\texttt{T238} and \texttt{T235}, using \texttt{R337} ($k=9$)
and \texttt{R333} ($k=10$) in the first row.
Write $l\le B\le h$, $D_*\le D_0$ and
$(d+B)b^2\le(d'+B)P^2$. The last column bounds the signed cost
in millionths of $\E L^2$.
\[
\begin{array}{c|rrrrr|r}
\text{row of Section~\ref{lk-frame}}&d'&P&l&h&D_0&\text{cost}\\\hline
1&11&.34098&1.022&1.191&.228&20259\\
2&13&.30731&1.018&1.16&.195&16094\\
3&15&.30731&1.09&1.15&.14&15849\\
4&15&.28194&1.017&1.106&.169&13545
\end{array}
\]
Indeed, $(12+B)(.32285)^2<(11+B)(.34098)^2$ and
$(14+B)(.29381)^2<(13+B)(.30731)^2$ for $B\ge1$.
In rows 1 and 2 the pointwise test also uses
\[
 D_*< C\max_k\{x_+(k)-b_*(k)/B\},\qquad
 C=17.5,\ 19.2,
\]
where the maximum runs over \emph{both} ranks in the row.
Indeed Appendix~\ref{fr-coupled} gives $D_*<C(x_{\rm ref}-a)$.
Use the endpoint table of Appendix~\ref{fr-extra} and $a=b/B$.
For $b\ge b_*$ use $x_{\rm ref}<x_+$. Below $b_*$ the speed
bound there gives $x_{\rm ref}<x_+-(3-P)(b_*-b)$, with $3-P>1/B$.
Rounding $x_+$ up and $b_*$ down preserves the bound.
We have $ab>.049$, hence $1.3444<\kappa<2.030$ by the two
moment inequalities of Appendix~\ref{auhigh-center}.
For \eqref{auhigh-tilt} only the first row with $r_0>1$ needs
a new endpoint, $(H,c)=(1.228,.2555)$. The degree-nine test there
with the same subdivisions gives coefficients greater than $.00046$
including the last ray. For rows 2--4 take $(1.20,.25)$.

For completeness, split the last row at $B=1.035$. In each resulting
interval use $\epsilon\le(P/l)^2$, $\beta/B^2\le\beta/l^2$ in
\eqref{auhigh-charge} and take the two endpoints in $\kappa$ as there.
Multiply the upper bound by
\[
 \max_{l\le B\le h}\min\{D_0B^4,(d'+B)P^2B^2-B^4\}.
\]
The second entry is decreasing since $(2d'+3h)P^2<4l^2$.
Thus bisecting the comparison of the two entries, retaining the
appropriate endpoint if there is no crossing, suffices. After 70
bisections take the smaller of the increasing entry at the right and
the decreasing entry at the left. The two parts of the last row give
$13545,13536$ respectively. All four allowances follow strictly.

\subsection{Two ways of eliminating the derivatives}
We spell out the two local calculations behind the numerical tests.
Put $D=D_x$, $r=r_0$, and set
\begin{align*}
 U&=W+BX/(2p^2),& h&=p^{-2}-p/r^3,& \psi&=Bh/2,\\
 w&=(\sigma-r^{-2})p^2,& z&=(p/r^2-1/p)/2,& T&=KX,\\
 P&=aH_0,& Y&=\Pi(\nabla H_0)X,& N&=(\nabla H_0)^\top\nu .
\end{align*}
In this calculation $N$ denotes a vector. Write $Z=K^{-\top}W$.
Differentiating $H_0$ gives
\[
 T=Y+pU+(X\cdot(N-U))\nu,\qquad T+pK\nu=P+\nu/p.
\]
With $x=(r-p)_+$ and the drift $\lambda$ of Section~\ref{lk-frame}
(zero in rows 2--4), define
\begin{align*}
 A_0&=2-\alpha+2w,\qquad
 \tau=((1-\rho)\lambda_\perp-1)/\epsilon+B/p,\\
 C_0&=B(p^{-2}+\sigma-r^{-2})+4\beta p^3(L-\eta)
          -\alpha Bh+2\lambda xp^2,\\
 E_0&=\alpha[(2/\epsilon-B/p)z^2-\psi^2D]-c_0L^2
     +\{\lambda[L/\epsilon-B(p-1)]-2D\lambda'\}x^2\\
 &\quad+\beta Bp(L-\eta)(L-2(p-1))
     +\beta p^2[\eta((2/\epsilon-B/p)L-2BD_*/p)-4\eta'D].
\end{align*}
Here $c_0$ is the chosen allowance. The cancellation of
Appendix~\ref{auhigh-cancel}, the constant spectral split and
$|\Pi\nabla H_0|^2\ge |Y|^2/D$ give the following lower bound
in the integral for $D>0$:
\begin{align*}
 &A_0|W|^2+C_0 W\cdot X+E_0-B\sigma p^2 Z\cdot\nu\\
 &\quad+\rho(|N|^2+|Y|^2/D)+\tau|P|^2+2(\psi X-wW)\cdot N\\
 &\quad-BphP\cdot T-Bp^2r^{-3}P\cdot(Y+(X\cdot N)\nu).
\end{align*}
At $D=0$, $X=W=0$ and only $E_0$ needs checking.

For \archivefile{src/V244.md}{\texttt{V244}}, apply Young's
inequality to the last mixed derivative term, leaving coefficients
$R,\tau'>0$ for the gradient and field squares. Since
$Z\cdot\nu=p(W\cdot X-Z\cdot P)$, eliminating $P$ costs
\[
 d_0|\sigma p^3Z-phT|^2,\qquad d_0\ge B^2/(4\tau').
\]
Keep $Z\cdot T=W\cdot X$ and use $|Z|\le i|W|$ for
$\operatorname{sym}K\succeq I/i$. With $\|K-\kappa I\|\le m$ add
$t\big(|Y+pU-\kappa X|^2+(X\cdot(N-U))^2-m^2D\big) +s(|N-U|^2-m^2)$
for $t,s\ge0$. Both brackets are nonpositive by
\eqref{lk-column-constraint} and the transpose norm bound.
Putting $v=t-d_0p^2h^2$, the coefficients for $Y$, $N_\parallel$,
$N_\perp$ relative to $X$ are respectively
$R/D+v,R+s+Dv,R+s$. Subtracting the squared linear half-coefficient
divided by each positive coefficient gives (244.2).

For \archivefile{replays/earlylow/V246.md}{\texttt{V246}}
retain the mixed derivative. With arbitrary $r_1,s_1,c$ and
$d_1,t,f\ge0$, add
\begin{align*}
 &2r_1[Z\cdot(P+\nu/p)-W\cdot X]+2s_1[Z\cdot T-W\cdot X]\\
 &\quad+d_1(|Z|^2-iZ\cdot W)+f(|N-U|^2-m^2)\\
 &\quad+2t[(D+c^2p^2)/i-(X+cp\nu)\cdot((1-c)T+cP+c\nu/p)] .
\end{align*}
The first line vanishes. The others are nonpositive by accretivity on
$Z$ and $X+cp\nu$ and the transpose bound. Put
$\Xi=s_1Z-BP/(2p)-t(1-c)(X+cp\nu)$.
Since $ph+p^2r^{-3}=1/p$, minimization over $Y,N$ gives the
value at $Y=N=0$ minus
$\bigl[D|\Pi\Xi|^2/\rho+ |(\psi+\Xi\cdot\nu)X-wW-fU|^2/(\rho+f)\bigr]$.
In particular the value at zero retains $f|U|^2$. Scaling
$X,W,\Pi P,\Pi Z$ by $\sqrt D$ leaves the normal components
unscaled. The first debit is now $D^2$ times a square and every
other term is affine in $D$ at fixed $p,L,B$ and fixed multipliers.
This proves the endpoint rule in Section~\ref{lk-frame}.

One can use the same completion throughout the compact region
$L\le1.60$ at $k=9,10$. Take $(i,\kappa,m)=(2.223,1.375,1.050)$
by \texttt{R335--336}. In rank ten use $.990+.025<1.050$.
For $j,\delta\ge0$ add
\[
 j\bigl(|Y+pU-\kappa X|^2-m^2D\bigr)-\delta\,U\cdot X .
\]
This is nonpositive by \eqref{lk-column-constraint} and
$U=AX/(ap^2)$ with $A\succeq0$. Include the new terms in the value
at zero and replace only the first debit by
\[
 \frac{D}{\rho+jD}\,|\Pi\Xi+j(pU-\kappa X)|^2 .
\]
After scaling, the factor $D^2/(\rho+jD)$ has second derivative
$2\rho^2/(\rho+jD)^3$. Thus the same endpoint rule applies.
The check in \path{anc/low/earlylow/} uses this form, taking
$j=\delta=0$ near $L=0,p=1$. There the final determinant is a
quadratic form in $L,p-r$ with variable coefficients. Checking its
two leading minors avoids dividing by a quantity that vanishes
on the sphere.

\subsection{Upper endpoints in Lemma~\ref{lk-joint}}
We supply the endpoint calculations, which must precede the
subdivision of the excess. Here $D=D_*=da^2+ab-1$.
For $k=12,11$, the compression estimate
\archivefile{src/R309.md}{\texttt{R309}}, \S3, applies with
$d\le47$ and gives $da^2<1.40,1.45$, respectively. Hence by
\texttt{R216} and $a<x_{\rm ref}$,
\[
 D<.40+.28846(.29381)<.485,\qquad
 D<.45+.30124(.30731)<.543,
\]
respectively. The estimate at $k=13$ needs a sharper bound than
$da^2<1.36$ from \archivefile{src/R219.md}{\texttt{R219}}.

Here are the details of the refinement in
\archivefile{src/R222.md}{\texttt{R222}}, \S1. Write
\[
 l=.27842,\quad P=.28194,\quad x_+=.27717,
\qquad S=D/a^2,\quad \ell_*=\Lambda/(a^2D),\qquad
\]
\[
 \mathcal W=\E\tr A(A-a\Pi)^2(I+A)^{-1}.
\]
We have $l<b<P$, $a<x_{\rm ref}<x_+$. The required result
$D<.358$ is immediate for $d\le16$. At $d=16$ we also need
$a<.269$ for \texttt{R229}. For $16\le d\le24$ suppose
$h\le a\le A_+$ in one column of the following tables.
The first upper bounds follow from $a<x_+$ and $da^2<1.36$.
The second table uses the conclusions $a<h$ of the first.
\[
\begin{array}{c|rrrrrrrrr}
 d&16&17&18&19&20&21&22&23&24\\\hline
 A_+&.27717&.27717&.2749&.2676&.2608&.2545&.2487&.2432&.2381\\
 h&.269&.262&.257&.253&.249&.245&.241&.2375&.234\\
 \ell_0&0&0&0&0&0&0&0&0&0
\end{array}
\]
\[
\begin{array}{c|rrrrr}
 d&20&21&22&23&24\\\hline
 A_+&.249&.245&.241&.2375&.234\\
 h&.247&.243&.239&.2355&.232\\
 \ell_0&.18&.23&.26&.29&.33
\end{array}
\]
The two inequalities used here are the exterior comparison (219.1)
and the half-shift bound of \archivefile{src/R298.md}{\texttt{R298}},
\S3, specialized as in \archivefile{src/R221.md}{\texttt{R221}}, \S1:
\begin{align*}
 \Lambda+\tau\mathcal W&\le (b+\tau)(x_{\rm ref}-a)
        -.93\tau(x_{\rm ref}-a)^2,\qquad .685<\tau<.730,\\
 \mathcal W/(a^3S)&\ge w-z\ell_* .
\end{align*}
The first uses only the pressure window and $a>.17010$,
$x_{\rm ref}>.25785$ in its derivation. We detail the second
substitution to distinguish this pressure window from the next one.
The covariance ceiling $1.021$ follows from $1/(1-P^2/4)<1.021$,
and $2+ab+\Lambda\le G=2.12$ by the first inequality.
For the half-shift cost use $K_0=.91$. Indeed the paired difference
quotient in \texttt{R221} is at most
\[
 \frac{(1+y)^2(1+u)^2[3+2.25(.27717)-y-u-.232yu]_+}
 {16(1+.232y)(1+.232u)},\qquad 0\le y\le\min(u,.61).
\]
For fixed $(1+y)(1+u)$ the ratio is largest at the least $y+u$,
hence on $y=u$ or $y=.61$. On the former use $0\le u\le.61$,
on the latter divide at $.61,1.10,1.40,3.63$ (beyond this
the bracket is negative). In $.91$ times the denominator minus
the numerator without the positive part substitute
$u=(u_-+u_+v)/(1+v)$ on each interval. After multiplication by
$(1+v)^6$ on the first and $(1+v)^3$ on the others, every
coefficient exceeds $.766$.

Explicitly, put
\begin{align*}
 s_-&=d+l/h-1/h^2,\quad s_+=d+P/A_+-1/A_+^2,\quad
 e=A_+^2,\quad B_+=P/h,\\
 c&=\frac l{A_+}\left(\frac1G+
       (2/G-1+1/B_+)\frac{(l/G)^2}{1.021}\right),\\
 j_-&=\frac{h}{2+2h},\quad j_+=\frac{A_+}{2+2A_+},\quad
 D_0=2-e(B_++1.52s_+),\\
 J&=1+\frac{2K_0e}{D_0(1-A_+)(1+j_-)^2(1+ch)},\\
 u_0&=\frac{(1+j_-/2)c}{1+A_+}
      -\frac{(d+1)(1-c)/s_--1}{4(1+h)}-\frac{K_0 e B_+}{D_0},\\
 Jw&=\frac{c+u_0/(1+j_+)^2}{1+cA_+},\\
 Jz&=\frac{ec+\big((1+j_+/2)e/(1+h)+K_0e(de+2.65)/D_0\big)/(1+j_-)^2}
              {1+ch}.
\end{align*}
To explain the substitution, let $U=A/a+\nu\nu^\top$,
$\mathcal I f=\E\tr f(U)$, $\theta(y)=2(y-1)/(1+y)$,
$V=\E|\theta(U)-\E\theta(U)|^2$ and
$w_*=\mathcal W/(a^3S)$. The mean floor $\E U\succeq cI$ follows
from $GF\succeq b(I+2N)$ and $N\succeq F^2/1.021$
with the matrices of Section~\ref{lk-frame}. In each eigendirection
of $\E\theta(U)$ split the averaged spectral measure into pairs
$y\le c\le u$ with mean $c$ and singletons above $c$ by matching
the masses weighted by distance from $c$. The preceding quotient
bounds the negative covariance of the argument with
$(y-1.5)^2/(1+ay)$ divided by the variance of $\theta$ on each
pair. Variance is concave under mixing. Hence, for
$U_j=\mathcal I[(y-c)(y-1)^j/(1+ay)]/S$,
$U_2-U_1+U_0/4\ge-K_0 V/S.$
By $\mathcal I(y-1)=-S$ and
$\mathcal I(y-1)^2=S(1-a^2\ell_*)$ we have
\begin{align*}
 U_2&=(1+ac)w_*-c(1-a^2\ell_*),\\
 (1+a)U_1&=c-a^2\ell_*-aU_2,\qquad
 (1+a)U_0=(d+1)(1-c)/S-1-aU_1.
\end{align*}
Use (298.1) with damping $a$ and $W(1)$ throughout, namely
$D_0 V/S\le e[B_++(de+2.65)\ell_*+2w_* /(1-A_+)] .$
Indeed the ambient derivative bound there uses
$4y(1+ay)/(1+y)^2\le1/(1-a)$, and
$\max(2.35,4(1-c)5.30/4.30)<5.30(.52)$.
Eliminating $U_0,U_1$ gives coefficient
$(1+a/(2+2a))^2$ on $U_2$. Bound the positive constant
and the negative coefficient of $\ell_*$ separately before
moving the $w_*$ term to the left. This gives $J,w,z$ above.

Here $0<s_-\le S\le s_+$, $.488<c<.577$,
$(d+1)(1-c)>s_-$, $D_0>1.25$ and $u_0>.017$ in every
column. Since $h/.730-z>.12$, the two comparisons give, if
$\ell_*\ge\ell_0$,
\[
 w+(h/\tau-z)\ell_0-
 \frac{(x_+-h)(1+P/\tau-.93(x_+-h))}{h^3s_-}\le0.
\]
In both tables the left side exceeds $.0076$ at each endpoint of
$1/\tau$, a contradiction by affinity. For $d=16$ the values at
$\tau=.685,.730$ exceed $.22109,.22440$, respectively.

It remains to rule out $\ell_*<\ell_0$ in the second table.
Use the support inequality of \archivefile{src/R286.md}{\texttt{R286}},
\S3, at $1$ and $.88$, with $p\ge ab>.05$ and
$2/(1-P^2/8)<2+P^2/(4-P^2)<2.021$ by the shell estimate
of Appendix~\ref{auhigh-center}. Define
\begin{align*}
 J_0&=\frac{8\ell_0+2.021s_++e[4s_++2(B_+-1)^2]\ell_0/2}
                {2+h^2(1+s_-)},\\
 P_0&=4+2.021\left(1-\frac{(1-PA_+)^2}{de}\right)
                 +2(1-lh)J_0/d,\\
 F(v)&=(\sqrt{1.20}-\sqrt v)^2/h,\quad U_0=e\ell_0/.96,\\
 \alpha_1&=(F(.88)-F(1))/.12,\qquad
 \alpha_2=(F(.05)-F(.88))/.83-\alpha_1 .
\end{align*}
To see the role of the two support levels, use
\[
 py\ge \frac{1.20y}{1+ay}
       -F(1)-\alpha_1(1-p)_+-\alpha_2(.88-p)_+ .
\]
Maximizing the rational term minus $py$ costs
$(\sqrt{1.20}-\sqrt p)_+^2/a$, bounded by the displayed
piecewise linear interpolant by convexity. Multiply by
$(y-1)^2$ and apply $\mathcal I/S$, keeping $p$ at the
same point. For $f_v=(v-p)_+/a^2$, (286.1) and the two
support comparisons in \texttt{R285--286} give
\begin{align*}
 \mathcal I[py(y-1)^2]/S+a^2\ell_*&\le \sqrt{P_0\ell_*}/2,\\
 \mathcal I[f_1(y-1)^2]/S&\le\sqrt{\ell_0s_+/8}+\ell_0/4,\\
 .88\mathcal I[f_{.88}(y-1)^2]/S
 &\le(S+.24/a^2+2\E f_{.88})\E f_{.88}/S.
\end{align*}
Here $\E f_{.88}/S\le a^2\ell_0/.96\le U_0$ by
$(.88-p)_+\le(1-p)^2/.48$ and $2\E(p-1)^2\le\Lambda$.
Since $1.20z>h^2$, the necessary inequality at $\ell_0$ is
\begin{align*}
 \tfrac12\sqrt{P_0\ell_0}
 &\ge1.20(w-z\ell_0)-F(1)+h^2\ell_0\\
 &\quad-e\left[\alpha_1(\sqrt{\ell_0s_+/8}+\ell_0/4)
 +\alpha_2(s_+U_0+\ell_0/4+2s_+U_0^2)/.88\right].
\end{align*}
Bounding each square root between consecutive multiples of $10^{-24}$
gives right side minus left side greater than
$.126,.083,.071,.057,.031$ in order. Thus $a<h$ in all columns.
Substitution of the last $h$ for each dimension into $dh^2+Ph-1$
gives the claimed ceiling $.358$.

\section{The field and moment estimates at the last three crossings}
\label{auhigh}
\running{Field and moment estimates}
We give details of the reductions in Section~\ref{hk-section}.
One centering argument works for all 28 moving frames. For the
42 pairs in the higher dimensions we give a common calculation
of the displacement cutoffs. None of these calculations involves the sign
of the difference of the two contact masses.

\subsection{Cancellation in the moving frame}
\label{auhigh-cancel}
Use the notation of Lemma~\ref{hk-frame-transfer}, abbreviating
$\mathsf B$ to $B$. Set $X=\Pi Y$, $F_0=(p-1)/\eps$,
$G=(p-r)/\eps$, $W_0=pH_0$, $V_0=|W_0|^2$ and
$\mathcal J=-\mathcal D-q$. Thus $Z=a\nabla G/p^2$.
Here is the integration by parts underlying the first three lines
of that lemma. For every smooth scalar $\psi$,
\begin{align}
 \E\nabla\psi\cdot(\nabla F_0/p+pK^\top\nu/a)
 &=\E\nabla\psi\cdot
 (pK^\top W_0-\nabla V_0/2+V_0\nabla\log p)
 \nonumber\\
 &\qquad -2a\E\psi\,\nu\cdot K\nabla G .
 \label{auhigh-pair}
\end{align}
Indeed, pair $\mathcal J W_0=-2\eps K\nabla G$ with $\psi\nu$
and use $\mathcal J(\psi\nu)=-\nu\mathcal D\psi-2A\nabla\psi$.
This gives
$\E\nabla\psi\cdot((\nabla W_0)^\top\nu-AW_0)
=-2\eps\E\psi\,\nu\cdot K\nabla G$.
To obtain \eqref{auhigh-pair}, substitute $W_0=pKY-\nu/a$
and differentiate $V_0$.

Take $\psi=(1-p^{-2}-B\vartheta/2)/(2\eps)$ and $w=r^{-3}$.
Then
\[
 \nabla\psi=p^{-3}\nabla G+\tfrac B2(p^{-3}-w)X,\qquad
 p\nabla\psi+2\eps\psi\nabla G
 =(1-B\vartheta/2)\nabla G+\tfrac B2 hX.
\]
In twice \eqref{auhigh-pair} use $\E\nu\otimes\nabla G=0$,
which follows from $\mathcal J\nu=0$ by testing $pY$.
Replace $\Pi K^\top\nu$ by
$(\nabla H_0)^\top\nu-a\nabla F_0/p^2$.
The $hX\cdot\nabla F_0$ terms cancel. The remaining terms
on the right are evaluated by
\begin{align*}
 2\E p\nabla\psi\cdot K^\top W_0
 &=-\eps^{-1}\E\big[|\nabla H_0|^2
 -(q+|\nabla\log p|^2)|H_0|^2\big]
  +B\E ph H_0\cdot KX ,\\
 (\mathcal D+2\nabla\log p\cdot\nabla)\psi
 &=p^{-3}\mathcal D F_0-\eps p^{-4}|\nabla F_0|^2\\
 &\quad-\tfrac B2\operatorname{div}_\gamma(wX)
   -B\eps w X\cdot\nabla F_0/p.
\end{align*}
The first line pairs $\mathcal J W_0$ with $p^{-2} W_0$.
Upon multiplication of the second identity by $V_0$ and integration,
the gradient squares in $p$ cancel. Integrating the divergence against
$V_0$ cancels the last term and leaves $B\E wp^2 H_0\cdot(\nabla H_0)X$.
Now $q+\eps\mathcal D F_0/p=1-ab/p$.
Multiplication by $\eps$ and the substitution $X_*=aX$ give the
claimed cancellation, including the mixed term with $K^{-1}\nu$
whose integral vanishes separately.

\subsection{A common centering bound}
\label{auhigh-center}
Write $D=D_*$ in this subsection. Put
\[
 s=p-1,\quad t=r-1=BL/4,\quad
 \kappa=\frac{\E L^2}{\eps D},\quad
 v_0=\frac{\E s^2}{\eps D},\quad
 \xi=\frac{\E sL}{\eps D},\quad x=\xi/B .
\]
Here $x\ge0$ by pairing $-\mathcal D L=2L-2ab s$ with $s$,
since $\nabla s\cdot\nabla L\ge0$. Pairing with $L$ gives
\[
 \kappa=2(1-\eps v_0)+ab\,\xi,\qquad
 \xi^2\le v_0\kappa .
\]
Consequently $\kappa\le2/(1-b^2/8)$. For the lower endpoint, the
pointwise trace bound $d q\ge(u-b)^2$, together with
$\Lambda\ge2\E s^2$, gives
$(3+2D-2ab)\E s^2\le(1-ab)D.$
Every frame row has $ab=b^2/B>.049$, so $1.3444<\kappa$.
Use the upper endpoint $2.019$ at $k=14$ and $2.018$ otherwise.

The spare-coordinate test on the odd vector $pY$ gives
$2\E p X\cdot\nabla p\le B\eps\E p|X|^2$ by the equation for $pY$.
Pair the drift of $L$ with $p^2$ and use
$\eps|X|^2=1+D+L-p^2$ to get
$\frac{\E p^2\ell}{BD} \le 1+\eps(\xi-v_0)\le1+\eps\kappa/4.$
For $c_i=m_i(\phi)/(DB^2)$ we claim
\begin{equation}\label{auhigh-tilt}
 c_2\ge-\kappa/32,\qquad
 .55c_1+.45c_2\le (3.66/32)\kappa-.36875x .
\end{equation}
For the first inequality use $p^2/r^2-1\ge2(p-r)-t^2$,
since the difference is $((p-r)/r-t)^2$.
The second follows by integrating
$(p^2/r^2-1)(.55/p+.45)\le2s-2t+3.66t^2-2.95st .$
Here are full rational tests for this last scalar inequality.
After multiplication by $pr^2$, the difference is
$f=-.45p^3+(-2.95r^3+4.95r^2-.55)p^2 +r^2(3.66r^2-6.37r+1.16)p+.55r^2 .$
At $r=1$ this is $(p-1)^2(.55-.45p)\ge0$ since $p^2\le1.36$.
For $r\ge1.6$ the coefficient of $p$ is positive, so $f$ has one
positive root by Descartes' rule. For $.5\le r\le1.6$, $r\ne1$,
the same follows from the negative discriminant. Indeed,
$-\operatorname{disc}_p(f)/(r^2(r-1)^2)$ is a polynomial of
degree at most ten whose Bernstein coefficients on the intervals cut by
$.5,.95,1,1.6$ exceed $.0012$.

It suffices to check $f$ at an upper bound for $p$. For $r<1$, use
$p^2\le1.36+(r-1)/.35$ since $B\le1.4$. In particular $r>.5$.
For $r>1$, use $p^2\le H+(r-1)/c$ with
\[
 (H,c)=(1.20,.25),\quad(1.284,.264),\quad(1.326,.285)
\]
according as the stated row bound on $D$ is at most $.20$,
between $.20$ and $.284$, or larger. These choices use respectively
$B\ge1,1.056,1.14$. Substitute $r=1+c(p^2-H)$ in $f$.
For $(H,c)=(1.36,.35)$ use intervals cut by $0,1,1.1,1.2$.
For the other three choices use $1.09,1.2,1.3,\ldots,1.8,2$
and expand in powers of $p-2$ beyond $2$.
All the degree-nine Bernstein coefficients on the finite pieces
and the ordinary coefficients on the last ray exceed $.0001$.
For example, if $f(l+(h-l)z)=\sum a_i z^i$ on a piece, the
$j$th coefficient in degree $m$ is
$\sum_{i\le j}a_i\binom ji/\binom mi$.
This proves \eqref{auhigh-tilt}.

If $c_2\le0$, use $2c_1c_2-c_1^2\le c_2^2$.
When this expression is positive and $c_2>0$, both means are positive
and $(1-.55^2)(2c_1c_2-c_1^2)\le(.55c_1+.45c_2)^2$.
Thus the left side of \eqref{hk-signed-cost}, divided by
$D B^4\E L^2$, is at most
\begin{equation}\label{auhigh-charge}
 \frac2\kappa\left[
 .85\max\left\{\frac{\kappa^2}{32^2},
 \frac{((3.66/32)\kappa-.36875x)_+^2}{1-.55^2}\right\}
 +\frac{\beta}{B^2}\big((1+\eps\kappa/2)x-x^2\big)
 \right].
\end{equation}
The linear radial credit is included here once. The maximum over $x\ge0$
may be restricted to $x\le1+\eps\kappa/2$, as the first term is
nonincreasing and the second becomes negative beyond that point.
For fixed $x$, only the two endpoints in $\kappa$ are needed.
On either active quadratic piece the expression has the form
$A\kappa+B_0+C/\kappa$ with $A\ge0$. If $C<0$ this increases,
and otherwise it is convex. The same conclusion holds across the
positive-part cutoff by continuity of the derivative, taking each
alternative of the maximum separately.

For reproducibility, on each ratio interval $[l,h]$ use
$\eps\le(b_+/l)^2$ and $\beta/B^2\le\beta/l^2$ with the upper
pressure endpoint $b_+$ in \eqref{hk-pressures}. Maximize the
resulting quadratics on their intervals by testing endpoints and
any interior vertex. Multiply by the maximum on $[l,h]$ of
$\min\{D_0 B^4,\ (d_++B)b_+^2B^2-B^4\},$
where $D_0$ is the row bound and $d_+$ the greatest tangent dimension
in the row. The second entry decreases, so one may bisect at the
intersection, using the left endpoint for the second entry and the
right endpoint for the first after 70 halvings. Split the first
$k=14$ and first $k=15$ frames at $B=1.03$.
In the order of Sections~\ref{hk-fourteen}--\ref{hk-sixteen},
upper bounds for the centering cost in units of $10^{-6}\E L^2$ are
\[
 \begin{array}{c|l}
 14 &12674\\
 15 &17684,\ 34427,\ 47990\\
 16 &3213,\ 6675,\ 9499,\ 12599,\ 15689,\ 18955,\ 22529,\
       23911,\ 26764,\ 30186,\ 33735 .
 \end{array}
\]
All are below the charges used there. At $k=15$, $26\le n\le29$,
\eqref{auhigh-charge} itself is below $.06435$, as required for
the second branch of the minimum.

\subsection{Which terms can be varied after integration}
\label{auhigh-projection}
Use $\mathcal L=-\mathcal D$ on odd scalars. Regard $Y$ and $\nu$
as maps from $\R^n$ by taking inner products. Revert to the notation
of Section~\ref{hk-mechanism}, with
\[
 M_0=\E A,\quad Z_0=\E A^2,\quad P=I-N,\quad
 F=Y^*\nu=M_0+bN,\quad \Sigma=P+bF.
\]
The identities follow by pairing the drift equations with $Y,\nu$.
Suppose the $(n+1)$st odd eigenvalue exceeds $1+\delta$, $\delta>0$.
Since the coordinate plane has negative Gram matrix
$-A_\delta=-bF-\delta\Sigma$ for $\mathcal L-1-\delta$, its
orthogonal complement in that form is positive. Otherwise a nonpositive
plane of dimension $n+1$ would contradict the eigenvalue bound.
Eliminating the coordinates gives, for every odd $f$,
$\langle f,(\mathcal L-1-\delta)f\rangle \ge -|A_\delta^{-1/2}(b\nu^*+\delta Y^*)f|^2 .$
Apply this to $\nu-Y\Sigma^{-1}F$ and set
\[
 C=N-F\Sigma^{-1}F,\quad
 \mathcal R=Z_0-N+bNF^{-1}N,\quad
 \mathcal U=Z_0-M_0P^{-1}M_0 .
\]
Using $\nu^*\mathcal L\nu=Z_0$ and
$M_0=F\Sigma^{-1}P-bC$ gives
\[
 \mathcal R\succeq\delta C+C(bF^{-1}-b^2A_\delta^{-1})C,\qquad
 \mathcal U=\mathcal R+C-C(bF^{-1}+b^2P^{-1})C .
\]
Thus $0\preceq\mathcal U\preceq(1+1/\delta)\mathcal R$,
where positivity of $\mathcal U$ is the Gram inequality for
$\Pi,A$. No commutation is used.

To vary the spectral fraction with position, let $\lambda=1+\delta$,
let $\lambda_1\ge\beta_0$ on the odd space, and denote projection
on the first $n$ odd modes by $P_-$. Put $P_+=I-P_-$.
If $\Sigma\succeq s_0 I$, then
\begin{equation}\label{auhigh-loss}
 \frac{\|P_- f\|_2^2}{\|f\|_2^2}
 \le q_0=\frac{b^2\{\tr\mathcal R+
 (1-\beta_0)^2\|F\|/(4b)\}}{s_0\delta^2(\lambda-\beta_0)}
 \qquad (Y^* f=0,\ f\ne0).
\end{equation}
Indeed $Z_0-N\succeq(\lambda-\beta_0)\nu^*P_+\nu-(1-\beta_0)N$.
Complete the square in $bNF^{-1}N-(1-\beta_0)N$ and use
$(\mathcal L-I)Y=-b\nu$ to obtain $\|P_+Y\|^2\le s_0q_0$.
All squared singular values of $P_-Y\Sigma^{-1/2}$ into its
$n$-dimensional target are therefore at least $1-q_0$.
Taking its product with its adjoint proves \eqref{auhigh-loss}
by projection off the coordinate plane.

Put $x=L_-$, $G=c x^2$ and $m=\sqrt{.83}(1-G)$.
For any $j>1$, \eqref{hk-weighted-energy} gives
\begin{align*}
 \E m^2|\nabla H_0|^2
 &\ge .83\,\E \left[
 \left\{\lambda(1-G)^2
  -(\lambda-\beta_0)\left(j q_0+\frac j{j-1}G^2\right)
  +m\mathcal Dm/.83\right\}|H_0|^2\right],\\
 m\mathcal Dm/.83
 &=(1-G)\big[4G+4c\,ab\,x(p-1)-8c\eps W\big]\1_{\{L<0\}} .
\end{align*}
The projection estimate is applied to $H_0$. Use Young's inequality
on $P_-H_0-P_-(G H_0)$, since the weighted field itself need not be
orthogonal to the coordinates. The formula for the drift follows from
$\mathcal D L=-2L+2ab(p-1)$ and $|\nabla L|^2=4\eps W$.
For the three $k=15$ rows take $c=.10,.30,.33$ in order.
For $k=16$, $22\le n\le27$, take $c=.19,.30,.30,.30,.30,.35$.
Use $j=3$ except for $(16,22)$ where $j=7/3$.
On the other frames use the constant split with the stated
coordinate-orthogonal gap. The remaining local Young parameters
are chosen after this estimate.

There is another cancellation in the $k=15$, $26\le n\le29$ frame.
If $J$ is a constant skew matrix, each of
$X_*\cdot J\nu,\quad pX_*\cdot J\nu,\quad p^2 Z\cdot J\nu$
has conditional expectation zero given $L$. Indeed, the weighted
divergence of $\psi(L)J\nu$ gives
$\E[(2\eps\psi'-\psi)X_*\cdot J\nu]=0$.
Every continuous function on the range interval is $2\eps\psi'-\psi$
for some $C^1$ function $\psi$. This proves the first cancellation
as an identity of measures. The second follows by testing
$\Pi JY$ against $\psi(L)$, since
$\operatorname{div}_\gamma(\Pi JY)=-bX_*\cdot J\nu/a$ and
$X_*\cdot \Pi JY=pX_*\cdot J\nu/a$.
For the third use $\operatorname{div}_\gamma(AJ\nu)=0$ by Codazzi
and skew symmetry, and $AX_*=\nabla p=a(p^2Z+BX_*/2)$
with $B=\mathsf B$. Thus one may subtract a fixed linear
combination with coefficients depending measurably on $L$ alone,
provided the products are integrable. This also treats atoms of $L$.

\subsection{Eliminating the common normal error}
\label{auhigh-common}
Here $D=D_*$, $y=a/b$, $\ell_{\rm n}=\Lambda/b^2$ and
$l=\ell_{\rm n}/D$. We give the matrix argument and scalar data
for the cubic cutoffs in Sections~\ref{hk-fourteen} and~\ref{hk-fifteen}.
The input estimates are those in the indicated rows of the
\archivefile{release/checks/high/sources.csv}{source table}.
Assume
\[
 \operatorname{sym}(M_0 P^{-1})\succeq gbI,\quad
 Z_0\preceq cM_0,\quad
 (1-ab)^2 s^2\ge\eta,\quad
 |(I+bNM_0^{-1})z|\ge s|z|
\]
for all $z$, with $bc<1$. In particular, the last hypothesis
uses $M_0$ in the first coordinates, as in
\archivefile{src/R193a.md}{R193a}.
In an orthonormal eigenbasis of
$C_0=M_0^{-1/2}Z_0M_0^{-1/2}$, give each eigenvalue $bv$
mass $b(M_0)_{ii}$ at $v$, and let $I$ denote integration against
this measure. Then $g\le v\le c/b$ by $\mathcal U\succeq0$ and
similarity of $M_0P^{-1}$ to $M_0^{1/2}P^{-1}M_0^{1/2}$.
We have
\begin{align*}
 I((v-y)^2)&\le T,\qquad
 I\left(\frac{(v-y)^2}{1-b^2v}\right)
 \ge\ell_{\rm n}+\eta\tr\mathcal R/b^2,\\
 D-\Lambda&\le I((v-y)^2/v)+(y/g)^2\tr\mathcal U .
\end{align*}
For the first inequality use
$\E A^3\succeq Z_0M_0^{-1}Z_0$ by the Gram inequality.
For the second, writing
$\mathcal K=M_0^{1/2}C_0(I-bC_0)^{-1}M_0^{1/2}$, polynomial
division gives
$(1-ab)^2\tr(\mathcal K-N) = b^2 I((v-y)^2/(1-b^2v))-\Lambda .$
At $Z_0-\mathcal R=N-bNF^{-1}N$ the value of $\mathcal K$ is $N$.
The supporting affine bound for the inverse gives
$\mathcal K-N\succeq(I+bNM_0^{-1})\mathcal R(I+bM_0^{-1}N).$
Finally, the difference $D-\Lambda-I((v-y)^2/v)$ is
$a^2\tr(P-M_0Z_0^{-1}M_0)$. The same inverse bound at
$M_0P^{-1}M_0$ and $\|PM_0^{-1}\|\le1/(gb)$ give the claim.

Write $b_-\le b\le p_+$,
$q=(1-p_+^2g)(1-p_+c)$, $h=b_-cg$, $m=1+1/\delta$.
Suppose $y\le Y$, $T/D\le t(l)=t_0+jl$ and
$\ell_{\rm n}\le e_0 T$. By the scalar inequality
\[
 \frac{bcg}{v}\le 1-\frac{(1-b^2g)(1-bc)}{1-b^2v},
 \qquad g\le v\le c/b,
\]
whose cleared numerator has sign $(v-g)(c/b-v)$,
the three moment bounds and $\mathcal U\preceq m\mathcal R$ imply
\[
 \frac{\tr\mathcal U}{D}\le\frac{m\tr\mathcal R}{D}
 \le u(l)=\frac{m p_+^2[t(l)-ql-h(1-p_+^2 l)]}
 {q\eta-hm p_+^2(Y/g)^2},
 \qquad 0\le l\le e=\frac{t_0}{1/e_0-j}.
\]
The proof uses the same residual in both inverse estimates.

Here are the successive inputs. We take $(b_-,p_+)=(.26824,.2714)$
at $k=14$ and $(.2591,.262)$ at $k=15$.
Each $K$ is the new strict upper bound on $D$ obtained starting from
$D\le D_0$. The last column is a lower bound, in millionths, for
the least of the three quadratic coefficients.
\begin{center}\scriptsize
\begin{tabular}{@{}ccrrrrrrrrrrr@{}}
\toprule
$k$&$d$&$D_0$&$Y$&$c$&$g$&$\eta$&$t_0$&$j$&$\delta$&$e_0$&$K$&min.\\
\midrule
14&33--47&.423&.760&1.10&.489&.950&.560&.191&.500&.93&.190&10536\\
14&27--32&.423&.840&.99&.488&.940&.548&.193&.588&.93&.240&604\\
14&27--32&.240&.782&.66&.491&.950&.548&.193&.588&.93&.205&209\\
14&26&.423&.854&.98&.4875&.938&.543&.216&.588&.93&.260&696\\
14&26&.260&.802&.685&.490&.948&.543&.216&.588&.93&.227&353\\
14&26&.227&.792&.62&.491&.950&.543&.216&.588&.93&.221&261\\
14&25&.424&.870&.90&.487&.937&.548&.196&.588&.90&.300&1592\\
14&25&.300&.831&.71&.4895&.943&.548&.196&.588&.90&.268&1214\\
14&25&.268&.820&.66&.490&.945&.540&.170&.588&.90&.246&850\\
14&25&.246&.814&.64&.4905&.946&.540&.170&.588&.90&.241&504\\
14&25&.241&.812&.63&.491&.946&.540&.170&.588&.90&.239&636\\
\midrule
15&29--32&.3365&.808&.721&.490&.948&.562&.219&.588&.857&.229&636\\
15&29--32&.229&.778&.605&.492&.956&.562&.219&.588&.857&.2175&124\\
15&33&.336&.762&.721&.490&.956&.604&.303&.582&.857&.254&1566\\
15&33&.254&.738&.644&.4915&.961&.604&.297&.582&.830&.238&94\\
15&34&.335&.751&.745&.490&.948&.604&.307&.576&.857&.240&1356\\
15&34&.240&.723&.650&.491&.948&.604&.301&.576&.840&.232&2578\\
15&35--47&.336&.740&.745&.490&.948&.604&.306&.500&.857&.230&2546\\
15&35--47&.230&.710&.745&.491&.948&.604&.300&.500&.857&.222&1659\\
\bottomrule
\end{tabular}
\end{center}
For $k=15$, $29\le d\le32$, the first $Y$ uses
$da^2<\min(1.284,1.590-.40y)$ from
\archivefile{src/T218.md}{T218}, giving
$a<.20931$, $.20618$, $.20319$ and $.20032$, respectively.
The bound on $D$ alone would not give this $Y$.

To verify the last column, let $S=p_+^2 l+u(l)$.
The denominator of $u$ is positive and $u>0$ by the endpoint values.
By Lemma~\ref{hk-cubic},
$D(g/y-S)^2\le H(l)= (1/y-b^2(1+dg))\big[t(l)-g+gp_+^2l+(2y-g)u(l)\big].$
Indeed $g/y>S$. With $B_0=ab$ we have
$S<(g/y)(2-B_0)/(2+2D-B_0)$, verified at $l=0,e$
using the largest $y$ from $D_0,d_{\min},b_-$.
As $b^2(dy^2+y)=1+D$, this proves that the left side increases
with $D$. The derivative of $H$ in $y$ is
$-[t(l)-g+gp_+^2 l+(2a^2(1+dg)-g)u(l)]/y^2<0$
since $da^2\ge1-ab$ and $t_0>g$.
Hence if $D\ge K$, lower $D$ to $K$.
Then lower $d,b$ to $d_{\min},b_-$, increasing $y$ and the second
factor of $H$. The first factor increases as well. Its derivatives
in $db^2$ and $b^2$ as separate variables are
$1/\sqrt{b^4+4db^2(1+K)}-g$ and
$(1+b^2/\sqrt{b^4+4db^2(1+K)})/(2+2K)-1$, both negative.
The factors are positive throughout, by $y>g$ and
$g(1+D)+ab<1$. Thus test at the endpoint root $y\in[0,1]$.
Bisect 88 times, using its upper bound in $f=g/y-S$ and
the second factor of $H$, its lower bound in the first factor.
The three numbers are $Kf(i)^2-H(i)$ for $i=0,e$ and
$Kf(0)f(e)-(H(0)+H(e))/2$.

At $(k,d)=(14,25)$ retain the last row with $l\le.53$ from
$\ell_{\rm n}<.835T$. Set $K(l)=.239-.066l$.
At the endpoint root use
\[
 y\le y_U=.81018-.02209l,\qquad
 z_L=1.23430+.03366l\le1/y\le z_U=1.23431+.03442l .
\]
Use the tangents of the concave root and its convex reciprocal at
zero and the reciprocal chord at $.53$. Then
$K(l)(g z_L-S)^2- [z_U-b_-^2(1+25g)] [t(l)-g+gp_+^2 l+(2y_U-g)u(l)]$
has degree-three Bernstein coefficients exceeding $.00063,.00134,
.00146,.00080$ on this interval. Thus $D<K(l)$.
Finally $.25785-b_-y_U-(.11901+.17420l)K(l)>.00055$,
by its negative derivative and evaluation at $.53$.
This yields the strict displacement bound used against G265.

\subsection{A radial estimate for the intermediate dimensions}
\label{auhigh-shell}
We spell out the common estimate in
\archivefile{src/T223.md}{T223} and \archivefile{src/T225.md}{T225}.
In this subsection write $B=ab$, $R=\tr\mathcal R$, $D=D_*$,
$s=p-1$, $v=\E s^2$, $S=a^2(D-v)$, $h=\E Ls$, $t=h-Bv$,
$w=\E qL$ and $x=w-B\Lambda$. Then
\begin{equation}\label{auhigh-parity}
 \frac{x^2}R+\frac{(x-2t)^2}{\Lambda-2v}
 \le4S+2Bt,\qquad t^2\le v(2S-Bt).
\end{equation}
A zero denominator forces its numerator to vanish and the quotient
is omitted. Indeed $\mathcal L L=2(L-Bs)$, so
$\E L^2=2S+Bh$ and Cauchy's inequality on $s,L-Bs$ gives
the second inequality. The zero matrix integral in
Appendix~\ref{auhigh-cancel} gives
$\E AX\nu^\top=(b/2)\E X\nu^\top$.
Pairing $\mathcal L L$ with $\nu\nu^\top$ now gives
$\E L\nu\nu^\top=-B(N-aF)$.

On $s,L$, the even stability form has diagonal
$\Lambda-2v,\ \E(1-q)L^2-2Bh$ and off-diagonal $w-2h$.
On the odd vector fields $\nu,L\nu$ sum the coordinate forms
$\mathcal L-1$ corrected by the position term
$b|\smash{F^{-1/2}}\nu^*f|^2$, using Appendix~\ref{auhigh-projection}
with zero shift. The diagonal is
$R,\ 4S+\E(q-1)L^2+B^2\Gamma$ and the off-diagonal is $w-B\Gamma$,
since $b\tr[(N-aF)F^{-1}(N-aF)]=\Gamma$.
Add the two Schur inequalities. The terms in $\E qL^2$ cancel.
Substitution of $w=x+B\Lambda$ and $h=t+Bv$ gives
\eqref{auhigh-parity}.

With $\Xi=\E[u\tr A(A-a\Pi)^2]$, Codazzi gives
$\operatorname{div}_\gamma A^2=\nabla q/2$. Integration against
$X$ yields $\E u\tr A^3=\E q+\E[q(|Y|^2-d-bu)]/2$,
hence $x=2a^2(\Xi+\Lambda-v)$.
Put $W_1=x/(2ab)$ and $r=R/b^2$.
Dropping the second square in \eqref{auhigh-parity} gives
$W_1^2\le r(D-v+bt/(2a)) \le r(D-v+b\sqrt{2Dv}/2)\le rD(1+b^2/8).$
Here $t\ge0$ by the drift of $L$ and convexity.

For $17\le d\le22$, the angular estimate of
\archivefile{src/G266.md}{G266, \S2} before bounding $W_1$
and the inverse estimate of
\archivefile{src/V233.md}{V233} as used in
\archivefile{src/G272.md}{G272, \S1} read
\[
 KT\le .25D+.163\ell_{\rm n}+2W_1,\qquad
 T\ge h_0D+q_0\ell_{\rm n}+\delta_0r,
\]
where $K=3-163/300$, $g=.4855$, $b_+=.2714$, $b_-=.26824$ and
\[
 h_0=.657 b_-g,\quad q_0=1-b_+^2g-.657b_+,\quad
 \delta_0=q_0-2b_+^2(Y-g)-.657 b_+^3Y^2/(.588g).
\]
Use $Y=1,.918,.903,.880$ at $d=17$--$19$, $20$, $21$, $22$,
respectively. Then $\delta_0>0$. Young's inequality cancels
$K\delta_0r$ and gives
\[
 \frac{\ell_{\rm n}}D\le
 \frac{.25+(1+b_+^2/8)/(K\delta_0)-Kh_0}{Kq_0-.163}
 <.373,\ .363,\ .361,\ .359
\]
in the same order. In particular the $d=20$ comparison uses
the sharper $.363$ from $a<.2461$, since $.2461/.26824<.918$.

\section{Bounds for the regression matrix}\label{aushape}
\running{Bounds for the regression matrix}

The field tests require a single matrix on the whole hypersurface.
For the first table, Appendix~\ref{fr-coupled} estimates two residuals
together. Appendix~\ref{fr-extra} proves the input bounds, including
the angular and lower endpoint estimates.
We give a common derivation of its norm, inverse and transverse
bounds from the moment estimates. In particular we can use the same
resolvent in dimensions $17$ through $27$ at $k=16$. The gain needed
in dimensions $19$ through $22$ comes from keeping the pressure term
in a fourth moment.

\subsection{Inputs and conventions}
Write
\[
 N=\E\nu\nu^\top,\quad F=\E\nu Y^\top,\quad M=F/a,\quad
 t=ab,\quad \Sigma=I-N+tM,\qquad G=K\Sigma=M+\Delta .
\]
Thus $G=\E[(\nu/p)Y^\top]/a$. The pressure endpoints are
$l\le b\le P$ from \texttt{R216} up to $k=14$, then
$(.2591,.262)$ and $(.25083,.25342)$ respectively.
Use the following bounds, with $\Gamma=b\tr[(N-aF)F^{-1}(N-aF)]$:
\begin{gather*}
 a_0\le a\le A_+,\quad N\preceq\min(v,a^2X^2)I,\quad
 N\preceq w F,\quad m(I+2N)\preceq M\preceq M_+ I,\quad
 sI\preceq\Sigma,\\
 \E(p-1)^2\le\Lambda/2\le q_0,\quad
 \Gamma\le g,\qquad
 V=\max\{\E(1/p-1)^2,\E|\nabla(1/p)|^2\}.
\end{gather*}
Appendices~\ref{fr-coupled} and~\ref{fr-joint} bound $\Lambda$
directly, with $\Lambda\le 2q_0$ on every interval tested. Stability gives the
first inequality. In particular $3-\E q\le2+PA_++2q_0$ in
\eqref{r27}.
Rows $9$ to $14$ denote the corresponding $k$ in the moving
field ranges. A plus sign singles out $d=k+3$ with $D_*\le.125$.
Rows $15_1,15_2,15_3$ denote $n=16$--$20$, $21$--$25$,
$26$--$29$. The last eleven rows give $n$ for $k=16$.
\begin{center}\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}crrrrrrrrrr@{}}
\toprule
&$a_0$&$A_+$&$v$&$w$&$m$&$M_+$&$X$&$s$&$q_0$&$g$\\\midrule
9&.2864&.3329&.36&.73&.481&1.785&1.904&.805&.00535&.023\\
10&.2755&.3159&.325&.67&.483&1.778&1.885&.829&.004&.0175\\
11&.2656&.30124&.292&.624&.486&1.79&1.88&.848&.002995&.0137\\
12&.2569&.28846&.265&.584&.487&1.79&1.86&.866&.00246&.0108\\
$11^+$&.2678&.2729&.264&.59&.525&1.83&1.919&.87&.002515&.01244\\
$12^+$&.2592&.2644&.252&.59&.525&1.83&1.937&.87&.00213&.01123\\
13&.255&.27717&.24&.547&.488&1.813&1.922&.882&.00205&.00845\\
14&.248&.26711&.230&.54&.483&1.83&1.934&.88&.00165&.00761\\
$15_1$&.2226&.2581&.26&.62&.481&2.134&2.291&.845&.00475&.014\\
$15_2$&.2056&.2386&.285&.64&.523&2.267&2.425&.830&.0085&.0176\\
$15_3$&.1948&.22306&.305&.682&.559&2.445&2.61&.810&.011045&.02209\\
17&.2419&.25&.208&.526&.484&1.82&1.82&.898&.00097&.003067\\
18&.23452&.24536&.175&.73&.493&1.911&1.785&.885&.001957&--\\
19&.22803&.24332&.198&.73&.495&1.952&1.952&.87&.003014&--\\
20&.22282&.24021&.217&.73&.503&2.067&2.091&.857&.003663&--\\
21&.21725&.23741&.233&.73&.511&2.086&2.222&.847&.003574&--\\
22&.21226&.2347&.247&.73&.517&2.054&2.165&.837&.004219&--\\
23&.21367&.2324&.26&.73&.520&2.10&2.225&.829&.00425&--\\
24&.20984&.2264&.271&.73&.535&2.161&2.300&.822&.004745&--\\
25&.2062&.2237&.281&.73&.542&2.220&2.368&.815&.005215&--\\
26&.20276&.2202&.264&.73&.550&2.234&2.375&.826&.00515&--\\
27&.19948&.2174&.273&.626&.557&2.289&2.44&.836&.00536&--\\
\bottomrule
\end{tabular}
\end{center}
In the row $k=16$, $n=21$ keep the lower bound $a>.21736$ of
\texttt{R280} until the upper bound $M_+=2.086$ has been obtained.
Indeed $20(.21736)^2+.25342(.21736)<1\le20a^2+ab$.
The weaker entry $.21725$ suffices for the subsequent matrix estimates.

Dashes use upper bounds for $V$ directly. In order these are
\[.0069,.0105,.0128,.01075,.0124,.014,.01504,.01656,.0163,.01550.\]
For the first two only the first moment in the maximum is needed.
These data come from \texttt{R333}, \texttt{T236}, \texttt{T238},
\texttt{T235}, \texttt{V241}, \texttt{V217--218},
\texttt{V221}, \texttt{V224}, and, in the last eleven rows,
\texttt{S98zzza}, \texttt{S98zzzc--g},
\texttt{R284--289} with the large-column bounds of
\texttt{V198}, \texttt{V200}, \texttt{V202}, \texttt{V206}
and \texttt{V208}. We use the improved normal bounds at
$n=18,19,20$ from \archivefile{src/R279-WEIGHTED-NORMAL-WIDTH-ODE.md}{\texttt{R279}}.
In those rows take $X\ge\sqrt v/a_0$ and
$s\le1-(1-l/w)v$. At $n=19$ the upper pencil below gives $M_+$
directly. For $n=17$ use $X\ge\sqrt{1.017}+\sqrt{.656}$
and $m\le1/(2+.0635+.00194)$ from \texttt{S98zzza}.
For $15_3$ the upper pencil also gives $M_+$ by maximizing
$x(\sqrt{1-(1-P^2/4)a^2x^2}+Pax/2)$
at $x=X$, $a=a_0$ (first increase $x$ to
$\min(X,\sqrt v/a)$, then decrease $a$). The values $a_0,A_+$ are rounded outwards.

Here are the conclusions. Columns $H,p_0$ indicate $u>H$ and
$p>p_0$, with $p_0$ taken directly from the indicated source
where $H$ is omitted. The column $c$ is used in
\eqref{aushape-cov}. The remaining columns give
\[
 \|K\|\le K_+,\quad \|K-k_0I\|\le r,\quad
 \operatorname{sym}K\succeq I/i,\quad
 2\langle\Pi K^\top\nu,\Pi K^{-1}\nu\rangle\le C .
\]
In particular $\|K^{-1}-iI/2\|\le i/2$ by applying the third
bound to $K^{-1}e$ and completing the square.
\begin{center}\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
&$H$&$p_0$&$c$&$K_+$&$k_0$&$r$&$i$&$C$\\\midrule
9&1.22&.347&.152&2.381&1.375&1.050&2.43&.2178\\
10&1.27&.347&.1283&2.288&1.35&.990&2.35&.1568\\
11&1.32&.35&.117&2.25&1.3&1.044&2.34&.185\\
12&1.37&.35&.104&2.25&1.3&1.044&2.34&.185\\
$11^+$&1.351&.35&.107&2.25&1.3&1.044&2.34&.185\\
$12^+$&1.351&.35&.098&2.25&1.3&1.044&2.34&.185\\
13&1.42&.362&.093&2.21&1.29&.975&2.25&.11\\
14&1.44&.357&.083&2.21&1.29&.98&2.25&.10\\
$15_1$&1.34&.298&.147&2.78&1.533&1.375&2.46&.34\\
$15_2$&1.315&.270&.201&3.06&1.685&1.64&2.44&.60\\
$15_3$&--&.249&.235&3.4&1.94&1.76&2.47&.34\\
17&--&.324&.067&2.18&1.15&1.03&2.20&2\\
18&1.53&.358&.098&2.49&1.277&1.21&2.26&2\\
19&1.475&.336&.118&2.56&1.285&1.274&2.33&2\\
20&1.435&.319&.123&2.74&1.353&1.401&2.33&2\\
21&1.4&.304&.120&2.70&1.365&1.39&2.28&2\\
22&1.375&.291&.132&2.68&1.38&1.41&2.33&1.14\\
23&--&.288&.14&2.78&1.454&1.37&2.344&1.10\\
24&--&.279&.148&2.91&1.5075&1.45&2.33&.38\\
25&--&.270&.157&3.04&1.554&1.54&2.40&.43\\
26&--&.271&.155&2.94&1.623&1.468&2.33&.40\\
27&--&.264&.158&3&1.673&1.505&2.33&.363\\
\bottomrule
\end{tabular}
\end{center}
In rows $15_2,26,27$ the smaller bounds
$1.62,1.455,1.490$ hold for $|\Pi K^\top\nu|$.

\subsection{Width and the reciprocal moment}
For a unit coordinate $y$, write $\nu_y$ for the matching normal
component. Test $\mathcal D y=b\nu_y-y$ against $yf(y^2)$ with
$f(t)=\sum_{j\ge0}t^j/(2j+1)!!$. The derivative is $1+y^2 f(y^2)$.
Hence
$1=\E[\nu_y^2(1+y^2f(y^2))-b\nu_y y f(y^2)].$
If $|y|\le H$, replace $y^2$ by $H^2$ in the positive term
and $f(y^2)$ by $f(H^2)$ throughout. Completing in $\nu_y$ bounds
the excess by $P^2y^2(f(H^2)-f(y^2))/(4H^2)$.
Since $f(y^2)\ge1+y^2/3$ we get
$1\le v[1+(H^2-l/w)f(H^2)]+3P^2(f(H^2)-1)^2/(16H^2).$
In every row with $H$ displayed the right side is less than one,
using the sum through $j=10$ plus twice term $11$. Thus the body
contains the ball of radius $H$ in its interior, proving the claim.

Put $z=1/p-1$, $V_1=\E z^2$, $G_1=\E|\nabla z|^2$,
$\mu=\E z=\E[(p-1)^2/p]\le\sqrt{q_0 V_1}$.
Centered even stability gives $G_1\ge(1-q_0)V_1$.
For odd $f$ subtract the coordinate function
$Y^\top F^{-1}\E(f\nu)$, then apply ordinary centered stability
to the corrected function times each $\nu_j$ and sum.
The coordinate drift gives
$\E(|\nabla f|^2-f^2)\ge -b\E(f\nu)^\top F^{-1}\E(f\nu).$
At $f=\nu_j/p$ sum over $j$. Testing the drift
$\mathcal Dp=(1-q)p-t$ against $p^{-3}$ gives
\[
 2G_1+t\E p^{-3}\le
 b\tr[(N+C_0)F^{-1}(N+C_0)],\qquad C_0=\E z\nu\nu^\top .
\]
Here $b\tr C_0F^{-1}C_0\le bw V_1$ by Cauchy and $N\preceq wF$.
Subtract $aF$ before using the triangle inequality.
Since $\E p^{-3}\ge1+3\mu+2V_1$, this yields
$2G_1\le(\sqrt\Gamma+\sqrt{bw V_1})^2$ and
$V\le g/(\sqrt{2(1-q_0)}-\sqrt{Pw})^2 .$

For $k=9,10$ use the sharper comparison in
\archivefile{src/R335.md}{\texttt{R335}}.
Put $U=b\nu^\top(N-aF)F^{-1}\nu$. Then $\E U=\Gamma$ and
$\E U^2\le bw\Gamma$ by ordinary Cauchy and $N\preceq wF$.
The spectrum of $F^{-1/2}NF^{-1/2}$ lies in $[.47l,w]$.
Indeed, for $H=2+PA_++2q_0$, its lower endpoint is at least
$2l/[H+P^2+\sqrt{(H+P^2)^2-12l^2}]$ by the normal pencil
in Appendix~\ref{fr-coupled}.
Subtract the midpoint and bound
$|F^{1/2}\nu||F^{-1/2}\nu|\le(R+1)/(2\sqrt R)$,
where $R=A_+ M_+/(.45l)$ bounds the condition number since
$F\succeq(l/H)I$ by \eqref{r27}. This last inequality follows by averaging
$x+AB/x\le A+B$ on the spectral interval $[A,B]$.
Thus $U\le b(w-a+\delta)$ with
$\delta=(w-.47l)((R+1)/(2\sqrt R)-1)/2$.
Use $z=1-p+(p-1)^2/p$ in $2\E zU$, centering $U$ in the
first term. The preceding comparison becomes
\[
 2(1-q_0)V_1\le 2G_1\le g+2\sqrt{(Pw-g)gq_0}
 +P(2w+2\delta-3a_0)\sqrt{q_0 V_1}+(Pw-2la_0)V_1.
\]
Here $g<Pw/2$ and both variable coefficients are positive.
After dividing by $V_1>0$ the upper bound decreases.
Substitution at $V_* = .01870,.01362$, respectively, gives
$V_1<V_*$. The undivided upper bound now gives $G_1<(1-q_0)V_*$.
If $V_1=0$ both moments vanish.

\subsection{Covariance of the reciprocal normal}
For a normal component $u_e=\nu\cdot e$, set $f=u_e/p$.
The drift of $u_e$ gives
$3\E p^2f^2|\nabla f|^2=\E p^2(1-t/p)f^4$
by testing against $f^3$ in the $p^2$ measure.
Ordinary stability at $pf^2-p\E(pf^2)$ gives
$\mathcal Q(pf^2)\ge-4N_{ee}^2/(2\E p^2+t)$
by completing in $\E(pf^2)$. Expanding this form yields
$\E (2+t/p)u_e^4/p^2\le 12 N_{ee}^2/(2+t).$
For unit $e,f$ and $x=\sqrt{N_{ee}}/a$ it follows that
\begin{equation}\label{aushape-cov}
 |e^*\Delta f|^2+q_0|e^*G f|^2\le c^2 x^2 .
\end{equation}
Indeed center $u_e y/p$ against $1-p$ and use Cauchy, with
$y=Y\cdot f$. It suffices that
$c^2\ge q_0\sqrt{3\E(y^4/p^2)}$. Alternatively Cauchy gives
\[
 \E(u_e^2 y^2/p^2)\le
 \left(\frac{12 N_{ee}^2}{2+t}\E\frac{y^4}{p(2p+t)}\right)^{1/2}
 \le\frac{N_{ee}}{2+t}\sqrt{12\E[y^4(1+z_+)^2]} .
\]
Thus it also suffices to have
$c^2\ge\frac{q_0}{2+t}\sqrt{12\E[y^4(1+z_+)^2]}$.
For complex vectors the same moment estimates follow by summing
over real and imaginary parts.

Here are formulas to verify the column $c$.
Set $B_0=1$, $B_j=(2j-1)B_{j-1}/(1-P^2/(4(2j-1)))$.
Testing the coordinate drift against $y^{2j-1}$ gives
$\E y^{2j}\le B_j$ by completing in $\nu_y$. With the test
$yz^2$, $D=\E y^2z^2$ satisfies
$(1-P^2/4)D\le V+2\sqrt{DV}$. Each $p_0\le.362<1/2$,
so $-1<z\le p_0^{-1}-1$ implies $|z|\le p_0^{-1}-1$. Thus
\[
 \E y^4z^2\le D^{6/7}[B_8(p_0^{-1}-1)^2]^{1/7},\qquad
 \E y^4z_+\le \sqrt{B_4V}.
\]
At $n=18,19$ for $k=16$ replace the first bound by
$\sqrt{B_4V_1}(p_0^{-1}-1)$.
Use the second sufficient bound for $k=9,10$ and for
$k=16$, $19\le n\le22$. Except at $n=19$ in this last group,
use the following sharpening in these rows. Insert $z_+$ into
the first two coordinate tests and add them with coefficients
$h=3/(1-P^2/4)$ and $1$ respectively. Cauchy gives
$(1-P^2/12)\E y^4 z_+ \le h(\sqrt{q_0}/2+\sqrt{q_0 V})+ \sqrt{V(B_3+2hB_2+h^2 B_1)} .$
Here $\E z_+\le\E(1-p)_++\mu$.

Finally, $\rho=\E(u_e^2/p)/N_{ee}$ satisfies
$(\rho-1)^2\le q_0(3-\rho^2)$ by centering against $1-p$.
Writing $\zeta=(\sqrt{2q_0+3q_0^2}-q_0)/(1+q_0)$,
regression and the expansion $p^{-2}=1+2z+z^2$ give
$s\|K^\top e\|^2\le \E(u_e^2/p^2)/a^2 \le(1+2\zeta)X^2+V/a_0^2 .$
This proves the norm column (or, if $\|K\|\ge K_+$, use
$\|K\|\le X/\sqrt{s}+\sqrt{(cX/s)^2-q_0K_+^2}$ by
\eqref{aushape-cov} with second vector parallel to
$\Sigma^{-1}K^\top e$ for a maximizing $e$).

\subsection{The shifted bound and the inverse}
We first treat all but rows $9,10,15_3$. Set $t_-=la_0$,
$t_+=PA_+$, using in the last five rows the bounds
\[
 (.0535,.0589),\ (.0526,.0574),\ (.05172,.05670),\
 (.05085,.05581),\ (.05003,.05510)
\]
of \texttt{V200}, \texttt{V202}, \texttt{V206}, \texttt{V208}.
The block covariance gives $FN^{-1}F\preceq\Sigma$.
Completing the square in $N^{-1/2}FN^{-1/2}$ and using monotonicity
of the positive square root gives
$F\preceq bN/2+\sqrt{N(I-N+b^2N/4)} .$
Thus $T=\Sigma^{-1/2}M\Sigma^{-1/2}$ has spectrum in $[h_-,h_+]$,
where
\[
 h_-=\frac m{1+t_+m},\qquad
 h_+=\frac X{\min(1,\sqrt{1-v+l^2v/4}+l\sqrt v/2)} .
\]
Indeed the generalized quotient is increasing in $M_{ee}$,
so evaluate on the two commuting envelopes of $M$. The denominator
in the upper one is concave in the eigenvalue of $N$.

Put $S=k_0^2-h_-h_+$, $z_0=2k_0-h_+-h_--St_+$,
$U=S+(-z_0)_+M_+$ and $D=Sa_0^2+(z_0)_+a_0/w$.
All these rows have $S,D>0$.
From $(T-h_-I)(T-h_+I)\preceq0$ one obtains
$\|e^\top(M-k_0\Sigma)\Sigma^{-1/2}\|^2 \le S(1-N_{ee})-z_0 M_{ee}\le U-Dx^2 .$
This uses the \emph{upper} bound on $M$ if $z_0<0$, in particular
in both plus rows. Bound the shifted norm by
$\sqrt{(U-Dx^2)/s}+cx/s \le\sqrt{(U/s)(1+c^2/(sD))}.$
For $n=21,23,24,25$ at $k=16$ use the left side at $X$
instead, since $c^2(U-DX^2)>sD^2X^2$.
For the projected bound write $u=|e^\top Kf|$ for orthogonal
unit vectors. By \eqref{aushape-cov} applied in direction
$\Sigma^{-1}f$, replace $cx/s$ by
$\sqrt{c^2x^2/s^2-q_0 u^2}$. The same maximization with
$x^2-s^2q_0u^2/c^2$ in place of $x^2$ divides the displayed
squared upper bound by $1+q_0(1+sD/c^2)$.

For the inverse, put $M_0=m(I+2N)$, $D_0=I-N+tM_0$,
$Q=M-M_0$. The exact resolvent identity is
\begin{align*}
 K&=(M_0+\Delta)D_0^{-1}+(I-N-t\Delta)P_0,\\
 P_0&=D_0^{-1} Q^{1/2}(I+t Q^{1/2}D_0^{-1} Q^{1/2})^{-1}
 Q^{1/2}D_0^{-1}.
\end{align*}
Write $d_0=1+t_-m$, $d_-=d_0-(1-2t_-m)v$,
$z=N_{ee}$ and $V_e=(N^2)_{ee}-z^2$.
Since $0\preceq P_0\preceq(M_+-m)I/d_-^2$,
the second term costs at most $j(\sqrt{V_e}+t_+cx)^2$
in the real part, where $j=(M_+-m)/(4(1-v)d_-^2)$.
Indeed use $\|P_0 e\|^2\le\|P_0\|(P_0)_{ee}$ and complete in
$\sqrt{(P_0)_{ee}}$. In the first term retain the constant,
linear and quadratic terms of $M_0D_0^{-1}$ at $t_+$, with coefficients
\[
 h_-,\qquad g_1=\frac{3m}{(1+t_+m)^2},\qquad
 g_2=g_1\frac{1-2t_+m}{1+t_+m}.
\]
Bound $\|D_0^{-1}e\|\le d_0^{-1}+c_Nz$ by the chord of the inverse
square followed by the tangent to the square root, where
$c_N=d_0(d_-^{-2}-d_0^{-2})/(2v)$.
Since $g_2>j$ and $g_1>cc_N X$, completing in $\sqrt{V_e}$
and using $z\ge a_0^2x^2$ gives
\[
 K_{ee}\ge h_-+g_1a_0^2x^2+g_2a_0^4x^4
 -cx(d_0^{-1}+c_Na_0^2x^2)-\frac{g_2j(t_+cx)^2}{g_2-j}.
\]
The fourth-degree Bernstein coefficients exceed $1/i+.001$
on each of 24 equal subintervals of $[0,X]$.
For this test only, subdivide $[a_0,A_+]$ in $15_1$ at $.24$
and in $15_2$ at $.214,.2175,.220,.222,.2245,.227,.2305$.
On a subinterval $[L,H]$ use $L,H$ for the endpoints and replace
$q_0$ by the lesser of itself and
$.21(.2581-L)$ in $15_1$, or by the minimum of itself,
$.193(.2581-L)$ and $.04175(24H^2+.262H-1)$ in $15_2$.
These follow from \texttt{V217} and \texttt{V221}.
Use $m=l/[H(2+2q_0+PH)]$ by the mean shape bound and
$c^2=q_0\sqrt{3\E y^4/p^2}$ with the moment upper bound above.

To check $C$, take a complex unit $e$. With $d=1-P^2/4$,
$\Sigma\preceq I/d$ by completing in the coordinate drift.
Put $h=(1/s-d)/(2\sqrt{d/s})$.
Center the columns $Me,\Sigma^{-1}e$ at their components along $e$.
The relative standard deviation on $[a,b]$, $a>0$, is at most
$(b-a)/(2\sqrt{ab})$ by the quadratic chord. Consequently
\[
 \frac{|e^*Ke-M_{ee}(\Sigma^{-1})_{ee}|}{M_{ee}(\Sigma^{-1})_{ee}}
 \le\delta=\frac{M_+-m}{2\sqrt{mM_+}}h+
 c\sqrt{1+h^2}\frac w{a_0}\sqrt{\frac{a_0/w-2ma_0^2}m}.
\]
For the last factor maximize $x/M_{ee}$ using the larger of
$m(1+2a_0^2x^2)$ and $a_0x^2/w$ at their intersection.
Indeed $4ma_0w<.403$ in the table, so the intersection occurs
before the maximum of $x/[m(1+2a_0^2x^2)]$.
Thus the numerical range has half-angle at most $\arcsin\delta$.
Writing $K=H+J$ with $H$ symmetric and $J$ skew, this means
$\|H^{-1/2}JH^{-1/2}\|\le\delta/\sqrt{1-\delta^2}$.
Inverting gives $\operatorname{sym}K^{-1}\succeq(1-\delta^2)H^{-1}$.
The pairing equals $1-(\nu^\top K\nu)(\nu^\top K^{-1}\nu)$
before doubling, so $2\delta^2\le C$ suffices.

\subsection{The first two rows}
Here are direct scalar tests for \archivefile{src/T237.md}{\texttt{T237}}
and \archivefile{src/R336.md}{\texttt{R336}}.
For the real part use $d=1,\xi=0,\alpha=(1-\theta)a/i$.
For the sector use $d=\sqrt{C/2}+\theta$,
$\xi^2=1-C/2$, $\alpha=0$. Put $Q=\Sigma^{-1}$ and
$\beta=c^2(d^2+\xi^2+\theta^2/q_0)/(4\lambda)$.
By \eqref{aushape-cov} with second direction $Qe$,
\[
 \Re[(d-\theta+\mathrm i\xi)e^*aKe]
 \ge\Re[(d+\mathrm i\xi)e^*FQe]-\lambda N_{ee}-\beta|Qe|^2 .
\]
We prove the right side exceeds $\alpha$, giving both required
bounds by conjugation and the preceding sector argument.
Take $(\gamma,\lambda,\theta,u,r_0)$ respectively in the real and sector tests:
\[
\begin{array}{c|cc}
 9&(.65,.428,.022,.970,1)&(.403,.266,.018,.331,.893)\\
 10&(.71,.412,.024,.971,1)&(.428,.241,.017,.287,.916)
\end{array}
\]
In the functional calculus of $N$, variable $z\in[0,v]$, let
$g_a=(1-\gamma)l(1+2z)/(2+PA_++2q_0)+\gamma g'$,
where $g'=ma(1+2z)$ or $z/w$, respectively. These minorants of
$F$ give, with $D_b=1-z+bg_a$ and $C_0=A_+M_+$,
\[
 Q=D_b^{-1}-bR,\qquad 0\preceq R\preceq
 R_*=\frac{C_0-g_{a_0}}{(1-z+lC_0)(1-z+lg_{a_0})}
\]
by inverse order. Substitute $FQ=g_a/D_b+(I-N)R$.
In the linear coefficient of $Re$ subtract $u+\mathrm i\xi r_0$
and use $e^*Re\ge(Re)^*R_*^{-1}(Re)$ for the returned term.
Completing the square leaves the sufficient conditions
\begin{align*}
 W&=u-\beta P^2R_*>0,\\
 4W(dg_a/D_P-\alpha-\lambda z-\beta/D_l^2)
 &>R_*\big[(d(1-z)+2\beta\tau-u)^2+\xi^2(1-z-r_0)^2\big].
\end{align*}
Use $\tau=.26,.54$ enclosing $b/D_b$, and $a=a_0,A_+$
by concavity on the left. Clear the denominator of $R_*$
and in the second inequality also $D_P D_l^2$.
Degrees two and six on the two intervals split at $.075$ have
positive Bernstein coefficients.

For the compact test of Appendix~\ref{aulow} we need the sharper
real-part floors $h=.45,.46$ of \texttt{R335}, \S3. By \texttt{R334}
use $q=\min(q_0,p_*(A_+-a)/2)$, where $p_*=.420,.376$ and
$A_+=.3329,.3159$, in place of
$q_0$ on the left of \eqref{aushape-cov}. The Cauchy bound on the
right then scales by $q/q_0$. Keep the same minorant with $\gamma=0$.
Take $d=1$, $\xi=0$, $u=.970$, $(\lambda,\theta)=(.430,.024)$
and $(.415,.023)$ respectively, and set
\[
 \alpha=(1-\theta)ah,\qquad
 \beta=c^2(q+\theta^2)/(4\lambda q_0).
\]
Before the last square completion the inequality is affine in $(a,q)$.
It suffices to check $(A_+-2q_0/p_*,q_0)$ and $(A_+,0)$, since
for smaller $a$ only $\alpha$ decreases. On the same two intervals
the cleared sextic controls exceed $.002778,.001607$, respectively.
Thus $\operatorname{sym}K\succeq hI$ and $1/h<2.223$ in both cases.

For the shifted bound put $\xi=.022$, $R=(1+\xi)^{-1}$,
$\rho=1.18$, $\lambda=1.18,1.36$, $v_0=.805,.828$,
$C_1=c^2(1+\xi^2/q_0)R^2/\rho$.
Here $X=1.904,1.885$ in the first table of Appendix~\ref{aushape}
is $X_0$ of \texttt{R336}. Apply \eqref{aushape-cov} to
$G=R(M+\Delta+\xi G)$ and complete against $r^2|e|^2$
in the bilinear test for $K-k_0I$. It suffices that
$|\Sigma f|^2-C_1|f|^2/a^2 -|(r^2 I-\rho N)^{-1/2}(RM-k_0\Sigma)f|^2>0$
for $f\ne0$. Now use the spectrum $z$ of $\sqrt N$,
contained in $[.148,.600]$ or $[.148,.571]$ by
$N\succeq F\Sigma^{-1}F$. Set
\[
 a_1=\max(a_0,z/X),\quad g=m(1+2z^2),\quad
 h=\frac z{2a_1}\left(v_0+\frac{1-(1-P^2/4)z^2}{v_0}+Pz\right)-g.
\]
The upper pencil and the tangent to the square root give
$0\preceq M-g\preceq h$. For $y=(M-g)f$ add the nonpositive
$\lambda(y^\top h^{-1}y-y^\top f)$ by contraction.
The resulting coordinate quadratic is
$(Df+ty)^2-C_1 f^2/a^2-(Wf+uy)^2/d+\lambda(y^2/h-yf)$
with $D=1-z^2+tg$, $d=r^2-\rho z^2$, $u=R-k_0t$ and
$W=ug-k_0(1-z^2)$. It is separately concave in $a,b$ since
$k_0^2>d>0$. Check $a=a_1,A_+$ and $b=l,P$.
Writing $L,B,E$ for the coefficients of $f^2,fy,y^2$,
the Bernstein coefficients of $h,a^2dL,hdE,a^2hd^2(4LE-B^2)$
in degrees $3,10,7,17$ respectively exceed $.0001$ on either
side of $Xa_0$.

\subsection{Keeping the covariance remainder in row \texorpdfstring{\(15_3\)}{15.3}}
We give the argument of \archivefile{src/V224.md}{\texttt{V224}}
with the inverse-square chord. Let $T=\Sigma^{-1/2}M\Sigma^{-1/2}$,
$J=\Sigma^{-1/2}(N-F\Sigma^{-1}F)\Sigma^{-1/2}$,
$H(x)=1-tx+a^2x^2$. Then
\[
 \Sigma^{-1}=H(T)+J,\qquad
 0\preceq \Sigma^{1/2}J\Sigma^{1/2}\preceq (g-\Lambda)I/.611
\]
by the normal regression bound of \texttt{R299}.
The preceding upper pencil gives $T\preceq 2.88I$.
Conjugating the lower bound for $M$ gives
$T\succeq .559(I-tT+3a^2T^2+3J)$.
At $u=.562$ retain $t=ab$. The scalar right side without $J$
is least at $b=.262$, $a=.1948$ since $6au>b$, and exceeds $u$.
Subtracting at $u$ gives $T-uI\succeq1.74J$ since
$1+.559t-6(.559)a^2u<.962$.
For a complex unit vector $e$, write $v_1=\Sigma^{1/2}e$,
$z=v_1^*Jv_1$, $\langle f\rangle=v_1^*f(T)H(T)v_1$,
$D=\langle x-u\rangle$. Then
$\langle1\rangle=1-z,\quad D\ge1.70z,\quad x_e^2=N_{ee}/a^2\le .322+2.94D+z/.0379 .$
Indeed $.982\le H(x)\le1+.13(x-u)$ and
$x^2/H(x)\le\psi(x)=.322+2.94(x-u)$ on $[u,2.88]$.
Use $.982$ up to $.68$, then
$H(x)\ge1-.262(.1948)x+.1948^2x^2$. The cubic difference
after multiplication has positive Bernstein coefficients.

The moment calculation gives $\|\Delta^*e\|^2\le2.49\Lambda x_e^2$
using $\E(p-1)^2\le\Lambda/2$.
Apply Young's inequality to
$\Sigma^{-1/2}(T-1.94I)v_1+\Sigma^{-1}\Delta^*e$.
Since $\|J\|/.982\le2.1r_0$, $r_0=g-\Lambda$, the squared norm
is bounded by the maximum at $x=u,2.88$ of
$1.53(1+2.1r_0)(x-1.94)^2+ (1+1/.53)2.49(g-r_0)(\psi(x)+r_0/.0231)/s^2 .$
Indeed the identity for $\Sigma^{-1}$ gives
\[
 x_e^2=\langle x^2/H(x)\rangle+z/a^2
 \le\langle\psi\rangle+r_0/.0231
\]
since $.611(.1948)^2>.0231$. Both terms are integrated against
the same positive measure of mass at most one before using convexity,
with $r_0/.0231$ kept outside. Both quadratics are below $1.76^2$
on $[0,g]$.

Finally $e^*Ke=u+D+v_1^*(T-uI)Jv_1+e^*\Delta\Sigma^{-1}e$.
The first error is at most
$\sqrt{(2.88-u)D\|J\|z/.982}\le\min(.25D,.062\sqrt D)$.
For the sector, the second is at most
\[
 \frac{\sqrt{2.49}}s
 \frac{g+.016(.322+2.94D)}{2\sqrt{.016}}
\]
by Young and $.016/.0379<.611$. Adding the tangent of
$.062\sqrt D$ at $.4$ gives less than $.412(u+D)$,
so $C=.34$ suffices. For the real part use $.25D$ and
bound $S_2=\|\Sigma^{-1}e\|^2$ by the chord of the inverse
square on $[s,1.018]$. As $|v_1|^2\ge1-z-.13D/.982$, this gives
$S_2\le1.014+2.69(z+.13D/.982)$.
Use $S_2\le1.08,1.165,1.525$ on the three intervals cut by
$.033,.14$, using $z\le\min(D/1.70,g/.611)$ or $S_2\le s^{-2}$.
With these constants the lower bound
$.562+.75D-\sqrt{2.49(g-.611z)S_2(.322+2.94D+z/.0379)}$
is increasing in $D$ on each interval by differentiation.
Substitution of $1.70z,.033,.14$ respectively gives values
above $.405>1/2.47$ by squaring and testing the three quadratic
differences on $[0,g/.611]$.

\subsection{A common bound for the low odd modes}\label{auprojection}
Let \(L=-\mathcal D\), and assume \(\lambda_{n+1}>1+\sigma\) on odd functions. View position \(Y\) and normal \(\nu\) as maps from \(\mathbb R^n\) into the odd space. 
Write $\mathcal R=\nu^*(L-1)\nu+bNF^{-1}N$ for the matrix below.
As $L\nu=q\nu$, we have
$\tr\mathcal R=\E q-1+b\tr(NF^{-1}N)=\Gamma-\Lambda\le g$.
Write \(C=N-F\Sigma^{-1}F\), \(V=\nu-Y\Sigma^{-1}F\), \(A_\sigma=bF+\sigma\Sigma\). Position is an \(n\)-dimensional negative plane for \(L-1-\sigma\), with Gram matrix \(-A_\sigma\). On its orthogonal complement \emph{in that form} the form is positive by the min--max principle. Subtracting the form projection gives
$(f,(L-1-\sigma)f)\ge-\|A_\sigma^{-1/2}(b\nu^*+\sigma Y^*)f\|^2 .$
Applying it to \(V\), using \(Y^*V=0,\ \nu^*V=C\) and
\(V^*(L-1)V=\mathcal R-bCF^{-1}C\), proves
$\mathcal R\succeq \sigma C+C(bF^{-1}-b^2 A_\sigma^{-1})C\succeq \sigma C.$
The identities follow by expanding with \(LY=Y-b\nu,\ L\nu=|A|^2\nu\). In particular on position-orthogonal odd functions the Rayleigh quotient is at least \(1+\sigma-P^2g/(\sigma^2 s)\).

For the weighted test let \(P_-\) project on the lowest \(n\) odd modes, \(P_+=1-P_-\), \(U=Y\Sigma^{-1/2}\), \(B=\Sigma^{-1/2}F\Sigma^{-1/2}\succ0\). The drift equation gives
$(L-1)P_+U+b(P_+U)B=-bP_+V\Sigma^{-1/2}.$
Pair with \(P_+U\) in Hilbert--Schmidt norm. The second term on the left is nonnegative. Hence
\[
 \|P_+U\|^2\le\|P_+U\|_{\rm HS}^2\le
 P^2\operatorname{tr} C/(s\sigma^2)\le q_*:=P^2g/(s\sigma^3).
\]
For $q_*<1$ the square map \(P_-U\) between spaces of equal dimension has least singular value at least \(\sqrt{1-q_*}\), so \(\|P_-f\|^2\le q_*\|f\|^2\) whenever \(Y^*f=0\). Indeed \(P_-(I-UU^*)P_-\preceq q_* P_-\). Also a unit first eigenvector \(\phi\) satisfies \(\|Y^*\phi\|^2\ge s(1-q_*)\) and \((1-\lambda_1)Y^*\phi=b\nu^*\phi\). Thus \(\lambda_1\ge1-P\sqrt{v/[s(1-q_*)]}\).

\section{The exterior estimate at the last crossing}\label{auentrance}\running{The exterior estimate}
We give the changes needed in the proofs of Section~\ref{cp-section}
to obtain \eqref{lg-exterior}. Write $P=.25342$, $B=ab$,
$L=\lambda D$, $V_A=D-b^2L$ and use $S=N$ in the earlier notation.
For clarity, denote the exterior integral at $c$ by
$\mathcal D(c)=g_c(1-bc)$.

\paragraph{Order of the estimates.}
Use the corrected trace of \archivefile{src/R184a.md}{R184a}
before the tilt of \archivefile{src/R184.md}{R184}.
For $y\le.665$, $da^2\le 2y-B(2y-L)\le1.330$
already follows from the preliminary $L<.405$.
The remaining affine bounds of R184, with upper bound $d_*$ on $da^2$,
are specified by the following left endpoints, values and slopes.
\[
\begin{array}{c|rrrrrr}
 y&.50&.78&.805&.84&.87&.90\\
 d_*&1.330&1.325&1.315&1.291&1.256&1.207\\
 d_*'&0&-.28&-.49&-.95&-1.35&-1.80
\end{array}
\]
The last interval ends at $.98614$ by the monotonicity
proved in Appendix~\ref{check-hazard}.
On each interval $d_*-1+P^2 y<.381$, and
$.4(d_*-1+.254^2y) <.37020[1-2.198/5.12-.97(.136+.0368y)]$
by checking the endpoints. Thus R184 gives $T<.37020$, $L\le.97T$.
Now $y\le Y_*(.381)<.89$. Only now do we use the third
operator comparison in Appendix~\ref{app:check-start}.

\paragraph{Improving the ratio.}
Here are details for \archivefile{src/R266.md}{R266}.
Suppose $L\ge.90T>0$. In the proof of Lemma~\ref{cp-tail}
the regression error $U$ satisfies
$\tr U\le b^2(1.244V_A+2.90L)$
by the second row in Appendix~\ref{app:check-ranks}.
The completion in \archivefile{src/R192.md}{R192}, \S1,
uses $M\succeq.477bI$, $M\preceq.445I$, $S\preceq.356I$ and gives
$.477V_A\le T+1.523\tr U$.
Consequently $\E|X|^2\le V_A+b^2 L<3.66T<68\Lambda$.
Use $J=3.16$, $\epsilon_0=d_*(y_-)/(2k-.646)$ and the following
parameters in the gamma integral of Lemma~\ref{cp-tail}.
\[
\begin{array}{c|rrrrr}
 y_-&.50&.78&.805&.84&.87\\
 k&17&16&14&13&12\\
 H&1.77&1.78&1.80&1.79&1.77
\end{array}
\]
With $r=.975/(2\epsilon_0)$ one has $k/r<H<J$.
The bounds $c_1=.00146$, $c_2=.00054$, $c_3=.00030$ follow
by using $\sum_{i=0}^{50}[r(J-H)]^i/i!$ below the exponential.

Use Lemma~\ref{cp-ratio}'s proof with
$(\mu_0,\zeta,\eta)=(.3764,.371,.5035)$,
$t_1=1-\eta$, $W=t_1G+\eta H$ and $\tau=.73P$.
In \eqref{cp-odd-tilt} the quadratic at $J$ still has positive
leading coefficient and negative discriminant. We have
$A_0^2-1>.52956$, $P_0<.021843$ and the tail loss is below $.01134$
using $68$ in place of $90$. Suppose $D_0\le1.3884$.
The entries below bound $d_W,q_W$ and
$P_0+\mu_0(\eta-\zeta)P(.86-y_-/4)-A_0\mu_0\zeta y_-/16$
from above. The final column bounds \eqref{cp-reflection}.
\[
\begin{array}{cc|ccccc}
y_-&y_+&w&d_W&q_W&m_1&\text{bound}\\
.5&.78&.079&.16921&.174&.02574&.12927\\
.78&.89&.105&.17459&.18384&.02183&.12950
\end{array}
\]
Indeed $d_W\le t_1(\Gamma+.03452\cdot.3884)+\eta BD_0$.
The same mixed product estimates give
\[
\begin{aligned}
q_W&\le t_1^2(1.5Y_1+X_1)+2t_1\eta BX_1
 +2\eta^2a^2(\Gamma-X_1)+(U_1/w+wU_2)/2,\\
U_1&=(4t_1\eta a)^2(\Gamma-X_1)+4\eta^4a^4V_1,\qquad
U_2=2.5Y_1+b^2X_1/4 .
\end{aligned}
\]
Use $a\le Py_+$, $Y_1\le\tau(1.3884-\Gamma)$ and
$V_1\le1.018(1.3884-\Gamma)/.477$, then check the three vertices
of $0\le X_1\le\Gamma\le1.3884\tau$.
Thus $D_0-1>.52956-.01134-.12950>.3884$, a contradiction.
Now \eqref{cp-paid} gives
$L/T\le[(1-\tau)(1+(1-P^2 y_+)^2(1+.47/16)^2\cdot.3884)]^{-1}<.90 .$

\paragraph{A signed projection.}
Here $q_0=1-B>1-P^2>.9357>.967^2$ and $d\le47$.
Hence the first pair in \archivefile{src/R271.md}{R271} applies
with $t_*=\sqrt{q_0}$. Its \S2 uses the two-atom matrix of
\archivefile{src/S98zzy.md}{S98zzy} with $m=45$ and the four
displayed coefficient changes. The three cleared leading minors
have bidegrees $(12,12),(18,22),(24,24)$. The positive Bernstein
coefficient test in \archivefile{src/R271.js}{\nolinkurl{src/R271.js}}
uses the two rectangles cut at $u=.55$ with $0\le y\le.1285$
in the local coordinates of that calculation.
In the notation of Lemma~\ref{cp-angular} this gives
\[
 \sqrt j\le .38\sqrt{r_J}+
 \sqrt{2(1.915\kappa-3.2z+.222H_*)/1.6825},
\]
where $\kappa$ denotes the normalized angular energy.
Indeed $P\sqrt{1.98/.922}<.38$ and
$.254(.815+1.1\cdot.051)<.222$.
Set $v=.35$, $C=1.915/(12.8v)$ and $h=.222/(12.8v)$.
In \eqref{cp-projection} bound $\sqrt{V_Az}$ by $vV_A+z/(4v)$.
The second radical multiplied by $b\sqrt L$ costs
$C\kappa-z/(4v)+hH_*+6.4vb^2L/1.6825$.
Use \eqref{cp-retained} and complete the square in $\sqrt{r_J}$.
Then $(1-C)T\le vD+.191L$, since
\[
 .065[1+v(6.4/1.6825-1)]-.0156C+h+
 \frac{(.065C+h+.097)^2}{4(.967)C}<.191.
\]
It follows that $T<.88D$. For $0\le\eta\le1/q_0$ we obtain
$b^{-1}\E[(\theta-a)(1+\eta(q-q_0))]\le .88D/q_0 .$
Indeed at the right endpoint the expression equals $(T-BL)/q_0$.
At zero, Lemma~\ref{cp-radial}'s signed calculation
(R192, (192.4)) gives the upper bound
$(\sqrt{V_Az}+\tfrac b2\sqrt{Lj}-BL)/q_0$.
Here $r_J\le T/.935$ and $H_*\le1.883T$ by \eqref{cp-retained}.
Cauchy in $3.2z$ and the complementary part of $1.915\kappa+.222H_*$
bounds the numerator by $\sqrt{2.334DT/3.2}+.0485T<.845D$.

\paragraph{Moving the tangency point.}
In the proof of Lemma~\ref{cp-exterior}, for $q\ge2$ we have
$E_1\gamma\le.254[1/\sqrt3+2(.508+\sqrt2)/3]<.473$.
Thus $F_a$ is concave up to $2$ and decreasing thereafter,
and $0\le F_a'(q_0)/F_a(q_0)\le1/q_0$ by $E_1u\le2/(1+q_0)$.
This works also for smaller $a$ at fixed $q_0$.
Hence $-g_a'(q_0)\le-g_0'(q_0)<.178$ and by concavity in $a$,
$F_a(q_0)\le F_0(q_0)<.130$. Integrate $t^2/2,t^3/3$ respectively
against $e^{-1.935t^2/2}(1-t/4+t^2/32)$.

The transported density for $g_a-aF_a$ is at most $e^{-w^2/2}$.
Indeed $Y_0\le1$, $K_0\le1+2aw$ in the same proof, and maximizing
in $X$ costs at most $\log(1+2aw)-1+1/(1+2aw)\le aw/2$,
by differentiation. Put $A=\sqrt{1+q_0}$, $V=\sqrt{1+s^2}$.
The Gaussian tangent remainder divided by
$(s-\sqrt{q_0})^2(s+\sqrt{q_0})$ equals
\[
 \sqrt{\pi/2}\,\frac{(s+\sqrt{q_0})(2A+V)}{2A^3 V(A+V)^2}<.196.
\]
Substitute $A\ge1.39$, $V\ge.4472(s+2)$ and
$s+\sqrt{q_0}\le s+1$. After these substitutions multiply the
difference by $A^3V(A+V)^2$ and use $\sqrt{\pi/2}/2<.627$.
The result exceeds
$.152-.394s+.294s^2>0$. For $s>3$ the tangent slope alone gives
$.233/(s-\sqrt{q_0})<.117$. The loss of concavity in $\theta$
costs at most $.812/s+2a/(3s^2)$, below $.019$ times the same weight.
Averaging, the linear term in $q$ costs at most $.178b^2L$,
and the signed projection applies with $\eta=F_a'(q_0)/F_a(q_0)$.

Finally $\mathcal D'(\xi)>.134$ on $[a,x_*]$.
For an explicit check, take the $128$ equal intervals $[l,h]$
of $[.125,.25]$ and $u=.9366<1-P/4$.
The two Jensen estimates of Lemma~\ref{cp-exterior}, retaining
$b\xi t^2/2$ in both exponents, give the lower bound
\[
\begin{aligned}
 &\frac{b_-\sqrt\pi}{8(1+2.258h/3)}
 \exp\left(-1.129P+.75b_-l+
 \frac{2.256ul}{3(1+.75h\cdot3.75/2.256)}\right)\\
 &\quad+\frac{u}{6(1+.998h)^2}
 \exp\left(-1.33P+b_-l+\frac{3.323ul}{3+4.063h}\right)>.134 .
\end{aligned}
\]
The last inequality follows using the degree-eleven exponential
polynomial and $\sqrt\pi>1.77245385$.
Integration now gives \eqref{lg-exterior}.
Using $\lambda\le.90\cdot.88$ first yields $x_*-a<.457D$,
independently of the subsequent improvement of $\lambda$.

\section{The angular minors and the rank bounds}\label{auminor}\running{Angular estimates}
We supply the two finite comparisons used in Appendix~\ref{auentrance}.
In both, a polynomial of degree at most $n$ on $[l,h]$ has Bernstein
coefficient of index $i$ equal to
\[
 \binom ni^{-1}[z^i](1+z)^n f\big((l+hz)/(1+z)\big).
\]
For rectangles apply this rule in both coordinates. Positive coefficients
give strict positivity also at the endpoints.

\subsection{A two-point reduction for the angular energy}
We retain the notation of Lemma~\ref{cp-angular} and assume
$d\le47$, $b\le.254$ and $t_*=\sqrt{1-B}>.967$.
Write $V=\tr\alpha^4-\chi^2$, $G=s^4 V$ and
$L_\alpha=q\sum_i\tr(\alpha(\nabla_i\alpha)^2)$.
The Simons equation for $A=s\alpha$ gives
\[
 (\mathscr D+2\nabla\log s\cdot\nabla)\alpha
 =-bs(\alpha^2-\chi\alpha)-K\alpha/q .
\]
Apply the same operator to $\chi=\tr\alpha^3$ and integrate
against its invariant measure $q\,\diff\E$. The result is
$\E(2L_\alpha-\chi K)=b\E s^3 V$.
Since $\|\alpha\|_{\rm op}\le\chi^{1/3}$, we have
$0\le V\le\chi^{4/3}-\chi^2\le4/27$. Hence
\begin{equation}\label{auminor-shape}
 b s^3 V\le .32 G+.051 b(s-t_*)^2(s+t_*).
\end{equation}
Indeed only $s<b/.32$ needs checking. Put $u=s/t_*<1$.
As $.32t_*/b>1.218$, it suffices that
$u^3(1-1.218u)\le.34425(1-u)^2(1+u)$.
With $v=u/(1-u)$, $w=v-2.7$, the difference times $(1+v)^4$ is
$.0542538+.044226w+w^2(2.12382+1.3544w+.218w^2)>0.$
The parenthesis exceeds $.020$ and the remaining quadratic is positive.

Set $c=1.915$, $\rho=1.1$, $o=3.2+.32\rho=3.552$.
It remains to show
\begin{equation}\label{auminor-block}
 cK+o\mathcal P+\rho(2L_\alpha-\chi K)\ge q|\nabla\chi|^2 .
\end{equation}
Indeed $\E\mathcal P=-\E G$ by Lemma~\ref{cp-angular}, so
\eqref{auminor-shape} gives precisely the additional cost
$.051\rho bH_*$ after division by $b^2$.
For three distinct indices, write $W$ for the sum of the three
squared principal fractions. The averaged coefficients of
$\mathcal P$ and $2L_\alpha-\chi K$ are at least $-W/3$
and $2W/3-1$. Thus $c>\max(\rho,(\rho+o)/3)$ suffices.

Use the singleton quadratic of Lemma~\ref{cp-angular} with
$\omega=o$ and add $\rho$ times
\[
 (2t-\chi)v^2+\sum_{j\ne i}(2t+4a_j-3\chi)v_j^2
 -4(t^2v+Z)(tv+R)+3\chi(tv+R)^2.
\]
This follows from $s\nabla_i\alpha_{jj}=C_{ijj}-a_jg_i$,
counting both off-diagonal permutations.
The other derivative coordinates occur only through $R,Z$ and
\[
 \sum_{j\ne i}(D_0+D_1 a_j)v_j^2,\qquad
 D_0=3c-ot^2+\rho(2t-3\chi)>0,\qquad D_1=4(ot+\rho).
\]
Indeed $D_0\ge3c-\max(o+\rho,3\rho)$.

For $h>0$ pad $z_j=a_j/h$ by zeros to $46$ entries.
Then $\sum z_j^2=1$, $\sum z_j^3=w=(\chi-t^3)/h^3$.
There are unique $0\le l\le r$ with
$45l^2+r^2=1$ and $45l^3+r^3=w$.
The function $r^3+(1-r^2)^{3/2}/\sqrt{45}$ increases on
$[1/\sqrt{46},1]$, and the power mean inequality on the remaining
entries gives $\max z_j\le r$.

We claim the replacement by $(l,\ldots,l,r)$ preserves the two
moments $R,Z$ at no greater derivative cost. At cost at most $D_0$,
the attainable pairs $(R/h,Z/h^2)$ form a possibly singular ellipsoid.
Its squared support function at $(a',b')$ is
\[
 \sum_j z_j^2(a'+b'z_j)^2/(1+\tau z_j),\qquad \tau=hD_1/D_0.
\]
Division of $(a'+b'z)^2$ by $1+\tau z$ leaves a nonnegative
constant remainder. Thus it suffices to maximize the sum with
$a'=1,b'=0$. For $l>0$, put $e=(\tau+2/l+1/r)^{-1}$ and choose
$\gamma$ so that
$z^2+\gamma(z-l)^2(r-z)(z+e)$
vanishes at $-1/\tau$. Then $\gamma>0$ and division by $1+\tau z$
gives a cubic with zero linear coefficient, as is seen at $z=0$.
This cubic majorizes $z^2/(1+\tau z)$ on $[0,r]$ with equality
at $l,r$. Its sum depends only on the given moments and the number
of entries, proving the claim by inclusion of the ellipsoids.
When $l=0$ the entries already agree up to permutation.

Average within each equal group. To specify the entire calculation
put $p=h^2$, $z_0=l$, $z_1=r$, $P_0=45l^2$, $P_1=r^2$ and
$v_j=a_j U_k$ in group $k$. Substitute
\[
 R=p\sum_kP_k U_k,\qquad Z=ph\sum_kP_k z_k U_k,\qquad
 \sum_{j\ne i}(D_0+D_1 a_j)v_j^2
 =p\sum_kP_k(D_0+D_1 h z_k)U_k^2 .
\]
Compute the leading minors in $(v,U_0,U_1)$ and divide them by
$p,p^2P_0,p^3P_0P_1$, respectively. Substitute
\[
 (t,h)=\frac{(2u,1-u^2)}{1+u^2},\qquad
 (l,r)=\frac{(2y,1-45y^2)}{1+45y^2}.
\]
Here $0\le u\le1$ and $0\le y\le1/(1+\sqrt{46})<.1285$.
Multiplication by $(1+u^2)^j(1+45y^2)^k$ gives polynomials
of bidegrees $(2j,2k)$. The coefficient rule above yields
\[
\begin{array}{c|ccc}
 (j,k)&(6,6)&(9,11)&(12,12)\\
 \text{lower bound}&.814&1.992&.539
\end{array}
\]
on both rectangles obtained by cutting $[0,1]\times[0,.1285]$
at $u=.55$ (\archivefile{src/R271.js}{\nolinkurl{src/R271.js}},
first row). Sylvester's criterion proves \eqref{auminor-block}.
Missing groups and $h=0$ follow by continuity of the original
quadratic, with any extra zero-slot cost nonnegative.

\subsection{The preliminary rank bounds}

We derive the affine bounds $da^2<d_*(y)$ of
Appendix~\ref{auentrance}. Write $p_0=.254$, $X=1-Q$, $P=I-S$.
The second operator comparison in Appendix~\ref{app:check-start}
gives the preliminary bounds
\[
\begin{gathered}
 da^2<1.373,\quad T<.417,\quad y+L<1.198,\quad
 Q>.922,\quad \E\theta^2<2.255b^2,\\
 Z\prec.305I,\qquad Z\preceq.80M,\qquad S\preceq.80F .
\end{gathered}
\]
The reflection in Appendix~\ref{app:check-start} also gives
$L\ge.97T>0\Rightarrow\tr\mathcal R>.322\Lambda$.
These inputs precede R184. They use neither the estimates of
S98zzt nor the sharper ratio in Appendix~\ref{auentrance}.

\paragraph{Consequences of the preliminary inputs.}
Lemma~\ref{cp-inverse} gives $M\succeq.465bI$,
$S\preceq Z/(1-.80b)\prec.383I$. The first square comparison in
Lemma~\ref{cp-ratio} applies with $m_0=.465b$ since
$.80/[(1-.80p_0)m_0]<9$.
Thus $L\ge.97T>0$ would give by \eqref{cp-paid}
$L/T\le[(1-.80p_0)(1+.935^2(1+.465/16)^2\cdot.322)]^{-1}<.97 .$
Hence $L\le.97T<.405$, also when $T=0$.

In fact $M\succeq gbP$ for $g=.4876$.
In a unit direction let $s_0,f$ denote the quadratic forms of $S,F$.
Then $f\ge b(1+2s_0)/(2+X)$ by \eqref{r27} and
$f^2\le s_0(1-s_0+bf)$ by Cauchy.
Substitution in the increasing quotient $f^2/(1-s_0+bf)$
gives $s_0\ge b^2/4.46$ by setting $s_0=0$ on the right of
\[
 s_0\ge \frac{b^2}{(2+X)^2}
 \frac{(1+2s_0)^2}{1-s_0+b^2(1+2s_0)/(2+X)}.
\]
Since $b^2/(2+X)\le2.23s_0$, the last fraction is at least one.
Therefore $(f-bs_0)/(1-s_0)\ge b(1+.21b^2)/(2+1.198b^2)>gb$.

\paragraph{The exterior comparison.}
Put $E_0=.98614-y$. In Lemma~\ref{lem:debit},
$.630<\omega<.756$ and $\int t^2\,\diff\mu<\omega$.
For the upper bounds we give the scaling argument of
\archivefile{src/S98zzn.md}{S98zzn}. For $j=2,3$ take the joint
law proportional to $t^{j-1}(1+at)^{-2}e^{-\Psi(a,z)}$ on $0<t<z$.
We show its mean of $t$ is below $j/\sqrt{2n_0+1}$, where $n_0=j+1$.
Put $p(x)=ax/(1+ax)$, $\alpha=t/z$ and
$\delta=\E[(1-\alpha)p(t)\mid z]$. Integration by parts with
velocity $t(1-\alpha)$ gives $n_0\E[\alpha\mid z]=j-2\delta$.
Thus $\E[p(t)\mid z]\ge jp(z)/n_0$ since
$p(t)/p(z)=\alpha+(1-\alpha)p(t)$. In this last variable $u=p(t)/p(z)$
the conditional density is proportional to
$u^{j-1}(1-p(z)u)^{1-j}$. Expand numerator and denominator of the
mean of $u(1-u)/(1-p(z)u)$ in powers of $p(z)$. At index $k$ the
coefficient ratio is
\[
 \frac{(j+k-1)(j+k)}{(j-1)(j+k+1)(j+k+2)}
 \ge \frac{j}{n_0(n_0+1)} .
\]
That mean equals $\delta/p(z)$, so
$\E[t\mid z]\le jz(1-p(z)/10)/n_0$.

For $\mathcal L=t\partial_t+z\partial_z$ define
$U=z\Psi_z+2p(t)=(2-p(z))z^2+(b/a)p(z)+2p(t)$.
Dilation gives $\E\mathcal L f=\E[(U-n_0)f]$.
Hence $\E U=n_0$, $\operatorname{Var}U=\E\mathcal L U\le2n_0$
and $\operatorname{Cov}(z,U)=\E z$. Writing $m=\E z$, $v=\E z^2$,
we get $v\ge(1+1/(2n_0))m^2$.
Since $U\ge z^2$, $\E z^6\le8\E z^4$.
Jensen under the $z^4$ weight gives
$\E z^4/v\le(n_0+2)/(2-p(\sqrt8))<2.05^2$.
Use Jensen now under the $z^2$ weight and Cauchy on $\E p(z)$ to get
$n_0\ge(2-p(2.05))v+(1+2j/n_0)am^2/(m+av).$
If $\E t\ge j/\sqrt{2n_0+1}$, convexity of $zp(z)$ gives
$m\ge r+mp(m)/10$, $r=n_0/\sqrt{2n_0+1}>1$.
Thus $v\ge v_0=n_0(1+p(1)/5)/2$.
The right side increases in $v,m$ since $(1+2j/n_0)a^2<1$.
Substitute $v_0,r$ and use $v_0/r<1.8$ and
$2(1+2j/n_0)r/n_0\ge5/3$. This forces
$2\ge (2-p(2.05))(1+p(1)/5)+(5a/3)/(1+1.8a).$
Clearing denominators in the right side minus two gives
$a/60+71a^2/150+697a^3/1500>0$, a contradiction.

For the lower bound compare the density
to $t e^{-2p_0t}\int_t^\infty e^{-z^2-p_0z}\,\diff z$.
The ratio is increasing since
$\Psi_z(a,z)\le2z+p_0$ and $a\le p_0$.
If $J(c)=\int_0^\infty e^{-z^2-cz}\,\diff z$,
$G=(1-3p_0 J(3p_0))/2$, $H=(J(3p_0)-3p_0G)/2$ and
$T_0=J(p_0)-J(3p_0)-2p_0G$, the comparison mean is
$(2T_0-4p_0^2 H)/(2p_0T_0)>.6352$ by exchanging the integrals.
Taylor polynomials of degrees $23,24$ for $e^{-cz}$ give
$.77226233<J(p_0)<.77226234$ and
$.60457483<J(3p_0)<.60457485$.

By convexity and decrease of $W$ under the probability
$t\,\diff\mu/\omega$, and $x_*/b<.98614$, we get
\[
 \frac{1-.80p_0}{1.80}L\le W(1)/b
 <(1+b/\omega)E_0-(b/\omega)L,\qquad L<1.723E_0 .
\]
For the first inequality, matrix Cauchy on
$\sqrt{A(I+A)}$ and $(A-aI)\sqrt{A(I+A)^{-1}}$ gives
$W(1)\ge\tr (Z-aM)(M+Z)^{-1}(Z-aM)$.
Now $M+Z\preceq1.80(M-bZ)/(1-.80p_0)$, so use the trace
identity in Lemma~\ref{cp-inverse}.

\paragraph{Directional use of stability.}
Take the symmetric solution of $PR+RP=2M$.
In its eigenbasis write $R_{ii}=bt_i$ and
$V_i=\E|(A-bt_i\Pi)e_i|^2=Z_{ii}-b^2t_i^2P_{ii}.$
Then $g\le t_i\le\sqrt{.305/.617}/.25<2.813$.
Set $\mathcal B=A+\theta\nu\nu^\top$, $C=\E\mathcal B$,
$\mathcal G=\mathcal B-C$, $H=C-R$, $U=\nu Y^\top-F$,
$V=\E|\mathcal G|^2/b^2$. Projection onto the tangent space
and the equation for $R$ give
$b^2V\ge\sum_iV_i+\tr HPH$.
Let $K$ now denote a constant nonnegative diagonal matrix.
The test $\mathcal G+UK$ has zero mean. From
$(\mathscr D+1+q)(\nu Y^\top)=2A+b\nu\nu^\top$ one gets
\[
\begin{aligned}
 \mathcal Q(UK,UK)&=\tr K^2[(2+X)F^2-bF-b(SF+FS)],\\
 \mathcal Q(UK,\mathcal G)&=-2\sum_iK_iV_i-\tr K(bP-2M)H\\
 &\qquad+\langle FK,\Lambda C-\mathcal J(1,\mathcal B)\rangle .
\end{aligned}
\]
Indeed $(Z-MC)_{ii}=V_i-(MH)_{ii}$,
$(PC-M)_{ii}=(PH)_{ii}$, and
$\E q\mathcal G=\Lambda C-\mathcal J(1,\mathcal B)$.

Put $j_B=\mathcal J(\mathcal B,\mathcal B)/b^2$.
For $W_0=\mathcal B/s$, differentiation gives
$q|\nabla W_0|^2=K_{\rm ang}+q|\nabla\chi|^2+2|A^2-\theta A|^2$,
where $K_{\rm ang}=q|\nabla\alpha|^2$. Subtract
\eqref{cp-ground} for $\chi$ from its sum over $W_0$ to obtain
$j_B=2z+j+T+B(V-L-\operatorname{Var}(\theta)/b^2).$
Here we used $\E q\theta=a(1-B)+bT-2a\Lambda$.
Let $C'=\operatorname{Sym}(C+FK)$ and let $C_2,C_o,C_t$
bound $|C|^2+2\langle C,FK\rangle$, $|C'-(\tr C'/n)I|^2$,
$\tr C'/n$, respectively. On expanding stability the mixed
$\mathcal J$ term uses $C'$ against $\mathcal J(1,\mathcal B)$.
Its trace part uses $\tr\mathcal B=u-b+\theta$ and
$\mathcal J(1,u)=0$. Thus the two mixed costs after normalization
are at most $2\sqrt{C_o L j_B}+2C_t(bL+\sqrt{Lj})$.

Write $d_J=1.9112$, $\gamma=1.375$,
$A_C=C_2+C_o/.375+.508C_t+C_t^2/.21$.
Using $.375j_B$ and $.21j$ in Young's inequality gives
\[
\begin{aligned}
 d_J b^2 V+4\sum_iK_i V_i
 &\le b^2[\gamma(2z+T)+(\gamma+.21)j+(A_C-\gamma/32)L]\\
 &\quad+\mathcal Q(UK,UK)-2\tr K(bP-2M)H .
\end{aligned}
\]
Here $2-\gamma p_0^2>d_J$ and $B\ge1/32$.
The preliminary inputs imply $\mu\le p_0\sqrt{2.255/.922}<.441$.
Use the proof of Lemma~\ref{cp-angular} with $P$ there replaced
by $p_0$, relaxing $2.10$ to $2.198$ and $.766$ to $.815$. Thus
$j\le (2.2/1.6825)(2.198\kappa-3.2z+.815p_0H_*)+11(.441)^2r_J .$
Add $8.36$ times the nonnegative difference
$.284V_A+z/1.136+(.16+p_0^2)L+p_0^2j/.64-T$
inside the bracket, by \eqref{cp-projection}.
After \eqref{cp-retained} the coefficients of
$\kappa,z,r_J,\sqrt{Lr_J}$ are bounded above by
$-.0075,-.0491,-1.566,1.108$.
Completing the square and absorbing $H$ using
$d_J P\succeq1.179I$ proves
\begin{equation}\label{auminor-tilt}
 \sum_i(1+4K_i/d_J)V_i
 \le b^2(1.243 V_A+P_L L)+P_K/d_J ,
\end{equation}
where
\[
\begin{aligned}
 P_L&=2.897+\frac{A_C-[1.146+.498/.375+.508(.270)+.270^2/.21]}{d_J},\\
 P_K&\ge\mathcal Q(UK,UK)+|(bP-2M)K|^2/1.179 .
\end{aligned}
\]

\paragraph{Pricing the test.}
For $y\in[l,h]$ suppose $da^2\ge d_*(y)$. Use
$K_i=k(t_0-t_i)_+/(t_0-g)$ so that $0\le t_i K_i\le A_0=gk$
as $t_0<2g$. The entries $w,G_0$ in this table are values at $l$,
followed by their slopes.
\[
\begin{array}{cc|rr|rr|rrr}
 l&h&w&w'&G_0&G_0'&t_0&k&r_0\\\hline
 .665&.72&.73&-2.55&.464&4.45&.885&.170&.00318\\
 .72&.75&.525&-.60&.774&2.25&.878&.209&.00462\\
 .75&.78&.50&-1.10&.849&3.40&.877&.213&.00478\\
 .78&.805&.472&-1&.969&5&.845&.190&.00340\\
 .805&.84&.445&-1.88&1.10&5.60&.80&.166&.00215\\
 .84&.87&.382&-1.94&1.29&5.64&.78&.162&.00187\\
 .87&.90&.31&-2.40&1.45&5.64&.77&.190&.00246\\
 .90&.98614&.24&-2.40&1.61&6.90&.77&.206&.00287
\end{array}
\]
With $u_{ij}=1-(t_i+t_j)/2$ the equation for $R$ gives
$F_{ij}/b=t_i\delta_{ij}+u_{ij}S_{ij}$.
In the cost defining $P_K/b^2$ the coefficient of $K_i^2$ is at most
\[
 \begin{aligned}
 A(t_i)&+[4.156t_i(1-t_i)-1-t_i]S_{ii}+\sum_j H(u_{ij})S_{ij}^2,\\
 A(t)&=2.078t^2-t+(1-2t)^2/1.179,\qquad H(t)=A(t)-t .
 \end{aligned}
\]
The discarded diagonal term is $-2(1-2t_i)^2S_{ii}/1.179$.
On the low block $t_i,t_j\le t_0$, $0\le u_{ij}\le.513$,
$H(u_{ij})<.85$ and $S^2\preceq.383S$, so the coefficient
below $-.44$ absorbs this sum. Across the blocks $u_{ij}\ge-.85$,
$H(u_{ij})<9.4$ and $\sum_{i\ {\rm low},j\ {\rm high}}S_{ij}^2
\le\tr S^2/4<.096$. The latter follows by taking a Gram factor
of $S$ and expanding the squared norm of the difference of its two
partial Gram sums. Thus with $N=1.373/l^2+p_0^2\ge nb^2$ take
$P_K=Nr_0+.91p_0^2 k^2$, where the quartic bound
$k^2(t_0-t)^2 A(t)/(t_0-g)^2\le r_0$ is checked below.

For $E_2=1+p_0^2(2.255-l)$, $D_2=.68p_0^2k^2$, take
\[
\begin{aligned}
 C_2&=E_2+2\sqrt{E_2(NA_0^2+D_2)},\\
 C_o&=\left(\sqrt{E_2-.981^2/(1.373+p_0^2h^2)}
               +\sqrt{NA_0^2/4+D_2}\right)^2,\\
 C_t&=\frac{1.037p_0h}{d_*(h)+l^2/16}+p_0(A_0+.513k/17).
\end{aligned}
\]
Indeed $|C|^2\le Q+\E\theta^2\le E_2$ and
$.981<a\tr C<1.037$ since $\E\theta\ge a(\E s)^2$
by Cauchy and $(\E s)^2>.850$ by \eqref{cp-retained}.
For $FK$ the cost beyond its leading diagonal is at most
$p_0^2k^2[.5+.383(.513)^2+.096(.851)^2]<D_2$ by the same block bounds.
Subtract $bA_0 I/2$ to quarter the leading cost for the trace-free part.
For the trace use $n\ge17$ and $\tr S=1$.

\paragraph{The final scalar comparison.}
For $f(t)=t(t-a)^2/(1+t)$,
\[
 f(t)-f(m)-f'(m)(t-m)=(t-m)^2
 \left[1-\frac{(1+a)^2}{(1+m)^2(1+t)}\right].
\]
In direction $e_i$ the tangent spectral measure has mass $P_{ii}$,
mean $m_i=bt_i$ and unnormalized variance $V_i$.
Thus $\sum_i P_{ii} f(m_i)\le W(1)+
\sum_i[(1+a)^2/(1+m_i)^2-1]V_i$.
Set $r=1-a/t$, $r_*=1-y/g$, $\sigma=1+a$,
\[
 e=(1/g+b)(1-w)^2,\quad \epsilon=-r_*\sigma w^2,\quad
 \beta=-2r_*w-(\sigma-r_*)w^2,\quad D_0=1+\beta-\epsilon .
\]
For $t\ge bg$, subtraction gives
$ef(t)/(bt^2)-(r^2+\beta r-\epsilon) =(r-r_*)(r-\sigma w)^2/(\sigma-r)\ge0.$
Multiply at $m_i$ by $P_{ii}m_i^2$ and sum, using
$\sum P_{ii}m_i^2=Q-\sum V_i$ and $a\sum P_{ii}m_i=1-B$.
It follows that
\[
 \begin{aligned}
 da^2&\le(1+\epsilon)(1-B)+D_0 b^2L+eW(1)/b+\sum_iG(t_i)V_i,\\
 G(t)&=D_0+(e/b)[(1+a)^2/(1+bt)^2-1].
 \end{aligned}
\]
Since $G$ is decreasing and convex, the two bounds
$G(g)\le G_0(1+4k/d_J)$ and $G(t_0)\le G_0$
give $G(t_i)\le G_0(1+4K_i/d_J)$.
Inserting \eqref{auminor-tilt} gives a right-hand side of slope
$1.243G_0b^2<.18$ in $da^2$. Hence the assumed violation requires
\[
\begin{aligned}
 d_* \le{}&(1+\epsilon)(1-B)+D_0b^2 L+
 e[(1+b/\omega)E_0-(b/\omega)L]\\
 &+G_0\{b^2[1.243(d_*-1+B-b^2L)+P_L L]+P_K/d_J\}.
\end{aligned}
\]

For reproducibility, round each radical in $C_2,C_o$ upwards
to the next multiple of $10^{-8}$. Multiply the two bounds on $G$
by $(1+bt)^2$ at the respective arguments and cancel $b$.
Use bidegree $(8,8)$ on $[.25,.254]\times[l,h]$ for these two
differences and for the last display, left minus right.
For the last sign use the endpoints $\omega=.630,.756$ and
$L=0,.405$ on the first two rows, $L=0,1.723 E_0$ thereafter,
by separate affinity in $1/\omega,L$. For the quartic use degree $16$
on both halves of $[g,t_0]$. Lower coefficient bounds for the two
chords, the quartic and the final difference, respectively, are
\[
 .0030969,\qquad .0260401,\qquad .00001925,\qquad .00030297
\]
(\archivefile{src/R184.py}{\nolinkurl{src/R184.py}}).
This proves all eight rows.

\section{Shell and regression estimates at the last crossing}\label{aulast}
\running{Regression at the last crossing}

This appendix proves the estimates used in the iteration of
Section~\ref{lg-section}. We keep its notation, except that $L$ below is
the centered squared radius and $B_0=F\Sigma^{-1}$ denotes the matrix
called $L$ in the regression estimate. All expectations use normalized
Gaussian boundary measure. The only spectral input in the argument is the
odd gap stated in Section~\ref{lg-section}. We use ordinary even stability
throughout.

\subsection{Two tests of one shell}\label{aulast-shell}
Set $X=\Pi Y$, $L=a^2(|Y|^2-\E|Y|^2)$, $h=\E LP$, $S_1=a^2(D-v)$,
$k_0=h-Bv$, $w_1=\E qL$, $R_1=\Gamma-\Lambda$ and
$x_1=w_1-B\Lambda$. Here $B=ab$ and $P=au-1$.
The drift of $L$ is $2(L-BP)$. Thus
\[
 \E L^2=2S_1+Bh,\quad
 k_0=\tfrac12\E\nabla L\cdot\nabla P=a^3\E X\cdot AX\ge0,\quad
 k_0^2\le v(2S_1-Bk_0),
\]
the last inequality by Cauchy on $P,L-BP$.

We give details of the two moments in \eqref{pr-sum}.
For a constant skew matrix $W$, the Gaussian surface divergences
of $W\nu$ and $\Pi WY$ are $\nu\cdot WY$ and $b\nu\cdot WY$.
Pair both with $CY\cdot WY$ for symmetric $C$ and sum over the
elementary skews, once per coordinate pair. Using
$\sum_W Wr(Wt)^\top=(r\cdot t)I-tr^\top$ gives
\begin{align*}
 \E\{ |Y|^2\nu\cdot CY-uY\cdot CY\}
 &=\E\{n\nu\cdot CY-u\tr C\},\\
 b\E\{ |Y|^2\nu\cdot CY-uY\cdot CY\}
 &=\E\{dY\cdot CY+|Y|^2(\nu\cdot C\nu-\tr C)\}.
\end{align*}
Eliminate the left sides using $\Sigma=I-N+bF$. This yields
$\E |Y|^2\nu\nu^\top=dN+bF$, hence $\E L\nu\nu^\top=-B(N-aF)$.
For the second moment, test
$\operatorname{div}_\gamma A^2=\nabla q/2$ against $X$.
Since $\nabla^\Sigma X=\Pi-uA$ and
$\operatorname{div}_\gamma X=d+bu-|Y|^2$,
$\E u\tr A^3= Q+\tfrac12\E q(|Y|^2-d-bu).$
Expanding $\Xi=\E u\Theta$ and using $\E qu=1/a-b$ gives
$x_1=2a^2(\Xi+\Lambda-v)=2abDJ_s$.

The even form $\mathcal Q$ on $(-P,L)$ and the odd form
$\mathcal U$ on $(\nu,L\nu)$ have the following two Gram matrices,
where $W_1=\E(1-q)L^2$:
\[
 \begin{pmatrix}\Lambda-2v&2h-w_1\\2h-w_1&W_1-2Bh\end{pmatrix},
 \qquad
 \begin{pmatrix}R_1&w_1-B\Gamma\\w_1-B\Gamma&4S_1-W_1+B^2\Gamma\end{pmatrix}.
\]
Indeed the support equation gives the even mixed entry. The odd
entries follow from $|\nu|=1$, $\mathcal L\nu=q\nu$ and the matrix
moment just proved. Both matrices are positive semidefinite.
Their Schur complements cancel $W_1$. Substituting $w_1=x_1+B\Lambda$
and $h=k_0+Bv$ leaves
\[
 \frac{x_1^2}{R_1}+\frac{(x_1-2k_0)^2}{\Lambda-2v}
 \le 4S_1+2Bk_0.
\]
A zero diagonal forces a zero mixed entry, and the corresponding
quotient is omitted. Here $x_1>0$ since the core is nonround,
$\Xi>0$ and $\Lambda\ge2v$. In particular $R_1>0$.
Add $2k_0^2/v\le4S_1-2Bk_0$ and use weighted Cauchy to get
$x_1^2(1/R_1+1/\Lambda)\le8S_1$.
Alternatively drop the second quotient and use
$k_0\le a\sqrt{2Dv}$. The two bounds become
\[
 J_s^2\le2\lambda(1-\lambda/\gamma),\qquad
 \frac{J_s^2}{\gamma-\lambda}
 \le1-\frac vD+b\sqrt{\frac v{2D}}\le1+\frac{b^2}{8}.
\]
Together with \eqref{pr-shift} they give \eqref{lg-harmonic}.
This derivation also applies to equal masses.

\subsection{An order estimate without simultaneous diagonalization}
Write $f=b/\beta$, $K_1=T_0$ and $r^2=wK_1/f<9$.
We know $F\succeq fI$ and $F^2/K_1\preceq N\preceq wF$.
For a unit vector $z$ let $\mu,\eta,\kappa_1$ be its moments of
$F,F^2,F^{-1}$, respectively. The matrix $N-F^2/K_1$ is a
compression $A_1^{1/2} Z A_1^{1/2}$ with
$A_1=wF-F^2/K_1$ and $0\preceq Z\preceq I$ (restrict to the
range of $A_1$). Applying the contraction $2Z-I$ between
$A_1^{1/2}z$ and $A_1^{1/2}F^{-1}z$ gives
$2 z^\top NF^{-1}z\ge w+\mu/K_1-\sqrt{(w\mu-\eta/K_1)(w\kappa_1-1/K_1)}.$
Put $t=\sqrt{\mu/f}$. Spectral Cauchy gives
$(\eta-f\mu)(1-f\kappa_1)\ge(\mu-f)^2$.
Applying $\sqrt{(A-B)(C-D)}\le\sqrt{AC}-\sqrt{BD}$
to the two factors, with $A=\mu(w-f/K_1)$ and
$C=w/f-1/K_1$, bounds the radical by
$t(w-f/K_1)-\sqrt{w/(K_1f)}(\mu-f)$. Consequently
$(2K_1/f)z^\top NF^{-1}z \ge 2+(1+r)(t-1)(t+2-r)\ge2.$
This proves the stated lower bound on $2b\operatorname{Sym}G$.
No commutation of $N$ and $F$ is involved.

\subsection{The reciprocal square}\label{aulast-polar}
Let $l=1/p$, $\E l=1+\delta=m_l$, $W_l=\Var l$,
$j=1+D-B=da^2$. Thus $\delta\ge0$ and $\delta^2\le vW_l$.
We have $v>0$ because constant support would give a sphere.
Testing the support equation against $l^3$ gives
$\Psi_2=\E l^2-B\E l^3-3\E|\nabla l|^2$. Even stability and
$q\ge(p-B)^2/j$ give
\[
 \E|\nabla l|^2\ge W_l+
 \frac{\delta^2+m_l^2v-2Bm_l\delta+B^2W_l}{j}.
\]
Use $\E l^3\ge m_l^3$ and discard the nonpositive terms in
$\delta^3$, $(m_l^2-1)v$ and $B^2W_l$. The coefficient
$1-3B+(6B-3)/j$ of $\delta^2$ is negative for
$.935\le j\le1.381$, $0<B<.065$. Hence
\[
 \Psi_2-(1-B)\le-3v/j+(2-3B+6B/j)\delta-2\delta^2/v
 \le-\left(\frac3{1+D}-\frac12\right)v .
\]
For the last step maximize the quadratic. After cancellation the
needed inequality is
$3/(1+D)\ge 3(2-j)/2+9B(2-j)^2/(8j)$.
The right side is below $1.7$. In particular $\Psi_2-Q\le\Lambda-Kv$.

We next justify the covariance term. Write $H=G^\top G$ and $s=s_*$.
Replacing the predictor in \eqref{pr-polar} by $B_0$ costs
$\E|A-B_0\Pi|^2=c+\Gamma-\Lambda-b\tr C_0F^{-1}C_0.$
Indeed $B_0(I-N)=M+bC_0$, so the increase over \eqref{pr-fit}
is $b^2\tr C_0(I-N)^{-1}C_0$. By \eqref{r27},
$|G|^2\le D[(3-Q)\gamma-2\mathcal N]$, and
$|B_0|^2\le K(1-c)$ by $\tr B_0\Sigma B_0^\top=1-c$.
Since $\operatorname{Sym}B_0\succeq(gb_- -\eta)I$, the first two
terms on the right of \eqref{pr-polar} are bounded together by
$s(\kappa+\gamma)\eps+ 2vm_1D(\beta\gamma-2\mathcal N).$
For the last term use the pointwise identity, with $f_s(t)=t(t-a)-2s(t+a)$,
\begin{align*}
 \langle(H-2sB_0)\nu,B_0\nu\rangle+2sa^2
 &=\langle G\nu,[f_s(B_0)+C_0\Sigma^{-1}]\nu\rangle\\
 &\quad+2s\langle C_0F^{-1}\nu,(B_0+aI)\nu\rangle .
\end{align*}
It follows by expanding $G=B_0-aI+C_0F^{-1}$. Multiplication
by $P$ and integration kills the added constant. Use
$f_s(B_0)=Sf_s(U)S^{-1}$ and
\[
 \E|C_0F^{-1}\nu|^2
 =\tr C_0(\Sigma^{-1}+F^{-1}C_0F^{-1})C_0
 \le c^2(K+\beta^2 c/b^2).
\]
Cauchy bounds the absolute value of the integrated term by
\[
 \sqrt{vD}\left[
 \sqrt{\mathcal N}(J_*f_*+Kc)
 +2s(\rho+\eta+A_*)\frac c{\sqrt D}\sqrt{K+\beta^2c/b^2}
 \right].
\]
Finally expand the deterministic square in Section~\ref{lg-section}
using $Z-aM=GM+\mathcal R$. Since
$\tr\mathcal R=\eps(\gamma-\lambda)$ and
$\tr GMG^\top=bD(\gamma-\mathcal N)$, this gives
\begin{align*}
 Z_s\le{}& u_0(2-u_0)\mathcal N+(1-u_0)^2\gamma
   +u_0\zeta(\gamma-\lambda)\\
 &+u_0^2\,H:\Delta_A/(bD)-y(\Lambda-v)/D .
\end{align*}
Insert the two bounds just obtained, using $v\le\lambda b^2D/2$
and $c\le eD$. The multiplier condition in Section~\ref{lg-section}
makes the combined coefficient of $\mathcal N$ nonnegative, allowing
the substitution of $V(\gamma)$. The remaining square-root term
is bounded by $C_*\sqrt{\lambda/2}$, giving \eqref{lg-upper}.

\subsection{Keeping the even part of the projection}\label{aulast-even}
Write $h_0=1-b^2/4$, $\tau=1+b^2/4$, $d_*=\tau+b^2/8$,
\[
 V=(h_0-L/(4y))\nu,\quad z=\tau P-L/(4y),\quad
 u_*=\nu-B_0Y,\quad m=\nu\cdot u_*,\quad
 f=Y^\top B_0Y-\E Y^\top B_0Y .
\]
By \eqref{pr-sum}, $\mathcal U(V)+\mathcal J(z)=2\eps s_0$.
For any odd vector $H$ let $P_YH=(\E HY^\top)\Sigma^{-1}Y$.
Position is in the kernel of $\mathcal U$, so the projection
argument of Lemma~\ref{pr-odd}, applied to $H-P_YH$, gives
$\mathcal U(H)\ge\sigma\E|H-P_YH|^2$. Indeed the correction matrix
$bF^{-1}-b^2(bF+\sigma\Sigma)^{-1}$ is positive semidefinite.

Set $W=\E L\nu Y^\top$. This matrix is symmetric by the ambient
Gaussian divergence theorem on the core applied to $LJY$ for skew
$J$, since $L$ is radial. Pairing the drift of $YY^\top$ with $L$,
and using $\E L\nu\nu^\top=-B(N-aF)$, gives
$W=a\{\E PYY^\top-(N-aF)\}.$
For symmetric $C$, even stability gives
$\Var(Y^\top CY)\le4\E|\Pi CY|^2\le4T_0|C|^2$.
Thus $|\E PYY^\top|\le2\sqrt{T_0v}$, while
$|N-aF|^2\le\|F\|\Gamma/b\le T_0\rho bD\gamma$.
Expanding the squared distance gives
\[
 \E|V-P_YV|^2=h_0^2c+\frac{h_0}{2y}B_0:W+
 \frac{\E L^2-|WS^{-1}|^2}{16y^2}.
\]
The last fraction divided by $\eps$ is at least $\psi$, by
$\E L^2\ge2a^2(D-v)$ and the preceding bounds. Hence, with
$M_*=B_0:(N-aF)/(bD)$,
\[
 \frac{\mathcal U(V)}{\sigma\eps}
 \ge h_0^2\kappa-\tfrac12 h_0 M_*+
 \frac{h_0}{2bD}\E Pf+\psi .
\]

It is useful to evaluate the mixed term before using Cauchy.
Set $j_0=\E Pm$. We claim
\[
 \E(L-BP)f=2a(c+j_0),\qquad \E Lm=a(bDM_*-\E Pf).
\]
The first left side is
$\tfrac12\E\nabla L\cdot\nabla f=2a^2\E X\cdot B_0Y$.
The skew part contributes zero by symmetry of $W$ and integration
of $\operatorname{div}_\gamma(\Pi JY)=b\nu\cdot JY$ against $L$.
Use $\E m=c$ and $\E Y^\top B_0Y=1/a$.
The second left side is $-B_0:W$. Eliminating $j_0$ gives
\[
 d_*\E Pf=\frac{b\tau}2c+\frac{b^3D}8 M_*
          +\E z(\tau f+bm/2).
\]
Here $\|m\|_2\le\sqrt c$ and $\|f\|_2\le2(1+\delta_*)\sqrt c$.
For the latter apply the variance bound to the symmetric part of
$B_0$, noting that $\Pi B_0Y=-\Pi u_*$ and
\[
 |B_0-B_0^\top|
 \le K T_0^2|[\Sigma^{-1},U]|=K T_0^2|[J_0,U]|
 \le K^2T_0^2\rho c.
\]
For the last step use the eigenbasis of $U$ and $|J_0|\le Kc$.

Since $z$ is centered, $\mathcal J(z)\ge2\E z^2$. Complete the
square against the mixed term to obtain
\begin{align*}
 \frac{2s_0}{\sigma}\ge{}&
 h_0^2\kappa-\frac{h_0\tau}{2d_*}M_*+
 \frac{h_0\tau b^2}{4d_*}\kappa+\psi\\
 &-\frac{\sigma h_0^2 b^2}{32d_*^2}
       [2\tau(1+\delta_*)+b/2]^2\kappa .
\end{align*}
Finally $M_*=\gamma-C_0:G/(bD)$.
In the $U$ eigenbasis the weights $(\Sigma J_0)_{ii}$ are
nonnegative by \eqref{pr-inverse} and sum to $c$. Thus
$C_0:B_0=\tr U\Sigma J_0\ge gbc$ and
$M_*\le\gamma+(Y_0-g)b^2\kappa$.
Since $Y_0-g<1/2$, the resulting term linear in $b^2\kappa$ is
nonnegative. This proves \eqref{lg-lower}.

The shell calculation uses the arguments of T221, T223 and T225.
The order estimate is the $r\le3$ case of R255. The two square
completions give the specializations of V271, R270 (covariance),
G306 and V276 needed here.

\subsection{Checking the 35 implications}\label{aulast-table}
Each step in Table~\ref{lg-iteration} uses only its predecessor.
One check using only integers is as follows. Enclose a positive root
$\sqrt x$ by $j/10^{24}$ and $(j+1)/10^{24}$, where
$j^2\le10^{48}x<(j+1)^2$. Round $Y_*(D_0)$ up to a multiple of
$10^{-10}$ and take $\omega$ to be the smallest nonnegative multiple
of $10^{-10}$ with $2r\omega+g\omega^2\ge\delta$.
Choose $g,h,K$ as in the text, performing both updates of $K$ without
rounding. Use the upper root bounds in $J_*,m,\eta,\delta_*$, the
subtraction in $\psi$ and the positive terms in $C_*$. The bound on
$\gamma$ admits a useful alternative check. Write $G=\gamma_0$ and
take $z_-\le\sqrt G\le z_+$ as above. For $\lambda\ge0$,
$C_*\sqrt{\lambda/2}\le C_*z_+/4+C_*\lambda/(2z_-).$
Hence, with $p=P_*+C_*/(2z_-)$ and $t$ rounded up, use
\[
 \gamma\le t+A_0+A_1G+C_*z_+/4+pG/2+p^2Gt/4 .
\]
This follows by maximizing the resulting quadratic in $\lambda$ on
the whole line. Apply each admissible multiplier independently to
the incoming line. Comparing the four resulting minima with the next
line gives 140 rational inequalities.

\bookmark[level=0,dest=appendix.O]{V. Supplementary estimates}
\section{Direct comparisons at the first eight crossings}\label{supp-start}
\running{The first eight crossings}
Appendices~O--U supply the estimates for Sections~9--14. Section~\ref{sec:methodology}
lists the accompanying programs. Appendix~\ref{joint-pressure-comparisons}
treats the pressure estimates, Appendices~\ref{fr-coupled} and~\ref{fr-extra}
give bounds for the moving fields, and Appendix~\ref{app:check-start}
starts the last iteration. Appendices~\ref{app:sixteenth-tail}
and~\ref{app:central} treat the tail and central regions.
\subsection{A direct high-pressure comparison in ranks three and four}
\label{auouter-new}
The following three tests replace the separate high-pressure cost and
moment comparisons for the slab and the upper part of the disk arc.
Only ordinary stability enters these tests. Use the notation of
Appendix~\ref{auouter-appendix}. Suppose $P\le j_2(m)$ and
$m\ge\tau_2$. There is no such contact on any of the strips
\[
\begin{array}{c|ccc}
 n& b_0&b_1&\text{radial intervals}\\\hline
 3&.877&.94&12\\
 3&.94&1&11\\
 4&.848&.895&11
\end{array}
\]
Indeed $F_1(.8)<.577<\tau_2$ forces $u>.8$ by containment in a slab.
The normal quartic of Appendix~\ref{auouter-mills} at the respective
pressure floors $.877,.848$ gives $\lambda_{\min}(N)>.14,.18$
respectively. Its left side is positive from zero through the proposed
bound in each case. Hence the circumradius $M$ satisfies
$M^2\lambda_{\min}(N)\le\E u^2\le n+1$, so $r\le5.5$.
At a slab contact these strips cover all pressures by
\eqref{out-rank-cap} and
$A_3(.877),A_4(.848)<1.565< H_1(\tau_1)$.
Both hazard comparisons have margin exceeding $.00011$ against $1.565$.

Put $t=r^2$, $G=t-u^2$, $L=r\rho_n(r)$,
$y=(b+\sqrt{b^2+4})/2$ and
\[
 Z=b(1-F_n(r))+e^{-y^2/2}/y .
\]
The maximum of $j_2(v)-b(1-v)$ equals $e^{-y^2/2}/y$.
Thus $\E[(L-uZ)/L]\le0$. Write
$D_s=1-bu+(1-n/t)u^2$ and set
$Y=Y_0(r)+(r-u)Y_1(r)+(r-u)^2Y_2(r)$.
For a nonnegative radial $v$ and $a\ge0$, use
\[
\begin{aligned}
 Q={}&L-uZ+D_sY-G(Y_r/r+KH Y_u)\\
 &+L\{v(\ell uH^2-H)-v'KHG/r+a[G-d(1-bu/2)]\}.
\end{aligned}
\]
By Appendix~\ref{auouter-operators} its expectation after division by
$L$ is nonpositive at the geometric value of $K$, with $\ell$ on
the lower polygon. Here $Y_r$ differentiates the entire function,
holding $u$ fixed. For each pressure endpoint and each of the four
polygon vertices the finite check gives
\[
 v>0,\qquad
 Q-Lv\ell u(b_1-b_0)^2/4>0
 \quad(.8\le u\le r\le5.5).
\]
This suffices since $Z$ is convex in $b$ as the upper envelope of
affine functions, and the only adverse quadratic term has coefficient
$Lv\ell u$. Along each edge the test is affine in $K$.
The contradiction applies also when $G=0$, using the trace bound.

The three lines of \texttt{data.jsonl} give $n,.8,5.5,b_0,b_1,0$
followed by integers in four successive blocks of lengths $14,14,14,11$
and a final block of length four. Divide the integers by $10^{12}$.
These are the ascending coefficients of $Y_0,Y_1,Y_2,v$ in
$4(r-2.5)/(r+2)$ and then $(a,0,0,0)$.
The check in \texttt{check.py} multiplies the corrected $Q$ by
$t^2(r+2)^{16}$ and uses the interval procedure below.
This computation uses the listed integers alone.

\subsection{Short and long axes in the earlier phases}
\label{auouter-early}
We give common sign conventions for the tests used before the seventh
phase. For a short axis use \eqref{out-short-support}, allowing $z$
in the last line to be replaced by
\[
 f(z)=\sum_{i=0}^5\frac{\binom{2i}{i}z^{2i+1}}{4^i(2i+1)}
\]
in G071 and S081. More precisely replace the entire last line by
$f(z)[h''(1-z^2)-h'(s-bz)]-hD_\gamma f(z)$.
Since $|\nabla z|^2\le q(1-z^2)$ and
$(1-z^2)f''\le zf'$ for $z\ge0$ by telescoping,
$-qzf'\le D_\gamma f\le0$ there, with reversed inequalities on
$z\le0$. For $s\ge0$ and $h\ge0$ this permits dropping the final
term on the positive side and replacing it by
$h z f'(z)M_2(1-z^2)$ on the negative side, where
$M_2\ge(M-b)^2$. Indeed $u\le M\sqrt{1-z^2}$ there, so
$0\le H\le(M-b)\sqrt{1-z^2}$.
For $f(z)=z$ retain the positive-side lower bound $q_+$ as well.

The 97 rows of \texttt{short.py} use the following data. A zero
in the $M_2$ column means $h=0$. The pressure ceiling and support
threshold in each row are those of its cited table.
\[
\begin{array}{lrrrrrr}
 &\#& b_- &p_-&p_+& M_2&q_+\\\hline
 \mathrm{G071}&12&.60&0&.78923^*&55&0\\
 \mathrm{S081}&3&.48&.789&.85588^*&100&0\\
 \mathrm{S082}&8&0&0&.85588&0&0\\
 \mathrm{S084}&6&.50&.785&.85588&150&0\\
 \mathrm{S088}&3&.50&.785&.85588&128&.20\\
 \mathrm{R089}&4&.50&.785& *&0&0\\
 \mathrm{R092}&8&0&0&.895753&0&0\\
 \mathrm{R094}&7&.44&.845&.895753&324&.14\\
 \mathrm{S095}&12&.40&.85&.895753^*&500&0\\
 \mathrm{R104}&14&.369&.895&.92265&841&0\\
 \mathrm{R110}&6&.47&.895& *&118,205&.289,.18\\
 \mathrm{R112}&12&.335&.92264&.942224&1225&0\\
 \mathrm{R114}&2&.43&.92264& *&200&.27
\end{array}
\]
Here $p=P/m$. In R089, R110 and R114 use the table's explicit ceiling.
In R110 and R114 use each row's own lower pressure.
In G071, above $.748$ interpolate to $(.77,.77124)$.
In S081 interpolate successively at
$(.6063,.85588),(.625,.84177),(.65,.82311),(.697,.78861)$.
In S095 subtract $.72(b-.52132)_+$.
These chords are valid because on a rank-$k$ profile,
$p_0(b)=\rho_k(r_k(b))/F_k(r_k(b))$ decreases, and with
$a=1+(k-1)/r_k(b)^2$,
\[
 p_0'=-p_0(b+p_0)/a,\qquad
 p_0''=p_0\{(b+p_0)(b+2p_0+a')-a\}/a^2.
\]
For $k=2,3,4$ the second derivative is positive on the indicated
chord intervals. In the braces use the lower endpoints for $b,a'$
and the upper endpoint for the argument of $p_0$, with $a$ maximal
on the left. These tests and the endpoint values are in
\texttt{prices.py}. For R110, $p+b_5$ increases with mass since
$b_5'>(p+b_5)/m$ there, so $-dp/db_5>.69$.
For R114 the direct upper bound gives $-dp/db_6<.73$.
Together with $b\le b_k(m)$ these give the stated ceilings.
R110 uses R104 first at $.502$, R114 uses R112 at $.45$,
S088 uses S082 at $.55$, and R094 uses R092 at $.502$.
The resulting floors on $u$ give $q_+$ by $dq\ge(u-b)^2$.

Use the series for $M(s)$ through $s^{22}/23!!$ and multiply the
last term on the positive side by $1/(1-h_*^2/25)$ for a tested
support $h_*$. This bounds the tail by a geometric series.
Check both triangles and both signs as in Appendix~\ref{auouter-verify}
at each pressure endpoint and each intermediate break in the upper
bound on $p$. For the last two rank-three intervals
$[.77,.78],[.78,.896]$ use the S066 polynomial with $h_*=1.38$,
$h=0$, and interpolate $p_+$ at $.77124,.7632,.6735$.
All strict signs concern the quotient after removing the common
quadratic factor at the origin.

For a long axis set $s=|x_e|$, $z=|\nu_e|$, $y=s^2$ and use
$g(y)=a_1+a_2/(1+a_3y)$ with $g_1=g+2yg'$.
Suppose $b/C\ge r_0$, $\E(u-c)^2\le v$ and take
$l=M_0-\eta$, $k=c-\eta$ under the rolling hypotheses of
Appendix~\ref{auouter-poles}. If $M\ge M_0$, the expression
\[
 r_0(1+2z^2)-sz+\lambda[(lz-k)_+^2-v]
       +g(s^2)(s^2-bsz)-g_1(s^2)(1-z^2)
\]
has nonpositive expectation. Indeed with the signed product
$x_e\nu_e$ the last two terms have mean zero by the coordinate drift
applied to a primitive of $x_e g(x_e^2)$. The directional bound
\eqref{auouter-start} and the rolling estimate control the other terms.
Taking absolute values of the product can only decrease the expression.
After multiplication by $(1+a_3s^2)^2$ denote the part without the
hinge by $Az^2-Bz+C_1$. Here $A>0$ since $g_1\ge a_1-a_2/8>0$.
Up to the tabulated split check $4AC_1>B^2$. Thereafter check
$lB>2kA$ and the negative discriminant of the quadratic including
the squared hinge. The first inequality puts the minimum before the
hinge at its right endpoint. Use both pressure endpoints by affinity.

For the 59 rows R072--R088 in \texttt{polar.py} take $r_0=b/C_*$
from the normal quartic. On each of 32 equal pieces of the stated
$U$ bracket, with left endpoint $u_0$, take
\[
 \Var(u)\le\min\left\{\frac{(C_*-2)U^2-b_0U}{2},
 \frac{d^2/4-[U(U-b_1)-d/2]_+^2}{2d+U^2}\right\}.
\]
The second estimate follows by maximizing $dw-w^2$ for
$w=U(U-b)\ge U(U-b_1)$. Use the square only when
$u_0(u_0-b_1)>d/2$. One of the two bounds on each piece gives
$\Var(u)+(U-c)^2<v$ by polynomial comparison. This handles also
the exceptional variance rows of R079, R081 and R087.

For R090, R091 and the four conditional rows of R093 keep instead
$C$ in the argument. Take $r_0=b/C_0$, $m_e=\E\nu_e^2$ and
$A_*=b(1+2m_e)$. For $\gamma\ge0$,
\[
 A_*/C\ge A_*/C_0+\gamma(C_0-C)-
                 (\sqrt{\gamma C_0}-\sqrt{A_*/C_0})^2 .
\]
This is the arithmetic--geometric mean inequality.
Check the final loss at the two extreme $A_*$ from the normal
quartic and $m_e\le(n+1)/M_0^2$.
It is less than $\lambda(v-v_*)$. Averaging the strictly positive
test then gives
$\gamma(\E q-3+C_0)+\lambda(v_*-\E(u-c)_+^2)<0$ whenever
$M\ge M_0$. This conclusion is conditional on a long axis.

In the five rows of V065 the same comparison uses $C_0=2.3$,
$.03<m_e\le6/M_0^2$ and a loss of $.0007$. The lower bound on
$m_e$ follows from $T_{ee}>.19$ and coordinate Cauchy, since
$q\ge(h-b_1)^2/4$. Here use the tabulated $g$ of V065 in place
of the two-term function above, the signed $z=\nu_e$ for $s=x_e\ge0$
and $f(s)=s/(1+.1s^2)$. The test of nonpositive mean is
\[
\begin{aligned}
 &b(1+2z^2)/2.3-.0007-sz+\gamma(q-.7)
 +g(s^2)(s^2-bsz)-g_1(s^2)(1-z^2)\\
 &\qquad +.112z\{q f-(s-bz)f'+(1-z^2)f''\}.
\end{aligned}
\]
The last term has mean zero by self-adjointness.
For $z\ge0$ substitute
$q=((\max(h,.12+(M_0-.12)z)-b)^2-(b_1-b_0)^2/4)/4$
at both pressure endpoints. The coefficient of $q$ is positive and
the subtraction pays for chord interpolation. For $z\le0$ use
both endpoints $(h-b_1)^2/4,(8.8-2s|z|)^2$ instead.
Indeed $u\le M-2s|z|$ there by Cauchy on the perpendicular
components and $M<9.3$ by R093. Clearing the positive denominators
gives strictly positive Bernstein tests on each rectangle in
\texttt{prices.py}, splitting at the break of the maximum.
This proves the five required strict radius bounds.

The two remaining long-axis estimates in rank three use
$(M_0,c,\eta,\lambda)=(4.6,1.22,.256,.2)$,
$g(y)=.118+.085/(1+.68y)$ and split $.36$.
On $[.696,.707]$ first $b/C>.24$ by
$U\ge5b/3$ and $2Q\ge(U-b)^2$. A pole of length $7.4$ would give
$m_e\le(1.812/7.4)^2<.06$, contradicting
$T_{ee}\ge .24(1+2m_e)$ and coordinate Cauchy.
Thus G071 gives $U\ge1.625$ there. On $[.707,.77]$ use
$U\ge 5b/(3-2b^2/9)>1.22$. On these two strips respectively,
\[
 2b/C>.53,\ .49,\qquad
 b/C-.2\E(u-1.22)^2\ge .22,\ .221+.15(b-.707).
\]
For the latter bounds use $1/C\ge2/a-C/a^2$ at
$a=2.5,2.67$ respectively with $2Q\ge (U-b)^2+\Var(u)$.
The upper bound for $(4+U^2)\Var(u)$ is
$1-(U(U-b)-1)^2$. On a $32$ by $32$ partition of the pressure
and mean intervals, use the nearest endpoint to zero of the range
of $U(U-b)-1$, or zero if the range contains it.
The resulting quartic signs in $U$ are checked in
\texttt{prices.py}. Substitute these constant and quadratic lower
bounds into the hinge test, absorbing the moment charge in its
constant coefficient. This proves $M<4.6$ through $.77$.
R072 and R072a continue it through $.896$.

\subsection{Interval signs at the true crossings}
\label{auouter-direct-knot}
Here is an alternative to moving a rational comparison back to the
true crossing. In particular no bound on the variation of a zero of
the comparison is required. Keep the original normalization throughout.
For the larger rank $n$ write $R=R_n(\tau_{n-1})$,
$R'=R_{n-1}(\tau_{n-1})$ and $\beta=R-(n-1)/R$.
Use simultaneous numerical approximations $y,z$ to $R,R'$ only as
proposals. At $y\pm10^{-85}$ test the CDF inequalities bracketing
the other radius by $z\pm10^{-85}\pm10^{-92}$, with the first signs
matched. Compare the densities on the resulting intervals. The
opposite signs certify the bracket by single crossing.
All operations below enclose the real quantities at this crossing.
In particular when a formula uses $p$ or $\beta$, retain its dependence
on the same $R$ in the algebraic cancellations.

For $g(r)=c\exp(-r^2/2)$ in the chosen normalization, write
$r=l+\Delta x$ on a directed interval, $0\le x\le1$,
$|\Delta|\le.501$. The Taylor coefficients in powers of $r-l$
through degree 41 are obtained from
$g_1=-lg_0$, $i g_i=-lg_{i-1}-g_{i-2}$.
Append a coefficient interval at degree 42,
\[
 \left[-\frac{c}{2^{21}21!},\frac{c}{2^{21}21!}\right].
\]
Indeed the Gaussian characteristic function bounds the 42nd derivative
by $c\,41!!$. This interval encloses the divided remainder at
\emph{each} point of the cell. Multiply by $r^n$ for $L$.
For $W$ integrate the product with $r^{n-1}$ from $l$, adding its
enclosed true value at $l$. This is valid with either orientation
because each power of $x$ is nonnegative, so the integrated remainder
is bounded by integrating its two bounds. Neither the local seed nor
the remainder is treated as a fixed approximation elsewhere.

In the following table each row uses the coefficients of the specified
comparison. For V061 and V066 use the same positive normalization
$c_{\rm mass}$ for the density, CDF and mass offset, namely
$8e^{-R^2/2}$ and $50\rho_5(R)/R^4$ respectively in the tied rows,
so the $c$ above is the density constant divided by $c_{\rm mass}$.
For ranks $n\ge6$ use the unmodified angular estimate
\eqref{auouter-angular}, with the V077 trace credit in its second
row only. Use $G/u$ itself throughout, including V070.
\[
\begin{array}{cclrr}
 n&\text{rows}&\text{data}&\text{radial cells}&
       \text{degree in }j\\\hline
 3&5&\mathrm{G073}&35&2\\
 3&10&\mathrm{S078},\mathrm{S066}&76&2\\
 4&2&\mathrm{V061}&28&4\\
 5&5&\mathrm{V066}&60&4\\
 6&6&\mathrm{V070}&117&8\\
 7&3&\mathrm{V072}&70&8\\
 8&2&\mathrm{V074}&54&8\\
 9&2&\mathrm{V077}&65&8
\end{array}
\]
For S078 and S066 the mass term uses the disk maximum at
$d=b+\delta$, with $\delta=0$ in S066. Its second derivative is
$\rho_2(r_2(d))/(1+1/r_2(d)^2)$, where $r_2(d)$ is the pressure
radius. It exceeds twice the tabulated pressure coefficient $k$
of $-k(b-b_0)$ in $Y$. This follows by taking the density at the
upper endpoint and the denominator at the lower. Thus the corrected
comparison is concave in $b$. The other tests use the pressure chord
subtraction from Section~\ref{out-tests}.

Put $u=r-j(r-h)$, $0\le j\le1$. In rank three multiply by
$t(r+2)^{16}$, in ranks four and five by $tu(r+2)^{16}$, and
in ranks six through nine by $tu(r+3)^{24}$.
Here $t=r^2$. The high-pressure comparison of
Appendix~\ref{auouter-new} uses degree four in $j$.
For the last four ranks the angular fields are at most linear in
$u$. After multiplication by $u$ the divergence square has a cubic
inside it and the metric bound has degree at most six. The radial
part has degree at most five. Thus the stated interpolation degrees
suffice. The indicated powers of $r+2,r+3$ also cover one derivative
of each field before squaring. Check $v$ separately after removing
the factor $s^2$ when prescribed at a knot.

In each tied row start at the true $R$ in both directions. Otherwise
start at the support floor. Take intervals of length $1/2$, shortening
at the endpoints. For each endpoint and curvature vertex interpolate
at the equally spaced nodes $i/J$ in $j$, with $J$ the last column.
In the radial variable use Bernstein degree equal to the larger of
115 and the computed polynomial degree. For each radial control
polynomial check the Bernstein coefficients in $j$, halving in $j$
up to 12 times as needed. If this fails bisect the radial cell and
restart. Interval arithmetic with 384-bit precision in
\texttt{initial.py} and \texttt{knot.py} gives the counts above.

At a tied row the diagonal value and slope vanish at $R$ by
$Y(R)=0$ and $p(d_b-\beta)=(b-\beta)Y'(R)$.
In the angular terms $\phi(r,r)-C_0W$ also has vanishing value and
slope. The constant in $\Psi$ cancels the divergence there.
For $n\ge6$ impose the two exact zero coefficients only at
$\omega=0$. At $\omega>0$ keep the mass term.
For each imposed pair first check that its interval contains zero.
At those radial indices the control polynomial has a factor $j$.
If its controls are $0,B_1,\ldots,B_J$, the controls after division
are $JB_i/i$ for $1\le i\le J$. Their positivity, with all the
remaining tests, proves a lower bound before clearing denominators.
In the tied rows it is $10^{-10}((r-R)^2+r-u)$ at rank three,
$10^{-6}((r-R)^2+G)$ in ranks four and five, and
$10^{-7}((r-R)^2+r-u)$ thereafter. All untied tests are strictly
positive. Hence equality forces the exact sphere.

\subsection*{The remaining disk and three-ball tests}

Retain the interval convention of the preceding calculation, with
the exact Gaussian quantities enclosed before evaluating the
numerator. The following substitutions specify a shorter replay of
the nondiagonal tests on these two branches. Throughout, $\Delta$
denotes $(b_1-b_0)^2/4$. In the disk test take $Z$ to be
\[
 (a-p)e^{-a^2/2}+p(1-F_n(r)),\qquad p=b-\lambda .
\]
This upper comparison holds when $a\le r_2(m)$ and
$p\le a-1/a$. The radius $a=1.44157$ works throughout the branch
for V057, T090 and S076 with their tabulated discounts. For larger
pressures we only require the following additional rows.
\[
\begin{array}{ccccr}
n&\text{row}&\text{pressure needed}&a&M\\\hline
4&\mathrm{V056}\ {\rm IV}&[.774,.803]&1.45891&5.2\\
4&\mathrm{V055}\ {\rm IV}&[.803,.831]&1.4789&5\\
4&\mathrm{T085}\ {\rm II}&[.831,.848]&1.498&5\\
5&\mathrm{T089}\ {\rm V}&[.774,.817]&1.4589&5.4
\end{array}
\]
In every line the left pressure is larger than $a-1/a$, so
$b\le b_2(m)$ supplies the radius directly. In the sign calculation
keep the original, possibly smaller, $b_0$ for defining the
multiplier $Y$. Use the short support $1.38$. In the last row
$3-\E q<2.403$ follows from the quartic at $y=.135$, $b=.75$.
For V059 use the true tangent at mass $.628$ in row I and the
pressure maximum in row II. The latter applies even for $m<.628$,
so it also covers the part $b\ge.638$ below that mass.
Its second derivative in row II is
at least $\rho_3(R_3(.697))/(1+2/R_3(.638)^2)>.28$ where
$R_i(b)-(i-1)/R_i(b)=b$.

Here are details of the signs. Set $G=r^2-u^2$, $H=u-b$,
$d=n-1$. In the mixed tests the multiplier of the surface
divergence is $Y+(a_1-u)\eta+(r-u)^2\xi$, with $a_1=2$ or $3$
as specified in the respective rows. Beyond the terms in which
only the radial fields are differentiated, its contribution is
\[
 G\{KH\eta+2(r-u)(KH-1/r)\xi\}.
\]
Add $L(uD_\gamma v-vD_\gamma u)$ with the radial Laplacian
$(d-r^2+bu)v'/r+G(v''-v'/r)/r^2$ and $D_\gamma u=H-uq$.
Use the vertices $K=0,1/(2d)$ and
$\ell=\max(1/d,(1-2K)/(d-1))$ for $q/H^2$, adding $K=1$
when either divergence coefficient is unrestricted. These
vertices follow by tracing on the orthogonal complement of $X$
and dropping the positive quadratic in its normal curvature.
The same bound extends to $GH=0$. The sign of $v$ is checked
separately. The pressure subtraction is
$u\Delta(\max(k-\kappa,0)+L\ell v)$ for
$Y=Y_0-k(b-b_0)$ and $\kappa=0$ except in V059 II where
$\kappa=.14$. In G077 the derivative of $k$ is retained.

In the angular comparisons the exact term $G/u$ can replace its
cubic majorant throughout. For T093--T095 the price of the shape
tensor admits the following direct test. Put
\[
 F(z)=\tfrac12(1+b_1z-\sqrt{(1+b_1z)^2-4z^2}).
\]
For each tabulated lower node $l$ one has
$l>b_1/(4-b_1^2)$,
$b_0(1+2F(l))>l(3-\E q)$ using the stated upper bound,
and $1+2F(l)>2lF'(l)$. Since $F''>0$, the last inequality
holds down to zero. Coordinate Cauchy and the coordinate
stability test therefore put all the eigenvalues above $l$.
As $F''$ increases above $l$, the quadratic tangent at $.6$
through $(l,F(l))$ is a lower bound, by the integral remainder.
Summing proves
$\|T^\circ\|_F^2\le p_0+p_1 U-(U-U_*)^2/n$
with the printed coefficients. In T093 and T094 write
$E_*=4.6\max|m-m_*|+(U_*/n)\max|P-P_*|$ on the mass interval.
Completing the square in $U-U_*$ costs at most
$E_*^2/[\min P\,(4-4/(n+4))]<.00024$.
This proves the mean correction independently of rounding the
branch endpoint. In T095 the negative square in $W-\omega$ makes
both mass endpoints sufficient. In V062--V064 the even gap
costs $2n\tau\omega^2$ and is paid by $-j_3''>3$.
V063 D starts at $.622$ by $b\ge.620>b_3(.622)$.
On the three long-pole alternatives in V063 also subtract
$w L(\gamma/.15)\ell\Delta$ for the curvature term in (63.1).

For the unsigned divergence sign in G076 use directly
$\E[(4-u)(t-d-bu)]=-\E A(X,X)\le0$ and the trace bound
$\E u\ge(n+2)b/(3-\E q)$. The normal quartics at $.06168,.06184$
give respectively $3-\E q<2.1324,2.1179$.
The programs below check every indicated sign, using the same
interval method as at the crossings. A radial cell for T095 is
counted once per mass endpoint.
\[
\begin{array}{lrrl}
\text{program}&\text{strips}&\text{cells}&\text{data}\\\hline
\texttt{disk.py}&22&273&
 \text{disk rows above and V059}\\
\texttt{three.py}&42&1002&\mathrm{T093}\text{--}\mathrm{T095}\\
\texttt{ball.py}&42&819&
 \mathrm{V062}\text{--}\mathrm{V064},\mathrm{S083},\mathrm{S089},
 \mathrm{G076},\mathrm{G077}
\end{array}
\]
In the mixed tests clear $r^3(r+s_0)^{18}$, where $r+s_0$ is
the denominator in the radial coordinate up to a scalar, and
also $u$ in the angular cases. The degree in $u$ is at most five
after clearing. For V062--V064 use $tu(r+2)^{16}$ with degree
four, and for G076 use $t(r+4)^{12}$ with degree two.
Radial supports for the additional rows use S079, S076, S086 and
S089 in the short-axis test above, together with the polar and
short-axis inputs already recorded.

\subsection*{Intersections and nondiagonal signs on branches four to eight}

The remaining arrays can all be tested before approximating any
reciprocal or moving a crossing. The following gives the precise
conventions for this verification. For a fixed phase $k$ write
$a$ for the mass used as origin, $W=F_n(r)-a$ and $\omega=m-a$.
For the coupled price arrays, take
\[
\begin{array}{c|cc}
 k&a&\overline p\\\hline
4&.60058488&.537976\\
5&.58908949&.54352304\\
6&.58071873&.54716683\\
7&.57429374&.54973358\\
8&.56917072&.55163529
\end{array}
\]
At $a$ bracket $r_k(a)$ by 210 bisections on $[0,k+1]$, using
the distribution function. Direct substitution gives
$a<\tau_k$, $j_k(a)<\overline p$, and
$(1+(k-1)/r_k(\tau_{k-1})^2)/j_k(a)>3$.
Consequently $P\le j_k(a)-b_k(a)\omega-3\omega^2/2$.
At a strip $b_0\le b\le b_1$ the exact ends used for the comparison
are
\[
 \omega_-=\max(0,F_k(R_k(b_0))-a),\qquad
 \omega_+=\tau_{k-1}-a .
\]
Use
$L-u j_k(a)+u[\pi W+(b_k(a)-\pi)\omega+3\omega^2/2]$
for the mass contribution, with the affine $\pi$ in the row.
After integration of the centered term this has the required sign.
Thus this convention also permits $\pi>b_k(a)$.

Here are the transfer details for the 540 arrays in
\texttt{cascade.py} and \texttt{v81.py}. The six entries of the
spectral test are $A,B,C,\gamma_0,\gamma_1,\delta'$ and
$\Lambda=\theta\lambda\alpha^2\overline p(n+4)/(4n)$.
Set $J_z=1+z^2-b_1z$, $\eta=(U_c-\zeta)/n$ and $D_z=zD$.
The polynomial test is
\[
\begin{aligned}
 &[(A-BU_c)z+C(D_z-.4z)]J_z^2+Bnz^2J_z
       -n\Lambda z[z(1-\zeta z)-\eta J_z]^2\\
 &\qquad+(\gamma_0 z+\gamma_1D_z)(nz^2-J_z)J_z
       -\delta'(nz^4-D_zJ_z)J_z>0 .
\end{aligned}
\]
Use the upper $D=(C_*-2)/b_0$ and the lower
$D=\max(D_{\min},3z+1/z-b_1-2/b_0)$.
The six knots bracket the two outer roots from outside and
the two switches from both sides, by substitution into the
quadratic after multiplication by $z$. On a switch bracket
check both adjacent polynomials. In particular every admissible
$D$ is covered by affinity. The exterior comparison of
\eqref{auouter-direct}, with the lower-knot hazard of the
appropriate phase, or the normal quartic proves each $C_*$.
Check $U_*^2\ge d+b_1U_*$ and $0<D_{\min}\le1/U_*$.

The resulting cost is $A+B(u-U_c)+C(g-.4)$. Usually
\[
 g=2/U_c-u/U_c^2+2(u-U_c)^2/(b_1 U_*^2).
\]
Use $g=1/u+4(u-U_c)^2/[b_1(d+(U_*+b_1)^2)]$
in G113B and G116. In G116 also add
$.0026(a_0-u)(U_*-u)^2/(b_1u)$ to $g$ and verify the
cleared inequality (112.1) on $[h,a_0]$. In each case
the coefficient of $(u-U_c)^2$ in the variance correction,
multiplied by $-C$, is at most $\Lambda/n$, so the discarded
trace pays for centering. The premium in G116 uses the
separate logarithmic lower bound, without changing this cost.

In the radial comparison take $Y+(4-u)\eta_r+(r-u)^2w_r$
and the support Laplacian term as above. The last four
entries are $\kappa,w_0,w_1,\delta_p$, with
$Y=Y_0-\kappa(b-b_0)$ and $\pi=b-\delta_p$.
Add the two terms of \eqref{out-extra-tests} with coefficients
$Lw_0,Lw_1$. In S105 and S106 omit the first and instead add
$w_0(b-b_0)$ to $\pi$. The only nonzero $w_1$ occur in the
support-dependent family, which assumes minimality after free
padding. For the angular contribution use the exact reciprocal
in \eqref{out-metric} and the divergence in
\eqref{auouter-angular}. The three possible angular array lengths
are 11, 21 and 33. They give respectively the projection square
alone, the radial gauge with $\mu=.35$, and the full
support-dependent gauge with the same $\mu$. In the first case
there is no divergence field or factor $1/(1-\mu)$. With
$s=4(r-4.5)/(r+4)$ and $e_0=8.5/(r+4)$ the last family has
\[
\begin{aligned}
 \phi&=c_W W+c_L L+P_6(s)+(r-u)e_0^3 P_3(s),\\
 \Psi&=P_5^\circ(s)+(r-u)e_0^4P_3(s),\\
 \psi&=e_0^4 P_4(s)+(r-u)e_0^6 P_3(s).
\end{aligned}
\]
Here the polynomials are independent, and the circle omits the
constant. In the radial family drop the terms in $r-u$ and the
factor $e_0^4$ on $P_4$. Use the exact derivative
$rW'=L,\ rL'=(n-t)L$. Since the only positive quadratic
coefficients to pay for in pressure and mass are bounded by
$u(\kappa+L\ell v)$ and $u(3/2-\theta)_+$ respectively,
subtract their products with $\Delta$ and
$(\omega_+-\omega_-)^2/4$ at all four corners.
Multiplying by $r^3u(r+4)^{20}$ then clears denominators.
The divergence after multiplication by $u$ is at most cubic
in $u$, so degree six suffices, and degree five suffices in
the radial family.

For clarity the other two groups use these conventions.
\begin{itemize}
\item In \texttt{shoulder.py}, G085, G087--G090, G092, G093 and
G098 have $\pi\le b_k(a)$ at both ends, so use
$L-u j_k(a)+u\pi W$. Where the coordinate trace weight is
positive, the normal quartic at the printed node gives
$U\ge(n+2)b/(3-\E q)\ge U_*b/b_*$. The angular price for
G089, G090 and G093 is a constant times the tabulated upper
bound on the traceless square, after integration. On a union
of strips only this traceless bound is needed. For G088 keep
the uncentered price instead. With its center $e$,
$f=F_{n+2}(r)-.609+.533e$ has angular mean
$m-.609+(.533-P)e-P(U-ne)/n$. Completing the square in
$P(U-ne)/n$ costs at most
$(n+4)(.008636+.004976e)^2/(n\cdot.5286)<.00033$.
In S097 on branch four retain the printed harmonic interpolation
and take the true tangent at
$a'=\max(a,F_4(R_4(b_0)))$.
The two slopes do not exceed $b_4(a')$ and $2n\tau\le3/2$.
Since $2\phi W-W^2-2\omega(\phi-W)$ has only affine dependence
on $\omega$, the two mass endpoints suffice. Use $G/u$
exactly, so no reciprocal loss is necessary.
The clearing factors are $r^3u(r+4)^{16}$ for the G rows and
$tu(r+2)^{16}$ for S097, with degrees five and four.
\item In \texttt{late.py} the V075, V076, V078, S094 and
eighth-branch S097 rows use the nondiagonal convention of V072
with $C_0=1$. The same four-vertex calculation as in the
tied rows applies. In V075 retain the tangent of the trace
square. The five auxiliary caps put $.177<z<1.88$, and the
endpoint ratios with $\zeta=.77$ and $R=3.021$ are below
$.0394$. In the other rows apply the above six-entry test with
$\Lambda=1$ and pay its price after averaging. The clearing
factor is $tu(r+3)^{24}$ and the interpolation degree is eight.
\end{itemize}

For these calculations take the same half-unit cells up to the
first left endpoint $l>14$. Thereafter use cells of length two
and the bounds $0<L(r)\le L(l)$ and $0<1-F_n(r)\le L(l)$.
Indeed the logarithmic slope of $\rho_n$ on this ray is at most
$-(l^2-n+1)/l$ and $l^2>n+1$. The programs enclose both
quantities in the ball of radius $L(l)$ centered at zero.
If necessary halve the radial cell before repeating the test.
The following are counts of successful final cells, over the
actual pressure rows, with all corner and vertex requirements.
\[
\begin{array}{l|rrrrr|r}
  &4&5&6&7&8&\text{cells}\\\hline
 \texttt{cascade.py}&14&96&131&98&104&13972\\
 \texttt{v81.py}&0&0&0&0&97&3139\\
 \texttt{shoulder.py}&77&24&5&0&0&3016\\
 \texttt{late.py}&0&0&0&13&12&745\\
 \text{adjacent rows above}&5&6&3&2&2&366\\\hline
 \text{total strips}&96&126&139&113&215&
\end{array}
\]
Finally \texttt{joins.py} sorts the rows at fixed $(k,n)$,
checks their pressure intersections up to the smaller of
$b_k(\tau_{k-1})$ and $2/\sqrt{n+1}$, and verifies that the
short support and radius used in every row are covered.
Where an initial pressure is rounded up from the radius table,
it retests $A_n$ at the actual first pressure against the
lower-knot hazard. The adjacent rank starts at its
own pressure at the tie. Thus no rounded first endpoint creates
a gap.

\section{The initial pressure estimates and the joint substitutions}
\label{joint-pressure-comparisons}
\running{Pressure and the joint substitutions}

\subsection{Before the first dimension cut}
We spell out the three initial estimates in $S_{15}, S_{22}, S_{28}$.
Use $b\le B$ with $B=.18,.22,.25$, respectively, $z=B^2$, and
$P_*$ as in \eqref{pr-start}. In this subsection write $L=\Lambda/b^2$,
$k=\E K/b^2$, $T=tD$, $u=T-k$, $v=\E(p-1)^2/b^2$, $m=\E s$,
$r=\E\theta/m$, $h\le 1-z$. Let $w$ bound the top generalized
eigenvalue of $(Z,M)$, starting with the values in
Section~\ref{pr-repairs}. Put
\[
 l\ge\frac1{(1-z^2)(1-Bw)},\qquad
 K_1\ge\frac{1+P_*w}{1-z^2},\qquad \alpha=2/K_1-z .
\]
Then
\[
 L\le lT,\quad L\le K_1(1-y),\quad
 D+\alpha L\le1,\quad D'=D-b^2L\le1-2L/K_1 .
\]
Indeed, in the generalized eigenbasis the trace in the last bound on
$\Lambda$ before Lemma~\ref{pr-derivlemma} costs at most $bT/(1-bw)$,
or at most $(1+P_*w)W(P_*)/(1-bw)$. In the second case combine
with \eqref{pr-start}. The coefficient of $1-y$ is at most
$\nu(b+\omega)/(b\nu+\omega)$ for $\nu=(1+P_*w)/(1-bw)$.
This increases in $\omega$ and equals $1+P_*w$ at $P_*$.
The other assertions use $1+D\le y(2+b^2L)$.
As in Lemma~\ref{cp-inverse},
\[
 M/b\succeq m_0 I,\qquad m_0=[2+z(1+(1-1/K_1)L)/(1-Bw)]^{-1}.
\]
In particular $T<A$ gives the next bound $w'=B+\sqrt{A/m_0}$.

Use $\mathcal J$ and \eqref{cp-retained}, which require no dimension
restriction. Put $H=\operatorname{Cov}(q,s)/b^2$,
$j_0=\mathcal J(\theta-rs)/b^2$. Then
\[
 \mathcal J(s)/b^2\le u/h,\qquad
 0\le H\le L+\sqrt{Lu/h},\qquad
 (1-5B/8)j_0\le 4k/3+BH .
\]
For the second estimate use $\mathcal J(P,s)/b^2=H-mL$.
For the third use \eqref{pr-ground} at $\chi-r$, replacing
$s^3$ by $5mq/4+(s-m)^2(s+m)$ and using
$2\E q(\chi-r)^2\le b^2j_0$.
For $r\le R$ and $L\le lT$, Cauchy on $k,u$ therefore gives
$\mathcal J(\theta)/b^2\le JT$ with
\[
 J=\big[4/3+B(l+\sqrt{l/h})\big]
             [(1-5B/8)^{-1}+3R^2/(4h)] .
\]
One may round $J$ upwards. By \eqref{pr-angle-start},
\[
 T\le\sqrt{.62 kD'}+B\sqrt{JLT}+zL.
\]
Hence $T^2\le\tau kD$ for
$\tau\ge .62/(1-B\sqrt{Jl}-zl)^2$ when the unsquared denominator
is positive. Also $T<A$ if
$c=\alpha-2z/A>0$ and $.62+zJ/c<A$.
Indeed if $T\ge A$, divide by $\sqrt T$, use Cauchy on
$D,cL$ and obtain
$\sqrt T\le\sqrt{(.62+zJ/c)(1-2zL/A)}+zL/\sqrt A<\sqrt A$
by the tangent inequality. The bounds on the mean and its ratio are
\[
 \begin{aligned}
 L&\le\min(K_1/2,l\tau/(1+\alpha l\tau)),\\
 m^2&\ge1-z[1+(2-1/K_1)L+\min(A,(1-\alpha L)\tau/4)/h],\\
 r&\le(B/m)[1+(A/h)(1+zJK_1/(4h))].
 \end{aligned}
\]
Use $\Var(s)/b^2\le L+u/h$, $u\le\tau D/4$, and complete in
$\sqrt L$ in
$(1-ab)(\E\theta-a)=bT-2a\Lambda-\mathcal J(P,\theta)$,
retaining $y\le1-L/K_1$.

Here are sufficient successive values. Use $h=.967$ for the first
three lines and $.951$ for the others. An omitted $\tau$ uses only
the other branches of the minima.
\[
\begin{array}{cc|ccccc|ccc}
 w&R&l&K_1&J&\tau&A&L< & m> &r<\\\hline
 2.70&1&1.95&4.083&3.692&3.02&.940&1.600&.932&.41\\
 1.61&.41&1.41&2.839&2.270&1.56&.750&.888&.956&.343\\
 1.43&.343&1.35&2.634&2.180&1.48&.734&.816&.959&.338\\\hline
 3&1&2.95&4.461&4.62&-&1.32&2.231&.832&.73\\
 2&.73&1.79&3.308&3.21&4.18&.97&1.45&.906&.53\\
 1.68&.53&1.591&2.939&2.72&2.87&.884&1.18&.920&.49\\
 1.60&.49&1.547&2.847&2.637&2.69&.863&1.12&.923&.476
\end{array}
\]
On the last line improve $m$ to $.931$ using
$\Var(s)/b^2\le.75L+1.5u/h$ by weighted Cauchy and
$u\le .64^2\tau(1-\alpha L)-.28L/l$
by the tangent to $T-T^2/(\tau D)$ at $.64\tau D$.
Both endpoints $L=0,1.12$ suffice. The new ratio bound below
gives $r<.465$. The respective final $w'$ are below $1.412,1.58$.

For $B=.25$ set $h=1-z$, $j_2=128/81,\ j_3=14/45$.
Completing $B\sqrt{Lu/h}-4u/3$ gives $j_0\le j_2T+j_3L$.
Keep both terms of the triangle bound, giving
\[
 T\le\sqrt{.62kD'}+
 B\sqrt{L-1.5v}(\sqrt{j_2T+j_3L}+R\sqrt{u/h})+zL.
\]
Combine $k,u$ first. The previous test for $T<A$ works with
$c=2/K_1-zR^2/(.62h)-2z/A$ and $J=j_2+lj_3$.
Suppose the actual top generalized eigenvalue $w$ is in $[1.70,3.2]$.
Take equality in $l,K_1$, $R=1$, $A=.94+.45(w-1.70)$.
Then $K_1/A<3.2$ and
\[
 (A-.62)(2-zK_1/(.62h)-.40)>zK_1J,\qquad
 (w-B)^2(1-Bw)>A[2-2Bw+z(1+K_1)/2].
\]
The first difference is concave, so check both ends.
The cubic difference has positive Bernstein coefficients on this
interval. The first inequality gives $T<A$, the second $T>A$ by
the top direction and $L\le K_1/2$. Thus $w<1.70$ and $T<.94$.
Use $l=1.746$, $K_1=2.98$.

For $\eta>\beta>0,\ \phi>0,\ \phi+\eta<1$ put
\[
 U=\tfrac z4(j_2/\phi+R^2/(h\beta)),\quad
 R_0=.62/(4\eta),\quad C=1/(1.5U)+1/[2h(\eta-\beta)] .
\]
Young's inequality with costs $\eta k,\phi(T+j_3L/j_2),\beta u$
gives $(\eta-\beta)u+1.5Uv\le R_0D'+A_1L$, where
$A_1=U+z+\phi j_3/j_2-(1-\phi-\eta)/l$.
Thus $\Var(s)/b^2\le(\sqrt v+\sqrt{u/(2h)})^2\le C(R_0D'+A_1L)$.
Use $D'\le1-2L/K_1$ and the endpoints $0,K_1/2$ for $L$.

To sharpen $r$ in either of the two larger pressure ranges use
\[
 Q\E\theta=a(Q-\Lambda)+bT-b^2rH-\mathcal J(P,\theta-rs).
\]
If $r\ge .465$ at $B=.22$ or $r\ge.55$ at $.25$, then
$\sqrt{L(J_0T+BH/(1-5B/8))}-rH$ decreases in $H$, by $L\le lT$,
where $J_0=(4/3)/(1-5B/8)$. Use $H=0$ in this upper bound.
For $Q\ge Q_0$, put $c_0=(1-1/K_1)/(hQ_0)$.
The inequality $1/Q\le1/h+b^2c_0 L$ follows from the bound on
$1-Q$. Completing in $\sqrt L$ gives
\[
 r\le\frac Bm\left[1+\frac Ah+
 \frac{(B/Q_0)^2J_0 A}{4(1/K_1-z(Ac_0-1/2))}\right].
\]
At $.22$ use $Q_0=.916$. At $.25$ the choices
$(R,\phi,\beta,\eta)=(1,.14,.18,.42),(.58,.13,.09,.43)$
give $m>.91,.916$ and $r<.58,.56$ with
$(A,Q_0)=(.94,.875),(.89,.884)$ respectively. Between these
steps, $R=.58$ gives $T<.89$ by the test above and
\[
 T\le .62D'/[(1-B\sqrt{lJ}-zl)^2-zR^2l/h]<4.824D'
\]
by combining $k,u$ again. Hence $L<1.27$, justifying the improved
$Q_0$. Now $w'<1.65$ and $l$ can be lowered to $1.71$.
At either $.22$ or $.25$, on a top unit eigenvector of $N$ let
$n_0$ be its eigenvalue, $\zeta,\mu$ the quadratic forms of $Z,M$.
Then $\zeta\ge(1-bw')n_0$, $\mu^2\le(1-n_0)\zeta$
and $bT\ge(\zeta-a\mu)^2/\mu$ by Cauchy. Writing
$v_0=\sqrt{\zeta/(1-n_0)}$, this forces $n_0<.56,.65$,
respectively, since already at those thresholds
$\zeta(v_0-B)^2/v_0>BA$ and increases thereafter.
Finally $d\le(2+b^2L)/(b^2y)-2$ gives $d\le123$ above $.18$
through $.22$, and $d\le83$ above $.22$.

\subsection{The two uses of the odd form}
Here $B=ab$, $v=\E P^2$ again. We derive the normal bound of
\archivefile{src/V276.md}{V276} used in Sections~\ref{pr-bulk}
and~\ref{pr-terminals}. Assume the odd gap $1+\sigma$.
For any odd vector $V$,
$\mathcal U(V)\ge\sigma\E|V-(\E VY^\top)\Sigma^{-1}Y|^2$
by the projection proof of \eqref{pr-shift}. Indeed $\mathcal U$
kills position, and on its $L^2$ complement the added matrix
$bF^{-1}-b^2(bF+\sigma\Sigma)^{-1}$ is positive.

Write $B_0=F\Sigma^{-1}$, $\rho\ge\|U\|$, $K\ge\|\Sigma^{-1}\|$,
$S_+\ge\|\Sigma\|$, and
$M_*=B_0:(N-aF)/(bD)\le\gamma+(1-g)b^2\kappa$.
The last bound follows from \eqref{trace-correct} and
$\tr B_0 C_0\ge gb\,c$ by \eqref{pr-inverse}.
For $0\le\omega<1$ define
\[
 l=1-\omega,\quad h=1+\omega-b^2/4,\quad
 \tau=l+b^2/4,\quad d_*=l\tau+b^2/8,\quad
 Z=\tau P-L/(4y),\quad V=(h-L/(4y))\nu .
\]
Here $L$ is the centered shell in Section~\ref{pr-projection}.
Put $m=\nu\cdot(\nu-B_0Y)$, $f=(Y^\top B_0Y)^\circ$,
$j=\E Pm$. The rotation divergence makes $\E L\nu Y^\top$
symmetric. Pairing $\mathcal L(YY^\top)$ with $L$ gives
\[
 \E L\nu Y^\top=a[\E PYY^\top-(N-aF)] .
\]
Also $\E(L-BP)f=2a(c+j)$ by integration by parts. Indeed in
$\E X\cdot B_0Y$ the skew part integrates to zero, since for skew $J$
one has $\E p\nu^\top JY=0$ by testing
$\operatorname{div}_\gamma(\Pi JY)=b\nu^\top JY$ against $L$
and using the same rotation identity.
Consequently $l\E Pf=b(c+j)/2+\E Zf$ and
$\tau j=\E Zm+b(bD M_*-\E Pf)/4$. Eliminating $j$ yields
\[
 d_*\E Pf=b\tau c/2+b^3 D M_*/8+\E Z(\tau f+bm/2).
\]
By even stability on $f$,
$\|f\|_2\le2(1+\delta)\sqrt c$,
$\delta=K^2S_+^{5/2}\rho\sqrt c/2$,
since $\Pi B_0Y=\Pi(B_0Y-\nu)$ and
$|B_0-B_0^\top|\le K^2S_+^2\rho c$. Also $\|m\|_2\le\sqrt c$.

In the form $\mathcal U\oplus\mathcal J$, the pair $(V,Z)$ differs
from $\mathbf A+\omega\mathbf D_1$ by $(0,-\omega p)$, a null
vector by the identity for $\mathcal J$ following
Lemma~\ref{pr-odd}. By \eqref{pr-sum} and the constant pairings
in Appendix~\ref{aupolar},
$\langle\mathbf A,\mathbf D_1\rangle=\Gamma-2\Lambda$
and $\|\mathbf D_1\|^2=\Gamma$. Hence
\[
 \mathcal U(V)+\mathcal J(Z)
   =\eps[2s_0+2\omega(\gamma-2\lambda)+\omega^2\gamma].
\]
In the odd projection the mixed term after division by $\sigma\eps$
is $h(\E Pf-bDM_*)/(2bD)$, exactly as in
Appendix~\ref{aulast-even} with $h_0$ replaced by $h$.
The pure shell term is unchanged. Indeed $\E L^2\ge2a^2(D-v)$,
$|\E PYY^\top|\le2\sqrt{S_+v}$ by even stability on quadratic forms,
and $|N-aF|^2\le S_+\rho b\gamma D$, giving the lower bound
\[
 \Psi=(1-v/D)/8-(KS_+/16)(2\sqrt{v/D}+\sqrt{\rho b\gamma})^2 .
\]
Insert the formula for $\E Pf$. Since $\E Z=0$, for
$H=\tau f+bm/2$ the remaining terms satisfy
\[
 \frac{\mathcal J(Z)}{\sigma\eps}+\frac{h\E ZH}{2bDd_*}
 \ge\frac{2}{\sigma\eps}\E\left(Z+\frac{\sigma bh}{8d_*}H\right)^2
   -\frac{\sigma h^2}{32Dd_*^2}\E H^2 .
\]
Use $\|H\|_2\le[2\tau(1+\delta)+b/2]\sqrt c$ and $c=b^2D\kappa$.
Thus for every $0\le\omega<1$,
\begin{equation}\label{pr-joint-shift}
 \begin{aligned}
 \frac{2s_0+2\omega(\gamma-2\lambda)+\omega^2\gamma}{\sigma}
 &\ge h^2\kappa-\frac{hl\tau}{2d_*}M_*+\Psi\\
 &\quad +b^2\kappa\left\{\frac{h\tau}{4d_*}
 -\frac{\sigma h^2}{32d_*^2}[2\tau(1+\delta)+b/2]^2\right\}.
 \end{aligned}
\end{equation}
In particular this is a new necessary inequality for the actual
$s_0$. It may be used to bound $\kappa$ before testing the shear
$\mathbf C$. Adding the two lower bounds on a common norm would
require a different argument.

\paragraph{The substitutions for C--F}
Use $\omega=.15$ and $\sigma=.40$ in \eqref{pr-joint-shift}.
Lemma~\ref{pr-entrylemma} and Appendices~\ref{aupolar}
and~\ref{augrad} give the common ceilings
\[
 (b,D,\gamma,\lambda,\kappa,K,S_+,\rho)
 \le(.22,.216,.604,.306,.50,1.10,1.013,.36).
\]
Hence $\delta<.017$ and $\Psi>.113$ by $v/D\le.153b^2$,
$2\sqrt{v/D}<.173$ and $\sqrt{\rho b\gamma}<.219$.
With $g\ge.49$ one has $M_*\le\gamma+.51b^2\kappa$.
Here $hl\tau/(2d_*)\le.575$, and
\[
 \frac{h\tau}{4d_*}(1-1.02l)
 \ge\frac{1.1379(1-1.02\cdot.85)}{4(.85+.0484/(8\cdot.85))}>.044 .
\]
The subtracted coefficient in braces is at most
$.40(1.15)^2[2(.8621)(1.046)+.11]^2/[32(.85)^4]<.116$.
Since $1.1379^2-.072(.0484)>1.291$, this proves
\begin{equation}\label{pr-CF-price}
 1.291\kappa+.110\le5s_0+1.38125\gamma-1.50\lambda .
\end{equation}

To recover the tabulated $k$, now write $B=b_*^2$ for the
squared upper pressure endpoint and $x=b^2$.
For $s_0$ use the upper bound $s$ of Appendix~\ref{aupress}
with $x,\kappa$ in place of $B,k$. Indeed \eqref{pr-shell}, \eqref{pr-g297} and
$2v\le\Lambda$ give the coefficient $-(y/2+1/8)$ of $x\lambda$
before rounding. In $5s$ the terms proportional to $xD$ are
$5xD[2\beta_2\gamma+(.5-2\beta_2)\lambda]$.
Bound these first using the entry ceilings and $x\le B$.
The rest increases with $x$ after inserting
$\gamma=g+r+\alpha-(2-g)x\kappa$, since the combined
$\gamma$ coefficient is negative, $\gamma\ge .492-1.508B(.50)>\lambda$ and
$g^2>\beta_0\lambda$. Thus set $x=B$.
In C weaken $1.291$ to $1.28$ and drop the nonpositive
$r,\alpha$ contributions. In D--F drop the nonpositive
$\alpha$ and $-.019(.31-\lambda)z$ terms, using $z<.465$ in
the $rz,Dz$ terms. With $A_C=-.91635$, $A_D=-.872878$
put $K_C=1.28+.06024 A_C-.006$ and
$K_D=1.291+.0729872 A_D-.075(.0484)$. Then
\[
\begin{aligned}
 K_C\kappa
 &\le 1.145+.04881+.494 A_C-1.8238\lambda+.049D+.06z,\\
 K_D\kappa
 &\le 1.14+5Bg^2+g A_D-(1.50+5B(1.6205))\lambda\\
 &\quad+[A_D+5(.104+.0308(.465))]r+.06465z\\
 &\quad+5[B(.326(.604)+.174(.31))+.00495(.465)]D .
\end{aligned}
\]
Division gives the stated bounds in C and D--F, respectively.

\subsection{Dependence on pressure in the final comparison}
In the notation of Appendix~\ref{aupress-terms} put $x=b_{\rm actual}^2$,
$B=b_*^2$, $e=x\kappa$, so that
$\gamma=g+r+\alpha-(2-g)e$. Use the endpoint $B$ in the dual and
in $C_a,C_b$. In the remaining terms keep the actual $x$, including
the positive term $t^2xV^2(\gamma-\lambda)/2$ and the signed term
$-qx\gamma/2$.
In the normal bound the first term is $g^2x$ and the last term
is $e n_2$, where $n_2$ is the coefficient of $Bk$ in the displayed
$\widehat N$. In A and B use $n_2=V^2+1.05BD-.545x$.
In A use $u_1=.505e-\alpha/2$ and $e$ for $Bk$ in $A_0$.

For clarity, these normal estimates come from the expansion in
Appendix~\ref{aupolar}. The chord of $\xi(\xi-a)$ on $[gb,\rho]$
in the mixed term, and \eqref{pr-alpha}, give
\[
 \begin{aligned}
 \mathcal N\le{}&g^2x+b(\rho+gb)r_g+b(\rho+gb-a)\alpha_g\\
 &+e\{\|G\|^2+K e D-[g^2+2g(y-g)]x\}.
 \end{aligned}
\]
Here choose $\rho=a+h_+$ with the applicable upper bound $h_+$ for
$(\|U\|-a)_+$. In E--J the first slope dominates both. In all rows
one may use
\[
 N\preceq w_0 F,\qquad
 w_0\ge\max\{gb+Kc/(gb),\rho+Kc/\rho\}
\]
by conjugating $N,F$ by $S^{-1}$ and bounding $J_0\preceq KcI$.
In checking the two endpoints replace $\rho$ by $b_*+h_+$,
$gb$ by $gb_*$ and $c$ by $B\kappa_+ D_+$, since $c\le b^2\kappa_+D_+$
on the lower endpoint and we may enlarge the spectral interval at
the upper endpoint.
The loss in the lower bound on $\operatorname{Sym}G$ beyond $a-gb$
is at most $S_+K\rho c/4+\|F^{-1}\|c/8$, by the Sylvester and
positive contraction estimates of Appendix~\ref{augrad}.
In I and J retain $1-y\ge .575\gamma D$ in this comparison.
For example, in J use $(h_+,K,S_+)=(.153,1.07,1.016)$,
$\kappa_+=.46$. The coefficient of $D$ after division by $b$ is
at most $(.11(.25)+2.071/8)(.46)-.575(.44658)<-.125$.
The constants for $w_0$ and $\mathcal N$ then follow by
substitution as in Appendix~\ref{aupolar}.

Normalize $\mathcal T$ by $160C$ with $C=a_1+j/2$, $a'=a_1/C$.
Put $\mu=.38$ in H and zero elsewhere. After inserting the bound on
$s_0$ the coefficients of $w,\mathcal N$ are
\[
 W=2(1-a'd),\qquad Q=1-\mu+a'(q-pt).
\]
In particular the negative normal term in H is combined
\emph{before} replacing $\mathcal N$ by its upper bound.
Let $G_+,L_+,k_+$ bound $\gamma,\lambda,\kappa$ on the actual domain.
Set $\eta=.55$ in A and zero otherwise, $n_-=-.545B$ in A and B,
$n_-=\min(0,n_2)$ otherwise, and
\[
 \begin{aligned}
 w_+&=1-g+(\beta_2)_+D_+,\\
 U&=-1/2-j/(4C)+a'(p^2/2-p+t^2 B V_+^2/2)+WBw_+,\\
 M&=-.505-.09(1.48)(.44(.505)-.0484)/.348,\\
 R&=-(2-g)U+Qn_-+W\eta M,\qquad H_j=((2+j)^2/32-j/4)/C.
 \end{aligned}
\]
Here $V_+$ bounds the displayed scalar $V$. Treating $\gamma$
temporarily as independent, its coefficient is at most $U$.
The derivative in $e$ after restoring $\gamma$ is at least $R$
at fixed $x,\kappa$ in all other terms. In A this includes the
$u_1$ and $A_0$ derivatives. Thus the total $\kappa$ slope is at
least $xR-.18(.087)W\eta$, including the $Z_1$ derivative.
For the $x$ slope one has the lower bound
\[
 Q(g^2-\Delta)-a'qG_+/2-(\beta_0-H_j)L_++R\kappa,
 \qquad
 \Delta=\begin{cases}.545Bk_+&\text{in A and B},\\0&\text{otherwise}.\end{cases}
\]
Indeed $\gamma-\lambda\ge0$ for the explicit $x$ derivatives,
and $\Delta$ pays for the second factor of $x$ in $-.545ex$.

Use the $D_+,\gamma_+$ of Appendix~\ref{aupolar},
$L_+=.29,.30,.306,.31$ on the four pressure strips, lowered to
$.16$ in F, and the following sharper data where applicable.
\[
\begin{array}{c|cccccccc}
 &A,B&C&D,E&F&G&H&I&J\\\hline
 k_+&.986&.50&.46&.46&.32&.312&.312&.46\\
 V_+&.22&.222&.197&.197&.123&.14&.158&.183\\
 h_+&.115&.135&.14&.14&.060&.080&.120&.153
\end{array}
\]
Substitution gives $W>.096$, $Q>.826$, $U<-.530$ and $R>0$.
Outside H the $x$ slope exceeds $.047$ even on dropping $R\kappa$.
Increase $x$ to $B$ first. The $\kappa$ slope at $B$ exceeds $.0062$,
so increase $\kappa$ to the displayed bound in Appendix~\ref{aupress}.
In H reverse the order. The $\kappa$ slope exceeds $.043$ even
at $x=.0484$. Its new value $k_m(\max(\lambda,.16))$ lies between
$.15175$ and $.34$, so $\gamma>\lambda$ remains valid and the $x$
slope exceeds $.074$ retaining $.15175R$ since $.485-1.075(.31)=.15175$. For $\lambda\le.16$ the
remaining slope in $\lambda$ is at least
\[
 2a'p-B(\beta_0-H_j)-WBw_+-a't^2BV_+^2/2-T_0>.058 .
\]
This justifies the last replacement in H. All derivatives here
apply to the sum, so no individual signed term requires a second
copy of the same estimate.

\subsection{Two details in the reciprocal estimates}
In \archivefile{src/T264.md}{T264}, Section~2, the local difference
is convex. Indeed with $e=.020$, $g=.494$, $b_*=.20$, $K=1.05$,
$\rho=.270+.8r$, $m=.111+.6r$, the difference
\[
 (.109+.46r)^2-(gb_*)^2-b_*(\rho+gb_*)r
 -2e(\rho-b_*)\rho-Ke^2r/.444-2em^2
\]
has quadratic coefficient $.0116$, positive linear coefficient and
constant above $.00087$. The desired inequality therefore holds
through $.075$. After the breakpoint one can use the global
$(\rho,m)=(.332,.156)$ and $D\le.24$ as there.

For the scalar covariance tests in T261, T264, T267 and T271c one
can use, with $B=ab$,
\[
  1+q\ge1+\frac{(p-B)^2}{1-B+D}
  \ge1+\frac{(1-B)^2}{1-B+D}-2|P|.
\]
This follows by trace Cauchy and the tangent at $P=0$.
In particular at $b\le.22$, $D\le.0676$ the constant term exceeds
$1.888$, as needed in T267. With $X=[S,U]$ and
$I_c(\phi)=\tr(\Sigma J_0\phi(U))$, the mean of
$f=\nu^\top(U-aI)\nu$ there satisfies
\[
 \frac{\E f}{bD}
 =g(1-e_b)+r_g-ye_b+
 \frac{I_c(\xi-a)}{bD}-\frac{|X|^2}{2D}\le g+r_g.
\]
Here cyclicity in the term $\tr(UN)$ gives the commutator correction
by \eqref{pr-inverse}. For the upper bound use
$(\|U\|-a)_+/b\le y+g$.
The quadratic multiplier in \eqref{pr-polar}, after replacing
$L_0$ by $U$ and recentering at $U-aI/2$, is symmetric. Hence the
skew part of $A/p-U\Pi$ gives the unused norm
$\E|\Pi U\nu|^2/2$. It enters once in this completion.

\subsection{A common calculation for the intermediate bounds}
\label{joint-pressure-fits}
The next comparisons give an alternative to the moving faces used
between the initial contractions and Lemma~\ref{pr-entrylemma}. In
particular one can avoid the final moving width in $S_{29}$, the
one-parameter interpolations in R257 and R263--R272, and the harmonic
tangent in $S_{30}$. We give the calculation and the rational tests
for its signs. Here $b\in[b_-,B]$, with $b>0$, $S_+\ge\|\Sigma\|$,
$y\ge Y$, $1-y>\ell\gamma D$, $\lambda\le L$ and
$D_{\min}\le D\le D_m$. The columns in the next table give
$B,g,Y,\ell,D_m,L$, then the entering ceilings on $\gamma,\kappa$,
the available odd gap parameter $\sigma$, and finally the conclusions
in order. A dash uses no gap. The symbols $G,k,l,E$ in the last
column denote upper bounds on $\gamma,\kappa,\lambda$ and a lower
bound on $(1-y)/(\gamma D)$, respectively. Read the rows within
each group in order, with the intervening support and dimension
comparisons below.
\[
\begin{array}{cccccc|ccc|l}
 B&g&Y&\ell&D_m&L&G&k&\sigma&\\\hline
 .18&.494&.5&.46&.366&.453&.743&1.71&-&G{<}.607,\ l{<}.31\\
 .18&.495&.5&.46&.30&.31&.607&1.27&-&G{<}.604\\
 .18&.495&.8&.575&.24&.31&.604&1.087&-&G{<}.572,\ l{<}.29\\\hline
 .22&.490&.5&.367&.427&.539&.89&1.592&.23&G{<}.70,\ k{<}1.10,\ l{<}.39\\
 .20&.492&.675&.367&.427&.539&.89&1.22&.30&G{<}.65,\ k{<}.65,\ l{<}.33\\
 .20&.492&.675&.367&.28&.33&.65&.65&.30&E{>}.607\\
 .20&.493&.78&.607&.28&.33&.65&.65&.40&k{<}.50\\
 .20&.494&.78&.607&.244&.33&.65&.50&.40&G{<}.585,\ l{<}.30\\
 .22&.490&.675&.367&.427&.539&.89&1.22&.30&G{<}.665,\ k{<}.745,\ l{<}.34\\
 .22&.492&.675&.367&.313&.34&.665&.745&.30&E{>}.579\\
 .22&.492&.77&.579&.313&.34&.665&.745&.40&k{<}.46\\
 .22&.492&.77&.579&.313&.34&.665&.46&.40&G{<}.604,\ l{<}.306\\\hline
 .25&.486&.5&.373&.443&.633&1.037&1.123&.34&G{<}.98,\ l{<}.60\\
 .25&.486&.67&.373&.443&.60&.98&.954&.40&G{<}.70,\ k{<}.60,\ l{<}.37\\
 .25&.486&.76&.373&.34&.37&.70&.66&.59&k{<}.45\\
 .25&.486&.76&.373&.34&.37&.70&.66&.49&k{<}.45\\
 .25&.486&.76&.373&.34&.37&.70&.45&.49&E{>}.583\\
 .25&.490&.76&.583&.30&.37&.70&.45&.49&G{<}.61,\ l{<}.31
\end{array}
\]
Use $S_+=1.009,1.011,1.013,1.016$ for $B=.18,.20,.22,.25$.
The left endpoint is respectively $0,.18,.20,.22$, except that
the first row at $.22$ covers the whole interval from $.18$.
Use $D_{\min}=.11$ in the second of the two parallel tests for
$k<.45$ and zero elsewhere.

Consider closed rectangles $[\gamma_-,G]\times[k_-,k]$. By
\eqref{pr-inverse}--\eqref{pr-alpha}, writing $e=B^2 k$,
\[
 g_0=g-(2-g)e,\qquad R=G-g_0,\qquad
 \gamma\ge g_0+\frac{(g-e)^2D_{\min}}{1-g(1+D_{\min})}.
\]
Raise $\gamma_-$ accordingly and discard empty rectangles. If
$(g-e)^2\ge\ell R^2$, let $d$ be the smaller of $D_m$ and
\[
 \frac{(1-g)R}{(g-e)^2+(g+\ell G)R}.
\]
Otherwise put $d=D_m$. In both cases $D\le d$, since the displayed
fraction with $\gamma$ in place of $G$ is increasing up to $R$
in the first case. Discard $d<D_{\min}$. Put $c_*=ed$,
$\beta=2+B^2(1+Ld)$, $T=S_+\beta$. The floor test after
\eqref{pr-alpha} uses $D_m$ in place of $d$.

To bound the largest eigenvalue of $U$, choose $\omega$ at least the
nonnegative root of
$(g+\ell G)\omega^2+2(g-e)\omega=R$, with $\ell\omega^2<1$.
Choose $h>B\omega$ so that, at $v=Y,1$,
\[
 (h+B(v-g))(h-Bv\omega)^2>
 B(1-g)\omega^2 K,\qquad K=[1+h(B+h)]/(1-c_*).
\]
Then $\|U\|<a+h\le\rho=B+h$ and $\|\Sigma^{-1}\|\le K$.
Indeed $I_0((\xi-gb)(\xi-a-a\omega)^2)\le b(1-g)\omega^2$
by expansion. The top summand alone excludes excess at least $h$
by log concavity in $v$, monotonicity after dividing by $b$, and
the increasing ratio of the left side to $1+h(B+h)$ for $h>B\omega$.
Use \eqref{pr-inverse} with the actual excess to start this comparison.

With $l_1=Kc_* /(2gB)$, $l_2=Kc_* /[2(h+BY)]$, take
\[
 m^2=S_+K\min_{\alpha}(1+\alpha)
 \max\left\{\max((1-g)^2B^2,l_1^2)+l_1^2/\alpha,\
                 (h+l_2)^2+l_2^2/\alpha\right\},
\]
where $100\alpha=5,10,15,20,30,40,50,65$.
This bounds $\|G_{\rm mat}\|^2$ for $G_{\rm mat}=NF^{-1}-aI$
by splitting $J_0$ at $KcI/2$ in the $U$ basis and using Young.
With $l=Kc/2$ the function $(x-a+l/x)^2+l^2/(\alpha x^2)$
is convex here. Half its second derivative is
$1-2al/x^3+3(1+1/\alpha)l^2/x^4$, positive since
$(a/x)^2\le1/g^2<3(1+1/\alpha)$.
Both endpoint fractions use $c\le b^2kd$. The same chord
as in the normal estimate above gives
\[
 \mathcal N\le V=(gB)^2+B(\rho+gB)R+m^2 e.
\]
Indeed the mixed traces are paid from $R-r_g$. More explicitly
$2\tr[(U-gbI)\Sigma J_0]/(bD)+z_c\le R-r_g$,
and their two multipliers are at most $B(\rho+gB)$.
Let $L_0'=F\Sigma^{-1}$ and put
\[
 X_0=S_+K\rho/4,\quad L_-=(g-X_0Bkd)_+ b_-,\quad
 L_+=\rho+X_0c_*,\quad
 w=\frac{\max(gB+c_* /(gB),\rho+c_* /\rho)}{1-c_*}.
\]
Then $\operatorname{Sym}L_0'\succeq L_-I$ and
$\|L_0'\|\le L_+$ by the Sylvester estimate. Also $N\preceq wF$
by \eqref{pr-inverse} and convexity of $x+c/x$.
In these comparisons $g>X_0Bkd$. For $b_->0$ we have $Tw\le9b_-$, so by
\archivefile{src/R255-opposite-gram.md}{R255},
$2b\operatorname{Sym}G_{\rm mat}\succeq-2b^2(1-1/T)I$.
For $b_-=0$ use $-.034I$ instead, since $T\le2.068$, $w\le.56$
and the endpoint test in $S_{16}$ applies.

\paragraph{The polar and odd bounds.}
Write $v=\E P^2$ and $X=y(\Xi+\Lambda-v)/D$ as in T259.
For the polar multiplier $s$ test the five pairs
$(100u,100s/h)=(96,14)$, $(92,13)$, $(100,10)$, $(90,19)$ and $(100,7)$.
Put $x=b_-^2$ or $B^2$, and set $w_x=2u(1-1/T)x$, replaced
by $.034u$ on the first pressure strip.
Define
\[
\begin{aligned}
 \phi&=\max\{(B+2s)^2/4+2sB,\ h\rho-2s(h+2B)\},\\
 \pi_0&=u^2 B(m^2/(8s)-L_-/2)_+,\\
 A_x&=u(2-u)V+[(1-u)^2+w_x]G+u^2Bs(k+G),\\
 p_x&=\pi_0 d(\beta G-2V)-w_x-Yx/2,\\
 C&=u^2\{\sqrt V(\sqrt{S_+K}\phi+Kc_*)+
                2s(L_++B)e\sqrt{d(K+\beta^2 kd)}\}.
\end{aligned}
\]
Skip a choice if $2\pi_0 L>u(2-u)$. Then
\[
 \gamma-X\le \max_x[A_x+p_x\lambda+C\sqrt{\lambda/2}].
\]
For $\gamma-X-v/(4D)$ one may replace $p_x$ by $p_x-x/8$.
This is the completion in
\archivefile{src/R270-covariance.md}{R270}, valid here also on the
smaller strips. In \eqref{pr-polar} use $L_0'$ and the multiplier
$H=G_{\rm mat}^\top G_{\rm mat}$. The fit must also be changed.
Expanding with $L_0'(I-N)=M+bC_0$ gives
\[
 \E|A-L_0'\Pi|^2=(\kappa+\gamma-\lambda)\eps
   -b\tr(C_0 F^{-1}C_0).
\]
The covariance, after adding
$2sa^2$ under $\E P$, factors as
\[
 \langle G_{\rm mat}\nu,
 [(L_0'-aI)L_0'-2s(L_0'+aI)+C_0\Sigma^{-1}]\nu\rangle
 +2s\langle C_0F^{-1}\nu,(L_0'+aI)\nu\rangle.
\]
Thus $\phi$ bounds the scalar polynomial by its vertex and upper
endpoint, since $h>4s$. For the second term use
$\E|C_0F^{-1}\nu|^2\le c^2(K+\beta^2c/b^2)$.
The trace from \eqref{r27} gives
$|G_{\rm mat}|^2/D\le\beta\gamma-2\mathcal N$.
Use $3/(1+d)-1/2\ge K$ in V271. Combine the coefficients on
$\mathcal N$ before raising it to $V$. The remaining dependence
on $b^2$ is affine, which explains the two $x$ tests.

To exclude a rectangle, it suffices to pass any one of the
following tests at both endpoints $x$ for a single pair $u,s$.
Let $F_x(p,I)$ be the maximum of $A_x+pl+C\sqrt{l/2}$ on $l\in I$,
using endpoints and the vertex in $\sqrt l$.
\begin{enumerate}
\item For a proposed upper bound on $\gamma$, exclude if, with
$Q_*=\sqrt{G/2}$,
\[
 \gamma_->Q_*+A_x+p_xG/2+C\sqrt G/2
       +(p_x+C/(2\sqrt G))^2 GQ_*/4 .
\]
Indeed $X\le\sqrt{2\lambda(1-\lambda/G)}
\le Q_*-(\lambda-G/2)^2/(GQ_*)$. Tangent the square root in
the polar at $\lambda=G/2$ and complete once.
\item For a proposed upper bound $l$ on $\lambda$, exclude if
$l>(1+B^2/8)/4+F_x(p_x,[l,L])$ by T225.
\item Whenever $\sigma>0$, exclude if
\[
 F_x(p_x-x/8,[0,L])<
 \sigma(m_k k_-+\Psi)/2-1/4+(1/2-\sigma/4)\gamma_- .
\]
Use the odd estimate above at $\omega=0$, evaluating $\Psi$ at
$v/D=B^2L/2$, $\gamma=G$, $b=B$, and take
\[
 m_k=(1-B^2/4)^2-B^2\{(1-2g)/4+
  \sigma[2(1+B^2/4)(1+\delta)+B/2]^2/32\},
\]
with $c_*$ in $\delta$. This uses
$2s_0=(1-v/D)/2+\gamma-2X$ on the same contact.
\end{enumerate}

For the $E$ tests set $E_0=\max_xF_x(p_x,[0,L])$.
When $\gamma_->E_0$ we have
\[
 z=\lambda/\gamma\ge z_0=
 [1-\sqrt{1-2(\gamma_--E_0)^2/G}]/2,
\]
with negative radicand excluding the rectangle.
In $S_{24}$ use $(p,\mu)=(1.10,.649)$, or $(1.106,.636)$
at $B=.25$. If $m=(g/G)[1-e/(g^2(1-c_*))]$, put
\[
 P_0=1-\frac{p+B}{1+pw}\left(w+\frac{gB-wm}{1+pgB}\right)
 -\frac{B(1-z_0)}p\left(\frac{(1+pB)^2}{(1+.47pB)^2}-1\right).
\]
Then use $\min(P_0,(P_0+Bz_0/\mu)/(1+B/\mu))$ as lower bound.
Indeed on the spectral measure with weights $F(W-aI)^2$
in the $W=F^{-1/2}NF^{-1/2}$ basis, the mean of $gb/W$ is at
least $m$ by the inverse estimate in $S_{13}$. Chord the concave
function $(1-bW)/(1+pW)$ in $1/W$ at $gb,w$. The predictor
$(NF^{-1}-aI)(I+pNF^{-1})^{-1}$ in the damped Schur inequality
gives precisely the resulting spectral average plus the residual
pairing bounded below by the last term, using
$\operatorname{Sym}(NF^{-1})\succeq.47 bI$. This retains the
same residual throughout.

For each test use the entire rectangle permitted by the current
bounds, starting $\gamma_-$ at $g-(2-g)B^2k$ and $k_-$ at zero,
and raise the appropriate lower endpoint for a proposed $G$ or $k$.
After each conclusion use its new ceiling in the next test.
A test for $l$ restricts $\lambda$ only in the second comparison.
In any rectangle one may also use the third comparison when the
gap is available. Bisect a remaining rectangle in $\gamma$ if
$4(G-\gamma_-)>k-k_-$, otherwise in $\kappa$, using its original
endpoints for bisection. For reproducibility round $\omega,d,m^2,K,
V,\sqrt{S_+K},\sqrt V,s,\phi$ and upper square roots in $C$ and
$F_x$ upwards to multiples of $10^{-8}$. Use the same upward
rounding for the roots in $\Psi,\delta$. Enclose each individual
square root first between the two consecutive multiples of
$10^{-16}$ beginning at its floor, using these enclosures also in
the first comparison and for $z_0$. Compute $\omega$ as $R$ divided
by $g-e+\sqrt{(g-e)^2+(g+\ell G)R}$ using the lower root bound.
The width $h$ is the upper
endpoint after twelve bisections on $[0,1]$, raised to $.005$ if
needed. Use exact rational arithmetic otherwise. All rectangles
close. The numbers of leaves in row order, counting separate
conclusions separately and omitting redundant $l$ tests, are
\[
\begin{array}{c|l}
 .18 &(136,1),\ 1,\ (115,1)\\
 .18\text{--}.22 &(10,4,1)\\
 .20 &(8,3,1),\ 2,\ 2,\ (7,1)\\
 .22 &(12,3,1),\ 2,\ 4,\ (10,1)\\
 .25 &(5,1),\ (25,7,1),\ 4,\ 5,\ 17,\ (84,7).
\end{array}
\]

\paragraph{The joins.}
Use the five successive rows of $S_{16}$, the five of $S_{23}$
and the first eight of $S_{29}$, respectively, with
T259, T262 and T269 for the signed pressure. For the last of
these substitutions use the unrounded bounds within each row.
For example at the eighth step the upper quotients on
$\gamma,t,k,D$ are below $1.036155,.856807,.953060,.442276$
and the displacement fraction exceeds $.373613$.
The first three sections of $S_{29}$ use $k=(\sigma/.40)\kappa$.
Consequently the entering bound before the new comparison is
$\kappa<.954(.40/.34)<1.123$. The first $\gamma,\lambda$ comparison
here gives the input to T270a directly. In the middle strip use
$\kappa<1.22(.30/.23)<1.592$ before raising the dimension gap.

On the first strip, the bound $\gamma<.607$ implies $t<.617$
by T259, and $D<.30$ by the size fraction. To pass to
$\kappa<1.27$ use $S_{16}$, Section~2, with signed coefficient
one. Indeed $m^2(1+D)\le2y$ since $m^2\le Q$ and
$1+D\le y(2+\Lambda)$. Use $.030$ in place of $.040$.
As in R256, set $h=\lambda_++\sqrt{.37\lambda_+/.967}$,
$r=.18[1+.30(t_++ .18\sqrt{2.18t_+\lambda_+})/.967]/.959$,
$\chi=108/9.7^2+7r^2/3$. With $(t_+,\lambda_+)=(.617,.31)$ use
\[
 J=(\chi t_++ .18h)[1/.8875+r^2/(\chi\cdot.967)]<1.056 .
\]
In $A_p$ use $Y_+=1.70$ and replace $.004$ by
\[
 \frac{(.09\sqrt{.31/.967}+.18r\sqrt{.31/1.934})^2}
             {4(.8055-.126^2/2)} .
\]
The ordinary bound gives $Y<1.633$. The signed bound divided by
$1-2.13(.0324)(.30)(1.71)$ is below $1.269$. This allows the
second row. Next $D<.264$ by the size fraction, so that
$S_{17}$, Section~1 gives $1-y>.575\gamma D$. Use the exterior
comparison below for $y>.80$, and row A of $S_{17}$ for
$\kappa<1.087$. After the third row $t<.60$ by T259, since
$t\ge.60$ would imply $\lambda/t<.65$. Row B of $S_{17}$ now
applies.

For size thresholds $d=.24,.20$ on this strip and $d=.34$ at
$B=.25$ retain $Y'=1-\ell Gd$ on both sides of the moment
comparison. Indeed $D\ge d$ requires
\[
 [G-g+(2Y'-g)e]\,[Y'-g(1+d)]-d(g-Y'e)^2\ge0 .
\]
The left side increases in $G$ up to the stated ceiling, by
differentiation. At $(G,k)=(.604,1.27),(.572,1.087),(.70,.60)$
respectively it is below $-.000497,-.000053,-.000744$.
All other size changes follow from the preceding size fraction.
In passing to $g=.490$ on the final strip use first $g=.489$
and $(G,k)=(.70,.45)$ to obtain $D<.30$.
The remaining dimension gates use \eqref{pr-dimension} unchanged.
For clarity, after the preliminary bounds of $S_{23}$, use T262
with $.173$ at $\gamma<.70$ to obtain $t<.70$. Its second
estimate with $.16$ at $\gamma<.65,.665,.585,.604$ gives
$t<.65,.655,.61,.62$, respectively. Likewise after the fifth
row of $S_{29}$ we have $\E\sqrt q>.94$. With $\gamma<.98,.70$ use
the second estimate in T269 with $.182$ to get $t<.82,.69$.
The last improvement to $t<.63$ is as in the main proof.

\subsection{Support estimates for the intervening comparisons}
Here is an alternative to the separate small-pressure exterior
joins. Use the notation of T263, with $s=\sqrt q$,
$t_0^2=1-ab$, $U,l$ ceilings for $u=T/D,\lambda$, and $B$ the
upper pressure. Write $N=-F_{b,q}(t_0^2,a)$,
$L(q)=\int J_a e^{-bz-z^2/2-qR_a(z)}\,\diff z$, $L=L(t_0^2)$.
Use Lemma~\ref{pr-derivlemma} throughout.
The following upper bound is useful in estimating all of the
Gaussian integrals in the proof of (263.3):
\[
 e^{-x}\le1-.967x+.361x^2\qquad(x\ge0).
\]
Indeed interpolate at zero and twice at $1/2$. The cubic remainder
is nonpositive. The linear and quadratic coefficients are
$5e^{-1/2}-4$ and $4-6e^{-1/2}$, respectively.

After the change of variable $w^2=2R_a(z)$, put
$\psi=bw(1-2y/3)+b^2yw^2/3+byw^3/3$.
The derivative bounds preceding Lemma~\ref{pr-derivlemma} give
the multiplier $e^{-\psi}$ against the Gaussian in $w$.
For $L$ or $-L'$ include also
$\int_0^1 3h^2/(1+bwh/3)\,\diff h\le1-bw/4+(bw)^2/15$.
For $s\le1.105$ use precision $2.23$ for $F_{b,qq},-L'$ and
$2$ for $L$ at $q=t_0^2$, since the original multipliers decrease
in $w$. Replace the exponential by the preceding quadratic.
For the estimates weighted by $b/B$ the upper ratios are
\[
\begin{array}{c|ccc|cc}
 B&F_{b,qq}&-L'&L&bL/B&R\\\hline
 .18&.754400&.673333&.734736&.126523&.221082\\
 .20&.731420&.645504&.710757&.123345&.211634\\
 .22&.709411&.619335&.687862&.120402&.203100
\end{array}
\]
To check each entry integrate the polynomial with $w$-weight
$w^k e^{-pw^2/2}$, $k=4,5,3$ respectively, dividing by the
integral of the weight. Use
$I_0=\sqrt{\pi/(2p)},I_1=1/p,I_{j+2}=(j+1)I_j/p$.
Use convexity in $y$ at $1/2,1$ and the Bernstein coefficients
in $b/B$ on $[0,1]$. To pass from the $L$ ratio to $bL/B$
multiply by $2/[3(2-B^2)^2]$. For $b\ge.22$ use $b=.22$ before replacing
the exponential, omitting the weight $b/B$. This gives upper
ratios $.688,.710,.817$ at $k=4$ for precisions $2,2.23,4$,
and $.620,.688$ at $k=5,3$ for precisions $2.23,2$ respectively.
These suffice for the upper damping estimates in T270.

For the last column above use $r_0=\sqrt{2-B^2}$,
$r_s=\sqrt{1+s^2}$, and put
\[
 M(s)=\frac{\sqrt\pi(r_s+2r_0)}{2r_0^3(r_s+r_0)^2},\qquad
 C(s)=\frac{2s^2(s^2+3)}{3r_0^4(1+s^2)^2}.
\]
On each of the 221 consecutive intervals $[x,z]$ of length
$.005$ starting at zero, the first two ratios $p_4,p_5$ satisfy
$p_4M(x)+(1+z)p_5^2 C(z)^2/.320<R$.
Here $M$ decreases and $C$ increases. This proves (263.2)
with radial coefficient $BR$ and angular coefficient $.080B$
by Taylor's formula and Young. Above $1.105$ use the favorable
sign since $D\le.215$, and the tail argument of T263 using
$N<.234$ and $R\ge.190$.

For $D\le d_0$ let $J,j$ be the angular bounds of T270, Section~1,
using $1-B^2 Y_0$ in place of $h_0$, $B$ for $.25$, and
$2.18,2.637,4.2$ for the initial multiplier on the respective
strips. Here $Y_0=1$ in rows 1,3,4,5,9 of the next table, and
$Y_0=Y$ elsewhere. Put
\[
 c=B\sqrt{lJ}+B^2Y_0l,\qquad
 H(u)=l+\sqrt{l[u-(u-c)_+^2/.62]/(1-B^2Y_0)} .
\]
This upper bounds $\E(s-t_0)^2(s+t_0)/\eps$ by (270.1) and
\eqref{pr-angle-start}. Averaging the preceding majorant and
using the mean derivative as in T263 gives
\[
 \frac{x_*-a}{bD}\le
 \frac{U+[B(RH(U)+.080j+B Y_0p_LU)-b_-(.1668)(U-l)]/.1316}
 {1-B(.225)d_0U/.1316},
\]
where $p_L$ is the bound on $bL/B$. Indeed
$.1316>B(.234+R(-H'(U))_+)$, allowing the endpoint $U$
by concavity. For the four rows at $.25$ use (270.2) as corrected
in Section~\ref{pr-repairs}, with the unchanged signed projection
$\chi=4(.08)/3$, replacing the lower derivative bounds by
$.1316,.1668$.
\[
\begin{array}{ccc|ccccc|cc}
 B&G&k&U&l&Y&d_0&g&D\text{ if }y\le Y&
 (x_*-a)/(bD)\\\hline
 .18&.604&1.27&.617&.31&.80&.171&.496&.16054&.920\\
 .22&.70&1.10&.70&.39&.675&.21&.49&.14275&1.075\\
 .20&.65&.65&.65&.33&.78&.195&.495&.16488&.945\\
 .22&.665&.745&.655&.34&.77&.19&.495&.17786&.998\\
 .22&.604&.46&.62&.306&.78&.19&.495&.12873&.929\\
 .25&.98&1.123&.82&.60&.67&.215&.49&.20458&1.131\\
 .25&.70&.66&.69&.37&.76&.215&.49&.19618&.883\\
 .25&.70&.66&.69&.37&.82&.11&.49&.11&.849\\
 .25&.61&.45&.63&.31&.78&.215&.49&.14875&.815
\end{array}
\]
Both final columns are upper bounds. In the penultimate column
use $e=B^2k$, $r=G-g+(2Y-g)e$ and
$D\le r(Y-g)/[(g-Ye)^2+gr]$. In rows 6 and 7 repeat this
calculation with $g=.494$ after the first comparison, and in
row 8 assume $D\le.11$. The last column applies throughout
$D\le d_0$ under $y\le Y_0$.
By Lemma~\ref{pr-refine} every row excludes $y\le Y$.
In particular rows 1,3,5 and 9 prove the support lines in
Lemma~\ref{pr-entrylemma} up to $d_0$, and beyond that the
constant lower bound already suffices.

\subsection{The mixed fit and the alternative weak-plane tests}
For the weak fit of G305 put $\ell=(aI-U)_+\sqrt{gb/U}$,
$L=S^{-1}\ell S^{-1}$, $V=L(Y\nu^\top-F)$ and $C=\E\Psi$
with $\Psi$ as in \eqref{pr-normal-fit}. Denote
$J=NF^{-1}$, $\xi=(\theta I-J)\nu$ and
$\bar D=-C_0F^{-1}\Sigma$. The change from the test centered
at $pF$ to that centered at $F$ adds
\[
 LF:\mathcal Q(P,\Psi-C)=LF:[\operatorname{Cov}(q,\Psi)-2\E P\Psi].
\]
Hence the last term in (302.3) cancels and the exact mixed identity is
\[
\begin{aligned}
 2(L:\mathcal R+LF:C_0F^{-1}\Sigma)
 ={}&-\mathcal Q(V,\Psi-C)-b LN:\bar D\\
 &+L(2F-bI-bN):\E\xi\nu^\top
     +LF:\operatorname{Cov}(q,\Psi).
\end{aligned}
\]
Use the direct sum of the two norms for the first and normal
terms, with $L_0$ in place of $J$ inside $\xi$. The squared factors
are bounded by $A_b$ and $Z_b$ of G305, respectively. In fact
the first uses $\mathcal Q(V)/\eps+X_\nu^2/.75$, the second
$\mathcal Q(\Psi-C)/\eps+.75\zeta_N$. The change back to $J$ is
a separate error. For the former factor the negative Gram term
from (302.2) is at most
$-1.48(.44u_b-.0484e_b)$ on using the tangent at $.22b$ and
nonnegativity if that tangent is negative. The remaining terms
are at most
\[
 1.03r_-+
 \frac{1.007(.095)}{.75}
 [1.15(4)(.505)r_-+(1+1/.15)(.024)^2]
 \le 1.33r_-+.00058.
\]
The positive diagonal weights in \eqref{pr-inverse} allow the
tilt at cost $(1-g)\alpha/(4g)$, and the commutator coefficient
$(1-g)(1.009)^3(1.041)^2(.295)^2/g<.11$ is absorbed in $z_c/2$.
This gives the combined charge in (305.4) with only one mixed
Cauchy estimate.

For the upper pressure strip, use the Haar average on a single
whitened plane as in V282. With the quadratic removed, the vector
in that plane is $(3|R|^2/(m+2)-2)R$, where $R$ is the coordinate
vector. Its squared norm per axis is
$(.6+1.2/(m+2))\bar\mu_6-4\bar\mu_4+4$, by the spherical second,
fourth and sixth moments. The linear angular charge is
$40qT_W/y^2$ with the weight of (282.2). The sum of angular
energies in this identity is already the trace on the full plane.
In particular no further division by $R_0$ is permitted.
For the singleton and block estimates of V281 and V283 keep
the actual pressure in the Gram product. Indeed
\[
 \Omega\|\Sigma\|\le
 \frac{1-b^2(.219-.61D)}{1-b^2/4}
 \le \frac{1-(.219-.61D)/16}{1-1/64}<1.002+.039D.
\]
The first bound uses \eqref{pr-inverse}, the second monotonicity
in $b^2$. Using $1.016$ separately on $\|\Sigma\|$ at this step
would lose the constant. For the return on sorted positive
weights $t,pt,qt,\ldots$ of V279, pad by zero. Use one if
$p\le.447$, two if $p>.447$ and $q\le.32$, otherwise three.
The rotated denominator for a block of size $m$ has factor at most
$1-.558(m-1)/(m+2)$ by $15.13/(15.13-4.30)>1.395$.
If $t'$ is the next unused weight and $u_i$ are the block weights,
then
\[
 \frac{(\sum_i u_i)^2}{m[1-.558(m-1)/(m+2)]}
 \ge 1.20\sum_i u_i^2-(t^2-(t')^2)/4 .
\]
For a singleton use $.20<(1-.447^2)/4$. Divide the difference by
$t^2$. For a pair set $t'/t=.32$ and test $p=.447,1$, obtaining
more than $.00125$. For a triple put $t'/t=q$ and test
$p=.447,1$ and $q=.32,p$, obtaining more than $.00155$.
Both differences are concave since $2/[3(1-.558(2/5))]<1.20$.
The endpoint cost telescopes. For $D\ge.011$ use
$(1.326-1.27D)^2/[4(1-1/64)]<.44$.
For $D<.011$ the singleton estimate suffices since
$.20(6.60)D<.44b^2$.

The singleton and block charges of V283 and the projected
charge of Appendix~\ref{pr-newcross} have the same right hand side. In $S_{33}$ use
the block charge for $R_e\ge S$ and the projected charge for
$R_e\le S$ on the part requiring a crossing, with $S$ as in
(33.3) of \archivefile{src/S-OPTION-33.md}{$S_{33}$}. For a direct verification of the angular
constant in case II, after substituting (312.4) and then (312.3)
in the displayed bound on $T_W$ in \archivefile{src/G312.md}{G312}, the resulting polynomial
decreases in $R$ for $0\le z\le.49$. Replace $R$ by
$.41z^2(1+1.45z^2)$. At $y=.78,1$ the polynomial subtracted
from $.225$ has positive Bernstein coefficients on each of the
four equal subintervals of $[0,.49]$. For case I use the bound
on $J$ in $S_{33}$ with $k$ from $S_{32}$, row B, and then
(312.3). Both substitutions have positive coefficients. In
particular the preliminary row B uses $\kappa\le.46$ and T272.
Equation (312.4) gives $\kappa<.731-1.627\lambda$ there since
$.693+.022(.10)+.072(.12)+.076(.347)<.731$. This allows T271b
before the narrower $\kappa<.312$ of Appendix~\ref{augrad}.
The margin from $.218+.41z^2-1.20R$ has positive
Bernstein coefficients on each of three equal subintervals of
$[0,.347]$ at $(y,R)\in\{.85,1\}\times\{0,.10\}$.

\subsection{The crossing in the projected estimate}\label{pr-newcross}
\begin{proof}[Proof of \eqref{pr-bulk-lines}]
Write $R=R_e$, $g=.49$, $Y=y-g$ and $e_b=b^2\kappa$.
Use the angular support estimate of V282 through (282.3).
The plane fraction in (282.1) needs the following refinement
from $S_{33}$, \S3. In particular the original $H_s$ there
does not suffice for the scalar comparison.

Write the requested lower bound as $A-BR$ and set
$D_0=.0676,.12$ in I, II respectively. The singleton bound
$6.39+2D-\max(36-100D,34-50D)R$ suffices through $D=.04$.
On $[.04,D_0]$ use the block bound
\[
 P_b=1.20[6.39+2D-(34-50D)R]-.0275/D.
\]
For $D<D_0$ one has $R\ge.072,.10$ respectively, so both
comparisons follow by the two endpoint tests in $D$ and
concavity. At $D=D_0$ with smaller $R$, use the following argument.
For $D\ge D_0$ the block estimate suffices above the crossing
\[
 S=\frac{A-1.20(6.39+2D)+.0275/D}{B-1.20(34-50D)}.
\]
Hence suppose $u=D-D_0\ge0$, $v=S-R\ge0$.

Since $\kappa\le.46$, we have $e_b\le.02875$ and
$\gamma\ge g-1.51(.02875)>.44658$. The entry bounds give
\[
 Y_-:=.461-.827D\le Y\le Y_+:=.51-.254D,\qquad
 h=.461+.07D\le Y+.899D,
\]
using $1-y\ge .575\gamma D$. Split $r_g=r_++r_-$ at $\xi=a$,
with $r_+$ the upper part. In the proof of \eqref{pr-excess}
the contribution of $\xi<a$ to $I_0((\xi-gb)(\xi-a))$
is at most $-D r_-/Y$. Cauchy's inequality on the other side gives
\[
 r_+\ge\frac{D(g-ye_b+yr_-/Y)^2}{Y-gD}
 \ge r_0+(a_0-1)r_-,\qquad
 r_0=\frac{.417D}{1-1.46D},\quad a_0=1+3.54D+6D^2.
\]
Indeed $.46125^2/.51>.417$, $(g+.575(.44658))/.51>1.46$,
and the coefficient of $Dr_-$ is bounded below by
\[
 \frac{.9225(1-.254D)}{(.51-.254D)(.51-.744D)}
 \ge 3.54+6D
\]
by monotonicity in $y$ and clearing the denominator. Thus
$r_-\le(R-r_0)/a_0$.

To see the improvement to the plane fraction, give each
$x_i=\xi_i/b$ weight $\Sigma_{ii}$ and put $R_0=D/b^2$.
For $z_i=(x_i-y)_+$ the mean under the probability measure
proportional to $(x_i-g)\Sigma_{ii}$ is at least
$y(g-ye_b)D/(Y-gD)\ge .899D$. The covariance of $z_i$
with the increasing function $z_i^2/(Y+z_i)$ is nonnegative.
Consequently $\sum_i\Sigma_{ii} z_i^2/R_0\le r_+/h$.
On the lower side the line $1-(x_i-g)/(.264Y)$ discards
at most $r_-/(.264Y_-)$ of the normalized second moment
$1-e_b$. The line is nonpositive on omitted lower axes.
Since $\|\Sigma\|\le1.016$, the unweighted line sum on the
chosen plane, divided by $R_0$, is bounded below by
\[
 \frac{.97125-r_+/h-r_-/(.264Y_-)}{1.016}
 \ \ge\
 U:=\frac{.97125-r_0/h}{1.016}
 -\frac{(a_0-1)/h+1/(.264Y_-)}{1.016a_0}(R-r_0).
\]
Here $r_+\le R-r_-$ and $.264Y_-<h$. Use this $U$ in
\emph{both} places occupied by $H_s$ in (282.1).

The coefficient of $R-r_0$ in the subtracted term is at most
$7.72$, since
$.264Y_-\{(7.72(1.016)h-1)a_0+1\}-h$
has positive Bernstein coefficients on $[.0676,.24]$.
The bounds for $S$ below follow by clearing the positive
denominator and checking the cubic Bernstein coefficients on
$[D_0,.12]$ and $[D_0,.24]$ respectively.
\[
\begin{array}{c|cc|rrrrrr}
 &S_-&S_+&U_0&L_0&V_0&V_1&H_0&H_1\\\hline
 \mathrm I&.06417+.12u&.06418+.20u&.635&5.067&22.76&308&4.827&34\\
 \mathrm{II}&.09768+.08u&.09769+.11u&.540&4.45&16.43&350&6.50&64
\end{array}
\]
Thus $A-BR\le L:=L_0+9u+Bv$. In
\[
 U\ge .97125/1.016-7.72S_+
       +[7.72-1/(1.016h(D_0))]r_0+7.72v
\]
use the tangent of $r_0$ at $D_0$. This gives
$U\ge U_0+1.30u+7.72v>0$, so the plane is nonempty.
Insert $T_W\le .218+.41D-1.20R$ in I, using $R\ge S_--v$,
and $T_W\le .225$ in II. Then
\[
 17.5(2.598U-.009Y_+-2.041T_W)\ge V_0+44u+V_1v,\qquad
 2+16DU/Y_+^2\ge H_0+H_1v .
\]
The product
$(V_0+44u+V_1v-.827L)(H_0+H_1v)-17.14L$
has positive coefficients on $1,u,v,uv,v^2$ in each row.
This proves the projected comparison and hence the claim.
\end{proof}

\section{Simultaneous input bounds for the moving fields}
\label{fr-coupled}
\running{Inputs for the moving fields}

Here is an alternative derivation of the first table in
Appendix~\ref{aushape}. It avoids assuming the large-column bounds
or the pressure estimates for the regression error. Throughout this
appendix $D=D_*$, $x=x_{\rm ref}$, $b\in[l,P]$, $x\le x_+$,
$\epsilon=a^2$, $B=b/a$, $S=D/\epsilon$, $\lambda=\Lambda/(\epsilon D)$
and $W(t)=\E\tr[A(A-a\Pi)^2(I+tA)^{-1}]$.
Appendix~\ref{fr-extra} proves the pressure and reference bounds
and the lower endpoints $a_0$ of Appendix~\ref{aushape}.
For the preliminary proof of the lower endpoints we use the
enlarged pressure comparison of Appendix~\ref{fr-reverse}.
All subsequent bounds use the final intervals. At $k=16$
use $.21736$ at $n=21$ as stipulated there, and $.22876,.22284$
at $n=19,20$, which follow from $D>0$. For the pressure comparisons
at ranks 15 and 16 only $a>.1843,.19$ respectively are needed,
by $D>0$ and $d\le28,26$. In the two plus rows, $D\le.125$
gives $a<.2729,.2644$ by substituting those values in
$da^2+la-1$. We use the mean shape bound
$(2+ab+\Lambda)F\succeq b(I+2N)$ of \eqref{r27} throughout.

\subsection{The pressure integral}
The logarithmic comparison of \texttt{R185} can be used uniformly.
With $o<\omega<O$ the bounds we need are
\begin{align*}
 \Lambda+\omega W(\tau)&\le
 (b+\omega)(x-a)-.94\omega(x-a)^2,\\[-2pt]
 \begin{array}{c|ccc}
 k&o&O&\tau\\\hline
 9&.677&.692&.952\\
 10&.681&.694&.953\\
 11&.684&.696&.955\\
 12&.687&.697&.956
 \end{array}
 &\qquad
 \begin{array}{c|ccc}
 k&o&O&\tau\\\hline
 13&.689&.697&.955\\
 14&.691&.698&.956\\
 15&.693&.715&.973\\
 16&.695&.713&.971
 \end{array}
\end{align*}
In fact let $K(0)=1$, $-(\log K)'(z)=z+(z+b)/(1+xz)$.
Normalize $t(1+at)^{-2}\int_t^\infty K(z)\,dz$ on $[0,\infty)$
to a probability $\mu$, and put $\omega=\int t\,d\mu$,
$d\mu_1=t\,d\mu/\omega$. Divide the exterior integrand by $K$.
Its average under the surface law times normalized $K\,dz$ is one
by the hazard equality. Its mean logarithm is thus nonpositive.
Differentiating the surface mean of the logarithm gives
\[
 \frac z{(1+az)^2}
 \left(\Lambda+zW(z)-(x-a)(b+z)\frac{1+az}{1+xz}\right).
\]
Integrate from zero and change order. It suffices by convexity and
monotonicity of $W$ to bound $\int t\,d\mu_1<\tau$ and
$\int (l+t)/(1+x_+t)\,d\mu_1>.94$.
Both laws shift stochastically down with increasing $a,b$ or decreasing
$x$, by the monotone density ratio, which persists under tail integration.
The lower comparison uses $(a,x,b)=(x_+,x_-,P)$ and the upper one
$(a_0,x_+,l)$, taking the smallest available lower bound in each group.

The eight rows are checked in \texttt{clockproof.py} by complex ball
integration. The inner primitive of $t^j/(1+at)^m$ is obtained by
expanding $(u-1)^j$ at $u=1+at$ and integrating each power after
division by $u^m$. The last lower comparison uses $m=3$ since
$a=x_+$ there. For $z\ge10$ each omitted positive integral is at
most $\int_{10}^\infty z^4 e^{-z^2/2}\,dz<10^{-18}$ by two
integrations by parts. Both logarithms use the analytic branch test.
The upper endpoints for $x$ at ranks 15 and 16 may be increased
to $.2581,.25$, respectively, as in the calculation.

\subsection{Upper endpoints without width hypotheses}
We verify the following strict upper bounds for $a$ by one test.
The index here is the tangent dimension $d$.
\[
\begin{array}{c|r|l}
 k&d&\multicolumn{1}{c}{\text{successive upper bounds}}\\\hline
 15&17\text{--}22&.25808,\ .2509,\ .24450,\ .2386,\ .2354,\ .2324\\
   &23\text{--}28&.2288,\ .2259,\ .22306,\ .21952,\ .21619,\ .21296\\
 16&16\text{--}21&.24725,\ .24493,\ .24250,\ .24008,\ .2374,\ .2347\\
   &22\text{--}26&.2324,\ .22573,\ .2229,\ .2201,\ .2174
\end{array}
\]
For $k=15$, $d=15,16$ use $a<.2581$. These bounds already imply
the required upper bounds on $D$ by substitution.

Here are the details for extending the comparison in
Appendix~\ref{aulow}. Set $U=A/a+\nu\nu^\top$, $\eta(y)=2(y-1)/(y+1)$,
$W_0=|U-I|^2$, $\mathcal I f=\E\tr f(U)$,
$V=|\eta(U)-\E\eta(U)|^2$, $\alpha=\tau a$,
$w_*=W(\tau)/(a^3 S)$. Suppose $\E U\succeq cI$, $.46\le c\le.61$.
We need the variance bound
\[
 [2-\epsilon(B+\rho S)]\E V
 \le\epsilon S\left[B+(d\epsilon+2.65)\lambda+
              \frac{2w_*}{1-\alpha}\right],
 \qquad \rho=1+\max\{2.35/5.30,4(1-c)/4.30\}.
\]
To see it, in each eigendirection of $\E\eta(U)$ let $m$ be the
mean of $\eta(y)$ for the averaged spectral law of $U$. If $m\le0$,
denote by $s$ the mean of $y$ and by $z$ the second moment divided by
$s$, using the same conventions when $m>0$. Size-biased Jensen gives $m\ge4s/(1+z)-2$, hence
$m^2\le4(1-c)(1-2s+sz)$. Indeed
$(1+z-2s)^2\le(1-c)(1+z)^2(1-2s+sz)$ need only be tested at
$s=c,z$ by convexity. At $c$ the difference is
$c(z-1)^2((1-c)z+1-2c)\ge0$ and at $z$ use $(1-c)(1+c)^2\ge1$.
If $m>0$ then $1-2s+sz\ge(2m/(2-m))^2$ by Jensen.
Consequently
\[
 (\eta(y)-m)^2\le5.30(y-1)^2+5.30(\rho-1)(1-2s+sz).
\]
For equal signs take the larger square. When $m\le0$, $y\ge1$,
apply Young to $y-1$ and $|m|$. For $m>0$, $0\le r=1-y\le1/2$
use $|\eta|\le4r/3$ and Young. Beyond $1/2$ use the chord
$|\eta|\le 8r/3-2/3$. After subtracting $5.30r^2$ this last
square is convex. At $r=1$ the required polynomial
$2.35(2m)^2+[5.30-(2+m)^2](2-m)^2$ has positive Bernstein
coefficients on the intervals cut by $0,.5,1,2$.
Summing gives $V\le5.30[W_0+(\rho-1)S]$ since $\E W_0\le S$.
Use $1-q=\epsilon(B+S-W_0)-2(p-1)$ and complete the square to bound
$(1-q)V$ by $\epsilon(B+\rho S)V+5.30(p-1)^2/\epsilon$.

For the derivative part, the intrinsic Simons equation integrated
on $\log\det A$ gives
$\E\sum_{ijk}(\nabla_k A_{ij})^2/(\kappa_i\kappa_j)=ab S+d\Lambda$
in principal coordinates. Equivalently use $\log\det(A+\delta I)$
on tangent spaces and pass to the limit by Fatou, with the same
upper bound since the principal curvatures are positive. The squared
divided difference for $\eta(A/a)$ is bounded by
$1/(\kappa_i\kappa_j)$ by AM--GM. The two ambient normal slots
cost $2\E\tr A^2\eta(U)^2\le2\epsilon S w_* /(1-\alpha)$
by $4y(1+\alpha y)/(1+y)^2\le1/(1-\alpha)$.
Thus centered stability and $2\E(p-1)^2\le\Lambda$ prove the variance bound.

On a box $h\le a\le H$ write $G\ge2+ab+\Lambda$. Take
\[
 c=\min\left\{.61,\frac lH
 \left[\frac1G+(2/G-1+h/P)(l/G)^2(1-P^2/4)\right]\right\}
\]
by the shape bound and $N\succeq(1-P^2/4)F^2$.
For $r=1+t$ use the pair decomposition of Appendix~\ref{aulow}
with $\alpha$ in the damping factors. With $\alpha_0=\tau h$,
$\alpha_1=\tau H$, take $K$ bounding
\[
 \frac{(1+y)^2(1+z)^2[2r+\alpha_1r^2-y-z-\alpha_0 yz]_+}
 {16(1+\alpha_0 y)(1+\alpha_0 z)},\qquad 0\le y\le c\le z .
\]
For fixed $(1+y)(1+z)$ use the smallest allowed sum, so it suffices
to enlarge to the diagonal up to $c$ and the arm $y=c,z\ge c$.
After removing positive factors, the derivative numerator on the
arm is
\[
 (2-\alpha_0+\alpha_0z)(2r+\alpha_1r^2-c-z-\alpha_0cz)
 -(1+\alpha_0 c)(1+\alpha_0z)(1+z).
\]
On the diagonal replace $c$ by $z$ in this expression.
All nonconstant coefficients are negative by $\alpha_0,\alpha_1<.26$,
$r\le1.9$. Thus bisection followed by enclosing the separate
factors bounds each maximum, and the positive part vanishes beyond $4$.
With $U_i=\mathcal I[(y-c)(y-1)^i/(1+\alpha y)]/S$ we obtain
$U_2-2tU_1+t^2U_0\ge-K\E V/S$.
As in Appendix~\ref{aulow}, this gives
\[
 (1+j)^2[(1+c\alpha)w_*-c(1-\epsilon\lambda)]
 \ge \frac{(2t+tj)(c-\epsilon\lambda)-t^2[(d+1)(1-c)/S-1]}{1+\alpha}
      -K\E V/S,\qquad j=\alpha t/(1+\alpha).
\]
Eliminate $\E V/S$ using the variance bound. Enclose the constant
and linear terms separately to write $w_*\ge w-z\lambda$.
One may enlarge the coefficient on the left after moving the
variance term there, since $w_*\ge0$. This is done before dividing
the constant and linear terms by that same coefficient. Whenever
$h/O>z$ this gives an upper bound $L$ on $\lambda$ by taking
the larger endpoint value at $s=o,O$ of
\[
 \frac{(x_+-h)[1+P/s-.94(x_+-h)]/(h^3S_-)-w}{h/s-z},
 \qquad S_-=d+l/h-1/h^2 .
\]
One may then update $G$ by $2+PH+LH^4 S_+$, $S_+=d+P/H-1/H^2$.

For the other direction replace the two hinges of
Appendix~\ref{aulow} by knots at $1,.93,.88,.8,\ldots,.1,.04$.
Indeed $p\ge ab>.04$ on these boxes. For $r'\in\{1,1.1,1.2,1.3\}$
linearly interpolate $(\sqrt{r'}-\sqrt p)_+^2/\alpha_0$ at the knots
and use the constant value at $1$ above it. Write this majorant
as its value at $1$ plus nonnegative multiples of $(v-p)_+$.
For $f_v=(v-p)_+/\epsilon$ put $H_v=\E f_vW_0/S$.
Then $H_1\le\sqrt{LS_+/8}+L/4$ and, for $v<1$,
\[
 H_v\le [S_+U_v+L/4+2S_+U_v^2]/v,\qquad
 U_v=H^2 L/[8(1-v)] .
\]
Indeed $F_0=(p-1)/\epsilon$ satisfies
$(\mathcal D+1+q)F_0=S-W_0$. Pair with $f_v$ and use
$\mathcal Q(f_v)\ge-2(\E f_v)^2$ by centering against $p$.
Indeed $\mathcal Q(p,f_v)=\E(B\epsilon-2p)f_v$ and $pf_v\le f_v$.
Since $q\le1+\epsilon W_0$ on the support, one gets
$v\E f_vW_0\le(S+2(1-v)/\epsilon+2\E f_v)\E f_v$.
Use $\E f_v/S\le\epsilon L/[8(1-v)]$ or, at one,
$\E f_1\le\sqrt{LS/8}$.
Multiply the resulting interpolation bound for
$r'y/(1+\alpha y)-py$ by $(y-1)^2$, integrate and divide by $S$.
Writing $C$ for the resulting upper bound gives the necessary test
\[
 r'w-C-(r'z-h^2)_+L\le\tfrac12\sqrt{P_0L},
\]
with $P_0$ from Appendix~\ref{aulow} using $L$ for $\ell_0$.
Here the estimate on the other side comes from
$\ell=|Y|^2-\E |Y|^2$ and $\mathcal P(\ell)=\E[|\nabla\ell|^2+(1-q)\ell^2]$.
In detail $\E q\ell=-\mathcal J(1-p,\ell)$ with
$\mathcal J=\mathcal Q+2\E$ on centered functions and
$\mathcal J(1-p,1-p)=\Lambda$, so the absolute value is at most
$\sqrt{\Lambda\mathcal P(\ell)}$ by the centered form.
The identity for $x$ in Appendix~\ref{auhigh-shell} gives
$\E q\ell/(2\epsilon S)\ge\mathcal I[py(y-1)^2]/S+\epsilon\lambda$,
since the extra numerator $B\Lambda/2-\E(p-1)^2$ is nonnegative.
For the bound $\mathcal P(\ell)/S\le P_0$ use
$q\ge[(1-ab)^2+2(1-ab)\epsilon F_0]/(d\epsilon)$.
Pairing the equation for $F_0$ with $\ell^2$ gives
\begin{align*}
 [2+\epsilon(B+S)]\E F_0\ell^2
 &=8\E F_0\ell-16\E F_0^2-S\E\ell^2+\E pW_0\ell^2\\
 &\quad+2\epsilon \E[2|Y-\nu/a|^2-2S+2(B-1)\ell+\ell^2]F_0^2 .
\end{align*}
To relate the two notations, put $L_0=\epsilon\ell$,
$v=\E(p-1)^2$ and $t=\E L_0(p-1)-abv$. Then
$2t=\E\nabla L_0\cdot\nabla p\ge0$ by the drift of $L_0$
and convexity, hence $\E F_0\ell\ge0$.
The shell calculation of Appendix~\ref{auhigh-shell} gives
\[
 \frac{\E\ell^2}{S}\le
 2-(2-b^2/2)v/D+b\sqrt{2v/D}\le 2+\frac{b^2}{4-b^2}<2.02
\]
by solving $t^2\le v(2a^2(D-v)-abt)$ and using
$\E L_0^2=2a^2(D-v)+ab(t+abv)$.
Drop the positive terms and complete the last square. This is exactly the bound $-\E F_0\ell^2/S\le J_0$
used there with $2.02$ in place of $2.021$.
The program \texttt{aperture.py} checks every upper endpoint above
by subdividing from that endpoint to $x_+$, trying $t=0,.1,\ldots,.9$
in the displayed comparison. At rank 15 one can split the pressure
range into eight equal parts, retaining $x\le .9854b$.

\subsection{Two estimates for the same residual}
We now derive the columns $v,w,m,M_+,X,s,q_0,g$ in
Appendix~\ref{aushape}. Write $L=\Lambda/b^2$, and let $1+\sigma$ be the lower bound
on the $(n+1)$st odd eigenvalue in Appendix~\ref{fr-extra}.
Use $.684$ for the first two ranks, $.694$ for 11 and 12
except $.69325$ for $12^+$, then $.690,.682$ and
$.772-.00575d$ at ranks 15 and 16, with $d$ allowed to increase
to the top of its group. We first use a bound $T\le uD+jL$.
Appendix~\ref{fr-joint} supplies $u,j$ without a bound for $L/D$.
It then bounds $L/D$ once the normal pencil tests below pass.
For the lower endpoints use Appendix~\ref{fr-reverse} first.

Write $M_0=\E A$, $Z=\E A^2$, $P_0=I-N$,
$\mathcal R=Z-N+bNF^{-1}N$, $R=\tr\mathcal R$, $C=N-F\Sigma^{-1}F$.
By Appendix~\ref{auprojection}, $\mathcal R\succeq\sigma C$ and
$\Gamma=\Lambda+R$. We also have
\[
 0\preceq Z-M_0P_0^{-1}M_0
 =\mathcal R+C-C(bF^{-1}+b^2P_0^{-1})C
 \preceq (1+1/\sigma)\mathcal R .
\]
The first inequality is the tangent Gram inequality and the equality
uses $M_0=F-bN$, $\Sigma=P_0+bF$.

Suppose $M_0\succeq mI$, $Z\preceq cM_0$, $N\preceq wF$, $b c<1$.
In this subsection $m$ denotes an absolute floor, distinct from
the table's scaled floor. One may always take $w=c$ by testing
$Z\succeq N-bNF^{-1}N$ in the normal pencil. For eigenvalues $s$
of $M_0^{-1/2}ZM_0^{-1/2}$ write $m_s$ for the diagonal of $M_0$
in that basis, $q_s=b m_s(s-a)^2/(1-bs)$. We have
\begin{align*}
 \Lambda+\eta R&\le\sum q_s\le b^2 T/(1-bc),\\
 \sum q_s(1/s-b)&\ge b[D-\Lambda-(a/m)^2(1+1/\sigma)R],\\
 bW(\tau)&\ge\sum q_s(1-bs)/(1+\tau s).
\end{align*}
Indeed, $\sum m_s(s-a)^2\le bT$ by the Gram inequality for
$A^{1/2}$ and $A^{1/2}(A-aI)$. The last estimate uses the same
inequality with reciprocal weights $I+\tau A$.
The complementary sum divided by $b$ equals
$D-\Lambda-a^2\tr(P_0-M_0Z^{-1}M_0)$, so use the inverse tangent
at $M_0P_0^{-1}M_0$. For the first lower bound use
\[
 \sum q_s=\Lambda+(1-ab)^2\tr(\mathcal K(Z)-N),\quad
 \mathcal K(Z)=\frac{M_0(M_0-bZ)^{-1}M_0-M_0}b.
\]
At $Z-\mathcal R$ the value is $N$, and the tangent on $\mathcal R$
is the congruence by $I+bNM_0^{-1}$. Thus we may use
$\eta=(1-ab)^2(1+bm)^2$ if $\operatorname{sym}(NM_0^{-1})\succeq mI$.
Otherwise $(1-ab)^2m(2+b)$ suffices by similarity to
$I+bM_0^{-1/2}NM_0^{-1/2}$ and $M_0\preceq I/(2+b)$ from the Gram matrix.

For clarity, here are the numerical-range checks. With
$D_1=M_0^{-1/2}NM_0^{-1/2}$, $J=M_0^{-1}$ we have
$A_1=D_1+D_1^{-1}+bI\preceq J\preceq A_2=I/m$.
For $U=D_1-mI$,
\[
 4r\operatorname{sym}(UJ)\succeq
 (U+rI)^2 A_1-(U-rI)^2 A_2
\]
by expanding the squares of $U\pm rI$ against $J-A_1,A_2-J$.
For an eigenvalue $z$ of $D_1/m$, $z\le w/[(1-bw)m]$.
With $r=4m$ the sign reduces to
$(z-1)^2(9-z)+(z+3)^2(m^2z^2+bmz)\ge0$,
valid through ten if $m>.07$ (on $[9,10]$ divide by
$z^2(z+3)^2$). For $m>.10362$ use $r=4.70m$ through $14.65$,
since $(1+.10362^2z^2+.22(.10362)z)(z+3.7)^2-z(z-5.7)^2$
has positive Bernstein coefficients on $[0,1.1]$ and $[1.1,14.65]$.

For a second estimate let $H\ge2+ab+\Lambda$ and let $g$ be the
smaller root of $3g^2-[(H+P^2)/l]g+1=0$.
We use $\operatorname{sym}(NF^{-1}),\operatorname{sym}(F\Sigma^{-1})
\succeq gI$ when the following tests pass.
In the first case conjugate by $F^{-1/2}$ instead of $M_0^{-1/2}$.
The same square with $U=D_1-gI$, $r=4g$, now has
$A_1=D_1+D_1^{-1}-bI$, $A_2=(H/l)I-2D_1$.
The spectrum lies above $g$ by $A_1\preceq A_2$. At $z\in[1,w/g]$
it suffices that
$16(1+g^2z^2-bg z)\ge(z-5)^2(1-3g^2z)$, which follows from
$w/g<6$ and $1-P^2/4>1-3g^2$.
For the other pencil put $T_1=\Sigma^{-1/2}F\Sigma^{-1/2}$,
$J_1=\Sigma^{-1/2}C\Sigma^{-1/2}$. Then
\[
 \Sigma^{-1}=I-bT_1+T_1^2+J_1,\quad
 3J_1\preceq(H/l+b)T_1-I-3T_1^2,\quad T_1^2+J_1\preceq wT_1 .
\]
Thus $U=T_1-gI\succeq0$ and $J_1=U^{1/2}Q U^{1/2}$ with
$0\preceq Q\preceq(H/l+P-6g)I/3$. Expand the squares against
$Q$ to get $\operatorname{sym}(UQ)\succeq-w\|Q\|I/4$.
Hence $\operatorname{sym}(U\Sigma^{-1})\succeq0$ if
$1-P^2/4>w(H/l+P-6g)/12$.

For $s$ now in the normal pencil $F^{-1/2}NF^{-1/2}$ give it
weight $bF_{ss}(s-a)^2$. The total weight is $\Gamma$ and the
moment of $1/s-b$ is $b[D-\Gamma-a^2\tr(\Sigma-FN^{-1}F)]$.
Predict $Y$ by $\Sigma F^{-1}\nu$ to bound the trace by
$\tr C/g^2$. To bound $bW(\tau)$ below by the moment of
$(1-bs)/(1+\tau s)$ subtract
\[
 \rho R,\qquad \rho=\frac b\tau
       \left[\frac{(1+\tau a)^2}{(1+\tau g)^2}-1\right].
\]
Indeed take the preceding weighted Gram lower bound as a function
of $Z$ and linearize at $Z-\mathcal R$. After division by $b$,
the $Z$-dependent terms are
$\tr Z/\tau+(1+\tau a)^2\tr[M_0(M_0+\tau Z)^{-1}M_0]/\tau^2$.
At the anchor, $M_0(M_0+\tau(Z-\mathcal R))^{-1}=(I+\tau NF^{-1})^{-1}$,
with norm at most $(1+\tau g)^{-1}$. Evaluating the anchor in
the normal pencil gives exactly the claimed moment.

Finally for $t\ge0$ we have
\[
 [1+b(2a(1+t)-g)/\sigma]\Gamma
 \ge b[g(1+t)^2D-(a-g)t^2].
\]
To check, give $s$ in the $T_1$ pencil weight $\Sigma_{ss}$.
Its first three moments starting at order zero are
$(1+D)/a^2,1/a,1-\tr C$. Expand $\Gamma/b$ using
$N=F\Sigma^{-1}F+C$. The cubic term is the moment of
$s(s-a)^2$ and the mixed term is at least $2(g-a)\tr C$,
since $(\Sigma J_1)_{ss}=1-\Sigma_{ss}(1-bs+s^2)\ge0$.
Drop the remaining positive square and use
$(s-g)(s-a-at)^2\ge0$, then $\tr C\le\Gamma/\sigma$.

\subsection{Numerical substitution}
In either pencil with endpoints $r,h$ use the chord
\[
 \frac{1-bs}{1+\tau s}\ge
 \frac{(1-bh)(1-br)+(b+\tau)rh(1/s-b)}{(1+\tau r)(1+\tau h)} .
\]
It is the secant of $z/(z+b+\tau)$ in $z=1/s-b$.
Use $(r,h)=(m,c)$ or $(g,w)$. Both the complementary moment and
the total mass are nonnegative, so the two coefficients can be
decreased separately. Multiplication of the pressure inequality
by $b/\omega$ gives $Z_1\Lambda+R_1R+J_1D\le X_1$,
where $X_1=P(1+P/o)(x_+-a)-.94l(x_+-a)^2$.
If $R_1>0$ use $Z_1>R_1$ and combine with
$\Gamma\le\beta D+\gamma\Lambda$ obtained from the first trace bound.
For $\gamma>0$ the combined numerator for $\Gamma$ is
$(Z_1-R_1)\beta D_++\gamma(X_1-J_1D_-)$ and the denominator
is $Z_1-R_1+\gamma R_1$. All occurrences of $R$ here concern
the same residual.

Start with $z=1$ bounding $\|N\|$, $M_0\succeq b(3-H)I/H$,
$c=a+\sqrt{TH/(3-H)}$ from the first Gram estimate and $w=c$.
Initially $\Gamma\le bc-ab<1$ by $N\preceq cF$.
At each update one can take
\[
 m=l\max\left\{\frac1{2+(H-2)/(1-Pw)},\frac{1-(H-2)z}{H}\right\}
\]
by the mean shape bound. To decrease $z$ use
\[
 \Gamma\ge\frac{b(z-aF_{ee})^2}{F_{ee}(1-aF_{ee})}
\]
at an actual top normal slot $e$, by Cauchy on it and its complement.
Use $F\preceq I/(2-P)$ above $1/2$. Below $1/2$ insert
$f(z)=\sqrt{z(1-z)+P^2z^2/4}+Pz/2$ from Appendix~\ref{aushape},
testing only when $z>af(z)$. Both $f(z)$ and $z/f(z)$ increase there.
If $R\le R_+$, updated bounds on $w,c$ respectively are
\[
 \max_{t=m,f(z)}
 \left\{\frac t{1-z+lt}+\frac{R_+}t
 \left(\frac1\sigma+\frac j{1-Pw}\right)\right\},\qquad j=0,1 .
\]
Indeed $N\preceq F^2/(1-z+lF)+(R_+/\sigma)I$ and the derivative
times $t^2$ is increasing. To pass to $Z$ use
$Z=N-bNF^{-1}N+\mathcal R$ and
$(NF^{-1}N)_{ee}\ge N_{ee}^2/F_{ee}$ in any direction.

The checks in \texttt{joint.py} use 192 equal intervals in $a$
per pair and five successive rounds, allowing a new split on the
top normal slot. The scalar bounds apply on whole closed intervals.
They also give $D/(x-a)<17.5,19.2,22.87$ in the ordinary rows of
ranks $9$--$10$, $11$--$12$, $13$, respectively, by testing
$t=0,.08,.15,.20,.25$ in the cubic comparison before dividing by
$D$. When $D_-=0$ only zero is used for this quotient.
To decrease $D_+$ directly one may also use $t=.23$ before
division by $D$, keeping the constant term in the cubic bound. The comparisons within
$15_1,15_2$ on $\Lambda$ needed for the inverse follow by first
using $\Lambda\le\beta D/(1-\gamma)$ for $\gamma<1$, then
substituting the resulting lower bound on $D$ in the exterior
inequality. No division by a mass difference occurs.

\section{Pressure endpoints and the odd eigenvalue estimates}
\label{fr-extra}
\running{Pressure and spectrum}

\subsection{The reference parameters}
The following strict bounds apply on the full chords of
Section~\ref{sec:paired}. Here $l<b<P$, $c<x<x_+$, $y_-<x/b<y_+$,
and $b_*$ is a lower bound on the larger endpoint pressure.
\[
\begin{array}{c|rrrrrrr}
k&l&P&c&x_+&y_-&y_+&b_*\\\hline
9&.33492&.34098&.31524&.33289&.94123&.97627&.34097613\\
10&.31766&.32285&.30074&.31588&.94672&.97844&.32284333\\
11&.30281&.30731&.28806&.30124&.95128&.98024&.30730903\\
12&.28985&.29381&.27685&.28846&.95512&.98177&.29380950\\
13&.27842&.28194&.26684&.27717&.95840&.98308&.28193793\\
14&.26824&.27140&.25785&.26711&.96124&.98422&.27139260\\
15&.25910&.26195&.2495&.25807000&.96&.9854&.26194185\\
16&.25083&.25342&.242&.24988991&.96&.98614&.25341390
\end{array}
\]
At each rank $j$, let $U_j,f_j$ be the distribution function and
density of the chi law. Starting from the half-normal and Rayleigh
laws, use $f_{j+2}(r)=r^2f_j(r)/j$,
$U_{j+2}(r)=U_j(r)-rf_j(r)/j$. To bracket the crossing bisect the
mass interval $[1/2,5/8]$ fifty times by comparing the densities at
the two quantiles, each bracketed by ninety bisections of $[0,8]$.
All comparisons are strict in the ball calculation
\texttt{reference.py}. Single crossing identifies the common mass.
At radius $r$ the endpoint data are
$(r-(j-1)/r,1/r,1/(r^2-j+1))$ in the order $b,x,x/b$.

Here is a short check of the stronger speed bound used in transporting
these data. At fixed exterior integral, differentiation gives
\[
 \frac1{x'(b)}
 =\E_\pi\frac{r(r+b)}{1+xr},\qquad
 \diff\pi(r)\ \propto\
 (1+xr)^{-1}\!\int_r^\infty K(t)\,\diff t\,\diff r ,
\]
with $K$ of Appendix~\ref{fr-coupled}. In particular $x$ increases.
Replace $(x,b)$ by $(x_+,l)$ in $K$, and $x$ by $c$ in the other
factor of the density. These changes increase the law in likelihood
ratio order. Indeed $-(\log K)'=t+(t+b)/(1+xt)$ decreases, and the
ratio of tails of two densities is the conditional average of their
ratio. Since the observable is increasing, an upper bound is the
average of $r(r+P)/(1+cr)$ in the new law. With $u=1+ct$ the two
primitives for this quotient of integrals are
\[
 \frac{ct-(2-Pc)\log u+(1-Pc)(1-1/u)}{c^3},\qquad
 \frac{\log u}{c}.
\]
Integrating each against the enlarged kernel as in
Appendix~\ref{fr-coupled} bounds the quotient strictly below $1/2.87$
in all eight cases. Beyond ten each omitted integrand is bounded by
$t^4e^{-t^2/2}$. Thus $x'(b)>3-b$ and $x/b$ increases since $x_+<l$.
In particular
\[
 x<x_+ +3b-b^2/2-3b_*+b_*^2/2 .
\]

\subsection{Odd eigenvalue bounds with a padded trace}
We give the calculation for the estimates of \texttt{S99o0},
\texttt{T212} and \texttt{T222} used in the moving fields and the displacement
and joint comparisons of Section~\ref{lk-section}. The table
gives $\lambda_{d+2}^{\rm odd}>1+\sigma$ whenever
$1\le d\le D$, $b_0\le b\le b_1$ under the hypotheses of
Appendix~\ref{aupress-gap}. The last column determines the cutoff.
\[
\begin{array}{c|cc|ccc}
 D&b_0&b_1&j&\sigma&\Delta\\\hline
14&.3176&.341&.03531&.684&0\\
9\text{--}21&.27842&.3074&.03172&.778-.006D&0\\
21\text{--}24&.27842&.3074&.03172&.774-.006D&0\\
32&.25&.282&.0291&.588&0\\
34&.25&.341&.03531&.565&0\\
35&.25&.320&.0331&.565&0\\
37&.31766&.32285&.03337&.500&0\\
45&.28985&.30731&.03172&.500&0\\
15&.28985&.29381&.03028&.69325&.002\\
15&.27842&.28194&.02902&.690&0\\
16&.25&.2714&.0279&.682&0\\
15\text{--}47&.25&.27&.0278&.772-.00575D&0
\end{array}
\]
All letters are local. Put $x=D-30$, $\lambda=1+\sigma$,
$m=1-\sigma$, $s=\sigma+j\lambda$ and
\begin{align*}
 \rho&=1.024-.0002D,& a&=.56-.00065D,& H&=.415-.0025D+\Delta,\\
 C&=.068-.0024x+.00004x^2,&\omega&=1.45+.022D,&\alpha&=.154-.002D,\\
 B&=.00048-.0000174x+.00000035x^2,&
 \epsilon&=.00033-.000014x+.0000004x^2 .
\end{align*}
Set $G=\lambda\alpha$, $w=1-a$ and define
\[
 GP=(\rho^2\sigma/16+\epsilon)\alpha+
 B\{G[D+(D+25)j]+s^2\}.
\]
Use \eqref{aupress-radius} with $R=\max(1/H,a\sqrt y+wu)$,
$h=1/R$ and $T=y-\alpha|X|^2$. For the integrated estimate one
may decrease $P$ to $P_d=P-B(D-d)$.

Assume the spectral conclusion fails. Use exactly the field $V$
and the functions $f,g$ of Appendix~\ref{aupress-gap}. Write $e=\E fg$,
so $e\ge0$, $\E g^2\le\lambda e$, $\E|\nabla g|^2\le\lambda^2 e/4$.
Put $Z=\E f X\cdot\nabla f$. Since $\E yf^2=d+b\E uf^2+2Z$
and $10u\le y+25$, we have $b\E uf^2\le j(d+25+2Z)$
by $j>b_1/(10-b_1)$. Also
$\E yf^2-d\le\sqrt{(b_1^2+4\lambda)\E yf^2}$ by pairing
$Yf$ with $b\nu f+2\nabla f$. As $(b_1^2+4\lambda)(D+22)<22^2$,
$\E yf^2<d+22$. In the identity for $\E T|\nabla f|^2$ in that
appendix, complete the square against $(2sf-g)X\cdot\nabla f$
and apply Cauchy to $Yf$ and $b\nu g+\nabla g$. This gives
\[
 \E T|\nabla f|^2\le
 \lambda[d+(d+25)j]-de+
 \frac{4s^2-(4s-\lambda)e}{4\alpha}
 +\sqrt{(D+22)(\lambda^2/4+b_1^2\lambda)e}.
\]
The last two gradient terms in the stability bound cost at most
$e(\lambda-4\omega C)^2/(16\omega)$ by completing a square in
each eigenvalue. Since $P_d-Bd=P-BD$, the only remaining correction
at $d<D$ is $-B\lambda j(D-d)\le0$. Hence
\[
 0\le-\epsilon+c\sqrt e-\frac{W}{16\omega G}e,\quad
 c^2=B^2(D+22)(\lambda^2/4+b_1^2\lambda),
\]
\[
 W=16\omega\{G(\rho^2/16+BD-P)+B\lambda(4s-\lambda)/4\}
       -G(\lambda-4\omega C)^2.
\]
The signs $W>0$ and $4\epsilon W>16\omega Gc^2$ contradict this.

For completeness the following polynomial tests suffice for the
pointwise comparison. Put $E(h)=G[mh^2-\omega(h^2-C)^2-P]$.
On the constant part test $E(H)+GBb_0^2>0$. Otherwise put
$k=uh$, $U=1-wk$, $Z=(1-k)[1+(2a-1)k]$.
Then $h^2|X|^2=Z/a^2$, $h^2T\ge1$ by $a<1-\alpha$,
and $|\nabla h|^2\le(Z/a^2)(a^2h^2/U+wl)^2$ for $l=h\|A\|$.
Use $h^2q\ge l^2+(k-bh-l)^2/(D-1)$, also valid for $d=1$.
As in Appendix~\ref{aupress-gap}, the minimum on the branch
with negative angular correction occurs at an endpoint by concavity.
At $l=k-bh$ we have $k\ge1/2$. It suffices to test
\begin{align*}
 &k-b_1h-(\rho-1)
 -\frac{1+(2a-1)k}{a^2}\left(\frac{a^2h^2}{U}+w(k-b_0h)\right)^2>0,\\
 &h^2[E(h)+G(\rho-1)(1-b_1h)]+GB>0 .
\end{align*}
The first expression is separately concave on $[1/2,1]\times[0,H]$.
Indeed the positive expression squared is convex in either variable
and increasing in $k$. Test the four corners.

On the zero correction branch minimize the quadratic in $l$ over
the line, using $0\le k-bh\le k-b_0h$ in the negative square and
$(k-bh)^2\ge K=(k-b_1h)^2-(b_1-b_0)^2h^2$ in the positive term.
The latter follows separately above and below $k=b_1h$. The resulting
lower bound for $h^2q-|\nabla h|^2$ is
\[
 K/D-\frac{ZD}{Da^2-Zw^2(D-1)}
       (a^2h^2/U+w(k-b_0h)/D)^2 .
\]
The denominator is positive by $w<a$, $Z\le1$.
Thus with $Y_*=a^2 h^2 E(h)+GB[a^2k^2+(1-\alpha)Z]$ test
\[
 (DY_*+Ga^2h^2K)[Da^2-Zw^2(D-1)]U^2
 -Za^2Gh^2[Da^2h^2+w(k-b_0h)U]^2>0 .
\]
The checks in \texttt{gap.py} use rational arithmetic, with
$h=Hv$, $k=b_0h+(1-b_0h)z$. Use Bernstein coefficients in $(v,z)$
at bidegrees $(6,0)$ and $(10,6)$ on the unit square.
If any coefficient is nonpositive, bisect by de Casteljau, alternating
coordinates starting with $v$ and omitting constant coordinates.
At most seven successive bisections suffice. The code also checks the
additional integer rows of \texttt{T222a}--\texttt{T222g}.
For $D=37,45$ see \path{low/earlyhigh/gaps.py}.

\subsection{Independent angular inputs for the regression table}
\label{fr-joint}
The following argument supplies the angular bounds for
Appendix~\ref{fr-coupled} at all eight crossings. It also eliminates
the separate residual estimate at the last crossing. We retain the intervals for $a$ at this stage.
The argument combines the shifted support covariance of
\texttt{S99s}, the common potential of \texttt{R306}, and the
normal moment of \texttt{V233}. It gives, in order from 9 to 16,
\[
 L/D<.474,\ .423,\ .394,\ .375,\ .362,\ .352,\ .351,\ .345
\]
on the moving intervals, including both plus rows.
Here $L=\Lambda/b^2$, $D=D_*$, $B=ab$, $p=au$,
$s=\sqrt q$, $t_*=\sqrt{1-B}$, $m=\E s$, $\chi=\tr[(A/s)^3]$,
$\theta=s\chi$, $n_0=\E\theta/m$, $f=\theta-n_0s$.

First use the angular reduction of Appendix~\ref{auminor} for
$d\le28$ with $c=C=2.74$, $o=5.363$, $\rho=1.21$ in
\eqref{auminor-block}. This pointwise inequality has no restriction
on $b$. Use multiplicity $26$ in place of $45$, $0\le y\le 1/6$,
and the same normalization of the three minors. The inequalities
$C>\rho$, $3C>o+\rho$ handle the unused slots.
At the same bidegrees the rational Bernstein lower bounds are
$1.53,7.0227,.1316595$, respectively, rounding down.
The calculation in \texttt{minor.py} uses at most two successive
bisections, first in $u$, then in $y$.

Take $a_-\le a\le a_+$ on a current interval,
$B_-=la_-$, $B_+=Pa_+$, $t_+=\sqrt{1-B_-}$, $v=1/\sqrt d$,
$H=(1-v)^2$ and
\[
 \delta=\frac P{\sqrt{1-B_+}}\left(1+\frac{\rho}{54H}\right),
 \quad\omega=o-\rho\delta,\qquad J=2-1.25Pt_+ .
\]
For $V=\tr[(A/s)^4]-\chi^2\le4/27$, we have
\[
 bs^3\chi(\chi-n_0)^2+\rho s^3(b-\delta s)V
 \le1.25bt_*q(\chi-n_0)^2+bH(s-t_*)^2(s+t_*).
\]
For $s\ge b/\delta$ this follows by
$s^3-1.25t_*q\le(s-t_*)^2(s+t_*)$ and
$\chi(\chi-n_0)^2\le H$. Otherwise $s<t_*$.
Put $r=s/(t_*-s)$ and $e=\delta t_*/b-1$.
The first term is covered by the first term on the right, and
$4\rho r^3(1-er)/27\le H(1+3r+2r^2)$ by
$r(1-er)\le1/(4e)$. Thus by \eqref{cp-ground} and the angular
identity preceding \eqref{auminor-shape},
\[
 \mathcal Q(f)+J\E f^2\le b^2 U,\qquad
 U=C\kappa-\omega z+PHH_* ,
\]
with $\kappa,z,H_*$ as in Lemma~\ref{cp-radial}.

Write $P_0=p-1$, $g=s-mp$ and
\[
 X^2=\E P_0^2/\Lambda,\quad Y^2=\E g^2/\Lambda,\quad
 Z^2=\mathcal Q(g)/\Lambda,\qquad W=\frac a b(\Xi+\Lambda-\E P_0^2).
\]
Here $\Xi$ is as in Appendix~\ref{aulast-shell}. Its two parity
tests apply by the odd bound above, and yield $\Lambda>0$,
$W^2\le(1+P^2/8)DR/b^2$ with $R=\Gamma-\Lambda$.
Set $R_0=\E[(A^2-\theta A):(A-a\Pi)]/b$.
The expansion in Lemma~\ref{cp-radial} gives
\[
 T=R_0+BL+
 \frac{\mathcal Q(f,P_0)+\E fP_0+n_0[\mathcal Q(g,P_0)+\E gP_0]}b
 -bm n_0X^2 L.
\]
In the following calculation use either no covariance ($c=0$,
$\xi=0$), or one copy ($c=1$) with $\xi=.26$ through rank 14,
$\xi=.18$ thereafter. For the latter, $m\ge M=.82$ and
$n_0\le N=.62$ will have been established. Use the identities
\begin{align*}
 b(W-T)&=\E P_0q(\theta-a)\\
 &=m^2\E P_0 f+\xi\Lambda+
 \E P_0(s-m)[m^2 n_0+(s+m)(\theta-a-\xi)] .
\end{align*}
The first uses $\E qP_0=\Lambda$. Bound the last integrand below by
$-Y_0 g^2-X_0P_0^2$. On equal signs the bracket is at least
$-\Delta$ with $\Delta=[(a_++\xi+v t_+)^2/(4v)-vM^2]_+$
by $\theta\ge vs$. Use $X_0=t_+\Delta+\Delta^2/(4Y_0)$
since $s-m=g+mP_0$. On opposite signs and $s\le1.9$ use
\[
 Y_0\ge[N+2.9(1.9-a_0-\xi)]/(4M)
\]
by $|P_0(s-m)|\le g^2/(4m)$, with the group's lower endpoint $a_0$.
For opposite signs beyond $1.9$ one has $P_0<0$,
$|P_0|\le1-a_0(s+l)$ by $\tr A\ge s$.
On successive intervals $[r,r+.025]$ put $h=r+.025$,
$u=1-a_0(r+l)$. Stop at $u<0$ and otherwise require
\[
 Y_0\ge\frac{u(h-M)[N+(h+1)(h-a_0-\xi)]}{(r-1+Mu)^2}.
\]
Indeed $x/(s-m+mx)^2$ is increasing up to $u<r-1$.
Use the maximum of the displayed bounds.

Subtract $cm^2\E fP_0/b$ from the first angular pairing and use
the covariance estimate on the removed term. By Cauchy the remainder
is at most $b\sqrt{UL(1-jX^2)}$, where
$j=2-\max\{(1-cM^2)^2,(1-ct_+^2)^2\}/J$.
The pairing with $g$, after its factor $n_0/b$, costs at most
$bNL[Z\sqrt{1-2X^2}+XY]$. Also $mn_0\ge am^2$ by
$\theta\ge q/\tr A$ and Cauchy. In \eqref{cp-retained} use
\begin{align*}
 \kappa&\le T+L[-2Y^2-Z^2+B((mX+Y)^2-1)],\\
 H_*&\le L[t_++Z\sqrt{1-2X^2}+2XY] .
\end{align*}
These follow from $s-m=g+mP_0$ and the two forms in
$\mathcal J(s,1)$.

Put $r=1/2$, $A_0=C/(2\omega)$, $h_0=PH/(2C)$,
$z_0=(h_0+PN)^2/(4r)$. Bound $R_0$ by
$A_0(D-b^2L)+z/(4A_0)$ and the angular radical by
$U/(4\omega A_0)+\omega A_0 b^2 L(1-jX^2)$.
The $z$ terms cancel. Completing the $Z$ square costs
$z_0(1-2X^2)L$. The remaining terms in $X,Y$ cost at most
$(-\alpha X^2+\beta XY-\epsilon Y^2)L$. Complete the square in
$Y$ and use $2X^2\le1$ to obtain
\[
 (1+c-r)T\le A_0D+cW+J_cL ,
\]
\begin{align*}
 \alpha&=(1-r)B_-M^2+A_0l^2\omega j+2z_0-cPX_0,\\
 \beta&=2rB_+t_++2h_0+PN,\qquad
 \epsilon=r(2-B_+)-cPY_0>0,\\
 J_c&=(1-r)B_++(\omega-1)A_0P^2+t_+h_0+z_0
             -cl\xi+[\beta^2/(4\epsilon)-\alpha]_+/2 .
\end{align*}
To start, take $c=M=0$, $N=1$, $\Lambda\le(P+O)(x_+-a_-)$,
where $O$ is the upper pressure weight of Appendix~\ref{fr-coupled}.
With the resulting bound for $T$, put $w=T/(1-B_+)$.
Lemma~\ref{cp-radial} and the preceding bound for $U$ give
\begin{align*}
 m^2&\ge1-B_+-\Lambda-(\sqrt\Lambda+P\sqrt w)^2/2,\\
 j_\theta^{1/2}:=\sqrt{\mathcal J(\theta,\theta)}/b
 &\le \sqrt w+\sqrt{2[CT+PH(\Lambda/l^2+\sqrt{\Lambda w}/l)]/J},\\
 m n_0&\le a_++(PT+P\sqrt{\Lambda j_\theta})/(1-B_+).
\end{align*}
The last line uses $\mathcal J(\theta,1)=(1-B)\E\theta-\E q\theta$.
These prove $m>.82$, $n_0<.62$ on the intervals used below.
Now use both values of $c$ with these better parameters.

Use the $c=0$ inequality for the affine bound on $T$ throughout
Appendix~\ref{fr-coupled}. For the rest of this subsection return
to its matrix notation $N=\E\nu\nu^\top$, $Z=\E A^2$,
$C=N-F\Sigma^{-1}F$. To apply $c=1$, whenever the two normal
pencil tests pass there, use the current lower and upper endpoints
$g,w$ for $F^{-1/2}NF^{-1/2}$. The normal moment gives
\[
 T\ge gwD+j_2 L+\delta_2R/b^2,\quad
 j_2=1-P(g+w),\qquad
 \delta_2=j_2-P[Pwa_+^2/(g\sigma)+2(a_+-g)] .
\]
Indeed expand $bT\ge\tr (Z-aM_0)M_0^{-1}(Z-aM_0)$ using
$Z-aM_0=(NF^{-1}-aI)M_0+\mathcal R$. The cross term is at
least $-2(a-g)R$, and the remaining square is nonnegative.
In the normal law with weights $bF_{ss}(s-a)^2$, the pure term
is the moment of $(1-bs)/b$. Insert
$1-bs\ge 1-b(g+w)+bgw/s$ and the complementary moment of
Appendix~\ref{fr-coupled}, with $\tr C\le R/\sigma$.
With $K=1.5$ one can therefore update
\[
 \frac LD\le
 \frac{A_0+(1+P^2/8)/(4K\delta_2)-Kgw}{Kj_2-J_1}
\]
whenever $\delta_2,Kj_2-J_1>0$, by completing the square in
$\sqrt R$. This uses no lower bound on $R/\Lambda$.

The verification in \texttt{joint.py} repeats all $44$ regression
calculations with the same $192$ subintervals and five rounds.
It starts without a relative bound on $L$. An update of the last
display is made only after a valid normal pencil comparison.
The resulting bounds imply the first table in Appendix~\ref{aushape},
including the support variances, and the additional comparisons
at the end of Appendix~\ref{fr-coupled}. Here $q_0$ bounds
$\Lambda/2$ in each final row. For ranks 15 and 16 use
$P=.26195,.25342$ respectively at this step. In the rows at
$k=16$ with $18\le n\le27$, the dashes may be replaced by
\[
 .00655,\ .00998,\ .0122,\ .0103,\ .0118,\ .0133,\ .01446,\
 .01591,\ .01469,\ .01586
\]
as bounds for $\Gamma$. For the direct bounds on $V$ use
$\Gamma/(\sqrt{2(1-q_0)}-\sqrt{Pw})^2$ separately on each interval.

Here are additional checks at the interface with
Appendix~\ref{aushape}. For the omitted widths put $H=p_0/a_0$
in the width comparison there. Its right side is below $.988$
for $15_3$, and below $.729,.992,.995,.990,.950,.961$ respectively
for $k=16$, $n=17,23,24,25,26,27$, by summing through term ten
and adding twice the eleventh. At $n=26$ retain the improved
$w=.610$ of the calculation. This proves the stated support floors.
The five bounds on $ab$ used in the shifted inverse comparison
follow from $la_0$ and the sharper upper endpoints in
Appendix~\ref{fr-coupled} times $.25342$. For $k=9,10$ the two
metric floors used in the reciprocal comparison also follow here.
In the normal pencil every eigenvalue $s$ satisfies
$3s^2-[(2+ab+\Lambda)/b+b]s+1\le0$ by the Gram and shape bounds.
The quadratic at $.482 b$ is positive since
\[
 1-.482(2+PA_++2q_0)+l^2(3\cdot.482^2-.482)>0
\]
in each row. Thus $s>.482l$. The lower bound $F\succeq .45lI$
follows directly from the mean shape inequality.

\subsection{Checking the lower endpoints before regression}
\label{fr-reverse}
Use the angular notation of Appendix~\ref{fr-joint}, in particular
$C=2.74$. We justify the $a_0$ used above without assuming any regression
estimate on the restricted intervals. Most follow from $D>0$ by
substitution. Suppose otherwise $a\le a_0$. The following table lists
the cases needing a further comparison, with $h<a\le H$, and the
bounds $L/D<e$, $T/D<t$, $(x-a)/D<\pi_0$ to be proved in that order.
\[
\begin{array}{c|c|cc|ccc}
 k&d&h&H&e&t&\pi_0\\\hline
 11&14&.2564&.2678&.351&.681&.225\\
 12&15&.2485&.2592&.340&.666&.208\\
 13&15&.2489&.255&.330&.654&.197\\
 14&16&.2416&.248&.324&.644&.185\\
 15&23,24,26\text{--}28&.1843&.2056&.341&.641&.190\\
 16&22\text{--}26&.19&.21367&.338&.634&.180
\end{array}
\]
Indeed the lower endpoint of each interval to check is the positive
root of $da^2+Pa=1$, exceeding $h$. Use that root also in
place of $a_0$ when computing $Y_0$ on this preliminary interval.
In the first four rows relax
the upper pressure weight and damping parameter to $.725,.98$,
respectively, keeping the other bounds. This enlargement is verified
by \texttt{clocklow.py} with these lower endpoints. In the plus rows
we need only the stipulated $D\le.125$.

Apply the five rounds just described on $192$ equal parts between
the root and $a_0$. Use only the pressure, angular and pencil
comparisons. At the resulting bounds for $T$ and $L$ the same
center checks give $m>.925$, $n_0<.32$, now with $.62\sqrt w$
in place of $\sqrt w$ in the bound for $\sqrt{j_\theta}$.
Use $M=.925$, $N=.36$ in the $c=0$ comparison. In the first
four rows also take $c=1.3$, $\xi=.32$, $M=.925$, $N=.32$.
The earlier $Y_0$ remains valid since the bound for $n_0$ decreased,
the lower bound for $m$ increased and the shift increased. Recompute $X_0$ with the new shift.
The identical calculation gives $K=1+c-r$ and the term
$c^2(1+P^2/8)/(4K\delta_2)$ in the numerator of the estimate
for $L/D$. These substitutions give the columns $e,t$
in \texttt{lower.py}.

Here are details of the last column. Use the notation of
Lemma~\ref{cp-exterior} with $\mathcal D(\xi)=g_\xi(1-b\xi)$,
$q_0=1-ab$ and $\lambda=q_0 F'_a(q_0)/F_a(q_0)$.
The tangents in Appendix~\ref{auentrance} give
\begin{align*}
 \mathcal D(x)-\mathcal D(a)
 &\le b F_a(q_0)\Psi+b^2[-g'_a(q_0)L+E H_*],\\
 \Psi&=\E[(\theta-a)(1+\lambda(q-q_0)/q_0)]/b ,
\end{align*}
where $E=.145$ for the first two rows and $.16$ otherwise.
For the global tangent of $F_a$, its concavity up to two and
nonnegative slope at $q_0$ are unchanged. If $q\ge2$ and $F'_a(q)\ge0$,
then $E_1u\le1/q$ and $E_1u^2\le3E_1u/(1+q)\le1/2$ in
the notation of Lemma~\ref{cp-exterior}. Hence
\[
 1/2\le E_1\gamma
 \le .30731(.5+.2678/2)+.2678(\sqrt2+.2678)/2<1/2 ,
\]
by the bound for $\gamma$ there.

For the remainder of $g_a-aF_a$ use the transport variables
$w,r=aw,T_0,J,X,Y_0,K_0$ of the same lemma.
Substituting $T_0\ge1+r/3+r^2/(36+6r)$ gives $Y_0\le1$
and $K_0\le1+hr$ with $h=1.1,1.2,2$ through $r=.8,1.2,\infty$,
respectively. These are checked by clearing denominators, using
Bernstein coefficients on the bounded intervals and ordinary
coefficients otherwise. For $r\le.8$ the logarithmic surcharge
is at most $(1.1r)^2/[2(1+1.1r)]\le.258r$.
Beyond $.8$, $X\ge rw(.25+w)/3$ and $a\le.2678$ imply $X\ge2hr$
with the applicable $h$, so $1+X+X^2/2$ suffices.
Thus the density is at most $e^{-\delta w-w^2/2}$
with $\delta=.22,.18$ for the two groups of rows.
For $s\le3$ replace the linear exponential by its upper quadratic.
Apply the tangent remainder formula in Lemma~\ref{cp-exterior}
at $\sqrt{1+q_0}$ instead of $\sqrt2$ for the powers $1,2,3$,
multiplying by $s+\sqrt{q_0}$ to express the cost in $H_*$.
Use the endpoints of each interval of length $1/1024$ in $s$
and $1-PH\le q_0\le1-lh$ separately in each positive or negative
term. The positive remainders divided by $(q-q_0)^2$ decrease
in either argument by the integral form of Taylor's formula. The ratio is below $E$. For $s>3$ the pure Gaussian
slope bound gives $.238/(s-1)$, and the curvature tangent loss
$.812/s+2a/(3s^2)$ is below $.019(s-\sqrt{q_0})^2(s+\sqrt{q_0})$.
Indeed the estimates on $g_s,g_0,F_a$ in Lemma~\ref{cp-exterior}
still hold. For the first, $b/s<.103$ and
$1/(b+s)+s/(b+s)^2\le 2/s-b/s^2$. For the last use
$A_t\le w^3/3$ and $J e^{-bt-t^2/2}\le e^{-w^2/2}$, which follow
from $p_a\le w$, $J\le e^{2aw/3}$ and $a<b$.
This proves the stated costs.

For the scalar coefficients put $A_y=\int_0^t p_y(r)^2\,\diff r$
and write $\langle f\rangle_{y,b}$ for the integral against the
unnormalized kernel at inverse radius $y$ and pressure $b$.
With $Q_0=1-PH$ one has
\begin{align*}
 F_a(q_0)&\le F=(1-lh)\langle A_h\rangle_{H,l},&
 -g_a'(q_0)&\le G=\langle I_h\rangle_{H,l},\\
 \lambda&\le1-Q_0\langle I_H A_H\rangle_{h,P}/\langle A_h\rangle_{H,l}<.34 .
\end{align*}
On each of twenty equal intervals $[u,v]$ in $[h,x_+]$ use
$\mathcal D'(\xi)\ge\langle (1-lv)A_v+lI_v\rangle_{u,P}$.
Indeed the multiplier is the integral of $r(r+b)/(1+\xi r)^2$.
The scalar checks in \texttt{reverse.py} use ball integration as
above, with tail below $10^{-16}$ by integration of
$t^5 e^{-t^2/2}$ beyond ten.

It remains to bound the signed projection. Use the local letters
$D',Z',w'$ for $D,Z_1,w$ in the proof of
Lemma~\ref{cp-radial}. Its identities give
\[
 q_0\Psi=R_0+b[\lambda Z'+(1-2\lambda)D'-w']-(1-\lambda)BL.
\]
By affinity test $\lambda=0,.34$. Put
$j=\max(\lambda,|1-2\lambda|/2)$, $r=r_J/D\le t/Q_0<1$,
$t_+=(1-lh)^{1/2}$, $H_1=t_+e+\sqrt{er}$.
Then $H_*/D\le H_1$ and $\kappa/D\le t-Q_0r$.
Write $H_2=(1-1/\sqrt{d_+})^2$ for the angular coefficient with
$d_+$ the largest dimension of the row. Use
$J=2-1.25Pt_+$ and the earlier $\omega$ with
$B_+=PH$ and with dimension $22$ in its denominator for the
last two rows, the actual dimension elsewhere.
By $|Z'|+2|D'|\le\sqrt{L j_\theta}$, the bound for $f$ and Cauchy
on $z$ and the complementary angular term,
\begin{align*}
 q_0\Psi/D\le{}&
 \sqrt{\left[\omega^{-1}+P^2e(2j^2/J-\omega^{-1})_+\right]
 [C(t-Q_0r)+PH_2 H_1]}\\
 &+.32Pj\sqrt{er}-(1-\lambda)lhL/D .
\end{align*}
In detail, $\sqrt{j_\theta}\le n_0\sqrt{r_J}+\sqrt{2U/J}$.
Pair the latter radical times $jb\sqrt L$ with
$\sqrt{(D-b^2L)z}$. Their combined squared coefficient is
$(D-b^2L)/\omega+2j^2b^2L/J$.
Multiply the last displayed projection bound by $PF/Q_0$,
add $P^2(GL/D+E H_1)$ and then increase $L/D$ to $e$ in the
combined expression. This is legitimate since $P^2G>(PF/Q_0)lh$
and the projection bound remains positive. Divide by the lower
bound for $\mathcal D'$ to get the column $\pi_0$.
The verification uses $1024$ equal intervals in $r$, keeping
the left endpoint in the negative term of the radical.
In each case $x_- -a_0>\pi_0(da_0^2+Pa_0-1)$ by substitution,
where $x_-$ denotes the lower endpoint for $x$ in
Appendix~\ref{fr-extra}.
Thus $a\le a_0$ is impossible. These comparisons precede the
regression estimates with the final endpoints.

\subsection{The longitudinal and spectral estimates}\label{fr-last}
For $n=26,27$ the quartic lower bound for $K_{ee}$ in
Appendix~\ref{aushape} gives more than the inverse column alone.
On the same $24$ subintervals its degree-four Bernstein coefficients
exceed $.43248,.43189$, respectively. Thus the longitudinal
corrections in \texttt{V207}, \texttt{V209} may use
$\operatorname{sym}K\succeq .431I,.430I$, respectively.

Take $\delta=.772-.00575(n-1)$ from Appendix~\ref{fr-extra},
$P=.25342$, $l=.25083$ and $(v,s_0,M_+)$ from the $v,s,M_+$
columns of Appendix~\ref{aushape}. Use $a\le A=.2201,.2174$
from Appendix~\ref{fr-coupled} and $\tr\mathcal R\le\Gamma\le
G=.01469,.01586$ from Appendix~\ref{fr-joint}, respectively.
Pair the position drift with a unit first odd eigenfunction.
The singular-value bound in Section~\ref{hk-sixteen} gives
\[
 \lambda_1\ge1-P\sqrt{v/(s_0-P^2v/\delta^2)}
 >\beta_0,\qquad \beta_0=.851,.848 .
\]
Apply \eqref{auhigh-loss} with $\lambda=1+\delta$.
Since $\|F\|\le AM_+$ and the field prices
$\lambda_*=1.55,1.54$ are below $\lambda$,
\[
 (\lambda_*-\beta_0)q_0\le\frac{P^2}{s_0\delta^2}
 \left(G+\frac{(1-\beta_0)^2AM_+}{4l}\right)
 <.00504,.00542 ,
\]
respectively. This suffices for the losses $.00628,.00695$.

For $22\le n\le25$ start with $\beta_0=.84$. The same test gives
$q_0<.011$, so in the first eigenvalue bound replace the denominator
by $s_0(1-q_0)$, using the preceding proof of \eqref{auhigh-loss}.
This gives $\beta_0=.86,.853,.849,.845$, respectively.
Recomputing at these floors gives losses below
$.00384,.00443,.00488,.00545$ for
$\lambda_*=1.546,1.58,1.57,1.56$. In particular the first low fraction
is below $.00384/(1.546-.86)<.00784$.

At rank $15$ take $\delta=.772-.00575d$ at $d=19,24,28$ for the three
bands and $(l,P)=(.2591,.26195)$. The first test gives
$\beta_0=.85,.8417,.8333$. Use $\lambda_*=1.653,1.634,1.611$
in the weighted inequality of Appendix~\ref{auprojection}, retaining
$1+\delta$ in \eqref{auhigh-loss}. Then
$\lambda_*-3(\lambda_*-\beta_0)q_0>1.63860,1.61507,1.58600$,
respectively. At rank $14$ the multiplier is constant.
The shifted position estimate gives
$1.682-.2714^2(.00761)/(.88\cdot.682^2)>1.680$.

\subsection{Closed cells in the field comparison}
For $k=14$ and the first $k=15$ band, the caps on $a^2$
in \texttt{V242} and \texttt{V219} follow by squaring $.26711$
and $.2581$. The checks in Appendix~\ref{fr-joint} give
$D_*<.158,.20$ respectively, as in \texttt{V241}, \texttt{V217}.
The additional cutoff in \texttt{V219} is
$D_*<3.6(.2581\mathsf B/.2591-1)$. For $a\le.244$ use $D_*<.20$.
Otherwise in Appendix~\ref{fr-coupled} take $t=0$ in the pair
bound, $c=.495$, $\tau=.973$, $G=2.078$ and $S<3.36$.
These follow from $2+ab+\Lambda<2+.26195(.2581)+.0095$
and the shape estimate. We may take $K=.40$ since, for
$u=y+z\le2.252$,
$(1+u/2)^4(2.252-u)<6.4(1+.237u)$
by bounding the factors on $100$ equal intervals.
With $V_0=.06663/[2-.06663(1.074+1.49\cdot3.36)]$ we obtain
\[
 (1+.252c+.8V_0/.748)w_*\ge
 c(1-.06663\lambda)-.4V_0[1.074+(19\cdot.06663+2.65)\lambda].
\]
Thus $w_*>.406-.10\lambda$ and
$\Lambda+\omega W(\tau)>.406\omega aD_*$ since $a>.10\omega$.
Apply the pressure inequality and use
$(1+.26195/.693)/.406<3.6$, $a\ge.2591/\mathsf B$.

For $20\le d\le24$ and $25\le d\le28$ the increasing affine
bounds on $1+D_*$ are, respectively,
\[
 1.202+1.62(\mathsf B-1.085),\qquad 1.303+.43(\mathsf B-1.16).
\]
Indeed at $\mathsf B=.2591/A$ each exceeds
$dA^2+.26195A$ by more than $.00098$ for the corresponding
upper endpoint $A$ in Appendix~\ref{fr-coupled}.
These are (S.1) and (U.1) of \texttt{S98zzzs}, \texttt{S98zzzu}.
The decreasing bound on a band follows as in
Section~\ref{hk-verification} from $1+D_*=(d+\mathsf B)b^2/\mathsf B^2$.

As a separate check of Section~\ref{hk-verification}, cut the
$\mathsf B$ and $p$ axes at the endpoints of the initial boxes.
For a closed cell with $y\le p\le z$, merge the radial intervals of
boxes containing that cell. They cover $[y^2-1-D_0,L_*]$ whenever
this interval is nonempty. The $4623$ comparisons in
\texttt{domains.py} include the shifted rectangles.

\section{Initial bounds for the last crossing}\label{app:check-start}
\running{Initial bounds for the last crossing}
We detail the passage from the contact hypotheses to the inputs of
Appendix~\ref{auminor}, and from its affine bounds to the two operator
estimates used in Appendix~\ref{auentrance}. We use the notation of
Section~\ref{cp-section}. In particular $L=\Lambda/b^2$, $s^2=q$,
$\theta=s\chi$, $m=\E s$, $\mu=\E(q\chi)/Q$, $x=\sqrt{r_J}$,
$V_A=D-b^2L$, $D=da^2-1+B$, $B=ab$, $y=a/b$.
Here $x$ is distinct from the reciprocal radius $x_*$.

\subsection{The whole pressure interval}\label{check-hazard}
At fixed hazard let $\mathcal D(c,b)=T(b,1/c)$ as in \eqref{exterior}.
For $0<b,c\le .254$, we have $\mathcal D_c>0$ and
$\mathcal D_b+\mathcal D_c<0$. Indeed the logarithmic derivative of the
integrand in direction $(1,1)$ is
\[
 -\frac{\log(1+ct)}c+\int_0^t\frac{r(b+r)}{(1+cr)^2}\,\diff r
 \le -t+(b+c)t^2/2+t^3/3.
\]
After multiplying the integrand by $t$ and normalizing, the density
relative to $t e^{-t^2/2}$ decreases. Its first two moments are therefore
at most $\sqrt{\pi/2},2$, and $.254\sqrt{\pi/2}+2/3<1$.
Differentiation is justified by Gaussian domination. Thus $x_*'(b)>1$.
At this crossing $x_*\le 1/R_{16}(w)<1/4<b$ by
\eqref{radiusbracket}, so $x_*/b$ increases. The endpoint ratios give
$.9658<x_*/b<.98614$ without assuming either type of contact.

Here are rational checks of the pressure endpoints of all eight crossings.
For row $k$ and $\sigma=\pm1$ put
$(r,s)=10^{-12}(i+1000\sigma,j+1002\sigma)$.
\[
\begin{array}{r|rr@{\qquad}r|rr}
 k&i&j&k&i&j\\\hline
9&3004048765823&3172133329552&13&3607937719584&3747452261921\\
10&3165761365117&3325096874188&14&3743800177109&3878185210668\\
11&3319663008692&3471485340844&15&3874921178796&4004703390809\\
12&3466781415183&3612060792146&16&4001763503674&4127385271796
\end{array}
\]
Both $F_k(r)-F_{k+1}(s)$ and $\rho_k(r)-\rho_{k+1}(s)$ have
sign $-\sigma$. To reproduce the signs replace the exponential in each
density by its Taylor polynomials of degrees 81 and 82, also integrating
them from zero for the distribution functions. For $\pi$ use 32 and 33
terms in each arctangent of Machin's formula. The densities decrease here.
For instance, for $\sigma=-1$ the larger rank at mass $F_k(r)$ has
radius greater than $s$ and hence perimeter less than $\rho_k(r)$.
Single crossing brackets both true radii. The pressure and ratio for
rank $i'$ at radius $r'$ are $r'-(i'-1)/r'$ and $1/(r'^2-i'+1)$.
The checks use no rounded tie mass.

\subsection{First bounds without an inverse assumption}
We give the details of the start in \archivefile{src/S98zzo.md}{S98zzo}.
Lemma~\ref{cp-angular} gives $z\le (5.59/9)\kappa<.622\kappa$
when $\kappa>0$, and $z=0$ otherwise. We use the weaker coefficient $.622$
throughout this appendix. The ground identity \eqref{cp-ground} gives
$j\le1.08\kappa+\E(q\theta)/b$ since
$9\chi^{4/3}-10\chi^2\le1.08$ and $0\le\chi^3\le\chi$.
Also $\E(q\theta)/b=T+y-B(y+2L)\le T+.9375$.
By the trace inequality and Lemma~\ref{lem:debit},
\[
 V_A\le(2y-1)(1-B)-b^2(1-y)L,\qquad
 b^2L<b(b+.756)(1-y).
\]
The bounds on the exterior mean in Appendix~\ref{auminor} use only $a\le b$
and $b\le.254$. Set $A_b=b(b+.756)$. If $y\ge.75$ or $L\ge.25$,
then $V_A\le(1-.75b^2)(2y-1)$.
Apply Cauchy in \eqref{cp-projection} with the unit vector
$(\sqrt{2y-1},\sqrt{2(1-y)})$ to get
\[
 T\le\sqrt{.622(1-.75b^2)T+A_b(2.08T+.9375)/2}+A_b/4 .
\]
Otherwise use $T\le\sqrt{.311T}+b\sqrt{(2.08T+.9375)/4}+b^2/4$.
Both right sides increase with $b$. At $b=.254$, division by $T$
excludes $T\ge1.105$. Thus $M\succeq.3851bI$ by \eqref{r27}
since $1-Q<b^2+.378b$. Lemma~\ref{cp-inverse} gives $Z\preceq1.96M$.

For the next three steps take $p=.26$, $r=1-p^2$,
$A_0=2.09(1+p/.586)$, $d_0=1.8675$. Given $Z\preceq cM$, put
$\ell=[(1-p^4)(1-pc)]^{-1}$ and $m_0=(1+c)/(1-p^4)$.
By Lemma~\ref{cp-inverse} and the $W(1)$ estimate of
Appendix~\ref{auminor} with $.80$ replaced by $c$,
$L\le\min(\ell T,m_0(1-y))$.
For $R=T-\kappa$, \eqref{cp-retained} gives
\[
 A_0(1-y)\ge T+.441L-p\sqrt{LR/r}.
\]
Indeed $T\le2.09W(1)/b+bH_*$. For $s\le1.09$ compare each
curvature directly. Above $1.09$ use $\tr A(A-a\Pi)^2\le s^3$
by $\tr A\le2s/b$, and
$(1-2.09/(1+s))s^3\le(s-1)^2(1+s)$.
Completing the square gives $1-y\ge .317T$.

Suppose $T\ge t$ in a row of the following table. We use
$\mu\le u$ and $.317t\ge U$.
\[
\begin{array}{rrrrrr|rr}
 c&u&\alpha&v&U&t&c_{\rm next}&\mu_{\rm next}\\\hline
 1.96&1&.995&.43&.21&.684&1.51&.59\\
 1.51&.59&.746&.40&.186&.600&1.41&.525\\
 1.41&.525&.684&.39&.179&.580&1.39&.511
\end{array}
\]
Use the tangent at $.78$ to $(2y-1)(1-y/16)$, giving
$V_A\le .94355-d_0(1-y)-b^2(1-y)L$.
In the cancellation bound following \eqref{cp-angular-budget}
take $\omega=3.2$, $h=1/(2v\omega)$, and relax $2.10$ to $2.198$
and $.766$ to $h_0=1,1,.90$ in successive rows.
For $1-y$ take the weighted mean, with weights $\alpha,1-\alpha$,
of $L/m_0$ and $(T+.441L-p\sqrt{LR/r})/A_0$. Thus for
$C=2.198/(12.8v)$, $F_0=ph_0/(12.8v)$,
\[
\begin{aligned}
 [1-C+d_0v(1-\alpha)/A_0]T
 &\le .94355v+J_0L+D_1\sqrt{LR/r}-CR,\\
 D_1&=F_0+pu+d_0pv(1-\alpha)/A_0,\\
 J_0&=p^2[1-(1+v)U+6.4v/(2-1.25p)]
       +F_0-d_0v[\alpha/m_0+.441(1-\alpha)/A_0].
\end{aligned}
\]
The last three terms of the first line are at most
$\ell T[J_0+D_1^2/(4Cr)]_+$. Substitution contradicts $T\ge t$
with margins above $.0056,.0027,.0008$ respectively at $t$.

For the updates write $N_\chi=\E q(\chi-\mu)^2/b^2$,
$v_s=\Var(s)/b^2$ and $\mathcal Y=\E\theta^2/b^2$.
The ground formula with the two centers in Lemma~\ref{cp-angular}
and $q|\nabla\chi|^2\le4K/3$ give
$(2-1.25p)N_\chi\le4\kappa/3+pH_*$.
Indeed $9(\tr\alpha^4-\chi^2)\le4/3$ for $\alpha=A/s$.
Complete the square in $\sqrt R$ in this estimate and in the
bound on $1-y$. This gives
\[
\begin{aligned}
 Q&\ge Q_-=1-p^2[1+(1-1/m_0)\ell t],&
 v_s&\le(\sqrt\ell+1/\sqrt r)^2t/2,\\
 N_\chi&\le(4/3+p\ell+3p^2\ell/(16r))t/(2-1.25p),&
 \E(q\theta)/b&\le 1+[1-(1-p/(7r))/A_0]t.
\end{aligned}
\]
In the last bound retain $1.75b$ in place of $.441$ before
completing the square. By $s^3\ge2s^2-s$ and Cauchy applied to
$s(\chi-\mu)$ and $1-ms/Q$,
\[
 (2Q-\sqrt Q)\mu/b\le \E(q\theta)/b+p\sqrt{N_\chi v_s/Q}.
\]
Both the resulting bounds for $\mu$ and $\sqrt Q\,\mu$ decrease
in $Q$. Use $Q_-$ here and in Lemma~\ref{cp-inverse}. Repeating
the update with $c=1.39$, $t=.58$ gives
$Q>.8964$, $\ell<1.574$, $\mu<.511$,
$\mathcal Y=N_\chi+Q\mu^2/b^2<4.063$.

\subsection{Two successive rank comparisons}\label{app:check-ranks}
Reset $p=.254$, put $E_0=.987-y$ and $X=1-Q$. For $Z\preceq cM$,
the estimate for $W(1)$ in Appendix~\ref{auminor} gives
\[
 \frac{1-bc}{1+c}L\le W(1)/b<
 (1+b/\omega)E_0-bL/\omega .
\]
Thus $L<2.213E_0$ at $c=1.39$ and $L<1.969E_0$ at $c=.96$.
The following rows are used in order. In the first use $L\le1.574T$.
The second requires the improvement $L\le1.019T$ proved below.
\[
\begin{array}{c|ccc|cccc|rrrr}
 &g&c_1&c_2&U&j_0&\eta&\mu_+&A_1&v&J(y)&x_0\\\hline
 1&.480&1.26&3.45&1.38&.23&.12&.511&8.66&.278&.1398+.039y&.205\\
 2&.486&1.244&2.90&1.375&.21&.10&.441&8.36&.284&.136+.0368y&.148
\end{array}
\]
In each row $M\succeq gb(I-S)$ by the directional argument of
Appendix~\ref{auminor}, using $X<.104,.082$ respectively.
Indeed $S_e\ge b^2/(2+X)^2$ follows by first using $S_e\ge b^2/4.58$
in the quotient there. The resulting lower bound divided by $b$
is $(1+.20b^2)/(2+X)$.

We spell out the calculations shared with \eqref{auminor-tilt}.
Let $V_*$ be the minimum of $\E|A-\Pi R|^2$ over symmetric $R$.
Use the proof with the diagonal test matrix zero and Young costs
$(U-1)j_B,j_0j$. For the three bounds $C_2,C_o,C_t$ take
$(1.230,.767,.277)$ and $(1.146,.498,.270)$ respectively.
Indeed $|C|^2\le Q+b^2\mathcal Y\le1+p^2(\mathcal Y-.5)$ by Jensen.
The trace satisfies $1-p^2/(4m^2)\le a\tr C\le1+p^2\mathcal Y/4$
by $\E\theta\ge am^2$ and Cauchy. The former follows from
$\chi\tr A\ge s$ and $\E\tr A=1/a-b$.
Use $m^2>.793,.850$ respectively by \eqref{cp-retained},
$na^2\ge1-p^2/4$ and $na^2\le 2+p^2,1.485$ respectively.

Substitute the bound
\[
 j\le\frac{2(1+\eta)}{1.6825}
 (2.198\kappa-3.2z+h_0pH_*)+(1+1/\eta)\mu_+^2x^2
\]
with $h_0=.84,.815$, respectively, and add
$A_1[vV_A+z/(4v)+(.16+p^2)L+p^2j/.64-T]$.
It is nonnegative by \eqref{cp-projection}. Eliminate the negative
multiple of $T$ by \eqref{cp-retained}. The coefficients of $\kappa,z,x^2$
are negative. Keep $-(A_1+U)BL/2$ together with
$(A_1-U)Bx\sqrt L$ and bound $1-B/2$ below by $1-p^2/2$.
After completing the square the cost in $L$ is convex in $B$.
At both $B=1/32,p^2$ it is below $3.368,2.859$ in the respective
rows, after division by $2-Up^2$. This gives
$V_*/b^2\le c_1V_A+c_2L$.
For the signed projection itself use $\omega=3.2$ and $h=1/2.56$
in the cancellation bound. Put $C_*=2.198/5.12$, $d_*=1-C_*$.
Both centers are at least $\ell a$ for
$\ell=.70,.78$ in the respective rows. Indeed
$\E(q\chi)\ge a(\E s^{3/2})^2\ge am^3$, by $\chi\tr A\ge s$
and Cauchy. For a center $c'\in[\ell a,1]$ the maximum of
$\chi(\chi-c')^2$ on $[0,1]$ is at most $(1-\ell a)^2$,
as $4/27<(1-\ell a)^2$. Since $b(1-\ell b y)^2$ is increasing,
the coefficient of $H_*$ is at most $h_1=p(1-\ell p y)^2/5.12$. Hence
\[
 d_*T\le .4D+J(y)L-.415(x-x_0)_+^2 .
\]
Indeed the cost in $L$ before completing the square is at most
$h_1+p^2(y+2.56/1.6825-.4-C_*y/2)$.
The other terms are bounded by
$(h_1+p\mu_++C_*p^2y)x\sqrt L-C_*(1-p^2y/2)x^2$.
The centers use $\sqrt L<.888,.714$ respectively, and the second
center falls below $.124$ once $L<.36$.

For $y\le.720$ in row one use
$D\le (2y-1)(1-y/16)+p^2 yL$ by the corrected trace
\archivefile{src/R184a.md}{R184a}. Elsewhere use the eigenbasis
of $R$ from Appendix~\ref{auminor}. Each tangent law has mass
$h_i=(I-S)_{ii}$, mean $m_i\ge gb$ and variance $V_i$ before
normalization. Write $\phi(t)=t(t-a)^2/(1+t)$.
Its remainder at $m_i$ equals
$(t-m_i)^2[1-(1+a)^2/((1+t)(1+m_i)^2)]$.
Thus $\sum h_i\phi(m_i)\le W(1)+\delta V_*$ with
$\delta=(1+a)^2/(1+gb)^2-1$.
For $w=1.33-1.08y$ up to $.80$ and $w=2.375(1-y)$ thereafter put
\[
 r_0=1-y/g,\quad e=(1/g+b)(1-w)^2,\quad
 \epsilon=-(1+a)r_0w^2,\quad
 \beta=-2r_0w-(1+a-r_0)w^2 .
\]
For $r=1-a/t$ and $t\ge gb$ we have
\[
 \frac{e\phi(t)}{bt^2}-(r^2+\beta r-\epsilon)
 =\frac{(r-r_0)(r-(1+a)w)^2}{1+a-r}\ge0 .
\]
Multiply by $h_i m_i^2$ at $t=m_i$ and sum. This yields
\[
 V_A\le V_*+\epsilon(1-B)+(\beta-\epsilon)(b^2L+V_*)
              +e[W(1)+\delta V_*]/b.
\]
Substitute $V_A=D-b^2L$ and the preceding bounds. After clearing
$(1+gb)^2$ the multiplier of $V_*$ is positive and that of $D$
on the left exceeds $.93$. Both are tested before division.

After clearing denominators the bound for $D$ is affine in $L$ and in
$1/\omega$ separately. Use $.597,.756$ for the latter parameter's
denominators and put $\widehat T=T+.727(x-x_0)_+^2$.
For the first row take $L=0,2.213E_0$. This gives
\[
\begin{aligned}
 da^2&<\min(1.420,2.58-1.45y,3.50-2.50y),\\
 \widehat T&<\min(.500,1.257-y,1.20-y+y^2/16+yL/8).
\end{aligned}
\]
Indeed $D$ is bounded by the corrected trace up to $.72$, and
the Hermite comparison applies thereafter. Thus $L<.787$.
The first operator comparison and the reflection below now give
$Z\preceq .96M$, $L\le1.019T$. In particular $L<.5095$,
$y+L<1.267$, $m^2>1-1.267p^2-1.045p^2>.850$ and
$\mu\le p\sqrt{2.76/.918}<.441$, as used in the second row.

For that row $da^2\le1.34$ up to $.67$ by the corrected trace.
On $[.67,.77]$ first use $L=0,1.019T$ in the bound on $d_*T$.
The coefficient left after collecting terms in $T$ is positive and
$T<.417$. Above $.77$ take $L=0,1.969E_0$ instead.
Thus $L<.425$. Using this endpoint through $.77$ gives
\[
 da^2<1.373,\qquad \widehat T<\min(.417,1.205-y,1.15-y+y^2/16+yL/8).
\]
In both comparisons the bound for $\E(q\theta)/b$ follows since
$B\ge y/16$. The second operator comparison now gives the hypotheses
used to derive the six affine bounds in Appendix~\ref{auminor}.
Use these for the third operator comparison with the second budget,
$x_0=.124$, $L\le\min(.36,1.723(.98614-y))$ and $T<.37020$.
In particular $Q>.926$. The same substitution gives
$\widehat T<1.09-y+y^2/16+yL/8$.

\subsection{The three operator comparisons}
Use the following rows in the indicated order. $T_+,L_+,\zeta_+$ are
upper bounds for $T,L,\E(q\theta)/b$, respectively. The three conclusions
in each row are $\mathcal Y<Y_+$, $Z\prec\tau I$ and $Z\prec cM$.
\[
\begin{array}{ccc|cc|rrr|rrr}
 T_+&L_+&\zeta_+&Q_-&g&Y_+&\tau&c&R_0&d_1&x_0\\ \hline
 .500&.787&1.20&.906&.465&2.76&.350&.96&.2245&.326&.205\\
 .417&.425&1.15&.922&.470&2.255&.305&.80&.34&.40&.148\\
 .37020&.360&1.09&.926&.477&1.98&.283&.73&.422&.57&.124
\end{array}
\]
Here $Q>Q_-$ follows by intersecting the constant and decreasing
bounds for $L$. Use Lemma~\ref{cp-inverse} with the preceding
$c'=1.39,.96,.80$ to get $M\succeq gbI$. With
$s_+=.888,.652,.60$, put
\[
 k_0=T_+-.935x^2,\quad H_0=L_++s_+x,\quad v_0=(s_++x)^2/2,
 \qquad n(h)=\frac{hk_0+pH_0}{1.6825}.
\]
Then $\kappa\le k_0$, $H_*\le H_0$ and $v_s\le v_0$.
For $n_0=n(4/3)$ the mean estimate above gives
\[
 \mathcal Y\le n_0+
 \frac{1.11\zeta_+^2+(1+1/.11)p^2n_0v_0/Q_-}{(2\sqrt{Q_-}-1)^2}<Y_+ .
\]
For a unit $e$ put $t=e^\top Ze$, $r=\E A_{ee}^2\le t$,
$f=\nu_e^2+A_{ee}^2/q\le1$. Projecting $\Pi e\otimes\Pi e$ off $A$
and using $A^2-\theta A\perp A$ gives
\[
 t/b\le\sqrt{.622k_0(1-\E f)}+\sqrt{Y_+r}.
\]
Since $\E(q f)=t+r$, the triangle inequality for the vector of
norms of $s\sqrt f,s\sqrt{1-f}$ compared with $m$ times the
corresponding norms without $s$ gives
$\sqrt{1-\E f}\le\sqrt{1-t-r}+b\sqrt{v_0(t+r)}$.
Indeed the determinant with columns
$(\sqrt{t+r},\sqrt{Q-t-r})^\top$ and $(\sqrt{\E f},\sqrt{1-\E f})^\top$
has absolute value at most $b\sqrt{v_0}$. Enlarging $Q$ to $1$ decreases
the signed determinant. Resolve the second column along the resulting
unit column and its perpendicular.
Divide the bound on $t$ by $t$. For $t\ge\tau$ and $r/t$ fixed
the maximum occurs at $t=\tau$, then at $r=\tau$ since
$Y_+(1-2\tau)>.622T_+\tau$. The bound is strictly below one.

Suppose $Ze=c_*Me$, $c_*\ge c$, and put $R=|Me|^2/t$.
The spectral measure of $M^{-1/2}ZM^{-1/2}$ weighted by $M$ has mass
$(1-B)/a$, first moment about $a$ equal to $-b^2L$ and second
moment at most $bT$ by matrix Cauchy. The atom at $c_*$ has
mass at least $c_*R$. Cauchy on the complement gives
\[
 cR[(c-a)^2+abT+2ab^2(c-a)L]\le bT,\qquad
 R\le R_0-d_1(x-x_0)_+^2.
\]
For the second inequality in row one maximize
$\min(.50,1.257-y)/(c-py)^2$ at $.757$.
The resulting constant is below $.2245$ and the displaced
square has coefficient at least $.2245(.727)/.50>.326$
when the constant is relaxed to $.2245$.
In row two up to $.67$ take $T\le.417-.727(x-.148)_+^2$.
Elsewhere use the preceding bounds for $T$ in the first inequality
with $R=R_0$ before restoring the square. In rows two and three its coefficient in the bound
for $R$ is at least
\[
 \frac{.727(.25)(1-pcR_0)}
 {c[(c-.125)^2+p^2T_++2p^3(c-.125)L_+]} .
\]
For the third row one may use $pT$ on the right and $y/16,y/32$
in place of $ab,2ab^2$ on the left.

Put $W=A/s+\chi\nu\nu^\top$, $\phi=s(W-\E(sW)/m)e$, $\Phi=Y_e\nu-Fe$.
For $N=n(2.374)$ we have $\mathcal J(\phi,\phi)\le2b^2N$ by
\eqref{cp-ground}, since $|(W-\E(sW)/m)e|\le1$ and
$\E q|\nabla(We)|^2\le2.374\E K$. For the latter put
$\alpha=A/s$, $P_\nu=\nu\nu^\top$, $\gamma=\alpha^2-\chi\alpha$.
Every $B_i=s\nabla_i W$ annihilates $\alpha$ and $P_\nu-3\gamma$
under the trace pairing. For a unit $v$ put $h=P_\nu:vv^\top$,
$u=\alpha:vv^\top$, $z'=3\gamma:vv^\top$.
In the dual of the squared norm $|B_i|^2-3(B_i:P_\nu)^2/8$
the squared distance of $vv^\top$ to the span of the annihilators is
\[
 1+3h^2/5-u^2-(8h/5-z')^2/(8/5+9|\gamma|^2)\le1.
\]
Indeed $z'\le3(\chi^{1/3}-\chi)u\le\sqrt{4/3}\,u$ and $9|\gamma|^2\le4/3$.
Sum the resulting operator bounds and use Lemma~\ref{cp-angular}
with $1+(5/8)2.198<2.374$.

Write $w=\E(sA)e$, $f_0=|Fe|/\sqrt t$ and
$K_e=\mathcal Q(\Phi,\Phi)/t$ for the ordinary form.
The Jacobi operator takes $Y_e\nu$ to $2Ae+b\nu_e\nu$. Hence
$tK_e=2Me\cdot Fe+(1-Q)|Fe|^2-b e^\top Fe$.
Expand ordinary stability on $\phi+\lambda\Phi$.
Use $|\E(q\phi)|^2\le2b^2N\Lambda$ by form Cauchy with $1$,
complete the normal square and minimize the tangential quadratic
in $\E(sW)e/m$. This gives
\[
\begin{aligned}
 (1+2\lambda)t\le{}& b^2N+(1+\lambda)^2w^\top(QI-Z)^{-1}w\\
 &+\lambda |Fe|\sqrt{2b^2N\Lambda}
 +\lambda^2(tK_e/2+b^2 e^\top Se/4).
\end{aligned}
\]
Since $S\preceq c'F$ and $S\preceq Z/(1-pc')$, set
$h=c'/[(1-pc')c]$, $s_0=\min(1,\tau/(1-pc'))$.
Then $e^\top Se\le ht$,
$f_0\le\sqrt{R_0}+p\sqrt{s_0h}$ and
$K_e\le2\sqrt{R_0}f_0+(1-Q_-)f_0^2-.25/c'$.
Here $Z\preceq c'M\preceq c'F$.
Using $gbI\preceq M\preceq U_0I$ with $U_0=.445$ by the Schur
complement for $Y,\nu$ gives $gbU_0/t\le(U_0+gb)/c-R$.

For the three rows respectively take
\[
\begin{array}{ccccc}
 \lambda&\delta&J&\eta& f_{0,+}\\\hline
 .15&.026&1.10&.30&.854\\
 .14&.030&.665&.193&.787\\
 .14&.026&.736&.20&.828
\end{array}
\]
Thus $K_e/2+p^2h/4+f_0^2p^2L_+/(2\delta)<J$.
Put $v=v_s$, $\sigma=|\E((s-m)A)e|/(b\sqrt t)$.
Then $|w|/\sqrt t\le\sqrt{(Q-b^2v)R}+b\sigma$, $\sigma^2\le v(1-R)$.
After weighted Cauchy the joint test requires
\[
 1+2\lambda\le J\lambda^2+
 \frac{(1+\delta)pN}{gU_0}\left(\frac{U_0+gp}c-R\right)
 +\frac{(1+\lambda)^2}{Q_--\tau}
 \left(\frac{(Q_--p^2v_0)R}{1-\eta}+\frac{p^2v_0(1-R)}\eta\right).
\]
Here the final quotient decreases in $Q$ and increases in $b^2v$
as $R<1-\eta$. In row three drop the negative term in the numerator.
For $R\ge.34$ there use $\eta=.125$ and replace $v_0(1-R)$ by
$.436^2(.6+x)^2$. Indeed ordinary form Cauchy on $s-m,\Phi$ gives
\[
 2\sigma\le\sqrt{K_e[(\sqrt L+x)^2-2v]}+
 b\sqrt{v/(1-pc')}+bf_0(L+x\sqrt L).
\]
Here $\mathcal Q(s-m,s-m)\le b^2[(x+m\sqrt L)^2-2v]$
and $|\E((s-m)q)|\le b^2(L+x\sqrt L)$ by $\mathcal J$.
Use $K_e<.814$ and retain $e^\top Se/t\le1/(1-pc')$
in the normal term. Put $u=\sqrt v/(.6+x)$. Up to $u=.536$
use $\sqrt{.66}\,u$. Thereafter
$\sqrt{.814(1-2u^2)}/2+.143u+.064$ decreases from below $.436$.
The joint test fails at both endpoints of each $R$ interval by the
polynomial checks below. This proves $Z\prec cM$, hence $S\preceq cF$.

\subsection{The reflection between the first and second rows}
The first row gives $L\le1.329T$ by Lemma~\ref{cp-inverse}.
Apply the tangent laws above to $t(t-a)^2$. Its remainder at
$m_i$ is $(t-m_i)^2(t+2m_i-2a)$. Thus
$.48V_A\le T+1.52V_*$, so
$\E|X_{\rm tan}|^2\le V_A+b^2L<4.16T$ for $T>0$,
where $X_{\rm tan}=a\Pi Y$.
Assume $L\ge.97T>0$. The last bound is then below $69\Lambda$.
Use Lemma~\ref{cp-tail} at $J=3.20$ with the following upper
endpoints and the same formula for $\epsilon_0$ as in
Appendix~\ref{auentrance}.
\[
\begin{array}{c|rrrrr}
 y_+&.83&.86&.90&.94&.987\\
 d_*&1.420&1.377&1.333&1.250&1.150\\
 k&16&14&13&11&9\\
 H&1.88&1.85&1.83&1.77&1.67
\end{array}
\]
Then $c_1=.002,c_2=.000715,c_3=.00041$ suffice.

Suppose $D_0=1+\tr\mathcal R/\Lambda\le1.322$.
Use $m_0=.465b$ in the symmetric part estimates of Lemma~\ref{cp-ratio}.
For $SF^{-1}$ the normalized argument is below $9$, and for $SM^{-1}$
below $11$. On $9\le z\le11$ put $u=m_0z$. Then
\[
 1+u^2+bu\ge1+(9\cdot.465/4)^2+9\cdot.465/16>
 11(6/14)^2\ge z((z-5)/(z+3))^2.
\]
Also $\|SF^{-1}\|^2\le.96\|S\|\|F^{-1}\|<4$ since
$(1-.244)S\preceq Z\prec .350I$ and $F\succeq .465bI$.
In Appendix~\ref{auentrance}'s reflection take
$(\mu_0,\zeta,\eta)=(.351,.343,.474)$, $\tau=.244$, $w=.12$.
Use $2$ in place of $.86$, $.465$ for the denominator of $V_1$
and $[.5,.987]$ as one interval. The quadratic in \eqref{cp-odd-tilt}
at $J$ has positive leading coefficient and negative discriminant.
The three bounds before \eqref{cp-reflection} are $.216,.245,.042$.
In particular at the three vertices the bounds for $q_W$ are below
$.191874,.238182,.244858$. The loss in the tail is below $.012374$
and the reflection costs less than $.157$. Thus
$D_0-1>.51439-.012374-.157>.322$, a contradiction.
Consequently \eqref{cp-paid} gives $L\le1.019T$. The same bound is
immediate for $L<.97T$ or $T=0$.

\paragraph{Reproducing the polynomial comparisons.}
On each interval $[l,u]$ the degree-$n$ Bernstein coefficient
of $z^j$ at $i$ is
$\sum_r\binom ir\binom{n-i}{j-r}u^rl^{j-r}/\binom nj$.
Use the actual degrees and take products in the two variables.
For the first two rank comparisons keep the whole $b$ interval
$[.25,.254]$ and split $y$ respectively at
$.72,.79,.80,.85,.94$ and $.67,.71,.77,.785,.80,.84,.92$.
In the angular test replace $2\sqrt{Q_-}-1$ by $.903,.920,.924$.
In the absolute test use $\sqrt{.622 k_0}\le m_1(1-m_2x^2)$.
The following rows also give the upper bounds used for
$\sqrt{1-2\tau},\sqrt\tau,\sqrt{Y_+\tau}$ and the right endpoints
of successive intervals starting at zero.
\[
\begin{array}{cc|ccc|l}
 m_1&m_2&&&&x\\\hline
 .55768&.935&.54773&.59161&.983&.205,.32,.50,.65,.732\\
 .50929&1.121&.6245&.55227&.82933&.148,.30,.40,.55,.668\\
 .47986&1.2628&.6589&.532&.7486&.124,.24,.36,.48,.63
\end{array}
\]
The right endpoint in each row exceeds $\sqrt{T_+/.935}$.
All coefficients of the strict differences are positive.

\subsection{The last crossing in smaller dimensions}\label{check-smaller}
The arguments up to and including the third operator comparison
apply also for $16\le d\le26$. The lower bound $y>1/2$ follows
from $da^2>1-B$, and we have not used the upper bound $Y_*(D)$.
The following comparison gives an independent check of the rank-16
inputs in Appendix~\ref{fr-coupled}.

First, if $L>.39T$, the first reflection still gives
$\tr\mathcal R>.322\Lambda$. Indeed replace the tail cost by
$.012374\cdot4.16\cdot16/(69\cdot.39)$. Subtracting this
and $.157$ from $.51439$ still leaves more than $.322$.

Second, after the third operator comparison we have $L\le.90T$
if $y\le.89$, by Appendix~\ref{auentrance}. For $.89\le y\le.98614$
we obtain $L\le.92T$ as follows. Assume $L>.92T$. Extend the last
tail interval to $.90$, then use
\[
\begin{array}{c|rrrr}
 y_+&.93&.95&.968&.98614\\
 d_*&1.207&1.153&1.117&1.0846\\
 k&11&10&9&9\\
 H&1.72&1.67&1.66&1.61
\end{array}
\]
The same three tail bounds apply. At $D_0=1.380$ and $w=.122$
use $.180,.194,.021$ for the three bounds in the reflection.
The last cost is below $.136$ and
$.52956-.01134-.136>.380$, so \eqref{cp-paid} gives $L<.92T$.

Now $\chi\ge1/\sqrt{26}$, so the two centers cost at most
$(1-1/\sqrt{26})^2<.647$. In the signed projection of
Appendix~\ref{auentrance} take $v=.34$, $C=1.915/(12.8v)$,
$h=.254(.647+.0561)/(12.8v)$ and $P=.25342$.
For $a\le A$ put $\delta=PA$. Keeping $B$ until the final step
in the square completion gives
\[
 (1-C)T\le v D+
 \left[h+P^2v(6.4/1.6825-1)+\delta(1-C/2)
 +\frac{(h+.38P+C\delta)^2}{4C(1-\delta/2)}\right]L .
\]
At $A=.25$ this gives $T<.612D+.332L$, $L<.792D$
using the unrounded coefficients. For $d=25,26$ the upper support
comparison in Appendix~\ref{fr-coupled} gives $A=.2201$, hence
$y<.89$. Here $T<.608D+.288L$ and $L<.739D$.

For completeness the lower bounds on $a$ at rank 16 require no
further displacement estimate. For $16\le d\le21$ substitute the
listed lower endpoints in $da^2+.25342a-1$. Each value is negative.
For $22\le d\le26$, suppose that $a$ does not exceed the respective
number in
\[
 .21367,\quad .20984,\quad .20620,\quad .20276,\quad .19948 .
\]
Then $y<.89$. Thus $L\le.90T$ and the signed projection and
exterior calculation in Appendix~\ref{auentrance} give
$x_*-a<.457D$. Put $r_*=1+x_*^{-2}-b/x_*\le17$.
By \eqref{hk-displacement} the coefficient of $x_*-a$ is at most
$2/.242-.25<8.015$, since $1/x_*>b$.
Consequently $D>.214(d-16)a^2$. Substituting the five endpoints
in $(d-.214(d-16))a^2+.25342a-1$ gives negative values again.

\section{Tail estimates at the last three crossings}\label{app:sixteenth-tail}
\running{Tail estimates at the last three crossings}
\subsection{The sixteenth crossing}

Write $T=L_*$, $D=D_0$ and use $W$ as in \eqref{hk-physical}.
Let $b_-,b_+$ bound $\mathsf B$ in the current row, $e_+$ bound
$\eps$ above, and $a_0$ bound $ab$ below. The tables of \texttt{verify16.py} follow
\texttt{S98zzzb}--\texttt{S98zzzl}, in order of dimension.
For $L\ge T$ put $U=V=1$, $\eta=L$, $I=1-(p/r)^3$, $J=1-(p/r)^2$.
At the switch either radial derivative is valid almost everywhere
on its level set since $\nabla L=0$ there. In \eqref{hk-schur},
$\mathcal A=1.15$ and $\mathcal C=\mathsf B(1+.15 I)/p^2$.
Use the constant part of the row's spectral estimate at $L>0$.
For $\mu=.01606$, let $t_0$ be the resulting lower constant in
$\tau_*\ge t_0+a_0/p-\mu/j$. Take $j=.42$ at $n=17$ and $.40$
otherwise, except that for $p\le1$ take $.54$ at $20\le n\le24$
and $.53$ at $n\ge25$. The two bounds
\[
 \frac{p^4W}{r^6}\le\frac4{27}
 \left(\frac{1}{b_-(1-b_-(1+D)/4)}\right)^3,\qquad
 \frac{p^4W}{r^6}\le \frac{T+D}{(1+b_-T/4)^6}\quad(p\le1)
\]
give $R_*\ge .17-jp^4W/r^6>0$.
The first maximizes $p^4(1+D+L-p^2)$ and then
$(1+D+L)/(1+b_-L/4)^2$. In the second the first maximum up to
$p=1$ is attained at one and the resulting quotient decreases in $L$.
Indeed $(p/r)^2\le 1/[b_-(1-b_-(1+D)/4)]$, whose cube is at most
four on each row, so $|I|\le1$.

Put $u=b_+/4$ and $l=1/4$ for $n\le21$, $l=b_-/4$ otherwise.
Write $m=m_0-m_2/(1+uL)^2$ for the upper bound on $\mathcal P/p^2$.
Indeed $r^{-2}\le\sigma$, so one can take $m_2$ twice the bound on
$|\Pi K^\top\nu|$ and $m_0\ge\sigma(m_2+b_+\|\Pi K^{-1}\nu\|)$.
Use $\tau_*\ge t+a_0/p$ with $t\le t_0-\mu/j$.
The identity
\[
 I/2-.85I^2/4-(1+.15I)^2/4.6=-(1-I)^2/4.6
\]
combines the two terms proportional to $\mathsf B^2W/p^2$ with the
corresponding term of the completed square after multiplication by
$p^2$. Thus a lower bound for
$p^2(\mathcal E-(\mathcal P+\mathcal C\sqrt W)^2/4.6)$ is
\begin{align*}
 &(A-B/p)J^2+p^4[(C-E/p)L^2-.68W]-C_*p^2L^2\\
 &\quad-H\sqrt W-\delta W/(t+a_0/p)
 -\frac{Fp^4W/(1+lL)^6+Gmp^2\sqrt W+p^6m^2}{4.6}.
\end{align*}
Here $B$ is a scalar coefficient distinct from $\mathsf B$.
Take $F\ge b_+^2$, $G\ge 2.30 b_+$, $H\ge b_+|\Pi K^\top\nu|$,
$\delta\ge\mu\|K\|^2$, subject to the refinement below.
The bounds
\[
 0<A-B/p\le .85(2/e_+-b_+/p)/4,\quad
 C-E/p\le .17(2/e_+-b_+(1+2D/T)/p)
\]
are affine checks in $1/p$. For $p\ge1$ use the last right side at
$p=1$ in place of $C-E/p$.

For $25\le n\le27$, $p\le1$, $L\le25$, put
$\|K-\kappa I\|\le R$. In the direction $v=X_*/\sqrt W$ take
$x=\mathsf B|h|$ and $y=\eps\mathsf B^2p^2h^2\sqrt W/(4\tau_*)$.
The combined unscaled cost divided by $\sqrt W$ is at most
\[
 x|\nu\cdot Kv|+y|Kv|^2
 \le y(\kappa^2+R^2)+R\sqrt{x^2+4\kappa^2y^2}
 \le Rx+y(\kappa^2+R^2+2R\kappa^2 y/x).
\]
This uses $v\perp\nu$. If $W=0$ or $h=0$ the cost vanishes.
Since $y/x\le\mu\sqrt{26+D}/(b_-(t+a_0))$, one may take
$H\ge b_+R$ and $\delta=.107,.109,.116$ respectively here.
Both bounds hold at $L=25$.

For $p\ge1$ complete a square using $W+p^2\le L+1+D$ to obtain
\[
 p^2m^2+Gm\sqrt W/p^2\le(L+1+D)m^2+G^2/4 .
\]
Since $2Lm'\le16m_2/27<m(T)$, the term $(L+1+D)m^2/L^2$
decreases. Divide the lower bound by $p^4L^2$, drop the $J^2$
term and use $W\le L+D$. With $X=T+D$ a lower bound is
\[
 .17(2/e_+-b_+(1+2D/T))-C_*
 -\frac{.68X+H\sqrt X+\delta X/t}{T^2}
 -\frac{FX/(1+lT)^6+(X+1)m(T)^2+G^2/4}{4.6T^2}.
\]
This exceeds $.01316$ in every row.

For $p\le1$ replace $J$ by $1-p^2/(1+lL)^2\ge0$, $W$ by
$d=L+1+D-p^2$, and $\sqrt W$ by $(d+c^2)/(2c)$ with $c>0$
constant on each interval of $s=1/L$. Set $e=0$ through $n=19$
and $e=1$ thereafter. In the first three rows $B=E=0$.
Multiply by
\[
 p^e s^2(tp+a_0)(s+l)^6(s+u)^4 .
\]
As $sd=1+s(1+D-p^2)$ and $(s+u)^2m=m_0(s+u)^2-m_2s^2$,
every term is polynomial of bidegree at most $(12,7+e)$, including
at $s=0$ by continuation. Use successive cuts $0,1/T$ with $c=2$ for $n=17$,
$0,.15,1/T$ with $c=3,2$ for $n=18$ and
$0,.15,.45,1/T$ with $c=3,2,1.5$ for $19\le n\le24$.
For the last three rows cut at $0,.04,.125,.2,.45,5/6$
and take $c=6,3.3,2.8,2,1.5$ respectively.
On the 36 closed subrectangles all 5850
Bernstein coefficients of degree $(14,9+e)$ exceed
$8.54\cdot10^{-10}$. This can be checked directly by replacing
each monomial $x^j$ in either variable on $[a,b]$ by its coefficient
at index $i$ in degree $N$,
\[
 \sum_{h=0}^{\min(i,j)}
 \binom jh a^{j-h}(b-a)^h\binom ih\big/\binom Nh .
\]

\subsection{The four preceding frames}
For \texttt{S99r} and \texttt{S98zzzq,s,u}, replace $.68$ by $4\beta$
and $.17$ in the radial coefficient by $\beta$, where
$\beta=.17,.17,.19,.21$, respectively. Use $e=1$ and the rows
of \texttt{verify14\_15.py}. For the second row at $p\le.33$,
$\eps<(.33/1.34)^2$ by $u>1.34$ in the support notation of
Appendix~\ref{aushape}. In the last two rows the projected-column
square is bounded by a convex quadratic in $v=.90-(1+uL)^{-2}$. Its chord
on $[0,.90]$ gives the bounds $2.175+10.84v$ and $2.29+14.13v$.
Use these for $p\ge1$ in place of $m^2$. For a chord of slope $k$,
$kLv'\le8k/27$ is smaller than the chord at $T$.
For $p\le1$ use a constant $m$ on either side of $s=.45$ and omit
the clearing factor $(s+u)^4$ in these two rows.

In the last two rows the term $-H\sqrt W$ can be omitted through
$p=.47,.44$, respectively. Put $z=\nu\cdot KX_*$,
$c_0=\eps\mathsf Bph/(2\tau_*)$, $h=I/p^2>0$. On these
intervals $0<c_0<1$ and $1-p^2\|K\|\ge c_0/(1-c_0)$, using
$c_0\le ab/[2(tp+a_0)]$. If $z\ge0$ the term $\mathsf Bhz$
is favorable. If $z<0$, the absolute normal component in the
completed square is at least
$(1-c_0)|z|+(1-p^2\|K\|)/p$.
Its cross product times $\tau_*/\eps$ pays $\mathsf Bh|z|$.
Thus the same completion works on the closed intervals, including the
joins. Direct expansion gives degrees $(12,8)$ on eleven rectangles
and $(8,8)$ on eight. All $2783$ elevated coefficients are positive.
\section{The central and shifted rectangles}\label{app:central}
\running{The central and shifted rectangles}

We give a second calculation for the fifteen parameter rows
of Section~\ref{hk-section}, including the shifted rectangles for
$k=15$, $26\le n\le29$. We use the geometric and spectral data of
\texttt{S99r}, \texttt{S98zzzq}, \texttt{S98zzzs}, \texttt{S98zzzu},
\texttt{S98zzzw} and \texttt{S98zzzb}--\texttt{S98zzzl}.
Write $B=\mathsf B$, and retain $W=1+D_*+L-p^2$.

\subsection{The lower coefficients}
For a pressure interval $[b_0,b_1]$ for $B$, set
\[
 e_+=\min(e_0,(\bar b/b_0)^2),\qquad
 D_+=\min(D_0,(d_{\max}+b_0)(\bar b/b_0)^2-1),
\]
where $\bar b$ bounds $b$ and $e_0$ bounds $\eps$.
This uses the decreasing function $(d+B)/B^2$.
In the last two $k=15$ rows take the further minimum with
$.202+1.62(b_1-1.085)$ and $.303+.43(b_1-1.16)$ respectively.
Indeed at the upper bound $a_i$ on $a$ in each dimension from
\texttt{R296} and \texttt{R298}, $da_i^2+\bar b a_i-1$
is below the corresponding expression at $.2591/a_i$, and
$B\ge .2591/a_i$. In the very last of these rows use
$\min(.048,.06435D_+ b_1^4)$ as an upper bound on the one
global centering price.

Put $x=L_-$, $G_0=gx^2$ with $g$ the coefficient from the relevant
spectral split. For a constant split take $g=0$. Let $\lambda$
be the high odd threshold and $\lambda_0$ the lower odd bound.
If $q_0$ bounds the low mass fraction of $H_0$, the split with
$m=\sqrt{.83}(1-G_0)$ gives a low-projection expense at most
\[
 .83(\lambda-\lambda_0)
 \left(\frac{\omega}{\omega-1}q_0\E|H_0|^2+
 \omega\E G_0^2|H_0|^2\right),
\]
by Young's inequality, with $\omega=1.75$ in dimension 22 at $k=16$
and $1.5$ otherwise. Let $t_0$ bound
$.83(\lambda-\omega(\lambda-\lambda_0)q_0/(\omega-1))-1$
from below. For $g=0$ instead take $.83$ times the position-orthogonal
gap minus one. Use the losses in Appendix~\ref{fr-last}, keeping
the sharper first-mode floors in the loss before rounding them down
to $.84,.83$ in the last two rank-$15$ quadratic terms. Differentiating $m$ as in \eqref{hk-weighted-energy}
adds $.83(1-G_0)(4G_0+4gB\eps x(p-1)-8g\eps W)$ on $L<0$.
Consequently after the Young cost with parameter $j>0$ we may use
\begin{align*}
 R_* &\le .17+.83(2G_0-G_0^2)-jp^4W/r^6,\\
 \tau_* &\le t_0+a_0/p-\mu/j
 +.83[(4-2\lambda)G_0-(4-\lambda+\omega(\lambda-\lambda_0))G_0^2]\\
 &\quad-.83(1-G_0)\eps g[4Bx(1-p)_++8W]\mathbf1_{\{L<0\}},
\end{align*}
where $a_0\le ab$, $\mu\ge b^2/4$. Choose positive lower endpoints
$R_*,\tau_*$ on the entire rectangle. They are used in the whole
squares before any expansion. In particular set $c=B^2/(4R_*)$,
$d_0=\mu/\tau_*$ even in the mixed products.

\subsection{Factorization}
Write $v=L_+$, $s=3$ at $k=16$, $n=17,18$, and $s=4$ otherwise,
$q=L_*^{-s}$, $\Omega=1-qv^s$. Thus $\eta=L(1-\Omega)$.
Put
\[
 z_1=\frac{1+r/p}{2r^2},\quad
 T_1=\frac2p+\frac{2p}{r(p+r)},\quad
 D_r=D_*+(1-B/2)L-(BL/4)^2 .
\]
Then $z=z_1(p-r)$, $h=-T_1z$ and $W=D_r-2pr^2z$.
Use this last substitution only in the taper derivative.
Take $U=V=0$. With $f=0$ except in the shifted comparison below,
put $\widehat\vartheta=\vartheta+f$.
For the unshifted test use a pair $(u,w)$ of singular-value bounds
as specified below. The coefficients of \eqref{hk-schur} with
$\mathcal P=0$, $\mathcal C=C_0L+C_1z$,
$\mathcal E=G L^2+H Lz+Y z^2$ are
\begin{align*}
 \mathcal A&=1.15+B\vartheta p^2-c\widehat\vartheta^2p^4
    -cWf^2p^2-d_0(\sigma p^3w+fp)^2,\\
 C_0&=4\beta\Omega r^3-\sigma B^2(1+r+r^2)/4,\\
 C_1&=-2B/p-(\sigma B-4\beta L\Omega)(p^2+pr+r^2)/z_1\\
 &\quad +T_1(\alpha B-2c\widehat\vartheta p^2-2d_0\sigma p^4),\\
 G&=\beta Bp\Omega(1-B/2)-C_*+\beta p^2q
 \big[(2/\eps-B/p)v^s-2BD_*v^{s-1}/p-4(s+1)v^{s-2}D_r\big],\\
 H&=-2\beta Bp\Omega/z_1+8\beta(s+1)q p^3r^2v^{s-1},\\
 Y&=\alpha(2/\eps-B/p)-WT_1^2(c+d_0p^2u^2+\alpha B^2/4).
\end{align*}
On $L\le0$ the bracket in $G$ vanishes. Else it is bounded below
by the polynomial
\[
 [2/e_+-b_1/p_-+(s+1)b_0^2/4]v^s
 -[4(s+1)(1-b_0/2)+2b_1D_+/p_-]v^{s-1}
 -4(s+1)D_+v^{s-2},
\]
where $p_-$ is the lower support endpoint. Use its smallest Bernstein
coefficient on the interval. All other expressions use interval
endpoints, retaining $B\widehat\vartheta=2(\sigma-r^{-2})+Bf$.

For $f=0$, diagonalize $K^\top K$, writing $X_*=\sqrt W\,n_0$ with
$n_0$ unit. Distribute the scalar terms with weights $n_{0,i}^2$.
At a fixed component and fixed gradient the form is concave in the
eigenvalue $\xi$, since its dependence is a sum of nonpositive
multiples of $\xi$ and $1/\xi$. Thus use $(u,w)=(\sqrt\xi,1/\sqrt\xi)$
at the two endpoints $\xi=K_-^{-2},K_+^2$, where $K_-,K_+$
bound $\|K^{-1}\|,\|K\|$ respectively. Use the same $j$ at both.

\subsection{The shifted sector}
For $k=15$, $26\le n\le29$ subtract the single zero integral
of $Bfp^2 Z\cdot(K^\top-K)\nu$ with $f=1.2(x-.12)_+$.
This is \texttt{S98zzzv}, (V.1), and \texttt{S98zzzw}, (W.1).
On the two shifted rectangles the three square costs are
\[
 c|hX_*-\widehat\vartheta p^2 Z|^2+cWf^2p^2|Z|^2+
 d_0|\sigma p^3K^{-\top}Z-phKX_*+fpZ|^2 .
\]
Use $(u,w)=(3.40,2.47)$ from \texttt{V224}. The product
$K^{-1}K=I$ supplies the unshifted mixed term. Allow any
perturbation of $C_1$ of size at most $2d_0ufp^2T_1$ to account
for the other mixed term when bounding the magnitude of the
linear gradient column. This follows from the triangle inequality
even if the linear expense is not parallel to $X_*$. The tangential
energy has now been used. There is no polar or tangential refinement
in this case.

\subsection{Sign criteria}
First take $S=W_+/(4\mathcal A_-)$ with positive lower
$\mathcal A_-$ and upper $W_+=1+D_++L_{\max}-p_-^2$.
Replacing the square coefficient by $S$ before expansion gives
the lower form
\[
 aL^2+bLz+cz^2,\qquad
 a=G_--S\sup C_0^2,\quad c=Y_--S\sup C_1^2,\qquad
 b\in[H]-2S[C_0][C_1].
\]
Here $c$ is local to this quadratic. Check positive definiteness
at the two ends for $b$. Alternatively, divide by $L^2$ if
$0\notin[L]$ and test the quadratic on $[z]/[L]$, or divide by
$z^2$ if $0\notin[z]$ and use $[L]/[z]$. Check endpoints and
any minimizing vertex. At $L=z=0$ no division occurs.

Only at $k=16$, $n=27$ do we also use the tangential estimate.
When $L\le0$, $z>0$, $W_+<.13$, take $\chi\in\{.16,.31,.06\}$
with $\chi W_+<R_*$. Put $b'=1.673-B/(2p)\in(0,1.505)$.
By \texttt{V204} with $U=0$, before the polar test add
$\chi p^2$ to $\mathcal A$, subtract $2\chi p b'$ from
$\mathcal C$ and add
\[
 E'=\chi W_+\left((b'_-)^2-
       \frac{R_*}{R_*-\chi W_+}(1.505)^2\right)
\]
to $\mathcal E$. Indeed the unused tangential square dominates
$\chi|pZ-b'X_*|^2-\chi R_*|(K-1.673I)X_*|^2/(R_*-\chi W)$
by completing a square. Now divide by $z^2$ and minimize
$G_-(L/z)^2+H(L/z)$ on the ratio interval at both ends for $H$.
Add $Y_-+E'/z_{\min}^2$, then subtract the upper cost of
$(C_0 L/z+C_1-2\chi p b'/z)^2W/(4(\mathcal A+\chi p^2))$.
One pair $(j,\chi)$ must work at both polar endpoints.

In \texttt{central.py} the 391 closed initial boxes give 21021
accepted leaves and 3630 leaves excluded by $W_+<0$ or $D_+<0$.
The shifted sector accounts for 9932 accepted leaves. The tangential
estimate is used on 103 leaves. This independent partition verifies
the signs on the central regions without relying on the original
subdivision counts.


\begin{thebibliography}{99}
\bibitem{ref1} W.~K. Allard, \emph{On the first variation of a varifold}, Ann. of Math. (2) \textbf{95} (1972), 417--491.
\bibitem{afp} L. Ambrosio, N. Fusco and D. Pallara,
\href{https://doi.org/10.1093/oso/9780198502456.001.0001}{\emph{Functions of Bounded Variation and Free Discontinuity Problems}},
Clarendon Press, Oxford, 2000.
\bibitem{ref3} M. Barchiesi, F. Cagnetti and V. Julin, \emph{Double-arc rearrangement and the symmetric isoperimetric problem in Gauss space}, \href{https://arxiv.org/abs/2610.15133}{arXiv:2610.15133} (2026).
\bibitem{ref4} M. Barchiesi and V. Julin, \href{https://doi.org/10.1007/s00440-019-00947-9}{\emph{Symmetry of minimizers of a Gaussian isoperimetric problem}}, Probab. Theory Related Fields \textbf{177} (2020), 217--256.
\bibitem{ref5} F. Barthe, \href{https://doi.org/10.1017/S0024609301008141}{\emph{An isoperimetric result for the Gaussian measure and unconditional sets}}, Bull. London Math. Soc. \textbf{33} (2001), 408--416.
\bibitem{ref6} C. Berg and H.~L. Pedersen, \href{https://doi.org/10.4310/MAA.2006.v13.n1.a4}{\emph{The Chen--Rubin conjecture in a continuous setting}}, Methods Appl. Anal. \textbf{13} (2006), 63--88.
\bibitem{borell} C. Borell, \href{https://doi.org/10.1007/BF01425510}{\emph{The Brunn--Minkowski inequality in Gauss space}}, Invent. Math. \textbf{30} (1975), 207--216.
\bibitem{ref9} J. Chen and H. Rubin, \href{https://doi.org/10.1016/0167-7152(86)90044-1}{\emph{Bounds for the difference between median and mean of gamma and Poisson distributions}}, Statist. Probab. Lett. \textbf{4} (1986), 281--283.
\bibitem{ref10} S. Chen, \emph{The dimension-free symmetric Gaussian isoperimetric profile: finite attainment and critical rank}, \href{https://hexagonmath.org/pdf/2611.00518v1}{Hexagon 2611.00518v1} (2026).
\bibitem{cm} T.~H. Colding and W.~P. Minicozzi II, \href{https://annals.math.princeton.edu/2012/175-2/p07}{\emph{Generic mean curvature flow I; generic singularities}}, Ann. of Math. (2) \textbf{175} (2012), 755--833.
\bibitem{dey} A. Dey, \href{https://doi.org/10.1007/s00039-022-00610-x}{\emph{A comparison of the Almgren--Pitts and the Allen--Cahn min-max theory}}, Geom. Funct. Anal. \textbf{32} (2022), 980--1040.
\bibitem{gaspar} P. Gaspar, \href{https://arxiv.org/abs/1710.04719}{\emph{The second inner variation of energy and the Morse index of limit interfaces}}, J. Geom. Anal. \textbf{30} (2020), 69--85.
\bibitem{guaraco} M.~A.~M. Guaraco, \href{https://doi.org/10.4310/jdg/1513998031}{\emph{Min--max for phase transitions and the existence of embedded minimal hypersurfaces}}, J. Differential Geom. \textbf{108} (2018), 91--133.
\bibitem{morgan} S. Heilman, \href{https://doi.org/10.1353/ajm.2021.0000}{\emph{Symmetric convex sets with minimal Gaussian surface area}}, Amer. J. Math. \textbf{143} (2021), 53--94. We cite \href{https://arxiv.org/abs/1705.06643v3}{arXiv:1705.06643v3}.
\bibitem{ref15} S. Heilman, \emph{Convex cylinders and the symmetric Gaussian isoperimetric problem}, \href{https://arxiv.org/abs/2204.12003v1}{arXiv:2204.12003v1} (2022).
\bibitem{bubbles} S. Heilman, \emph{Stable Gaussian minimal bubbles}, Calc. Var. Partial Differential Equations \textbf{65} (2026), Paper No.~271, \href{https://doi.org/10.1007/s00526-026-03408-z}{doi:10.1007/s00526-026-03408-z}.
\bibitem{hies} F. Hiesmayr, \href{https://doi.org/10.1080/03605302.2018.1517790}{\emph{Spectrum and index of two-sided Allen--Cahn minimal hypersurfaces}}, Comm. Partial Differential Equations \textbf{43} (2018), 1541--1565.
\bibitem{ht} J.~E. Hutchinson and Y. Tonegawa, \href{https://doi.org/10.1007/PL00013453}{\emph{Convergence of phase interfaces in the van der Waals--Cahn--Hilliard theory}}, Calc. Var. Partial Differential Equations \textbf{10} (2000), 49--84.
\bibitem{kz} D. Ketover and X. Zhou, \href{https://doi.org/10.4310/jdg/1536285626}{\emph{Entropy of closed surfaces and min-max theory}}, J. Differential Geom. \textbf{110} (2018), 31--71. See \href{https://arxiv.org/abs/1509.06238}{arXiv:1509.06238}.
\bibitem{lamanna} D.~A. La Manna, \href{https://doi.org/10.1515/acv-2017-0007}{\emph{Local minimality of the ball for the Gaussian perimeter}},
Adv. Calc. Var. \textbf{12} (2019), 193--210.
\bibitem{ref18} M.~M.-C. Li, D. Parise and L. Sarnataro, \href{https://doi.org/10.1007/s00205-024-02070-z}{\emph{Boundary behavior of limit-interfaces for the Allen--Cahn equation on Riemannian manifolds with Neumann boundary condition}}, Arch. Ration. Mech. Anal. \textbf{248} (2024), Paper No.~124. We cite \href{https://arxiv.org/abs/2312.07210v1}{arXiv:2312.07210v1}.
\bibitem{vone} M. Liu, \emph{Symmetric Gaussian isoperimetry in prescribed dimension and noise stability at small correlations}, \href{https://doi.org/10.5281/zenodo.25314176}{Zenodo 25314176}, v1 (17 December 2026).
\bibitem{standalone} M. Liu, \emph{Symmetric Gaussian isoperimetry in prescribed dimension},
\href{https://doi.org/10.5281/zenodo.25380907}{Zenodo 25380907}, v1 (18 December 2026).
\bibitem{plane} Z. Liu, \emph{Symmetric Gaussian isoperimetry and quantitative stability in the plane}, \href{https://doi.org/10.5281/zenodo.23278359}{Zenodo 23278359} (2026).
\bibitem{ref19} F. Maggi, \emph{Sets of Finite Perimeter and Geometric Variational Problems}, Cambridge University Press, 2012.
\bibitem{ref20} E. Milman, \emph{The symmetric Gaussian isoperimetric problem in the plane}, \href{https://arxiv.org/abs/2611.12456}{arXiv:2611.12456} (2026).
\bibitem{ref21} J. Milnor, \emph{Morse Theory}, Annals of Mathematics Studies, vol.~51, Princeton University Press, 1963.
\bibitem{sudakov} V.~N. Sudakov and B.~S. Tsirel'son, \emph{Extremal properties of half-spaces for spherically invariant measures}, Zap. Nauchn. Sem. LOMI \textbf{41} (1974), 14--24. English translation, \href{https://doi.org/10.1007/BF01086099}{J. Soviet Math. \textbf{9} (1978), 9--18}.
\bibitem{tw} Y. Tonegawa and N. Wickramasekera, \href{https://doi.org/10.1515/crelle.2011.134}{\emph{Stable phase interfaces in the van der Waals--Cahn--Hilliard theory}}, J. Reine Angew. Math. \textbf{668} (2012), 191--210.
\bibitem{ref30} C. Viana, \href{https://doi.org/10.4310/jdg/1695236595}{\emph{Isoperimetry and volume preserving stability in real projective spaces}}, J. Differential Geom. \textbf{125} (2023), 187--205. Lemma numbers refer to \href{https://arxiv.org/abs/1907.09445v2}{arXiv:1907.09445v2}.
\bibitem{ref31} N. Wickramasekera, \emph{A general regularity theory for stable codimension 1 integral varifolds}, Ann. of Math. (2) \textbf{179} (2014), 843--1007. See \href{https://arxiv.org/abs/0911.4883v2}{arXiv:0911.4883v2}, Section~18.
\bibitem{ref32} J.~J. Zhu, \href{https://doi.org/10.1007/s00526-018-1417-8}{\emph{First stability eigenvalue of singular minimal hypersurfaces in spheres}}, Calc. Var. Partial Differential Equations \textbf{57} (2018), Paper No.~130. We cite \href{https://arxiv.org/abs/1610.04816v2}{arXiv:1610.04816v2}.
\bibitem{ref33} J.~J. Zhu, \href{https://doi.org/10.4310/jdg/1583377215}{\emph{On the entropy of closed hypersurfaces and singular self-shrinkers}}, J. Differential Geom. \textbf{114} (2020), 551--593. We cite \href{https://arxiv.org/abs/1607.07760v1}{arXiv:1607.07760v1}.
\end{thebibliography}
\end{document}